\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{microtype,booktabs,graphicx,xcolor,xurl,fancyvrb}
\usepackage[a4paper,textwidth=166mm,top=23mm,bottom=25mm,headheight=15pt]{geometry}
\definecolor{navy}{RGB}{20,62,91}
\usepackage[colorlinks,linkcolor=navy,urlcolor=navy,citecolor=navy,bookmarksnumbered=true,pdfauthor={Kaiwen Jin}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}

\newcommand{\step}[1]{\hyperref[#1]{#1}}
\newcommand{\clauselabel}[1]{\phantomsection\label{#1}}
\newcommand{\clause}[2]{\subsection*{#1.\enspace #2}\clauselabel{#1}\addcontentsline{toc}{subsection}{#1.\enspace #2}}
\newcommand{\subclause}[2]{\subsubsection*{#1.\enspace #2}\clauselabel{#1}\addcontentsline{toc}{subsubsection}{#1.\enspace #2}}
\newcommand{\filename}[1]{\nolinkurl{#1}}
\newcommand{\tabfit}[1]{\begingroup\setbox0=\hbox{#1}\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi\endgroup}

\newcommand{\point}{\par\smallskip\noindent\hangindent=1.5em\makebox[1.5em][l]{\(\bullet\)}\ignorespaces}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\title{The Ernst--Brito conjecture for three-dimensional inelastic hard spheres and sharp relaxation for hard potentials}
\author{Kaiwen Jin\thanks{\texttt{yui.ui.siki@gmail.com}}}
\date{January 3, 2027}
\maketitle
\begin{abstract}
We prove uniqueness and global attraction of the self-similar cooling
profile for the homogeneous inelastic Boltzmann equation in three dimensions
with uniform scattering, for every restitution coefficient $0<\alpha<1$
and collision power $0<\gamma\le1$. At $\gamma=1$ this settles the
Ernst--Brito conjecture for three-dimensional inelastic hard spheres in
its uniqueness and attraction formulation and answers AIM~239 in full,
without a symmetry hypothesis. We take centered profiles of positive
energy and finite $(2+\gamma)$-moment. Every initial probability of
finite positive centered energy is allowed, with the $(2+\gamma)$-moment
of the solution locally integrable in time from zero. In velocities relative to the conserved mean and
rescaled by $(1+t)^{1/\gamma}$ the error in total variation with quadratic
weight is $O((1+t)^{-1})$. This rate is sharp. The entire first-order
term is a time translation of the cooling curve. To prove this we first
eliminate angular components on complete limiting trajectories and
contract the radial distribution in squared speed. With a radial collision
partner we then obtain a strictly faster rate for the shape at fixed energy.
The proof uses computer-assisted interval bounds.
\end{abstract}
\clearpage
\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\section{Introduction}

A spatially homogeneous granular gas loses kinetic energy at every
inelastic collision with nonzero normal relative velocity. In the frame
of the mean velocity, the gas cools towards a point mass. A different
question emerges if velocities are measured in units of their current
root mean square speed. A thin beam and an isotropic cloud may then have
the same energy. Does the gas eventually forget that distinction? And if
one uses a prescribed cooling scale, how much of the initial distribution
is still visible at first order?

We consider the homogeneous inelastic Boltzmann equation
$\partial_t f=Q(f,f)$ in three dimensions. Here $f$ is the velocity
distribution of a particle, collisions occur at a rate proportional to
the relative speed raised to a power $\gamma$, and scattering is uniform
in the forward representation specified in Section~\ref{TARGET}.
At $\gamma=1$ this includes the physical hard-sphere law. A constant
normal restitution coefficient $\alpha$ specifies the fraction of the
incoming normal speed retained at impact.

\subsection*{The profile and its basin of attraction}

Ernst and Brito \cite[\S I]{eb} asked about attraction in instantaneous
thermal units at fixed inelasticity. Their prediction also concerns
the high-energy tail. We use the name \emph{Ernst--Brito conjecture}
in the hard-sphere sense of Mischler and Mouhot \cite[\S1.4]{mm2},
namely uniqueness and attraction of the self-similar profile. The
distinction between these two properties matters. Existence of a radial
profile for inelastic hard spheres at any restitution in $(0,1)$
was established by Mischler and Mouhot \cite[Theorem~1.1]{mm1}.
Their Conjectures 1 and 2 in \cite[\S5]{mm1} ask for uniqueness and
convergence in rescaled variables. Even uniqueness alone would not
rule out a time-dependent limit of translates of a rescaled solution.

For weak inelasticity, Mischler and Mouhot
\cite[Theorem~1.1 and Remarks~1.2]{mm2} obtained uniqueness and
attraction near elasticity. We refer here to profiles of finite third
moment and to their attraction result with a smallness threshold
depending on an initial third-moment bound. They separated a slow eigenvalue from the rest of
the spectrum near elasticity and obtained a refined expansion for
more regular data. This separation by perturbation from an elastic
Maxwellian gives no immediate comparison at strong inelasticity.
A different limit is available if the power of the relative speed can
vary. At each fixed restitution, Shmalo \cite[main theorem, part (ii)]{sh}
obtains uniqueness in three dimensions for sufficiently small positive
powers, by perturbing from the Maxwell case. The coefficient of $\operatorname{div}(vG)$
in the stationary equation is $(1-\alpha^2)/8$ there and $1/\gamma$
here. Multiplying velocities by a positive factor multiplies this
coefficient by that factor to the power $\gamma$, so the choices
are equivalent for $\gamma>0$.

The solution class also matters. In a recent preprint, Wen
\cite[Theorem~1]{wen} distinguishes flows with an integrated third
moment from weak solutions admitting an incoming flux at large velocities.
The additional stationary laws there have infinite third moment.
As pointed out in \cite[Remark~1]{wen}, the moment argument in
\cite[Proposition~2.1, Step~1]{mm2} invokes \cite[Proposition~3.1]{mm1},
which assumes a locally time-integrable third moment. We use no
uniqueness assertion for stationary laws with only finite energy.
For the selected flow, Wen \cite[Theorems~2--4]{wen} gives global
attraction of finite-energy densities near elasticity with a time
shift, radial attraction near the restitution interval $[0,171/256]$
in three dimensions for nearly uniform scattering, and local angular
stability near uniform scattering at complete inelasticity. In particular,
normalizing the energy, studying entire trajectories and identifying
a time shift have precedents in that work. Local angular stability still
leaves the question of a trajectory that stays away from every radial law.

\subsection*{What remains of the initial law}

For uniform scattering we prove that there is a unique centered
profile of positive energy and finite $(2+\gamma)$-moment at the
prescribed drift, for every $0<\alpha<1$ and $0<\gamma\le1$.
Every initial probability of finite positive centered energy, including
a singular law, gives a unique solution in the class with locally
time-integrable $(2+\gamma)$-moment starting at time zero. Its shape
in thermal units converges to the normalized profile. At the prescribed
velocity scale $(1+t)^{-1/\gamma}$, the error is $O((1+t)^{-1})$ in
total variation with weight $1+|v|^2$. This norm controls the energy
and reduces to weighted $L^1$ for densities.

At $\gamma=1$ the change from an impact normal to a scattering direction
contributes the factor $2\pi$ for surface area on the sphere of normals.
Rescaling the profile by $1/(2\pi)$ therefore gives the unit-drift
density in AIM~239. We verify both directions of this correspondence,
including the third moment and entropy conditions, in \step{P7}.

There is a simple reason to expect the power one in the error.
If $G$ is the stationary law for the prescribed scale, a solution
started on the same cooling curve with time offset $a>0$ has velocity
law $(t+a)^{-1/\gamma}V$ for $V$ of law $G$. Its energy in the prescribed
units is
\[
 E(G)\left(1+\frac{a-1}{1+t}\right)^{-2/\gamma}.
\]
For $a\ne1$ the error is of order $(1+t)^{-1}$. The question is whether
a change of shape can be as slow, or slower. We prove that the entire
first-order term is a time translation. Its coefficient is determined
by a convergent integral of the excess cooling rate along the trajectory.
For this conclusion one needs a strict improvement on the rate for the
shape after its energy is fixed.

\subsection*{Why the two angular estimates differ}

Consider late translates of the law in thermal units, in a clock
whose speed is the root mean square velocity raised to the power
$\gamma$. Such limits exist for all past and future times. On these
histories even a small positive decay rate eliminates an angular component
if it stays bounded in the past. The odd component satisfies an equation
with an even collision partner. Once the odd component vanishes,
we subtract the rotational average from the even law. The collision
partner for the difference is the arithmetic mean of the two laws,
so half of this partner is radial. Exploiting
these two facts in order reduces the problem to a comparison of radial
laws. For those laws equality of mass and energy permits two integrations
in the squared speed. The resulting scalar primitive contracts.

For the sharper rate, the partner in the linear term is now the radial
profile itself. Averaging its direction before estimating the unfavorable
harmonics gives additional dissipation. A second difficulty is that
these angular and radial comparisons only estimate smooth observables.
We prove that the least collision frequency at the radial profile exceeds
the time-translation rate. We obtain a differential inequality for the weighted variation
with damping faster than time translation and a forcing term controlled
by finitely many smooth observables.

We use computer-assisted bounds for the comparison inequalities. After
the reductions to scalar functions and quadratic forms, the checks
enclose continuous parameter intervals, with separate bounds for
unbounded angular orders, frequencies and speeds. The choice of estimates
varies over the parameter range. In particular, at intermediate powers
we use reflection to treat several angular projections together. The
subdivisions describe where the estimates work and have no asserted
physical significance.

Theorem~\ref{cooling} concerns a fixed parameter pair. It gives no
uniformity as $\gamma$ tends to zero or $\alpha$ tends to one and
does not address general angular laws, spatial dependence or a pointwise
tail asymptotic. We give the proof from the comparison estimates in
Section~\ref{synthesis}. Sections~\ref{FLOW}--\ref{RADIAL} treat the evolution,
weighted variation and radial contraction. Sections~\ref{FORMS}--\ref{COVER}
establish the angular estimates over the full parameter range.
Appendix~\ref{REPLAY} describes how to reproduce the finite comparisons.
\section{The equation and the cooling law}\label{TARGET}

Consider a spatially homogeneous gas in $\mathbb R^3$. Fix a constant
coefficient of normal restitution $0<\alpha<1$ and a collision power
$0<g=\gamma\le1$. Write $q=(1+\alpha)/2$, $\beta=q(1-q)$.
Given the incoming velocities $v,w$, put $u=v-w$. With $\omega$ uniform
on the unit sphere, the outgoing velocities are
\[
 v'=v+\frac q2(|u|\omega-u),\qquad w'=v+w-v'.
\]
In particular the angular average below uses \emph{probability} area.
The collision operator has symmetric bilinear polarization and satisfies
\[
 \langle Q(f,f),\psi\rangle
 =\tfrac12\iint |u|^g\mathbb E_\omega
 [\psi(v')+\psi(w')-\psi(v)-\psi(w)]\,df(v)\,df(w).
\]
The integrand vanishes for $u=0$. We test distributional identities against
compactly supported smooth functions and identify densities almost everywhere.

For a finite real Borel measure $H$ let $m_j(H)=\int|v|^j\,d|H|(v)$ for $j>0$.
Write $X_j$ for the space with finite norm
$\|H\|_{X_j}=\int(1+|v|^j)\,d|H|(v)$. This is weighted total variation
with no factor $1/2$. For a probability law $f$ write $E(f)$ for its
centered second moment, so $E(f)=m_2(f)$ in the frame of the mean.
Let $S_a$ denote pushforward by multiplication by $a>0$ and put
$D H=\mathscr D H=\operatorname{div}(vH)$.

We subtract the conserved mean before rescaling. In these coordinates
a physical solution is a centered probability curve continuous in $X_2$
such that for every finite $t\ge0$
\[
 \int_0^t m_{2+g}(f_r)\,dr<\infty,\qquad
 f_t=f_0+\int_0^t Q(f_r,f_r)\,dr .
\]
The integral is an integral of measure kernels. The moment condition includes
the initial time even when $m_{2+g}(f_0)$ is infinite. In particular the
uniqueness assertion below specifies a class of solutions.

\begin{theorem}[Cooling and time shift]\label{cooling}
For every initial probability with finite, strictly positive centered energy
there is exactly one physical solution after centering.
There is exactly one centered stationary probability $G=G_{\alpha,g}$ of
positive energy with finite $(2+g)$-moment satisfying
\[
                       Q(G,G)=g^{-1}\mathscr D G .
\]
It is radial and has a density. For $\tau=\log(1+t)$ let
$g_\tau=S_{(1+t)^{1/g}}f_t$. Then
\[
 \|g_\tau-G\|_{X_2}\le C(\alpha,g,f_0)e^{-\tau}
 \qquad(\tau\ge0).                                                   \tag{1}
\]
More precisely, there is a unique $T\in\mathbb R$ and some $\delta>0$
such that
\[
 \begin{aligned}
 T&=\lim_{t\to\infty}\left[\left(\frac{E(G)}{E(f_t)}\right)^{g/2}-t\right],\\
 g_\tau-G&=(T-1)e^{-\tau}Q(G,G)+O_{X_2}(e^{-(1+\delta)\tau}).
 \end{aligned}                                                       \tag{2}
\]
The exponent in (1) is optimal for the class at every parameter pair.
\end{theorem}

The data may be nonradial or singular. For densities, (1) is the weighted
$L^1_2$ estimate. The constants, the remainder threshold and $\delta$ may
depend on both parameters and the initial law. Formula (2) describes
nonlinear trajectories. It gives no spectral classification on a space of
arbitrary signed measures.

\begin{corollary}[Three-dimensional inelastic hard spheres]\label{aim}
For every $0<\alpha<1$ the problem of uniqueness of the homogeneous cooling
state in AIM~239 \cite{aim} has an affirmative answer in its full stated class.
More explicitly, use surface area $dn$ on $S^2$, replace the rate and angular
average in $Q$ by $|u\cdot n|\,dn$, and use the impact rule
\[
 v'=v-q(u\cdot n)n,\qquad w'=w+q(u\cdot n)n.
\]
For the resulting operator $Q_\alpha$ there is exactly one nonnegative
density $H$ satisfying, in distributions,
\[
 Q_\alpha(H,H)=\operatorname{div}(vH),\qquad
 \int H\,dv=1,\qquad \int vH\,dv=0,
\]
with $\int (1+|v|^3)H\,dv<\infty$ and $\int H|\log H|\,dv<\infty$.
No rotational symmetry is imposed. In the notation of
Theorem~\ref{cooling} this law is $S_{1/(2\pi)}G_{\alpha,1}$.
\end{corollary}

\subsection*{Two ways to rescale}
The prescribed clock $\tau$ retains the time shift. To estimate the shape
alone, measure velocities in units of the instantaneous root mean square
speed and use collision time $s$,
\[
 s(t)=\int_0^t E(f_r)^{g/2}\,dr,\qquad
 F(s(t))=S_{1/\sqrt{E(f_t)}}f_t,\qquad
 \lambda(F)=\frac{\beta}{4}\iint |v-w|^{2+g}\,dF(v)dF(w).
\]
Here $\lambda$ is the coefficient of the dilation term for the law of
unit energy. We write $\Phi$ for a radial stationary law in this
normalization, constructed in \hyperref[F7]{F7}, and $R_*=g\lambda(\Phi)$.
In collision time we shall need decay strictly faster than $e^{-R_*s}$.
This strict inequality makes the correction to the cooling rate integrable
in physical time and determines the constant $T$ in (2).

\paragraph{Notation for the estimates.}
The single letter $g$ abbreviates the power $\gamma$, whereas $g_\tau$
denotes the law in the prescribed scale. Letters and numbers such as \hyperref[F7]{F7} refer to the indicated
subsections. Equation numbers are local to the argument in which they occur.
In the angular estimates the letter $s$ in a multiplier denotes a real Mellin
exponent. In those estimates the time derivative still refers to collision
time. A sphere of radius zero carries the unit mass at its center.

\section{Proof of the cooling law}\label{synthesis}
We first prove Theorem~\ref{cooling} and Corollary~\ref{aim} using
the estimates proved in the rest of the paper. There are two distinct
questions about the shape. To identify a possible limit it suffices to
eliminate every angular component on a trajectory defined for all time.
To compute the first correction in (2) we need a stronger estimate, but
only with the limiting radial law as collision partner. This distinction
will allow different tests for the two questions.

In this section a prime denotes a derivative in collision time $s$ unless
otherwise indicated. A complete history is a normalized trajectory on the
whole real line with all polynomial moments uniformly bounded. Constants
may depend on the fixed parameter pair.

\clause{P1}{Two estimates for the angular components}

By the \hyperref[SOURCES]{integration and transform facts}, \hyperref[FLOW]{flow construction} and \hyperref[RADIAL]{radial comparison}, we obtain global physical solutions, a radial normalized steady \(\Phi\), and compactness of late translates of \(F\), with strong \(X_4\) convergence at fixed translated times by \hyperref[F9]{F9}--\hyperref[F12]{F12}. The clocks and normalized equation are
\[
 Y=(1+t)E(f_t)^{g/2},\quad \tau'=1/Y,\quad Y'=1-g\lambda(F)Y,\quad
 F'=Q(F,F)-\lambda(F)DF,\quad g_\tau=S_{Y^{1/g}}F.
\]
In particular \(Y\) is bounded above and bounded away from zero. The compactness statement supplies complete normalized histories on the entire real line with bounded moments of every order. At this stage there is no symmetry assumption on a complete history.

\hyperref[FORMS]{The transform lemma} defines the Fourier norm and the signed pairing \(D_z\) used in the angular estimates. We distinguish two uses of this form. In both, the partner \(C\) specified below is a probability with finite \((2+g)\)-moment. For a real measure \(H\) with finite fifth absolute moment, vanishing mass, momentum and rotational average, put \(D_z(H)=-\Re(H,2Q(H,\delta_z))_{B_p}\) and write
\[
 B_p(H)=\int |\widehat H(\xi)|^2|\xi|^{-3-p}d\xi,\qquad \sigma=p/2,\qquad
 {\cal L}_{C,p}(H)=\int D_z(H)dC(z)=-\Re (H,2Q(H,C))_{B_p}.
\]
Here \(0<p<4\) and \(B_p(H)^{1/2}\) is the Fourier norm. The corresponding inner product is conjugate-linear in its first slot. A measure of zero mass and momentum satisfies
\[
 |\widehat H(\xi)|\le 2\min(1,|\xi|^2)\|H\|_{X_2}.
\]
This follows by subtracting the first two Taylor terms at small argument. The squared majorant is integrable with the weight by polar integration. In particular the norm controls every fixed compact smooth test by inversion and Cauchy--Schwarz with the reciprocal weight, and vanishing of the norm implies \(H=0\). Fubini in the definition of \({\cal L}\) follows by this bound and the pair energy bound applied at order \(2+g\), since the collision increment at a fixed pair has both cancellations.

Let \(\mathcal R\) average over rotations (replace each velocity by the uniform law at its speed). Let \(P_F=(F+F^-)/2\), where minus denotes reflection at zero, and write \(A=\mathcal RF,\ O=(F-F^-)/2,\ J=P_F-A\). The angular lemmas below supply both of the following statements. All constants and choices of \(p\) are fixed while time evolves.
\point For \(H=O\) use \(C=P_F\). Once \(O=0\) identically, for \(H=J\) use \(C=(P_F+A)/2\). On each bounded complete history there exist exponents \(p\), positive constants \(\epsilon\) and positive locally absolutely continuous functions \(b\) bounded above and below by positive constants, with
\[
 {\cal L}_{C,p}(H)\ \ge\
 \big[\sigma\lambda(F)-(\log b)' +\epsilon\big] B_p(H).                \tag{C}
\]
The relevant functions are constants or powers of speed moments. The strict margin may depend on a uniform bound for the fourth moment on the history.
\point Separately, for each parity of \(H\) there is a possibly different \(p\) and \(d_0>R_*=g\lambda(\Phi)\) such that
\[
 {\cal L}_{\Phi,p}(H)\ \ge\ [\sigma\lambda(\Phi)+d_0]B_p(H).            \tag{L}
\]
Only the radial normalized steady occurs as a partner here.

The closed regions giving these statements are the \hyperref[STAIR]{first family of rectangles}, the \hyperref[BANDS]{middle and connecting bands} and the \hyperref[EDGE]{upper edge}. The exact cover is checked in \hyperref[COVER]{the parameter comparison}. One may choose either complete argument at a shared boundary. No parameter-dependent norm is differentiated in a parameter. All required continuous inequalities, truncations and arithmetic comparisons are part of these lemmas.

\clause{P2}{Complete limits are radial}

Rotation equivariance of the collision rule follows by rotating the uniform vector. In particular \(\mathcal R\) is an orthogonal projection for \(B_p\) by spherical integration in frequency. Reflection commutes with the flow, so bilinearity gives
\[
 O'=2Q(O,P_F)-\lambda(F)DO,\qquad
 J'=(I-\mathcal R)[Q(P_F,P_F)+Q(O,O)]-\lambda(F)DJ.
\]
Both \(O,J\) have the cancellations of \hyperref[P1]{P1}. For the even equation subtract \(Q(A,A)\), which is radial. The remaining first difference is \(2Q(J,(P_F+A)/2)\). Thus with \(O=0\) on the history the two equations have exactly the partners in (C). The odd equation has the indicated form without any restriction on \(J\).

Here is the differentiation rule including singular inputs. If \(H'=K-\lambda(F)DH\) with the two cancellations for \(H,K\), pull back by \(S_{\exp(-\int\lambda(F))}\) on a compact interval as in Section~\ref{FLOW}. This leaves the time integral of the pulled-back \(K\) only. Its \(X_2\) norm is integrably bounded by the moment hypotheses, including for the projected sources. The weighted Fourier images are measurable and have an integrable norm majorant by \hyperref[P1]{P1}. Expanding the squared norm of the pulled-back initial value plus the integrated source and splitting the double integral into the two time orderings gives the integrated derivative formula by Fubini. Restoring dilation, which multiplies squared norm and polarized pairing by the scale to the power \(p\), gives
\[
 \tfrac12 B_p(H)'=\Re(H,K)_{B_p}+\sigma\lambda(F)B_p(H)
\]
a.e. with locally absolutely continuous left primitive. A term \(\mathcal R K\) pairs to zero with \(H\) of zero rotational average.

Apply (C) to \(O\). Then \((B_p(O)/b^2)'\le-2\epsilon B_p(O)/b^2\). Unit energy, bounded mass and the positive lower bound for \(b\) bound this quantity on the whole past. Integrate from a time tending to minus infinity to get \(O=0\) at every time. The same argument now applies to \(J\) and proves \(F=A\) throughout.

\clause{P3}{Identification of the limit}

By \hyperref[F9]{F9}--\hyperref[F12]{F12}, any sequence of late translates has a subsequence converging to a complete normalized law with bounded moments, strongly in \(X_4\) at fixed translated times. \hyperref[P2]{P2} makes this law radial, and Section~\ref{RADIAL}, \hyperref[R1]{R1}(1), makes it identically \(\Phi\). No assumption on convergence of the original nonradial orbit has been made. Consequently \(F\to\Phi\) in \(X_4\), since any sequence violating convergence at time zero of the translates contradicts this extraction. For a probability \(H\) let \(\mu_H\) be the law of \(|v|^2\) under \(H\) (written \(P_H\) in the radial comparison). We use the local distance
\[
 U(A)=\int_0^\infty K(X)\left|\int (x-X)_+\,d(\mu_A-\mu_\Phi)(x)\right|\,dX,
 \qquad K(X)=1+\rho_0 X^{-j},\quad j=1\ \text{or}\ 3/2
\]
with the parameter-dependent weight \(\rho_0>0\) of Section~\ref{RADIAL}. The bound \(2X\) on the hinge difference near zero follows from equal mass and energy, and for \(X>1\) a bound \(C/X^2\) follows from the sixth moments. Thus this distance is finite and continuous on the moment-bounded family.

The scalar \(Y=(1+t)E(f_t)^{g/2}\) satisfies
\[
           Y'=1-g\lambda(F)Y,\qquad \tau'=1/Y,\qquad
           g_\tau=S_{Y^{1/g}}F.
\]
For any sequence of late times take a subsequence along which \(Y\) converges at the translated origin. On any fixed translated compact time interval the convergence of \(F\) just proved gives uniform convergence of the coefficients in the scalar equation. Its integrating factor thus gives a limit solution both forward and backward, bounded above and away from zero for all real times by the same bounds on \(Y\). With \(F=\Phi\) its form is \(1/R_*+C e^{-R_*s}\), forcing \(C=0\). All subsequential limits coincide. By strong compactness at fixed translated times and continuity of dilation of the steady density,
\[
             F\longrightarrow\Phi\ \text{in }X_4,\qquad
             g_\tau\longrightarrow G=S_{R_*^{-1/g}}\Phi\ \text{in }X_2 .
\]
The normalized steady equation and homogeneity give the fixed-clock stationary equation. A stationary competitor in the stated class produces a constant fixed-clock trajectory by the construction in \hyperref[F8]{F8}, so must be \(G\).

\clause{P4}{Nonlinear errors near the radial state}

Use \(W\) for the weighted variation of \(F-\Phi\) equivalent to \(X_4\) in (T2) of \hyperref[T1]{T1}. For the two exponents \(p_o,p_e\) supplied by (L), put \(Z_o=\sqrt{B_{p_o}(O)},\, Z_e=\sqrt{B_{p_e}(J)}\). At late times replace \(P_F,(P_F+A)/2\) by \(\Phi\) in the linear collision terms. Each error is a bilinear term with two \(O(W)\) factors in \(X_{2+g}\), as is the additional even source. The pair energy bound gives an \(O(W^2)\) estimate in \(X_2\), which transfers to the square-root Fourier norm by the moment cancellations. At \(\Phi\), (L) gives both strict margins, possibly with different exponents. Since \(\lambda(F)\to\lambda(\Phi)\), the actual angular inequalities for some \(d>R_*\) at all sufficiently late times are
\[
                    Z_i'+dZ_i\le C W^2,\qquad i=o,e .
\]
Use \(\sqrt{Z_i^2+\varepsilon^2}\), which adds at most \(d\varepsilon\) on the right, and pass in the integrated inequalities. The norms themselves are locally absolutely continuous by the integral majorant for their pulled-back increments in \hyperref[P2]{P2}.

For the entire angular part write \(\Delta=F-A,\ L(\Delta)=\iint|v-w|^{2+g}d\Delta(v)d\Delta(w)\). Rotational equivariance and \(\mathcal R\Delta=0\) kill the mixed radial projections. The radial part obeys
\[
 A'=Q(A,A)-\lambda(A)\mathscr D A+
       \mathcal R Q(\Delta,\Delta)-\delta\lambda\,\mathscr D A,\qquad
 \delta\lambda=\lambda(F)-\lambda(A)=\beta L(\Delta)/4.                       \tag{5}
\]
The last two terms together have zero mass and energy. Let \(\mathcal J\) be the squared-speed pushforward of \(\mathcal RQ(\Delta,\Delta)\). The extra source on the primitive, almost everywhere in \(X\), is
\[
 J_0(X)=\int (x-X)_+\,d\mathcal J(x)+2\delta\lambda\int_{x>X}x\,d\mu_A(x).
\]
For \(X\le1\) replace the upper hinge by the lower hinge \((X-x)_+\) and the second term by \(-2\delta\lambda\int_{x<X}x\,d\mu_A\). Equality holds away from atoms by the two cancellations. Thus \(|J_0(X)|\le X(\|\mathcal J\|_{\rm TV}+2|\delta\lambda|)\) there. For \(X\ge1\) integration of the displayed upper formula costs at most \(C\int x^2 d|\mathcal J|+C|\delta\lambda|\int x^2d\mu_A\). Since \(j<2\), \(|L(\Delta)|\le C\|\Delta\|_{X_{2+g}}^2\), pair energy nonincrease and \(|v-w|^\gamma\le |v|^\gamma+|w|^\gamma\) give
\[
 \int K|J_0|\le C\left(W^2+\|\Delta\|_{\rm TV}\|\Delta\|_{X_{4+\gamma}}\right)
       \le C W^{3/2}                                                     \tag{6}
\]
at late times, using interpolation between \(X_4\) and uniformly bounded \(X_6\) and \(0<\gamma\le1\). The integrated hinge test and absolute value argument of Section~\ref{RADIAL} remain valid because this source is locally bounded in weighted integral. In particular no derivative norm of the moving law \(A\) is used.

\clause{P5}{Strict shape decay}

Apply the forced inequality of \hyperref[R1]{R1}(2) to \(U=U(A)\) in \hyperref[P3]{P3}. In the neighborhood reached there, its coefficient \(a\) exceeds \(R_*\). The source contributes at most \(\int K|J_0|\) by (5), so (6) gives \(U'+aU\le C W^{3/2}\). Every compact smooth test has a radial average \(\varphi(x)\) at speed \(\sqrt x\) with bounded second derivative. Near zero use Taylor expansion through degree five with derivative remainders through order two and the vanishing of all odd spherical averages. Its pairing against \(A-\Phi\) equals the integral of \(\varphi''\) times the hinge difference by the integral Taylor formula. The two affine terms disappear and absolute Fubini costs at most a constant times the fourth moments. Therefore the radial part costs at most \(C U\). The angular parts cost at most \(C(Z_o+Z_e)\) by \hyperref[P1]{P1}. Applying (T2) of \hyperref[T1]{T1} to these finitely many tests gives
\[
 W'+bW\le C(U+Z_o+Z_e),\qquad b>R_*.
\]
Choose \(R_*<\kappa<\min(a,b,d)\). Add a sufficiently large multiple \(N(U+Z_o+Z_e)\) to \(W\) to absorb the linear terms. Then take time sufficiently late that \(NC(W^{1/2}+2W)\le b-\kappa\). This proves \(W=O(e^{-\kappa s})\), and the same estimate for \(|\lambda(F)-\lambda(\Phi)|\) by the quadratic formula and \(2+g\le4\). Since \(\tau'\to R_*\), any \(1<\theta<\kappa/R_*\) now gives
\[
        \|F-\Phi\|_{X_4}+|\lambda(F)-\lambda(\Phi)|
                     =O((1+t)^{-\theta}).                            \tag{8}
\]

\clause{P6}{Time shift and optimality}

The energy identity in physical time gives
\[
 (E^{-g/2})'=g\lambda(F(t)),\qquad
 T=\frac{E(0)^{-g/2}}{R_*}
       +\int_0^\infty\left(\frac{\lambda(F(t))}{\lambda(\Phi)}-1\right)\,dt .
\]
Here \(F(t)\) abbreviates \(F(s(t))\), \(E(0)=E(f_0)\), and the derivative is in \(t\). The integral is finite on bounded intervals by positive energy and its identity, and absolutely convergent at infinity by (8). Therefore
\(E^{-g/2}=R_*(t+T)+O((1+t)^{1-\theta})\).
As \(E(G)=R_*^{-2/g}\), this proves the limit formula of (2). No positivity of \(T\) is needed at late times.

For completeness the steady has all polynomial moments. The bilinear estimate
\(\|Q(B,C)\|_{X_j}\le C_j\|B\|_{X_{j+g}}\|C\|_{X_{j+g}}\)
for \(j\ge2\) follows from the pair energy bound. Thus \(\mathscr D G=gQ(G,G)\in X_{2+g}\). Integrate against a compact smooth test to obtain
\[
 S_{\exp h}G-G=-\int_0^h S_{\exp x}\mathscr D G\,dx .
\]
The supremum over tests bounded by the weight gives a local \(O(|h|)\) bound in \(X_{2+g}\). The supremum formula follows by truncation and smooth approximation against finite weighted measures. Also
\[
 S_{\exp x}\mathscr D G=g e^{-gx}Q(S_{\exp x}G,S_{\exp x}G).
\]
The bilinear estimate and the first bound give \(\|S_{\exp x}\mathscr D G-\mathscr D G\|_{X_2}=O(|x|)\). Integrating again gives \(S_{\exp h}G=G-h\mathscr D G+O_{X_2}(h^2)\). This argument never relies on variation continuity of the dilation of a general measure.

Insert (8) into \(g_\tau=S_{Y^{1/g}}F\). The dilations stay bounded and the energy formula gives
\[
 g_\tau=S_{\exp h}G+O_{X_2}(e^{-\theta\tau}),\qquad
 h=-g^{-1}\log(1+(T-1)e^{-\tau}).
\]
The argument here first replaces \((E(G)/E(f_t))^{g/2}\) by \(t+T\) with error \(O((1+t)^{1-\theta})\). After division by \(1+t\), taking the logarithm changes the scale exponent by \(O(e^{-\theta\tau})\), allowed by the local dilation bound just proved. Expansion proves (2) with \(\delta=\min(1,\theta-1)>0\). Bound the earlier compact time interval by mass and energy to obtain (1). The direction is nonzero since the energy moment of \(Q(G,G)\) equals \(-2E(G)/g\). Consequently
\[
 \lim_{\tau\to\infty} e^\tau\|g_\tau-G\|_{X_2}
                         =|T-1|\,\|Q(G,G)\|_{X_2}.
\]
For every \(s_0>0\), \(f_t=S_{(t+s_0)^{-1/g}}G\) is an exact solution with \(T=s_0\). Its rescaled energy equals \(E(G)(1+(s_0-1)e^{-\tau})^{-2/g}\). Choosing \(s_0\ne1\) excludes a larger universal exponent.

\clause{P7}{Proof of Corollary 1}

Set \(g=1\). For \(u\ne0\), \(e=u/|u|\), use \(\omega=e-2(e\cdot n)n\). The outgoing formulas in Section~\ref{TARGET} with this \(\omega\) give exactly the impact rule in the problem of Corollary~\ref{aim}. In polar coordinates for the normal about \(e\), \(t=e\cdot n\) and the azimuth are area coordinates. The new cosine is \(1-2t^2\) with absolute derivative \(4|t|\), and the azimuth changes by a constant on each hemisphere. Both hemispheres contribute. Thus \(|e\cdot n|dn\) pushes forward to \(d\omega/2\). The rate at \(u=0\) vanishes. The operator \(Q_\alpha\) is therefore \(2\pi Q\).

For \(r>0\), \(Q(S_rG,S_rG)=r S_rQ(G,G)\), \(DS_rG=S_rDG\) by testing. The unit-drift law for the problem of Corollary~\ref{aim} is \(S_{1/(2\pi)}G\). Conversely, dilating any admissible competitor by \(2\pi\) gives a stationary law in \hyperref[P3]{P3}. Its energy is positive because a probability density cannot be supported on a singleton. The third moment remains finite under either scaling. The radial steady of Section~\ref{FLOW} has a density of finite absolute entropy. Dilation preserves this property since a density changes to \(r^{-3}F(v/r)\) and the integral with absolute logarithm increases by at most \(3|\log r|\) for mass one. This gives existence and uniqueness with precisely the constraints of AIM 239.

\section{Evolution and compactness in thermal units}\label{FLOW}
We construct the physical flow and a radial steady state, then consider
sequences of solutions translated far forward in collision time. Moment
bounds give narrow compactness. To obtain compactness in variation, we
retain two successive gains in the collision integral. This step allows
the initial probability to have a singular part. The integration conventions
used here and in the subsequent Fourier calculations are given in
Appendix~\ref{SOURCES}.

Throughout this section \(0<\alpha<1,\ 0<\gamma\le1,\ q=(1+\alpha)/2,\ \beta=q(1-q)\), \(h=\gamma/2\). All bounds may depend on these parameters. In velocity space \(\mathbb R^3\) use the Euclidean length, Lebesgue volume and uniform spherical probability \(d\sigma/(4\pi)\). For a finite signed Borel measure \(\mu\) let \(m_j(\mu)=\int |v|^j\,d|\mu|(v)\) for \(j>0\), \(m_0(\mu)=|\mu|(\mathbb R^3)\) and \(X_j=\{\mu:\|\mu\|_{X_j}=m_0(\mu)+m_j(\mu)<\infty\}\) for \(j>0\). The variation has no factor \(1/2\). Write \(S_R\) for pushforward by \(v\mapsto Rv,\ R>0\), and \(D\mu=\operatorname{div}(v\mu)\) in distributions, so \(\langle D\mu,\phi\rangle=-\int v\cdot\nabla\phi\,d\mu\). All test functions for distributional identities in velocity are smooth with compact support. Narrow continuity and convergence refer to bounded continuous tests. A law is a Borel probability, centered if its vector mean is zero. We write \(E(f)=m_2(f)\) for a centered law. A radial law is invariant under all rotations. Densities are identified almost everywhere.

\clause{F0}{Integration and approximation}

The measure-theoretic results used here are the following forms of S. Axler, \href{https://measure.axler.net/MIRA.pdf}{Measure, Integration \& Real Analysis}, Springer GTM 282 (2020), author edition of 14 December 2026.

\point On any measure space an increasing sequence of nonnegative measurable functions has integral of its limit equal to the limit of its integrals, including infinity (3.11, p. 78). For measurable extended real functions converging almost everywhere to a measurable limit, all dominated in absolute value almost everywhere by a single nonnegative integrable function, the integrals converge to that of the limit (3.31, p. 92).
\point For two sigma-finite spaces and a product-measurable nonnegative function, both section integrals are measurable functions of the other variable, and both iterated integrals equal the product integral (5.28, p. 129). The identities and measurability hold for an absolutely integrable real function, with absolute section integrability almost everywhere in both orders (5.32, p. 132).
\point The primitive from \(-\infty\) of a real Lebesgue integrable function on the line has that function as derivative almost everywhere (4.19, p. 111). We extend time integrands by zero outside a finite interval when using this assertion.

All fixed factors here are finite Borel measures, volume, time, or counting measure, hence sigma-finite. Signed integrals are split after an absolute bound. The lower integral inequality for a limit inferior of nonnegative functions follows by increasing the infima over tails. For time-dependent Borel kernels with nonnegative finite masses, indicator rectangles give measurability of the integral in the other variable, followed by closure under complements and disjoint countable unions, then approximation by simple functions. Indeed a class closed under these operations containing an intersection-stable generator contains its sigma algebra, by taking the smallest such class and proving closure under intersections by fixing first one generator and then one class member. On unbounded time intervals exhaust finite pieces. The product formula for integration against a kernel follows by the same indicator argument with measure on the joint space given by iterated integration. This permits interchanging the resulting joint measure with additional fixed factors. Narrowly continuous positive laws are kernels since bounded continuous ramps approximate indicators of intervals and then boxes pointwise. The argument also applies to differences of such kernels.

We record some elementary details used below. Variation on a Borel set is the supremum over finite measurable partitions of the sums of absolute masses. Refining along disjoint sets and combining finite partitions proves countable additivity by both inequalities. For differences of positive measures it is bounded by their sum. Positive and negative parts are obtained by adding and subtracting the signed measure from its variation and halving. Multiplication by a nonnegative Borel weight multiplies variation by the same weight, first for simple functions, then by approximation. For a kernel its variation on each Borel set is measurable in the parameter. In fact it suffices to restrict partitions to that set from the countable algebra of rational boxes, since for each finite measure the class of sets approximable in measure by this algebra is a sigma algebra by finite truncation of unions. Use the dominating sum of positive measures, and refine approximate partitions to disjoint pieces. This also gives determination of measures by compact smooth tests, using products of smooth interval ramps with the prescribed endpoint values and cutting off at infinity. Weighted spaces \(X_j\) are complete. A series with summable norms defines a countably additive measure dominated by the sum of variations, with the norm of its tail bounded by the corresponding tail sum. Apply this to a summably Cauchy subsequence. For a density variation is its absolute density by the sign partition. The same series proof gives completeness of \(L^1\) and closedness in variation of the class of measures with densities. Compact continuous functions approximate integrable densities in \(L^1\) with continuous weight \(1+|v|^j\) by truncation, simple functions, boxes and ramps. Thus \(R\mapsto S_R\mu\) is continuous in \(X_j\) at every \(R>0\) for densities in \(X_j\), by the formula \(R^{-3}f(v/R)\) for the pushforward and the local bound \(\|S_R\|_{X_j\to X_j}\le\max(1,R^j)\). No such norm continuity is assumed for arbitrary laws.

We use the integral Hölder inequality by normalizing the factors and integrating the weighted arithmetic-geometric mean bound, which follows by concavity of the logarithm. In particular \(m_{(1-a)i+aj}\le m_i^{1-a}m_j^a\) for \(0<a<1\). Convex norm-power inequalities at an average follow by integrating a supporting affine function at the average, with the zero bound at the origin. Products and continuously differentiable functions of scalar primitives satisfy the integrated chain rule by subdivision, the mean value formula and uniform continuity of the derivative on the compact range. The error in replacing each increment by its linear part is bounded in sum by the modulus of the derivative at the maximal oscillation times total variation. We use differential inequalities for primitives in this integrated sense. In particular \(y\le A+\int b y\) on an interval from its left endpoint, with \(b,y\ge0\) and \(b,by\) integrable, implies \(y\le A\exp(\int b)\) by multiplying the right side by the reciprocal exponential. For a nonnegative primitive satisfying \(y'\le C-cy^{1+\eta}\) with \(C,c,\eta>0\), its value at elapsed time \(t>0\) is bounded by
\[
 \max\{(2C/c)^{1/(1+\eta)},(\eta ct/2)^{-1/\eta}\}.
\]
Above the first threshold the derivative of \(y^{-\eta}\) is at least \(\eta c/2\). Integration on any excursion above the threshold also excludes an upward crossing.

\clause{F1}{Compactness and coordinates}

A uniformly tight sequence of laws in Euclidean space has a narrowly convergent subsequence. Choose a subsequence on which the masses of every half-open dyadic cube at levels \(0,1,\ldots\) converge, using successive selection and the diagonal. The limits satisfy the finite child-sum identities and sum to one at level zero by tightness. Split the unit interval into successive intervals of these lengths at level zero and subdivide each recursively using the child lengths. Except at countably many endpoints the nested cube centers converge to a measurable map from the interval to velocity space. The image of interval length under this map realizes the continuous test limits. Indeed a finite set of level-zero cubes suffices up to an arbitrarily small tail. On their closures the oscillation of a continuous test over cubes of a common fine level tends uniformly to zero, so sums of test values at their centers give the result. This argument does not prescribe the mass of a cube boundary in the limit.

There is a countable uniformly dense family of compact smooth tests for continuous functions vanishing at infinity. One may interpolate rational values on finite rational grids with continuous tent functions, extend by zero with a boundary layer of zero values and smooth by a fixed compact smooth probability bump at rational radii tending to zero. On a uniformly tight family, summing truncated absolute test differences with weights \(2^{-i}\) metrizes narrow convergence, where truncation is at one and \(i\ge1\) indexes this family. For curves uniformly tight and equicontinuous on each such test, extract at rational times, use a finite time net to get uniform Cauchy convergence on each compact interval and use pointwise tightness to realize the limits. Exhaust time intervals diagonally. The resulting convergence is locally uniform in time on each bounded continuous test. Products of finitely many laws converge on compactly supported continuous tests by finite sums of products of continuous cutoffs on small boxes, with error controlled by uniform continuity. Such approximations result by taking partitions of unity in the separate variables, for instance by normalizing distances to complements of open sets in finite covers of the relevant compacts. Tightness extends this to bounded continuous tests. Bounds on a higher moment permit tests with strictly lower polynomial growth by tail truncation, also locally uniformly in time. Each upper moment bound passes by increasing bounded truncations. For kernels continuous with values in \(L^1\) on compact sets the same finite sums, using fixed \(L^1\) vectors as coefficients, give the analogous conclusion in norm.

Here are the change of coordinates facts we use, including the parameter dependence. In one dimension, on an interval of strictly monotone continuously differentiable change with derivative away from zero, substitution follows for interval indicators by integrating the derivative, then for Borel functions by determination and simple approximation. For a smooth map of Euclidean variables at a point where a square derivative minor of order \(n\) is invertible, use the corresponding \(n\) outputs and all remaining input coordinates as new local coordinates. To see this, permute rows and columns to put a nonzero derivative first. In a small box it stays away from zero. The scalar inversion for this first output works on a smaller common open neighborhood by monotonicity and endpoint comparison. It depends continuously on the remaining variables and nearby parameters by the lower derivative bound, and difference quotients in its identity give derivatives by dividing by the pivot. Elimination leaves an invertible minor of order \(n-1\). Repeating proves the assertion and the absolute inverse determinant density by successive one-dimensional substitutions. The construction is valid with parameters continuous in the map and the differentiated variables' derivatives. In particular cutoffs supported in a sufficiently small interior neighborhood can be transformed on a common coordinate box for nearby parameters and extended by zero away from it. The ordinary coordinates \(v=(r\sqrt{1-z^2}\cos\theta,r\sqrt{1-z^2}\sin\theta,rz)\) have volume element \(r^2\,dr\,dz\,d\theta\) by the determinant, apart from a null axis and seam. They yield uniform spherical probability \(dz\,d\theta/(4\pi)\), rotation invariant by linear substitution on shells. Thus the dot product of a fixed unit vector with a uniform direction is uniform on \([-1,1]\). Rotated charts give continuous positive angular densities on small interior patches. These local formulas suffice by cutoffs on compact subsets.

\clause{F2}{Collision kernels, solutions and transport of variation}

For incoming \(v,w\), set \(u=v-w\) and
\[
 v'=v+\tfrac q2(|u|\sigma-u),\qquad w'=v+w-v'.
\]
For signed inputs \(B,C\) let \(\mathcal G(B,C)\) be the first outgoing measure, obtained by integrating \(|u|^\gamma\delta_{v'}\) against \(dB(v)dC(w)\) and uniform spherical probability. Put \(\nu_C(v)=\int |v-w|^\gamma\,dC(w)\) and define the symmetric bilinear form
\[
 Q(B,C)=\tfrac12\big(\mathcal G(B,C)+\mathcal G(C,B)-\nu_C B-\nu_B C\big).
\]
Exchanging the inputs and replacing \(\sigma\) by \(-\sigma\) gives the equivalent half pair increment. In particular \(Q(f,f)=\mathcal G(f,f)-\nu_f f\). The new relative velocity is \((1-q)u+q|u|\sigma\), so the sum of squared speeds cannot increase. Thus \(|v'|,|w'|\le |v|+|w|\), and for \(j\ge2\)
\[
 \|Q(B,C)\|_{X_j}+\|\mathcal G(B,C)\|_{X_j}+\|\nu_C B\|_{X_j}
 \le C_j\big(m_0(B)m_{j+\gamma}(C)+m_0(C)m_{j+\gamma}(B)+m_0(B)m_0(C)\big).       \tag{F.1}
\]
Indeed the paired absolute integrand is bounded by \(C_j(1+|v|^{j+\gamma}+|w|^{j+\gamma})\). Also
\[
 Q(S_R B,S_R C)=R^\gamma S_R Q(B,C),\qquad D S_R B=S_R DB
\]
by testing, with pushforward of a distribution defined by composing the test with the dilation.

For a centered finite-energy law \(f_0\), the physical solution on \(t\ge0\) is a probability curve continuous in \(X_2\), with \(\int_0^T m_{2+\gamma}(f_t)\,dt<\infty\) for every finite \(T\), satisfying
\[
 f_t-f_a=\int_a^t Q(f_r,f_r)\,dr\qquad(0\le a\le t).
\]
This identity means equality of measures. An integrable bound on the \(X_j\) norms of a kernel gives an \(X_j\) measure integral by integrating its values on Borel sets, with variation bounded by integrated variation by the partition definition. We use this convention even for families that are only weakly measurable. Hence for a narrowly continuous probability curve with locally bounded energy and the stated integrated moment, the compact-test equation already gives this measure identity by (F.1) and determination. It also gives \(X_2\) continuity. In particular no assertion about other distributional solutions outside this class is required.

For later use suppose \(H\) is a narrowly continuous signed measure curve with bounded variation norm on compact time intervals, solving on compact smooth tests
\[
 \partial_r H=-\ell(r)DH-\nu_r H+B_r.
\]
Here \(\ell\) is locally integrable, the nonnegative Borel multiplier \(\nu_r(v)\) is bounded on compact time and velocity sets and \(B_r\) is a signed kernel of locally integrable variation there. Write
\[
 d(r,a)=\exp\left(\int_a^r\ell(z)\,dz\right),\qquad
 U(r,a)\mu=S_{d(r,a)}
 \left(\exp\left[-\int_a^r\nu_z(d(z,a)v)\,dz\right]\mu(dv)\right).
\]
The notation in parentheses denotes multiplication of \(\mu\) by the displayed function. Then
\[
 H_r=U(r,a)H_a+\int_a^r U(r,z)B_z\,dz,\qquad
 \partial_r|H|\le-\ell(r)D|H|-\nu_r|H|+|B_r|.                        \tag{F.2}
\]
The second assertion is an integrated inequality on nonnegative tests. To verify both, first remove drift by \(S_{1/d(r,a)}\). The weak product rule for this step follows by telescoping on a partition against \(\phi(v/d(r,a))\). The spatial derivatives vary uniformly on a common compact support, and the time derivative is \(\ell(r)\) times a continuously varying compact test. In the terms differentiating the measure the errors go to zero by the assumed local variation and integrability bounds. In the terms differentiating the test use narrow continuity uniformly on its compact family of test factors by finite approximation. In pulled coordinates the multiplier is \(\nu_z(d(z,a)v)\). On any compact velocity set the equation is now a measure integral with bounded multiplier, since the identity on compact tests determines measures locally. The scalar exponential formula solves it by product integration and the integrated scalar chain rule, and uniqueness there follows by the integral comparison of \hyperref[F0]{F0} on the difference. This proves the first formula.

In the pulled coordinates take variation in this formula on each subinterval. The existing variation is multiplied by the nonnegative survival factor, and the added source is bounded by its integrated variation. For a fixed nonnegative bounded compact test sum the increments on a partition, expanding the first factor as one minus the integrated multiplier with error bounded by a constant times the squared interval length. In its linear term replace the initial variation on each small interval by the current variation. The error vanishes since the pulled measure is continuous in variation locally by the bounded multiplier and integrable source, and taking variation is Lipschitz in variation norm. This gives the integrated loss inequality. Transporting back via the same product rule gives (F.2). Truncation extends it to \(1+|v|^j\) when the weighted terms are integrable in time, by smooth radial cutoffs with \(|v\cdot\nabla\chi_R|\le C\) and pointwise vanishing cutoff derivative. One may smooth \(|v|^j\) at zero using \((|v|^2+\epsilon^2)^{j/2}\) with \(0<\epsilon<1\), whose absolute value and radial derivative times radius are bounded by \(C_j(1+|v|^j)\). These arguments also apply to the equality before taking variation.

\clause{F3}{Balances and collision moments}

The collision preserves mass and mean. For a centered law \(f\) write
\[
 L(f)=\iint|v-w|^{2+\gamma}\,df(v)df(w),\qquad \lambda(f)=\tfrac{\beta}{4}L(f).
\]
For \(u\ne0\) let \(T=(1-\hat u\cdot\sigma)/2\), uniform on \([0,1]\), where \(\hat u=u/|u|\). The sum of the two energies changes by \(-2\beta T |u|^2\) by the relative velocity formula. The rate is zero at \(u=0\). The physical energy therefore satisfies
\[
 E'(t)=-\tfrac{\beta}{2}L(f_t)=-2\lambda(f_t),\qquad
 L(f)\ge\max\{(2E(f))^{1+h},m_{2+\gamma}(f)\}.                       \tag{F.3}
\]
The two lower bounds are convexity on squared distance and conditional convexity in \(w\), using centering. The corresponding integrated energy equality holds from time zero in the physical class by (F.1). A useful upper bound is \(L(f)\le 2^{1+\gamma}m_{2+\gamma}(f)\). Indeed for \(p=2+\gamma\),
\[
 |v-w|^p\le 2^{p-2}(|v|^{p-2}v-|w|^{p-2}w)\cdot(v-w).
\]
The difference of right and left sides is concave in the cosine of the angle. At opposite directions use convexity of \(x^{p-1}\) on \(x\ge0\), at identical directions its superadditivity, and at zero speed the inequality is immediate. Integration eliminates the cross terms by centering.

The first moment satisfies
\[
 m_1'(f_t)\ge-\iint\min(|v|,|w|)|u|^\gamma\,df_t(v)df_t(w)
            \ge-2m_1(f_t)^{1+\gamma}.                                 \tag{F.4}
\]
Indeed the new sum of speeds is at least \(|v+w|\ge\big||v|-|w|\big|\), and \(|u|^\gamma\le |v|^\gamma+|w|^\gamma\). Use the other speed to bound the minimum in each term and \(m_\gamma\le m_1^\gamma\).

For \(j>2\) put
\[
 A(T)=\sqrt{1-q(2-q)T},\qquad B(T)=q\sqrt T,\qquad
 b_j=1-\int_0^1(A^j+B^j)\,dT>0 .
\]
Here \(A^2+B^2=1-2\beta T\). For \(r=|v|\ge l=|w|\), the two outgoing lengths differ from \(Ar,Br\) by at most \(2l\), since they arise by adding \(w\) to vectors of lengths \(A|u|, B|u|\). The mean value bound on the \(j\)th power and \(l^j\le r^{j-1}l\) then give
\[
 \mathbb E_\sigma(|v'|^j+|w'|^j-r^j-l^j)
 \le -b_j(r^j+l^j)+C_j r^{j-1}l.
\]
Use \(|u|^\gamma\ge r^\gamma-r^{\gamma-1}l\) for \(r>0\), which follows from \((1-z)^\gamma\ge1-z\) on \([0,1]\). Also \(|u|^\gamma\le 2r^\gamma\) and \(l^{j+\gamma}\le r^{j-1+\gamma}l\). Thus after multiplication by the rate, the right hand side can be bounded by \(-b_j(r^{j+\gamma}+l^{j+\gamma})+C_j r^{j-1+\gamma}l\), enlarging the constant. The joint zero case has zero increment. Exchange the velocities on the other ordered half and integrate the half pair formula. This proves
\[
 \int |v|^j\,dQ(f,f)\le -b_j m_{j+\gamma}(f)+C_j m_{j-1+\gamma}(f)m_1(f).       \tag{F.5}
\]
All moment formulas use finite moments of the indicated collision order, or their integrated bounds in time. For a rate capped by \(\min(n,|u|^\gamma)\), dropping the negative term before multiplying still gives the positive error in (F.5).

\clause{F4}{Construction for compact data}

For a compactly supported centered law cap the rate by \(\min(n,|u|^\gamma)\), \(n\ge1\). The resulting quadratic field is bounded and Lipschitz on every \(X_j\) ball, \(j\ge2\), by the pair energy bound, bilinearity and the rate cap. On a time interval shorter than the available ball margin divided by the field bound, polygonal Euler curves stay in the ball, and their integral equation residuals are uniformly \(O(\text{mesh})\) by the Lipschitz estimate. The integral comparison of \hyperref[F0]{F0} applied to their differences gives a Cauchy family as the mesh tends to zero. Completeness gives the solution and the same comparison gives uniqueness. Steps of size at most \(1/n\) preserve probability by the nonnegative gain and the bound \(n\) on the loss multiplier. They preserve centering and do not increase energy. The limit has these properties. The positive moment estimate in \hyperref[F3]{F3} and \(j-1+\gamma\le j\) give \(m_j'\le C_j m_1(1+m_j)\) for \(j>2\). The integral comparison yields bounds uniform in \(n\) on each bounded interval, and fixed-\(n\) continuation follows since any bounded ball allows a common positive time step for the construction in a larger ball. Solutions constructed at integer orders agree by uniqueness at order two. Hence the estimates at all orders hold on the same curves.

The energy bound yields tightness, and the increment on each bounded continuous test has time derivative bounded by a constant times \(\|\phi\|_\infty m_\gamma\), uniformly in \(n\). \hyperref[F1]{F1} gives locally uniform narrow subsequential convergence. The angularly averaged increment is continuous for continuous tests since the output map is continuous even at equal velocities. Rates are eventually uncapped on each compact, and all tails for the equation and moment tests are uniformly small by the next higher moment bounds. The product convergence of \hyperref[F1]{F1} passes the physical equation to the limit, and (F.1) gives the measure equation with the required continuity. This constructs physical solutions with moments of every order bounded on compact time intervals for compact data. The bounds (F.3)--(F.5) hold there in integrated form.

\clause{F5}{Stability and finite-energy initial laws}

For two physical solutions put \(H=f-\widetilde f,\ P=(f+\widetilde f)/2\). The equation for \(H\) is \(2Q(H,P)\), consisting of the loss \(-\nu_P H\) and the source \(\mathcal G(H,P)+\mathcal G(P,H)-\nu_H P\). All three source terms have integrable \(X_2\) norms by (F.1), and \(\nu_P\) is bounded on compact sets. Apply (F.2) with zero drift to \(W(v)=1+|v|^2\). Against \(|H|(dv)P(dw)|u|^\gamma\) the net upper bound for the increment is
\[
 W(v')+W(w')+W(w)-W(v)\le 2W(w).
\]
Consequently, using \(|u|^\gamma\le |v|^\gamma+|w|^\gamma\), one gets
\[
 \|H_t\|_{X_2}\le \|H_0\|_{X_2}
 \exp\left[C\int_0^t(1+m_{2+\gamma}(P_r))\,dr\right].                   \tag{F.6}
\]
With an additional inhomogeneous signed source one may add its integrated \(X_2\) norm up to time \(t\) to the initial norm on the right. The same estimate holds with capped rate if the indicated moments are integrable, by the identical pair bound. In particular the physical solution is unique.

For a centered law with \(0<E_0=E(f_0)<\infty\), restrict to a growing ball and replace the omitted mass, if nonzero, by that mass at its barycenter. This preserves the center, does not increase the energy by convexity, and the \(X_2\) error is at most twice the omitted integral of \(1+|v|^2\). By (F.3), each approximating physical solution satisfies
\[
 \int_0^T m_{2+\gamma}(f_r)\,dr\le 2E_0/\beta .                          \tag{F.7}
\]
Thus (F.6) yields a uniform limit in \(X_2\) on bounded intervals, a centered probability curve retaining (F.7) by truncation.

The higher moments of the approximating solutions are uniformly bounded away from the initial time. Indeed by \(m_1\le\sqrt{E_0}\) and \(x^{j-1+\gamma}\le\epsilon x^{j+\gamma}+C_\epsilon\), (F.5) absorbs half the negative term. For \(j>2\), interpolation between orders \(2\) and \(j+\gamma\) gives
\[
 m_{j+\gamma}\ge E_0^{-\gamma/(j-2)}m_j^{1+\gamma/(j-2)}.
\]
The comparison of \hyperref[F0]{F0} now bounds \(m_j\) on \(t\ge a>0\) independently of the initial \(j\)th moment. Passing to the limit as in \hyperref[F4]{F4} proves the physical equation there. Send \(a\downarrow0\) using \(X_2\) continuity and (F.1), (F.7). This proves existence, the balances from zero, and all positive-time moments. Estimates at any fixed finite higher order and its collision order give continuity in \(X_j\) in physical time on each compact subinterval of \(t>0\) by (F.1). The zero-energy law is \(\delta_0\), a constant physical solution by the vanishing rate.

If \(f_0\) has a density, the physical law has a density at every time. For compact density data the capped Euler steps preserve this property. In center and relative variables the two outputs are the center plus fixed shifts for fixed relative velocity and angle. Null sets therefore receive zero gain by integration in the center first. Use closedness of densities in \(X_2\) for the Euler limit. The uncapped compact-data solution differs from the capped equation by a source bounded in integrated \(X_2\) by the omitted high relative-speed tail in (F.1), which tends to zero by the physical integrated moment. Apply the forced capped estimate (F.6), whose exponent is uniformly bounded on compact time intervals by \hyperref[F4]{F4} and the capped moment bounds. Finally approximate a general density as above, putting the omitted mass uniformly on a ball of radius one around its barycenter. The \(X_2\) error still tends to zero and the initial energies stay bounded, so (F.6) gives the assertion. Rotations and simultaneous velocity translations commute with the physical equation by the collision formula and rotation invariance of the angle. Thus arbitrary finite-energy data can be centered at their conserved mean, and radial data remain radial.

\clause{F6}{Two time changes and uniform moments}

Suppose \(E_0>0\), so \(m_1(f_0)>0\). By (F.4), (F.3) and convexity,
\[
 (m_1(f_0)^{-\gamma}+2\gamma t)^{-1/\gamma}
 \le m_1(f_t)\le\sqrt{E(t)}
 \le(E_0^{-h}+\gamma\beta\,2^{h-1}t)^{-1/\gamma}.                      \tag{F.8}
\]
These follow by integrating the derivatives of \(m_1^{-\gamma}\) and \(E^{-h}\) on the positive interval, whose finite endpoint cannot be a first zero by the lower bound. Put
\[
\begin{gathered}
 s(t)=\int_0^t E(z)^h\,dz,\quad
 \tau=\log(1+t),\quad F(s(t))=S_{1/\sqrt{E(t)}}f_t,\\
 Y(s(t))=(1+t)E(t)^h,\quad g_\tau=S_{(1+t)^{1/\gamma}} f_t .
\end{gathered}
\]
Both clocks are increasing and unbounded by (F.8). The scalar \(Y\) is bounded above and below by strictly positive constants. With primes denoting \(s\) derivatives in the first line we have
\[
 \begin{split}
 F'&=Q(F,F)-\lambda(F)DF,\qquad
 Y'=1-\gamma\lambda(F)Y,\qquad \tau'=1/Y,\qquad
 g_\tau=S_{Y^{1/\gamma}}F,\\
 \partial_\tau g&=Q(g,g)-\tfrac1\gamma Dg,\qquad
 \frac{d}{dt}E(t)^{-h}=\gamma\lambda(F(s(t))).                         
 \end{split}
\tag{F.9}
\]
In fact if \(R=\sqrt{E(t)}\), (F.3) and the power \(2+\gamma\) in \(L\) give \((\log R)'=-\lambda(F)\) and \(dt/ds=R^{-\gamma}\). Composition with a dilation of scale \(d\) adds \(-(\log d)'D\) to the transported equation. The test rule of \hyperref[F2]{F2}, the homogeneity (F.1) and scalar product rule give (F.9), with integrable terms up to zero by (F.7), (F.8). Here and below homogeneity is the pair identity just after (F.1). Both rescaled curves are narrowly continuous, and \(F\) is centered with unit energy at each time.

Conversely any narrowly continuous centered unit-energy solution of the first equation of (F.9) on a finite interval with integrable \(m_{2+\gamma}\) can be unscaled. Take \(R>0\) solving \((\log R)'=-\lambda(F)\) from an arbitrary positive initial value and integrate \(dt/ds=R^{-\gamma}\). Then \(S_R F\) solves the physical equation and has the integrated moment, hence is the physical solution by \hyperref[F2]{F2} and \hyperref[F5]{F5}. In particular every such normalized history is determined forward by its law at one time, taking initial \(R=1\). Similarly the solution with fixed drift \(-cD\), \(c>0\), is
\[
 H_r=S_{\exp(cr)} f_{(\exp(c\gamma r)-1)/(c\gamma)}.                   \tag{F.10}
\]
The inverse rescaling proves uniqueness in the narrowly continuous class with locally bounded energy and integrated \(m_{2+\gamma}\). Both changes use scalar time substitutions on finite intervals with continuous positive derivative.

The law \(g\) has bounded energy by (F.8). For \(j>2\), (F.5) applies at positive \(\tau\) with the extra term \(j m_j/\gamma\) from drift. On compact positive-time intervals all moment tests are legitimate by \hyperref[F5]{F5} and the cutoff rule of \hyperref[F2]{F2}. Interpolation and absorption as in \hyperref[F5]{F5}, also absorbing the positive linear term, give \(\partial_\tau m_j\le C-c_0 m_j^{1+\gamma/(j-2)}\) for some \(c_0>0\) using the uniform energy upper bound. \hyperref[F0]{F0} bounds these moments uniformly for \(\tau\) bounded away from zero by starting at a smaller positive time. Thus \(F\) also has all moments uniformly bounded at late \(s\) by the bounds on \(Y\). In particular \(\lambda(F)\) is bounded there and is bounded below by \(\beta 2^{1+h}/4\) by unit energy and (F.3).

\clause{F7}{An invariant set and a radial steady state}

Fix \(c>0\) in (F.10). In the set of radial laws impose
\[
 m_1\ge l,\qquad E\le M,\qquad m_4\le N .
\]
Choose \(0<l<1<M\) so \(cl-2l^{1+\gamma}>0\) and \(2cM-(\beta/2)(2M)^{1+h}<0\). By (F.4), (F.3) with drift these first two restrictions are invariant. Integrate the scalar derivative inequality in a neighborhood of each forbidden crossing, where its right side has strict sign. With \(E\le M\), (F.5) at order four gives
\[
 \partial_r m_4\le 4c m_4-\tfrac12 b_4 m_{4+\gamma}+C(M),\qquad
 m_{4+\gamma}\ge m_4^{1+\gamma/4}.
\]
The first estimate uses \(m_1\le\sqrt M\) and scalar absorption. Choose \(N>1\) so the resulting upper derivative is strictly negative for \(m_4\ge N\). For compact data these comparisons start at zero. For general data in the set take radial truncations with omitted mass at zero. Their energies and fourth moments obey the upper bounds. They converge in \(X_2\) and their first moments tend to that of the datum. For any fixed positive time apply (F.6), (F.7) and (F.10), and use lower semicontinuity for the fourth moment. The first lower bound follows directly by the integrated inequality for \(m_1\) through zero. The fixed-drift map preserves this set.

It is convex, contains uniform probability on the unit sphere, and is narrowly compact by \hyperref[F1]{F1}, since tightness follows from the fourth moment, the lower moments are continuous under that bound, and radiality and the upper fourth moment bound pass to the limit. Here sequential compactness in a metric space implies finite subcovers. Otherwise a sequence avoiding successively larger finite unions of a countable subcover could have no convergent subsequence. Such a countable subcover exists by finite nets of each reciprocal integer radius (failure of such a net gives a separated sequence) and the resulting countable base. For continuity of each fixed-time map on this set take narrowly converging initial data in the set. The uniform moments and the equation on compact tests give equicontinuity. Extract as in \hyperref[F1]{F1} and pass the equation to the limit by the uniform fourth moments, since \(2+\gamma<4\). Every limit has locally integrable moment of order \(2+\gamma\) and belongs to the same set. The inverse of (F.10) and uniqueness identify the limit at every time, proving continuity.

A continuous self-map \(\mathcal T\) of this compact convex set has a fixed point by the following argument. Cover the set by finitely many relatively open neighborhoods of oscillation \(<1/n\) for the first \(n\) tests of \hyperref[F1]{F1}, and choose representatives and a continuous partition of unity as in \hyperref[F1]{F1}. Send a vector of simplex coefficients to the partition values at \(\mathcal T\) of the convex combination of the representatives with those coefficients. A simplex fixed point gives a law differing from its image on each of the first \(n\) tests by at most \(1/n\). Taking a convergent subsequence as \(n\to\infty\) then gives the desired fixed point.

For the simplex assertion in dimension \(k\), use iterated barycentric subdivision. Ordering barycentric coordinates gives the simplices with vertices the means of nested nonempty faces. Indeed a point with coordinates in decreasing order is the sum of the successive face means weighted by the differences of successive coordinates times the current face size, taking zero for the last successor. This gives compatible face subdivisions and shows that ties are shared faces. Each diameter contracts by a factor at most \(k/(k+1)\), by bounding the distance between the means of two nested faces using their relative sizes. Label each vertex by an index for which its coordinate exceeds that of its image under the simplex map, unless the vertex is already fixed. Such a label belongs to the supporting face. In every subdivision the number of fully labeled top simplices is odd. In dimension zero this holds immediately. For the induction count incidences with faces bearing precisely labels \(0,\ldots,k-1\). Interior faces count twice and boundary faces must lie on the facet opposite label \(k\), where the induction gives an odd count. The interior multiplicity follows because a codimension-one simplex separates two sides in the triangulation, each occupied once off the boundary. A fully labeled top simplex contributes once, one with just the first \(k\) labels contributes twice, and any other contributes zero. This proves the parity assertion. Take fully labeled simplices of vanishing diameters and extract a limit point of their vertices. By continuity each coordinate of the point dominates the corresponding image coordinate. Their sums are both one, so the point is fixed.

Take fixed points of time \(1/n\) under (F.10) and extract a narrowly converging subsequence. The associated laws over the whole intervals \([0,1/n]\) converge to the same limit uniformly on each bounded continuous test by equicontinuity and tightness. Integrate the equation on a compact smooth test, divide by \(1/n\) and pass to the limit using the uniform fourth moment. The endpoint increment vanishes. This gives a radial positive-energy law \(H\) with \(Q(H,H)=cDH\) and finite fourth moment.

\clause{F8}{Admissibility, density and entropy of stationary laws}

Any probability \(H\) satisfying \(Q(H,H)=cDH\) distributionally with \(c>0\) and \(m_{2+\gamma}(H)<\infty\) has zero mean. Test the momentum with smooth cutoffs and let their radii tend to infinity, using integrability of the collision moment and finite first moment for the drift cutoff derivative. The constant trajectory at fixed drift unscales by (F.10). The integrated moment is finite on every compact time interval, so \hyperref[F2]{F2} gives the physical integral equation and continuity in \(X_2\) for this trajectory after unscaling. \hyperref[F5]{F5} gives all polynomial moments at positive physical times, hence for \(H\). If \(E(H)>0\), testing energy gives \(cE(H)=\lambda(H)\). Therefore
\[
 \Phi=S_{E(H)^{-1/2}}H,\qquad Q(\Phi,\Phi)=\lambda(\Phi)D\Phi,\qquad
 H=S_{(c/\lambda(\Phi))^{1/\gamma}}\Phi .                              \tag{F.11}
\]
Conversely any centered unit-energy normalized steady with finite \(m_{2+\gamma}\) gives a fixed-drift law by the last relation, by homogeneity. In particular \hyperref[F7]{F7} supplies a radial choice of \(\Phi\). At \(c=1/\gamma\) set \(G=S_{(\gamma\lambda(\Phi))^{-1/\gamma}}\Phi\).

We give a direct entropy proof for the radial choice at each \(c\). Write \(P\) for the pushforward of \(H\) by the speed \(|v|\), and \(J\) for the pushforward of \(\mathcal G(H,H)\) by speed. For every \(r>0\)
\[
 J([0,r])\le C_q r^\gamma .                                           \tag{F.12}
\]
For \(u\ne0\) the first outgoing sphere has radius \(R=q|u|/2\) and center \(a=v-qu/2\). If \(r<R/2\) and \(|a|<R/2\), the ball of radius \(r\) misses this sphere. Otherwise for \(r<R/2\) and \(|a|\ge R/2\), the uniform cosine formula gives probability at most
\[
 [r^2-(|a|-R)^2]_+/(4|a|R)\le r^2/(2R^2).
\]
For \(r\ge R/2\) use probability at most one. Thus the probability in all cases is bounded by \(\min(1,4r^2/R^2)\), and multiplying by \(|u|^\gamma\) gives the bound by splitting at \(|u|=r\). Equal inputs have zero rate. This proves (F.12).

The gain has no atom at zero and \(\nu_H(0)=m_\gamma(H)>0\). For smooth radial nonincreasing cutoffs equal to one on the radius-\(r\) ball and zero outside radius \(2r\), the drift pairing \(c\langle DH,\phi\rangle\) is nonnegative. The loss integrated against such a cutoff is bounded by \(J([0,2r])\). Sending \(r\downarrow0\) excludes an atom of \(P\) at zero. On \(r>0\) let \(B\) be the finite signed measure \(J\) minus the speed pushforward of \(\nu_H H\), restricted to the positive half-line. The radial test equation is
\[
 c\,\partial_r(rP)=B .
\]
The locally integrable function \(B((0,r])\) has derivative \(B\) in distributions by product integration. A distribution with zero derivative on a connected interval is constant since a compactly supported smooth test of integral zero is itself a derivative of such a test. Thus \(c rP\) has density \(C+B((0,r])\) there. This forces \(C=0\) since \(B((0,r])\to0\) at zero and \(P\) is finite and nonnegative. Hence \(P\) has a density \(p\) with
\[
 0\le p(r)\le C_{c,q} r^{\gamma-1}\quad\text{for almost every }r>0 .
\]
Radiality now gives a spatial density \(H(v)=p(|v|)/(4\pi |v|^2)\). Indeed convolving a radial law with a radial smooth probability bump at scales tending to zero gives rotation invariant continuous densities, for which tests can be replaced by their spherical averages by polar integration. Passing on continuous compact tests and their continuous spherical averages proves it for the given law. This proves \(H(v)\le C|v|^{\gamma-3}\) for almost every \(v\ne0\). Accordingly \(\int H\log^+ H\,dv\) is finite by \(\int_0^1 r^{\gamma-1}|\log r|\,dr<\infty\) and boundedness of the upper bound on \(|v|\ge1\). For \(0\le z\le1\), \(z\log(1/z)\le |v|^2z+\exp(-1-|v|^2)\) by maximizing the difference, with zero at \(z=0\) for the left side. This and finite energy give \(\int H|\log H|\,dv<\infty\). The absolute entropy requirement persists after any fixed dilation, since the log density then changes by the additive constant \(-3\log R\) in the pushed measure.

\clause{F9}{Complete limiting histories}

In the collision clock take any sequence \(s_n\to+\infty\). The laws \(F(s_n+z)\) are uniformly tight on every compact interval of \(z\) after finitely many omissions. They have every fixed moment bounded on these intervals by the same late-time bounds from \hyperref[F6]{F6}. The drift in (F.9) is bounded and the collision term on compact tests is bounded, hence the curves are equicontinuous on compact smooth tests. The scalars \(Y(s_n+z)\) are bounded, bounded away from zero and equi-Lipschitz. By \hyperref[F1]{F1} and diagonal selection there are a subsequence and a pair \((F_\infty,Y_\infty)\) on the entire real axis with convergence locally uniform on every bounded continuous test and locally uniform for the scalars. The limits inherit all the bounds on the entire axis, centering, and unit energy of \(F_\infty\). Passing to the limit in the pair integrals on each finite interval gives the first two differential equations of (F.9), using the higher moments for truncation and in particular locally uniform convergence of \(\lambda\). Every finite interval of the limiting law belongs after unscaling to the physical solution class by \hyperref[F6]{F6}.

The same argument applies to any sequence of translates of a complete normalized history with such global bounds, including translations toward the remote past. More generally it applies on any exhaustion of the real line by time intervals on which a common bound of each required order holds.

\clause{F10}{Survival and the part with two gains}

We strengthen this convergence first in total variation, at any fixed translated time. Consider the normalized curves above and the limiting curve on a common compact time interval. Write \(F_r\) temporarily for any one of the laws at time \(r\) of these curves. There is a uniform \(\nu_*>0\) such that \(\nu_{F_r}(v)\ge\nu_*\) for every \(v\), independently of the interval provided the same moment bounds hold. In fact \(m_1(F_r)\ge m_4(F_r)^{-1/2}\) by interpolation with \(m_2=1\). For a random \(Z\) of law \(F_r\) and \(V=|v-Z|\), centering and the triangle inequality give
\[
 \mathbb EV\ge\max(|v|,m_1(F_r)-|v|),\qquad \mathbb EV^2=|v|^2+1 .
\]
By Cauchy--Schwarz above the threshold and the trivial bound below it,
\(\mathbb P(V\ge\mathbb EV/2)\ge(\mathbb EV)^2/(4\mathbb EV^2)\).
Both this lower bound and \(\mathbb EV/2\) have positive lower bounds uniform in \(v\), by separating \(|v|\le1\) and \(|v|\ge1\). This proves the assertion for \(\mathbb E V^\gamma\). The frequencies converge locally uniformly in time and velocity along \hyperref[F9]{F9}. For each velocity use the uniform narrow convergence with moment truncation. For compact velocity sets use \(|\nu_{F_r}(v)-\nu_{F_r}(w)|\le |v-w|^\gamma\) and a finite net. The multipliers are jointly continuous by the same argument. Thus in (F.2) with \(\ell=\lambda(F)\) and \(\nu_r=\nu_{F_r}\) the scale factors and survival weights converge uniformly on compact time and velocity sets.

Fix translated time \(z\) and \(T>0\), working on \([z-2T,z]\). Write \(\mathcal G_a=\mathcal G(F_a,F_a)\). The mild formula (F.2) over a length \(T\) ending at \(z\) gives the free term \(U(z,z-T)F_{z-T}\) of mass at most \(e^{-\nu_* T}\), plus the transported gain integral. In \(\mathcal G(F_r,F_r)\) in that integral substitute (F.2) over length \(T\) ending at \(r\) in its first factor only. The term with a free first factor has total mass at most \(C e^{-\nu_*T/2}\) after integration. Indeed \(A=U(r,r-T)F_{r-T}\) is a nonnegative submeasure of \(F_r\) of mass at most \(e^{-\nu_* T}\). Its moment \(m_\gamma(A)\le m_{2\gamma}(F_r)^{1/2}m_0(A)^{1/2}\le m_0(A)^{1/2}\) by unit energy. Hence the gain from this factor has mass at most \(2e^{-\nu_* T/2}\), and the final transport retains at most a fraction \(e^{-\nu_*(z-r)}\) of that mass, with the integral of this fraction bounded by \(1/\nu_*\). The remaining term is
\[
 B_T(z)=\int_{z-T}^z\int_{r-T}^r
 U(z,r)\mathcal G\big(U(r,a)\mathcal G_a,F_r\big)\,da\,dr .            \tag{F.13}
\]
The difference \(F_z-B_T(z)\) is nonnegative with mass bounded by \(e^{-\nu_*T}+2e^{-\nu_* T/2}/\nu_*\). This bound is uniform both for the limit and for the sequence once the translated interval lies in the bounded region.

\clause{F11}{Continuity of the two-gain kernel in density norm}

In (F.13), for first pair \(x,w\) at time \(a\) and last partner \(y\) at time \(r\), the intermediate and last velocities are
\[
 X=d(r,a)\big((1-q/2)x+(q/2)w+(q/2)|x-w|\sigma\big),\qquad
 Z=d(z,r)\big((1-q/2)X+(q/2)y+(q/2)|X-y|\xi\big).
\]
The two independent spherical directions have product uniform probability. The kernel is the law of \(Z\) weighted by \(|x-w|^\gamma|X-y|^\gamma\) and the two survival factors, the first evaluated at the first output before its dilation and the second at the last output before its dilation. On bounded input sets and the fixed time triangle these weights are bounded, continuous, and converge uniformly when replacing the sequence's scales and survival functions by the limiting ones.

If \(x=w\), the kernel is zero and its norm tends to zero as these inputs coalesce on a compact set. Otherwise \(X\) describes a positive-radius sphere. The exception \(X=y\) has angular measure zero. At each remaining \(\sigma\), the \(\xi\) derivatives span the plane orthogonal to \(\xi\). An inner tangent derivative \(b\ne0\) of \(X\) gives a derivative of the last output whose component along \(\xi\), divided by the positive final dilation, equals
\[
 b\cdot\left((1-q/2)\xi+(q/2)\frac{X-y}{|X-y|}\right).
\]
It vanishes for at most a null set of \(\xi\) by the atomless uniform cosine formula, since \(1-q/2>0\). The set where the differential has rank below three is measurable in angular charts, so product integration gives rank three almost everywhere.

At any fixed input with \(x\ne w\), discard an arbitrarily small area of the product of spheres so the retained set is compact and regular. This is possible by exhausting the open regular set by compacts at distance at least \(1/n\) from the complement. Cover the retained compact by finitely many patches where three angular coordinates can be replaced by \(Z\), leaving one coordinate unchanged as in \hyperref[F1]{F1}. Shrink the supports of continuous cutoffs into these patches with sum one on the retained set and between zero and one everywhere. For instance use a partition of unity also allowing the complementary open set, dropping its cutoff. On each of the retained supports a fixed minor stays away from zero for nearby inputs, times and scale factors. Use smaller interior patches as in \hyperref[F1]{F1}. In the transformed coordinates the cutoff, area density, survival weights, rates and reciprocal absolute determinant give a continuous density with uniformly bounded compact support, extended by zero. For converging inputs and scales and locally uniformly converging survival weights these densities converge in \(L^1\) by bounded convergence, since the local inverses and determinants vary continuously. Integration over the unused coordinate decreases the \(L^1\) difference. The discarded angular mass times the uniform weight bound controls the error uniformly in variation. Letting the discarded mass go to zero proves that the kernel is a density and is continuous in \(L^1\), also for converging sequences of inputs and times with the varying scale factors and survival weights in \hyperref[F10]{F10}. On compact sets this implies uniform norm convergence of the kernels to the limiting kernel by taking convergent subsequences of any alleged bad inputs and times.

\clause{F12}{Strong compactness at translated times}

Integrate the kernels of \hyperref[F11]{F11} against \(F_a(dx)F_a(dw)F_r(dy)\). On compact input sets with continuous cutoffs the continuous \(L^1\)-valued kernel approximation in \hyperref[F1]{F1} gives density convergence in \(L^1\) under narrow input convergence. For the triangle of times this approximation may include the time coordinates as additional factors in a finite partition. In particular the resulting integral is an \(L^1\) density, obtained as a variation limit of finite combinations of fixed densities. \hyperref[F11]{F11} controls the replacement of the varying kernel by the limiting one. For fixed \(T\) the kernel masses are bounded by \(C_T(1+|x|+|w|+|y|)^2\) by the two rates and bounded scales. The input tails are uniformly negligible by the fourth moment bounds, so the same conclusion holds after removing cutoffs. This proves convergence of \(B_T(z)\) in total variation to a density for fixed \(T,z\).

Send \(T\to\infty\) using the uniform remainder estimate in \hyperref[F10]{F10}, first choosing \(T\) large and then taking the sequence index large. At each fixed \(z\) the convergence of \hyperref[F9]{F9} is in total variation and \(F_\infty(z)\) has a density by closedness. For every finite \(j>0\) it is also convergence in \(X_j\), by truncating to a ball and bounding the weighted tail outside radius \(L>1\) by \(L^{-1}\) times the sum of the moments of order \(j+1\). No further subsequence is required. By the density dilation continuity of \hyperref[F0]{F0} and the upper and lower bounds on \(Y\), the corresponding \(S_{Y^{1/\gamma}}F\) converge at these translated times in \(X_j\) as well. This establishes compactness without assuming a strong modulus of continuity under dilation of the original singular initial law.

\section{From smooth observables to weighted variation}\label{TRANSFER}
The Fourier norm in \step{P1} and the radial integral in \step{P3}
control smooth tests. The nonlinear errors in \step{P4} require control in
variation. We exploit a strict lower bound for the collision frequency and
approximate the gain on bounded velocity sets by finitely many columns.
The rate lost in this approximation must leave a margin above $R_*$. 

\clause{T1}{Statement and hypotheses}

Fix \(0<\alpha<1,\ 0<\gamma\le1\) in three dimensions and put
\(q=(1+\alpha)/2,\ \beta=q(1-q)\). Write \(D\mu=\operatorname{div}(v\mu)\),
\(S_c\mu\) for pushforward by multiplication by \(c>0\), and
\(\|\mu\|_{X_j}=\int(1+|v|^j)\,d|\mu|\).
For two incoming velocities \(x,z\), the outputs are
\(x'=x+(q/2)(|x-z|\sigma-x+z)\), \(z'=x+z-x'\) with \(\sigma\)
uniform on \(S^2\). We use the symmetric bilinear form
\[
 Q(B,C)=\tfrac12\iint |x-z|^\gamma
 \big(\mathbb E_\sigma(\delta_{x'}+\delta_{z'})-\delta_x-\delta_z\big)
 \,B(dx)C(dz)
\]
and the quadratic functional
\[
 \lambda(B)=\tfrac{\beta}{4}\iint |x-z|^{2+\gamma}\,B(dx)B(dz).
\]
Symmetry follows on replacing \(\sigma\) by \(-\sigma\) when exchanging the inputs.

In collision time \(s\) let \(F\) be a narrowly continuous unit-energy centered
probability solution of
\[
 \partial_s F=Q(F,F)-\lambda(F)DF .
\]
It suffices that the equation hold on smooth compactly supported tests.
Assume that moments of every order are uniformly bounded for \(s\ge s_0\),
and that \(F\to\Phi\) in \(X_2\), where \(\Phi\) is a radial stationary
probability density of unit energy with all moments finite. Put
\[
 H=F-\Phi,\quad \lambda_*=\lambda(\Phi)>0,\quad
 R_*=\gamma\lambda_*,\quad \nu(x)=\int|x-z|^\gamma\,\Phi(dz).
\]
Positivity follows since \(\Phi\) is not a point mass. We prove
\[
 \inf_x\nu(x)=m_\gamma(\Phi)>R_*,
 \qquad m_\gamma(\Phi)=\int |z|^\gamma\,\Phi(dz),                    \tag{T1}
\]
and the following estimate for each \(R_*<b<m_\gamma(\Phi)\).
There exist \(M\ge1\), finitely many \(\psi_i\in C_c^\infty(\mathbb R^3)\)
and \(C<\infty\) such that
\[
 \begin{split}
 w(x)&=M+|x|^4,\qquad W(s)=\|H(s)\|_w=\int w\,d|H(s)|,\\
 W'(s)+bW(s)&\le C\max_i|\langle H(s),\psi_i\rangle|
                    \quad\text{for a.e. sufficiently large }s.
 \end{split}                                                        \tag{T2}
\]
Here \(W\) is locally absolutely continuous on this late interval. In
particular \( \|H\|_{X_4}\le W\le M\|H\|_{X_4}\). No density assumption is made on \(F\).
All estimates are at fixed parameters.

\clause{T2}{Strict inequality for the loss frequency}

For a unit vector \(e\), a uniform direction \(\Omega\), and \(0\le t\le1\), set
\(X=|e-t\Omega|^\gamma,\ Y=|e+t\Omega|^\gamma\). Then
\[
 \mathbb E X\ge1,\qquad \mathbb E(XY)\ge1.
\]
Indeed, for \(\varepsilon>0\) the function
\(u_\varepsilon(y)=\tfrac12\log(|y|^2+\varepsilon)\)
has Laplacian \((|y|^2+3\varepsilon)/(|y|^2+\varepsilon)^2\ge0\).
To see the sign directly, put \(z=e\cdot\Omega\), \(a=1+t^2+2tz\) and \(L(t,z)=\tfrac12\log(a+\varepsilon)\).
Then \(L_t=(t+z)/(a+\varepsilon)\), \(L_z=t/(a+\varepsilon)\), and
\[
 \partial_t(t^2 L_t)+\partial_z((1-z^2)L_z)
 =t^2\frac{a+3\varepsilon}{(a+\varepsilon)^2}.
\]
Indeed the two terms give \(3t^2/(a+\varepsilon)\) minus
\(2t^2((t+z)^2+1-z^2)/(a+\varepsilon)^2\).
Integrate against \(dz/2\) from \(-1\) to \(1\). The second derivative term in divergence form contributes zero by its endpoint factor. The functions are smooth on the closed rectangle for fixed positive \(\varepsilon\). The mean of \(t^2 L_t\) therefore increases from zero. This proves monotonicity of the mean of \(L\) on \([0,1]\). By reflection of the uniform cosine the same holds with \(-z\) in place of \(z\).
Thus the mean of \(u_\varepsilon(e\pm t\Omega)\)
is at least \(u_\varepsilon(e)\). Apply Jensen to the exponential of
\(\gamma\) times one of these functions and to the exponential of \(\gamma\)
times their sum, then use bounded convergence as \(\varepsilon\downarrow0\).
For fixed lengths \(r,l\), factoring out the larger length and averaging their
relative direction therefore gives a mean of \(|x-z|^\gamma\) at least
\(\max(r,l)^\gamma\). Radiality proves \(\nu(x)\ge\max(|x|^\gamma,m_\gamma(\Phi))\),
with equality to \(m_\gamma(\Phi)\) at \(x=0\).

The upper estimate \(\mathbb E X\le(1+t^2)^{\gamma/2}\) follows from concavity.
For \(0<t\le1\) the strict tangent bound gives
\[
 (1+t^\gamma)\mathbb E X-\mathbb E(XY)
 \le (1+t^\gamma)(1+t^2)^{\gamma/2}-1
 < t^\gamma+\tfrac12(1+t^\gamma)t^2\le 2t^\gamma.
\]
By momentum conservation and subadditivity,
\(|x'|^\gamma+|z'|^\gamma\ge |x+z|^\gamma\).
Testing \(Q(\Phi,\Phi)=\lambda_*D\Phi\) with \(|v|^\gamma\) yields
\[
 R_*m_\gamma(\Phi)
 \le \tfrac12\iint |x-z|^\gamma
       \big(|x|^\gamma+|z|^\gamma-|x+z|^\gamma\big)\,\Phi(dx)\Phi(dz)
 < m_\gamma(\Phi)^2.
\]
For the test, multiply \((|v|^2+\varepsilon)^{\gamma/2}\) by a smooth cutoff
equal to one on the ball of radius \(L\), vanishing outside radius \(2L\),
with gradient bounded by \(C/L\). The test and its Euler derivative are bounded
by \(C(1+|v|^\gamma)\) uniformly for \(0<\varepsilon\le1,\ L\ge1\).
Dominated convergence applies first as \(L\to\infty\) and then as
\(\varepsilon\downarrow0\), by the output bound \(|x'|,|z'|\le |x|+|z|\).
For the strict inequality, on radii \(r\ge l>0\) the average of the integrand
equals \(r^{2\gamma}[(1+t^\gamma)\mathbb E X-\mathbb E(XY)]\)
with \(t=l/r\), strictly below \(2r^\gamma l^\gamma\). The integrand
vanishes if either radius is zero, and positive radii have positive
probability. This proves (T1).

\clause{T3}{Linearization with the full drift}

Write
\[
 a(x)=\tfrac{\beta}{2}\int|x-z|^{2+\gamma}\,\Phi(dz),
 \qquad \lambda(F)-\lambda_*=\langle H,a\rangle+\lambda(H).
\]
Since \(D\Phi=Q(\Phi,\Phi)/\lambda_*\), it is a signed measure in each
\(X_j\), \(j\ge2\). Indeed the output bound gives
\(\|Q(B,C)\|_{X_j}\le C_j\|B\|_{X_{j+\gamma}}\|C\|_{X_{j+\gamma}}\).
Define the measure-valued column and its action by
\[
 K_x=\int |x-z|^\gamma\big(\mathbb E_\sigma(\delta_{x'}+\delta_{z'})
                    -\delta_z\big)\,\Phi(dz)-a(x)D\Phi,\qquad
 KH=\int K_x\,H(dx).
\]
The exact difference equation is
\[
 \partial_s H=-\lambda(F)DH-\nu H+\mathcal B,\qquad
 \mathcal B=KH+Q(H,H)-\lambda(H)D\Phi.                                \tag{T3}
\]
In particular, the first variation of \(\lambda\) acting on \(\Phi\)
has been incorporated into \(K\). For any fixed \(M\ge1\),
\[
 \|Q(H,H)-\lambda(H)D\Phi\|_w
 \le C_M\|H\|_{\mathrm{TV}}\|H\|_{X_{4+\gamma}}.                     \tag{T4}
\]
This follows by bounding the sum of the four weights times the rate by
\(C_M(1+|x|^{4+\gamma}+|z|^{4+\gamma})\), and the scalar kernel by the same expression.

\clause{T4}{Continuity of the columns}

The map \(x\mapsto K_x\) is continuous in \(X_4\).
The scalar \(a(x)\) is continuous by dominated convergence and
\(a(x)\le C(1+|x|^{2+\gamma})\). In the other terms put \(k=q/2\) and
\(y=z-x\). Before final translation by \(x\), the three maps of \(y\) are
\[
 ky+k|y|\sigma,\qquad (1-k)y-k|y|\sigma,\qquad y .
\]
They act on the density \(|y|^\gamma\Phi(x+y)\), continuous in \(x\)
in weighted \(L^1(dy)\) with weight \(1+|y|^4\). In fact approximate \(\Phi\)
by smooth compactly supported densities in the \(4+\gamma\) weight.
The induced error is bounded uniformly for bounded \(x\) by a constant
times the approximation error, using
\((1+|y|^4)|y|^\gamma\le C(1+|x+y|^{4+\gamma})\) there. For a smooth compact
input the continuity follows by dominated convergence.

The maps push measures boundedly into \(X_4\) since the output lengths
are at most \(|y|\). For each \(\sigma\) the first two pushforwards of densities
are densities. Their Jacobian determinants at \(y\ne0\) are
\(c^2(c\pm k\widehat y\cdot\sigma)\), with \(c=k,1-k\) respectively,
positive except on a null set. On its complement countably many local
inverse charts suffice by \hyperref[F1]{F1} and the countable base of rational balls.
Use these charts in \((y,\sigma)\) jointly, retaining the direction as a parameter.
Disjointize by subtracting prior chart domains and substitute the three
output coordinates on each piece as in \hyperref[F1]{F1}. The absolute volume Jacobian of
the inverse times the pulled density and the piece indicator gives a joint
density relative to volume times spherical probability. Its sum over pieces
converges absolutely in weighted integral by the pushforward bound.
Integration over directions therefore gives a density with the stated norm bound. Translation by \(x\) is locally
bounded on \(X_4\) and continuous on each fixed weighted \(L^1\) density,
again by approximation by smooth compactly supported functions.
This proves the asserted column continuity.

\clause{T5}{Tail margin and finite observations}

Fix \(R_*<b<m_\gamma(\Phi)\), and take a finite positive bound \(B_0\)
on \(\lambda(F(s))\) for \(s\ge s_0\), available from the moment bounds.
Put \(r=|x|\) and
\[
 L(x)=(\nu(x)-b)(M+r^4)-4B_0 r^4,\qquad V(x)=1+r^{4+\gamma}.
\]
Choose \(M\ge1\) so \(L(x)\ge 2\delta V(x)\) for some \(\delta>0\).
Indeed \(\nu(x)\ge r^\gamma\) controls large \(r\) first with \(M=1\),
and \(\nu-b\ge m_\gamma(\Phi)-b>0\) permits increasing \(M\)
on the remaining compact set. We claim that after decreasing \(\delta\)
there is a radius \(R\) with
\[
 L(x)-\|K_x\|_w\ge 2\delta V(x)\quad (r\ge R).                         \tag{T5}
\]

To see this, write \(\ell=|z|,\ S=r^2+\ell^2\) and
\(\Delta=S-|x'|^2-|z'|^2\). Squaring the new relative velocity
\((1-q)(x-z)+q|x-z|\sigma\) gives
\(\Delta=\beta |x-z|^2(1-\widehat{x-z}\cdot\sigma)\) for \(x\ne z\)
and zero otherwise. Hence \(0\le\Delta\le S\) and
\[
 \mathbb E_\sigma(|x'|^4+|z'|^4)
 \le\mathbb E_\sigma(S-\Delta)^2\le S^2-\beta S|x-z|^2.
\]
Using the triangle inequality also for the loss at the partner gives
\[
 \begin{split}
 L(x)-\|K_x\|_w
 &\ge\int |x-z|^\gamma
   \big(\beta S|x-z|^2-2r^2\ell^2-2\ell^4-2M\big)\,\Phi(dz)\\
 &\quad -bw(x)-4B_0 r^4-a(x)\|D\Phi\|_w\\
 &\ge \beta r^{4+\gamma}-C_M(1+r^4).
 \end{split}
\]
Indeed \(S\ge r^2\) and \(\int |x-z|^{2+\gamma}\Phi(dz)\ge r^{2+\gamma}\)
by centering and convexity. The negative terms inside the integral cost
at most \(C_M(1+r^{2+\gamma})\) since \(|x-z|^\gamma\le r^\gamma+\ell^\gamma\).
The linear drift column has the same lower order. As \(\beta,\gamma>0\),
this proves (T5).

On the closed ball of radius \(R+1\), continuity gives finitely many
neighborhoods with representative columns \(U_i=K_{x_i}\) differing from
\(K_x\) by at most \(\delta\) in the \(w\) norm on their respective neighborhoods.
Use a smooth nonnegative partition of unity there subordinate to the cover
(choose finitely many open balls with closures within the neighborhoods
covering the compact set, take a smooth bump positive on each ball and zero
outside, and divide by their positive sum near the compact set),
and multiply its functions by a smooth cutoff equal to one on \(r\le R\)
and zero near \(r\ge R+1\), taking values in \([0,1]\). Call the resulting
tests \(\psi_i\), extended by zero. Then
\[
 P_x=\sum_i\psi_i(x)U_i,\qquad
 \|K_x-P_x\|_w\le L(x)-\delta V(x)\quad\text{for every }x.              \tag{T6}
\]
Inside \(R\) this uses \(\delta\le L-\delta V\). In the transition
annulus the error is bounded by a convex combination of \(\delta\)
and \(\|K_x\|_w\), so (T5) applies. Outside, \(P_x=0\).
By (T3), (T4) and (T6) we have
\[
 \begin{split}
 \|\mathcal B(s)\|_w&\le J(s),\\
 J(s)&=\int(L-\delta V)\,d|H(s)|
  +C\max_i|\langle H(s),\psi_i\rangle|
  + C_M\|H(s)\|_{\mathrm{TV}}\|H(s)\|_{X_{4+\gamma}},
 \end{split}                                                        \tag{T7}
\]
with \(C=\sum_i\|U_i\|_w\).

\clause{T6}{Weighted variation along dilations}

Here is a justification valid even when particle masses move along
individual characteristics. On any compact interval of \(s\ge s_0\)
with left endpoint \(s_1\) set
\[
 c(s)=\exp\!\left(\int_{s_1}^s\lambda(F(u))\,du\right),\quad
 \widetilde H(s)=S_{1/c(s)}H(s),\quad \nu_s(y)=\nu(c(s)y).
\]
The rate \(\lambda(F(s))\) is continuous by narrow continuity, truncation and
the uniform higher moments. Thus \(c\) is continuously differentiable.
Testing (T3) with \(\varphi(x/c(s))\), \(\varphi\in C_c^\infty\),
cancels the transport term and yields the integral measure identity
\[
 \widetilde H(t)-\widetilde H(s)=\int_s^t\big[-\nu_u \widetilde H(u)+S_{1/c(u)}\mathcal B(u)\big]\,du
 \qquad (s\le t).                                                     \tag{T8}
\]
The time-dependent test is justified by the weak equation and product
rule, for instance by approximating the test and its first derivatives
uniformly on the interval by time interpolation in the space of spatial
\(C^1\) functions on a common compact support. The integrals on the right
are defined by integrating signed measure kernels. Indeed the collision
kernels are Borel, \(F\) is narrowly continuous, and the stationary
measure \(D\Phi\) in (T3) is fixed. On the interval the norms of the
integrands in \(X_{4+\gamma}\) are uniformly bounded by the moment estimates
through order \(4+2\gamma\) and boundedness of \(c,1/c\). Integration
against smooth tests therefore determines an equality of finite measures
with the indicated weight. In particular \(\widetilde H\) is locally Lipschitz in
\(X_{4+\gamma}\), directly by testing the integrated measure with functions
bounded in modulus by the weight.

Write \(w_s(y)=w(c(s)y)\). Then \(W(s)=\int w_s\,d|\widetilde H(s)|\)
is locally Lipschitz. Indeed \(\big||\mu|-|\eta|\big|\le|\mu-\eta|\)
as measures. On every Borel subset the absolute difference of the two
variations is bounded by the variation of the difference by the triangle
inequality. Summing over a partition proves the assertion. Also \(|w_t(y)-w_s(y)|\le C|t-s|(1+|y|^4)\). Moreover \(J\) in (T7) is continuous. For each integral
against \(|H|\) pull the weight back by \(c(s)\) and use continuity
of \(\widetilde H\) in \(X_{4+\gamma}\), then dominated convergence against the fixed
measure at the time of evaluation. The weights \(L,V\) are continuous
and grow at most as \(C(1+|y|^{4+\gamma})\) in these coordinates.
Continuity of the finite tests follows from narrow continuity.

Here is the precise scalar calculus used for locally Lipschitz quantities.
On a compact interval let \(b_n\) be the step function of slopes of a
real Lipschitz function on its level \(n\) dyadic subdivision. Its
\(L^2\) norm is bounded by the Lipschitz constant times the square root
of the interval length. Each refinement has the old slopes as cell averages.
Thus for \(m\ge n\),
\(\|b_m-b_n\|_2^2=\|b_m\|_2^2-\|b_n\|_2^2\).
The sequence is Cauchy in \(L^2\), hence also in \(L^1\) by Cauchy--Schwarz.
The primitive of the \(L^1\) limit has exactly the original increments
on all dyadic endpoints and hence everywhere by continuity. \hyperref[F0]{F0} gives
the derivative a.e. and recovers all increments by integration.

The map \(s\mapsto \nu_s \widetilde H(s)\) is continuous in \(X_4\) since
\(\nu_s(y)\le C(1+|y|^\gamma)\) on the interval and
\(|\nu_u(y)-\nu_s(y)|\le |c(u)-c(s)|^\gamma |y|^\gamma\).
Thus for \(t=s+\epsilon,\ \epsilon\downarrow0\), the loss integral
in (T8) equals \(-\epsilon\nu_s \widetilde H(s)+o_{X_4}(\epsilon)\), including
its negative sign. The source integral has \(w_t\)-weighted variation
at most
\[
 \int_s^t (1+C'\epsilon)J(u)\,du=\epsilon J(s)+o(\epsilon),
\]
because \(w_t(y)\le (1+C'\epsilon)w_u(y)\) for \(s\le u\le t\)
on the interval, and (T7) holds before pullback. Consequently
\[
 W(t)\le \int w_t(y)|1-\epsilon\nu_s(y)|\,d|\widetilde H(s)|(y)
       +\epsilon J(s)+o(\epsilon).
\]
In the difference quotient the derivative of \(w_t\) at \(s\)
is \(4\lambda(F(s))|c(s)y|^4\), and
\(\big||1-\epsilon\nu_s|-1\big|/\epsilon\le\nu_s\).
Dominated convergence using \(X_{4+\gamma}\) gives at every differentiability
time of \(W\)
\[
 W'(s)\le \int\big[4\lambda(F(s))|x|^4-\nu(x)w(x)\big]\,d|H(s)|(x)+J(s).
\]
Inserting (T7) and \(\lambda(F(s))\le B_0\) gives
\[
 W'(s)+bW(s)
 \le C\max_i|\langle H(s),\psi_i\rangle|
  -(\delta-C_M\|H(s)\|_{\mathrm{TV}})\|H(s)\|_{X_{4+\gamma}}.
\]
Since \(H\to0\) in \(X_2\), the last term is nonpositive for all
sufficiently late times. This proves (T2). The same input and the late
moment bound give \(W(s)\to0\), by truncating at radius \(L\) and
bounding the fourth moment tail by \(L^{-2}m_6(|H|)\).

\section{Contraction of the squared-speed distribution}\label{RADIAL}
For two radial laws of mass and energy one, the difference of their
squared-speed distributions annihilates affine functions. Integrating it
twice therefore gives a primitive that is small at both ends of the
half-line. Its evolution retains the sign of the correction from the
cooling rate. We shall use this property first on complete radial
histories and then for the more stringent comparison near equilibrium.

\clause{R1}{Two scales of comparison}

Let \(0<\alpha<1,\ 0<\gamma\le1,\ h=\gamma/2,\ q=(1+\alpha)/2,\ \beta=q(1-q)\). Use uniform probability on the outgoing sphere in three dimensions, and the weak pair factor \(1/2\). In collision time \(s\) a normalized law has unit energy and velocity drift \(\lambda=\beta\mathbb E|V-W|^{2+\gamma}/4\), with drift term \(-\lambda\mathscr D\), \(\mathscr D=\operatorname{div}(v\,\cdot)\). Let \(\Phi\) be a radial normalized steady law, supplied by the existence argument. Use the positive time and late moment bounds of the flow proof. We prove the following three assertions.

\par\smallskip\noindent\textbf{1.} Every complete radial normalized trajectory with uniformly bounded polynomial moments equals \(\Phi\). Every forward radial normalized solution with the late bounds converges narrowly and in all polynomial moments to \(\Phi\). In particular the choice of \(\Phi\) was immaterial.
\par\smallskip\noindent\textbf{2.} Let \(A\) be radial with unit energy, \(P_A\) its squared-speed law, and \(\Phi_x=P_\Phi\). Put
\[
 Z(X)=\int (x-X)_+\,d(P_A-\Phi_x)(x),\quad
 U=\int_0^\infty K(X)|Z(X)|\,dX,\quad K(X)=1+\rho X^{-j}.
\]
For each fixed parameter pair there are \(\rho>0,\ j\in\{1,3/2\}\) and \(a>\gamma\lambda(\Phi)\) such that near \(\Phi\), along the radial equation, \(U'+aU\le0\). A source \(J\) added to the equation for \(Z\) adds \(\int K|J|\) on the right. Here closeness means narrow and moment closeness with bounded higher moments. The inequality holds in integrated form for narrowly continuous paths satisfying the forced equation with the moments locally bounded and \(\int K|J|\) locally integrable.
\par\smallskip\noindent\textbf{3.} The file \nolinkurl{inputs/radial/moments.csv} gives upper bounds \(A_1,H\) and a positive lower bound \(L\) on closed parameter boxes. The columns are \(4096q_{\rm lo},4096q_{\rm hi},1024\gamma_{\rm lo},1024\gamma_{\rm hi},A_1,H,L\), with the last three read as binary64 round trips. They satisfy
\[
 m_4(\Phi)\le A_1,\qquad 2\lambda(\Phi)\le H m_\gamma(\Phi),\qquad
 m_\gamma(\Phi)\ge L,\qquad H<.509 .
\]
Thus \(H/2\) bounds \(\lambda(\Phi)/m_\gamma(\Phi)\). Using the printed decimal as an exact rational in this last bound, an addition of \(10^{-8}\) to its half more than covers binary64 conversion since \(H<1\). The parameter endpoints \(\gamma=0,\alpha=0,1\) can occur in enclosures only. All decimal constants in the analytic tests denote rationals except explicitly specified machine data.

We first compare across all radial trajectories using \(j=1\) with a correction by a fractional moment. Then we prove the faster local inequality by using additional stationary moment information. The second weight can differ from the first. The computer checks in \hyperref[R11]{R11} are part of this proof.

\clause{R2}{From the nonlinear radial equation to a signed column}

Write \(P_1=P_A,\ P_2=\Phi_x,\ P=(P_1+P_2)/2,\ f=P_1-P_2\). For any such squared-speed probability \(P_i\) use \(M_k(P_i)=\int x^k\,dP_i(x)\). A bare \(M_k\) uses \(P\). If independent radial velocities have a common squared-speed law \(Q\), put
\[
 c(Q)=\tfrac\beta2\mathbb E_Q R^{1+h},\qquad
 R=|V-W|^2,\qquad c=(c(P_1)+c(P_2))/2 .
\]
The drift on squared speeds is twice the velocity drift. In particular \(h c(\Phi_x)=\gamma\lambda(\Phi)\). The drift \(c\) averages the two actual drifts. For energies \(x,z\) let \(V=\sqrt{x}e,\ W=\sqrt{z}n\), \(e\) fixed, \(n\) uniform on the sphere. Write \(Y_i\) for the two outgoing energies and \(\Delta_\phi=\phi(Y_1)+\phi(Y_2)-\phi(x)-\phi(z)\). All expectations with both energies fixed use incidence and scattering, or the indicated one of these. Subtraction and polarization give
\[
 \partial_s\int\phi\,df
 =\iint\mathbb E R^h\Delta_\phi\,df(x)dP(z)
 +c\int x\phi'(x)\,df(x)
 +\beta\iint\mathbb E R^{1+h} df(x)dP(z)\int y\phi'(y)\,dP(y).             \tag{R1}
\]
This is the unforced part. The products follow by writing the difference of two products in terms of their means and differences.

Here is a representation allowing differentiation before averaging. Take \(C\) uniform on \([-1,1]\) and an independent (conditionally on \(n\)) uniform unit vector \(m\perp n\). Define
\[
\begin{gathered}
 a_1=1-q(1-q/2)(1-C),\quad a_2=q^2(1-C)/2,\\
 d=\beta(1-C)/2,\quad L_c=q\sqrt{1-C^2}/2,\quad
 T_i=\sqrt z(dn+(-1)^{i-1}L_c m).
\end{gathered}
\]
Then \(Y_i=a_i x+a_{3-i}z+2V\cdot T_i\) have the required joint law. Condition the original scattering direction on its cosine \(C\) with \(V-W\). The transverse term in the first energy is \(2L_c\sqrt{xz-(V\cdot W)^2}\) times a uniform circle coordinate, with opposite sign in the second. The deterministic terms give the rest of this formula. Put \(G_i=a_iV+T_i\), \(r=V-W\). By expansion
\[
 a_1+a_2+2d=1,\quad a_1a_2=d^2+L_c^2,\quad
 |G_i|^2=a_iY_i,\quad G_1+G_2-V=-2dr,\quad Y_1+Y_2=x+z-2dR.
\]
These coefficients are independent of \(V\). Let \(\Pi(u,w)=(3(e\cdot u)(e\cdot w)-u\cdot w)/2\), of operator norm one. At \(V=\sqrt{x}e\), \(\Pi:\partial_V^2 F(|V|^2)=4xF''(x)\). The product rule thus gives
\[
 \partial_x^2\mathbb E R^h\Delta_\phi=
 \mathbb E\frac{R^h}{x}\left[
 \sum_i\Pi(G_i,G_i)\phi''(Y_i)-x\phi''(x)
 +\frac{2h}{R}\Pi(r,G_\phi)-\frac{h(1-h)}{R^2}\Pi(r,r)\Delta_\phi\right],       \tag{R2}
\]
where \(G_\phi=\sum_i G_i\phi'(Y_i)-V\phi'(x)\). At \(r=0\) both the increment and its first velocity derivatives vanish. For bounded smooth tests on bounded energy intervals their sizes are \(O(R),O(\sqrt R)\), respectively, by Taylor's formula with bounded second derivatives. Hence the rate-weighted increment extends \(C^2\) there with zero second derivative. The same reasoning applies to \(R^{1+h}\). In particular
\[
 l(x,z)=\beta\partial_x^2\mathbb E R^{1+h}
       =\beta h(1+h)x^{-1}\mathbb E R^{h-1}\Pi(r,r).
\]

Define the measure \(A_{x,z}(db)\) by the right side of (R2) with \(\phi(y)=(y-b)_+\), omitting the \(-x\phi''(x)\) term. Here \(\phi''(Y_i)=\delta_{Y_i}(db)\), and the terms with at most one derivative multiply \(db\). Put \(I_y(b)=\mathbf1_{0<b<y}\),
\[
 H^x_{x,z}=A_{x,z}+l(x,z) I_x\,db,\qquad
 \nu(X)=\int\mathbb E R(X,v)^h\,dP(v),
\]
\[
 B_X=\int H^X_{X,v}\,dP(v)
       +\left(\int l(X,v)\,dP(v)\right)\int v(I_v-I_X)\,dP(v)\,db.       \tag{R3}
\]
Here \(v\) in a partner integral denotes squared speed. The two last averages are separate and \(M_1=1\). The \(I_X\) step inserted and subtracted in (R3) allows the use of lower hinges near zero. Since \(Z\) also equals \(\int(X-x)_+\,df(x)\), \(|Z(X)|\le2X\).

For clarity, the distributional equation on \(b>0\) is
\[
 \partial_s Z(b)+(\nu(b)-2c)Z(b)+c\,\partial_b(bZ(b))
       =\int B_X(db)Z(X)\,dX+J(b)\,db.                              \tag{R4}
\]
The left side is understood with Lebesgue measure in \(b\). To verify it, integrate (R1) against upper hinges with any smooth compactly supported density in \(b>0\). This gives a smooth test with bounded derivatives and affine growth, justified by truncation. For the first and last terms in (R1) take two derivatives in the first energy and pair with \(Z\). In detail, each averaged scalar function \(F(x)\) so tested is continuous down to zero, has \(F''(x)=O(1/x)\) near zero and polynomial growth with its derivatives at infinity. For these bounds in (R2), expand \(\Delta_\phi\) at \(V=W\) as above, with the constants bounded by a polynomial in \(1+x+z\), and use the partner moments. Thus \(F'(\epsilon)=O(1+|\log\epsilon|)\). In two integrations by parts on \(x>0\), the zero boundary term \(F'(\epsilon)Z(\epsilon)\) vanishes and \(F(\epsilon)Z'(\epsilon+)\to F(0)f(\{0\})\) since \(Z'(0+)=-f((0,\infty))\). This restores precisely the possible atom at zero. The upper boundary terms vanish by high moments. The separated input point mass gives \(-\nu Z\) and \(\int x I_x(b)\,df(x)=Z-bZ'\) for almost every \(b\), giving (R4).

On bounded positive time intervals the integrated hinge equation represents the distributional time derivative by a locally integrable function, using the bound \(C(x+z)^{1+h}\) on the collision term and the forcing hypothesis. The continuous representative given by the laws is absolutely continuous in \(s\) for a.e. \(b\). In space \(Z\) is Lipschitz. Thus (R4) holds as an equality of measures for a.e. time by countably many tests. Multiply by \(K\operatorname{sgn}Z\), integrate first on \(\epsilon<b<N\), then pass to the endpoints. The drift boundary terms vanish since \(bK|Z|=O(b^{2-j})\) at zero and \(N|Z(N)|\le\int_{x>N}x^2\,d(P_1+P_2)\). The column bounds proved below imply \(\|B_X\|_K\le K(X)(\nu(X)+C_0)\) in the regimes used, with \(\|\cdot\|_K\) weighted variation. Together with \(\nu\le(X+1)^h\) and finite high moments these bounds justify absolute Fubini and passage to the limits. For absolute continuity of \(U\), the spatial derivative term also satisfies \(\int K(X)X|Z'(X)|\,dX<\infty\) locally uniformly by integrating the tail of \(P_1+P_2\). Consequently
\[
 U'\le\int K(X)|Z(X)|F_j(X)\,dX+\int K|J|,\quad
 F_j(X)=\frac{\|B_X\|_K}{K(X)}-\nu(X)
       +c\frac{(2-j)\rho+2X^j}{\rho+X^j}.                            \tag{R5}
\]

\clause{R3}{Two fractional moment inequalities}

For a single unit-mean radial energy law \(Q\), the following estimates apply along the unforced radial flow, including a constant solution. Every moment differentiation follows by testing with \((x+\varepsilon)^a\) and smooth cutoffs and passing to the limit. Pair energy nonincrease bounds the increments by polynomial moments and multiplication by \(x\) controls the possible derivative singularity at zero. At speeds \(1,r\), \(0\le r\le1\), let \(t\) be the incidence cosine with probability \(dt/2\), \(R=1+r^2-2rt\). For \(p=29/50\) the two checked inequalities are
\[
 \mathbb E_t R^h(1+r^{2p}-\mathbb E_\sigma[Y_1^p+Y_2^p])_+
            \le pH(r^{2p}+r^{2h}),                                   \tag{R6}
\]
\[
 \mathbb E R^h(1+r^{2h}-Y_1^h-Y_2^h)+d_0(1-r^{2h})^2
           \le 2b_0 h r^{2h}\quad (0<h\le1/4).                      \tag{R7}
\]
Use constant \(H\) on a parameter box, \(d_0=.4\) up to \(h=1/8\) and zero above, except for \(4096q\le2272,\ h\le1/16\), where the comparison uses \(.74\). Adjacent tests include their shared endpoints. The positive \(b_0\) is specified below.

Conditional on incidence the two output energies are each uniform on \([a(1-\sqrt T),a(1+\sqrt T)]\), by projection of a sphere. With \((x,z)=(1,r^2)\) and the swap,
\[
 a=Ux+Vz+\beta rt,\quad T=1-[(1-q)x+qrt]^2/a^2,\quad
 U=(1+(1-q)^2)/2,\quad V=q^2/2.
\]
Indeed the center plus sphere representation gives center energy plus squared radius \(a\) and difference of those two terms \((1-q)x+qrt\). The means \(a\) are at least \(U-\beta^2/(4V)=1/2\), \(V-\beta^2/(4U)=q^2/(2(1+(1-q)^2))\ge.1\) by completion of squares. For \(0<p'<1\),
\[
 \mathbb E_\sigma Y^{p'}=a^{p'}\left(1-p'\sum_{k\ge1} c_k(p') T^k\right),
 \qquad c_k(y)=\frac{\prod_{i=1}^{2k-1}(i-y)}{(2k+1)!}.
\]
Integrate the binomial series for \(T<1\). At one, by monotone convergence of the subtracted sum its value is \((1-2^{p'}/(1+p'))/p'\). Use the first eight terms and charge the entire remaining coefficient sum at \(T^9\) to get a lower bound on the moment.

In \nolinkurl{fraction.cpp}, take \(p'=p\) and 1024 and 512 equal subdivisions of \(r,t\), respectively. Bound the positive loss on each box by interval arithmetic. It vanishes on the first speed cell. Multiply the upper loss by \(R^{j/16}\), \(j=0,\ldots,8\), then average over incidence cells. Use chords between consecutive exponents by convexity, with \(0^0=1\) for auxiliary values. On \(h\in[k,k+1]/1024\), \(0\le k<512\), take the larger chord endpoint there and divide by \(p(r_-^{2p}+r_-^{2(k+1)/1024})\) at the left speed endpoint \(r_->0\). The maximum bounds the required \(H\). For \(4096q\in[2048,2560]\) use intervals of width 8 and append \([2560,2564]\). Each bound is below \(.313+.280 h+.220 h^2\) checked at the lower endpoint. Use the enclosing upper value of this quadratic on each full comparison band. From \(4096q=2564\) use the intervals with consecutive endpoints \(2564,2624,2688,\ldots,4096\). Each comparison band takes an upper bound in millionths valid on every auxiliary interval meeting its interior, enlarged by outward rounding.

For (R7) use \(b_0=.48\) in the \(.74\) case, otherwise \(.5\) up to \(4096q=2272\), and \(.52\) from there on, subject to the decrease below. If \(r\le1/512\), the sum of the moments is at least \((.98^h+.198^h)/(1+h)\ge2-3.65h\) by \(T\le1\) and \(\log(.98\cdot.198)>-1.65\) (use the first twelve terms of the exponential). Set \(u=1-r^{2h}\ge u_0=1-2^{-18h}\). For \(0<h\le1/16\), concavity gives \(8h\le u_0<.55\), so \(u-.75u^2\ge\min(1/4,8h(1-.75\cdot .55))\ge3.65h\). The weighted loss is then at most \(-.74u^2\) since \(R^h\ge511/512\). Up to \(h=1/8\), \(u_0\ge6.25h\) and \((1-3.65/6.25)511/512>.4\). Up to \(h=1/4\), \(u_0\ge3.65h\). These endpoint inequalities follow by concavity and integer powers.

For the rest use \nolinkurl{moment.cpp} with intervals of width \(1/512\) in speed, \(2/128\) in cosine and \(1/128\) in \(h\). Use width 32 in \(4096q\) below 2560, then the same strip \([2560,2564]\) and upper intervals as for (R6). Put \(J_y(a)=(1-a^y)/y,\ J_0(a)=-\log a\), decreasing in \(a\) and nonincreasing in \(y\) by convexity. For a power interval \([\ell,u]\) use the lower endpoint of the enclosed mean \(a\) since the output moment at fixed \(T\) increases with \(a\). Bound \((1-\mathbb E_\sigma Y^h)/h\) above by \(J_\ell(a)+a^h\sum c_k(\ell)T^k\) there, using the same tail rule. Each coefficient decreases in the exponent, and their sum at zero is \(1-\log2\) by monotone convergence. Add the two bounds, subtract \(J_u(r_+^2)\) at the upper speed, multiply by the interval for \(R^h\) retaining possible negative values, and average. Add \(d_0(1-r_-^{2u})J_\ell(r_-^2)-2b_0 r_-^{2u}\). This bounds the excess in (R7) divided by \(h\). The checked maxima are negative. For \(4096q\ge2564\) the selected slope \(b_0'\le.52\) in millionths may replace \(.52\) if adding \(2(.52-b_0')\) still gives nonpositive upper bounds in the overlapping power cells, since \(r^{2h}\le1\). The verification includes that check.

By homogeneity, restoring the larger speed in (R6) changes the right side to \(pH(x^pz^h+x^hz^p)\). In (R7) the right side becomes \(2b_0 h x^hz^h\) and the variance term becomes \(d_0(x^h-z^h)^2\). Integrate with independent energies, use the pair factor and add the drifts. With \(m=M_h(Q)\) this gives
\[
 c(Q)-Hm\le p^{-1}(\log M_p(Q))',\qquad
 m'\ge d_0\operatorname{Var}_Q(x^h)+hm(c(Q)-b_0m).                 \tag{R8}
\]
The latter applies for \(h\le1/4\). Unit mean ensures positivity of the moment inside the logarithm.

\clause{R4}{The moment region}

Let \(X,Y\) be independent energies of a single radial law \(Q\), \(Z_0=V\cdot W\), \(S=X+Y,\ R=S-2Z_0,\ W_0=R^h\). Put \(a=M_2(Q)\), \(J_0=\mathbb E XYW_0\), \(K_0'=\mathbb E X^2W_0\),
\[
 D=q^2(1-2(1-q)^2)/3,\quad D'=D+2\beta,\quad
 B=2(q^2+\beta^2)/3,\quad P_0=\beta-4\beta^2/3,\quad T_0=q^2-4\beta^2.
\]
The two conditional output second moments are \(a_i^2+q^2R(a_i-q^2R/4)/3\), with \(a_i\) the two means from \hyperref[R3]{R3}, since the cosine has variance \(1/3\). Subtract \(X^2+Y^2\) from their sum and divide by two. The respective coefficients of \(X^2+Y^2,XY,SZ_0,Z_0^2\) are \(-D'/2,B,P_0,-T_0/3\), giving
\[
 a'=-D'K_0'+B J_0+P_0\mathbb E SZ_0 W_0
       -(T_0/3)\mathbb E Z_0^2 W_0+2c(Q)a .
\]
Here \(P_0,T_0\ge0\). At fixed energies use \(Z_0=t\sqrt{XY}\), uniform \(dt/2\), and extend by continuity to vanishing energies.

\point Pair opposite cosines and use \(((1+u)^h-(1-u)^h)/2\ge hu\) on \([0,1]\), by convexity of the power \(h-1\) in the derivative. This gives \(\mathbb E SZ_0W_0\le-(2h/3)\mathbb E XY S^h\le-(2h/3)J_0\).
\point The average of \((1\pm2t\sqrt{XY}/S)^h\) over signs is at most one and decreases as \(2\sqrt{XY}/S\) increases. Its integral is at least \(2^h/(1+h)>11/12\) using \(2^h\ge1+.69h+(.69h)^2/2\) and the negative discriminant after subtracting \(11(1+h)/12\). Its integral against \(t^2\) is at least \(1/3-1/12=1/4\), giving \(\mathbb E Z_0^2 W_0\ge J_0/4\).
\point For \(X\ge Y,\ y=Y/X\), \(\mathbb E_t W_0/X^h\ge1+d_h y,\ d_h=h(1+2h)/3\). Integrate the cosine to get \([(1+\sqrt y)^{2+2h}-(1-\sqrt y)^{2+2h}]/[4(1+h)\sqrt y]\), whose coefficients are nonnegative by the signs of the odd binomial coefficients. Take endpoint limits. Since \(1-y^h\ge h(1-y)\) and \(d_h\le h\), \((1+y^2)(1+d_hy)-1-y^{2+h}\ge d_hy(1+y)\ge d_hy(1+y)^h\). Symmetrizing gives \(K_0'\ge M_{2+h}(Q)+d_hJ_0/2\).

Set \(B_h=B-2hP_0/3-D'd_h/2-T_0/12\). By concavity under \(XY\)-tilted probability \(J_0\le(2a)^h\). Under \(X\)-tilted probability \(M_{2+h}(Q)\ge a^{1+h}\). For \(c(Q)\) use Jensen under the input law and under the \(R/2\)-tilted law, with \(\mathbb E R^2=2a+10/3\). We obtain
\[
 a'\le-D'M_{2+h}(Q)+(B_h)_+(2a)^h+2c(Q)a,\quad
 \beta 2^h\le c(Q)\le\beta(a+5/3)^h .                              \tag{R9}
\]
Use bounds \(0<D_-<D,\ \beta_-\le\beta\le\beta_+\), \(E_-=D_-+2\beta_-\) and take \(B_*>0\) bounding \(B_h\) from above with \(D'\) replaced there by \(E_-\). Retaining the actual \(D'\) on the negative term, concavity of \((a+5/3)^h\) gives \(a'\le a^h[B_*2^h+2\beta_+h(5/3)-Da]\). Thus \(a\) eventually lies below the outward upper bound
\[
 A_0=(B_*2^h+2\beta_+h(5/3))/D_-<20 .
\]
The derivative has a strictly negative upper bound once \(a\ge A_0\), so entry is uniform for fixed parameters and bounded initial \(a\). At stationarity \(c(\Phi_x)\le H M_h(\Phi_x)\le H\) by (R8). Starting from \(A_0\) update \(u\leftarrow\min\{u,(B_*2^h+2H u^{1-h})/E_-\}\) with outward upper values 24 times. Each is valid by (R9) at stationarity divided by \(a^h\). Write \(A_1\) for the result.

For the moving law Jensen under energy tilt gives \(m\ge A_0^{h-1}\) after entrance. For \(h\le1/4\), Cauchy--Schwarz gives \((A_0-1)\operatorname{Var}_Q(x^h)\ge(M_{1+h}(Q)-m)^2\ge(1-m)^2\). Thus (R8) implies
\[
 m'\ge d_0(1-m)^2/(A_0-1)+hm(\beta_-2^h-b_0m).
\]
Use as lower barrier \(m_*\) a lower endpoint of \(\beta_-2^h/b_0\) minus \(.0001\), raised when \(d_0>0\) to the largest \(k/1000,\ 1\le k<1000\) with strictly positive lower right side there, if higher. Below the ratio the drift is strictly positive when \(m>0\), and beyond it the right side is nonincreasing up to one. If the ratio is zero, a positive grid test is sufficient by monotonicity. This proves eventual entry and no downward exit, uniformly for fixed parameters after the preceding bound, since \(m\ge A_0^{h-1}>0\). Use \(m_*=0\) for \(h>1/4\). All eventual bounds hold at all times on a bounded complete trajectory by starting arbitrarily early.

For the arithmetic mean in \hyperref[R2]{R2} the bounds used are
\[
\begin{gathered}
 M_2\le A=(A_0+A_1)/2,\quad c\le C=\tfrac12[\beta_+(A_0+5/3)^h+
   \min\{H,\beta_+(A_1+5/3)^h\}],\\
 M_h\ge L=\tfrac12[\max(m_*,A_0^{h-1})+\max(m_*,\beta_-2^h/H)].
\end{gathered}
\]
These follow separately on each law. Lower bounds use outward lower endpoints. In particular \(L\) also applies when both laws are \(\Phi_x\). Finally
\[
 c-H M_h\le(\log M_p(P_1))'/(2p).                                 \tag{R10}
\]

\clause{R5}{The angular integrals and the cooling derivative}

For input \(X>0\) and partner \(v\ge0\), set \(M=\max(X,v)\), \(x=X/M,\ z=v/M,\ a=\sqrt x,\ p_1=\sqrt z,\ S=x+z\). Put
\[
\begin{gathered}
 \mu=xH^x_{x,z},\quad n=\mathbb E R(x,z)^h,\quad
 g=x^{j-1}\int b^{-j}\,d|\mu|(b),\quad f_0=\int d|\mu|(b),\\
 g_0=g-n,\quad g_1=f_0-xn,\quad \Lambda=x^{1-h} l(x,z).
\end{gathered}
\]
Homogeneity gives \(H^X_{X,v}=(M^h/x)(b\mapsto Mb)_\#\mu\), frequency \(M^h n\), and \(l(X,v)=X^{h-1}\Lambda\). Thus the first term of (R3), less frequency, contributes at most
\[
 \int[\rho x^{-h}g_0+X^j x^{-1-h}g_1]\,dP(v)                        \tag{R11}
\]
to \((\rho+X^j)X^{-h} F_j(X)\). The series used for \(K_0'\) gives \(n\ge1\).

Use \(K_0=\beta_+h(1+h)\) and
\[
 u_1=(1-h)(3+2h)/3,\quad u_2=(3+2h)(1+2h)/30,\quad
 d_*=\min(2u_2,1-u_1+u_2(1-h)(2-h)).
\]
Then
\[
 0<\beta h(1+h)d_*\max(X,v)^{h-1}\le l(X,v)
       \le \beta h(1+h)(X+v)^{h-1}.                                \tag{R12}
\]
For the upper bound write
\(\Pi(r,r)=R-\tfrac32 v(1-t^2)\). Then \(\mathbb E R^{h-1}\Pi(r,r)\le(X+v)^h-v(X+v)^{h-1}\) by Jensen for the ordinary and \(\tfrac32(1-t^2)\)-weighted cosine laws with mean zero. The weight makes the integral finite even at coincidence. For the lower bound use
\[
\begin{gathered}
 \mathbb E_t R^{1+h}=\max(X,v)^{1+h}F(y),\quad y=\min(X,v)/\max(X,v),\\
 F(y)=\sum_{k\ge0}d_k y^k,\quad d_k=\binom{4+2h}{2k+1}/(4+2h)
\end{gathered}
\]
by cosine integration. All \(d_k\ge0\), since the negative factors occur in pairs. Differentiate twice in \(X\). For \(X<v\) keep the quadratic term. For \(X>v\) retain the first three terms, giving \(1-u_1 y+u_2(1-h)(2-h)y^2\) after division by \(h(1+h)X^{h-1}\). This is decreasing since \(2u_2(1-h)(2-h)/u_1=(1+2h)(2-h)/5<1\). Higher terms contribute nonnegatively. At equality take limits by the Hessian formula. In particular
\[
 \beta_-h(1+h)d_*[X/(1+X)]^{1-h}\le\int\Lambda\,dP\le K_0
\]
by \(\max(X,v)\le X+v\) and Jensen.

To evaluate \(\mu\), write \(p_1=p'\) in this calculation only, \(w=\sqrt{1-t^2}\), \(R=(a-p')^2+2ap'(1-t)\), \(\xi=a-p't\), \(H_0=(3\xi^2/R-1)/2\), \(J_0'=H_0/R\). With \(d'=\beta/2,\ \epsilon_i=(-1)^{i-1}\), take the \(i\)-th row for \(a_0,a'_1\) and the other for \(b_0,b'_1\) of
\[
 \begin{pmatrix}1-q+q^2/2&q-q^2/2\\q^2/2&-q^2/2\end{pmatrix}.
\]
The coefficient of \(x\) in \hyperref[R2]{R2} is \(a_i=a_0+a'_1 C\). The rotation formulas at fixed incidence are
\[
\begin{aligned}
 A&=a_0x+b_0z+\beta ap't,&F&=a'_1x+b'_1z-\beta ap't,&D_2&=\epsilon_i qp'w,\\
 B&=\sqrt{F^2+a^2D_2^2},&c_*&=F/B,&v_*&=aD_2/B,\\
 Z_0&=a_0a+d'p't,&U&=(a'_1a-d'p't)c_*+D_2v_*/2,&
 V_*&=D_2c_*/2-(a'_1a-d'p't)v_*,\\
 Q_0&=\xi Z_0+d'(p'w)^2/2,&
 Q_1&=\xi U-\tfrac12[d'(p'w)^2c_*+p'tD_2v_*/2].
\end{aligned}
\]
In \hyperref[R2]{R2} the cosine \(C\) and \(\sqrt{1-C^2}\) times the transverse circle coordinate are two coordinates of a uniform sphere point. Rotate them to the orthonormal rows \((c_*,v_*),(-v_*,c_*)\). Then \(Y_i=A+Bu\), with first coordinate \(u\) uniform on \([-1,1]\), and the second has conditional mean zero and second moment \((1-u^2)/2\). Direct substitution of \(G_i\) gives conditional expectations
\[
\begin{gathered}
 P_*=\mathbb E[\Pi(G_i,G_i)\mid u]=\tfrac32[(Z_0+Uu)^2+V_*^2(1-u^2)/2]
       -\tfrac12\bar a\,Y_i,\\
 \mathbb E[\Pi(r,G_i)\mid u]=Q_0+Q_1u,\qquad \bar a=a_0+a'_1c_*u .
\end{gathered}
\]
In the mixed term use \(n\cdot T_i=p'd\). For \(x>0\) the amplitude \(B\) is positive at almost every incidence, also when \(z=0\).

The following are the contributions to the density of \(\mu/(b\,db)\) before incidence averaging and with \(R^h\) suppressed. On \(0<b<S\) use lower hinges \((b-y)_+\), with the correcting step in (R3). Write \(L=A-B,\ D=A+B\). An output contributes zero below \(L\), and for \(L<b<D\) it gives, with \(u=(b-A)/B\),
\[
 \frac1{2B}\left[\frac{P_*}{b}
 -\frac{2h}{R}\frac{b-L}{b}\left(Q_0+Q_1\frac{u-1}{2}\right)
 -h(1-h)J_0'\frac{(b-L)^2}{2b}\right].                              \tag{R13}
\]
Above \(D\) the contribution is \([-2hQ_0/R+h(1-h)J_0'(A-b)]/b\). These are (R2) integrated over the active uniform interval, with the point mass giving density \(1/(2B)\) times its conditional coefficient. Add both outputs and once the input terms
\[
 h(1-h)J_0'\frac{(b-x)_++(b-z)_+}{b}+
 \frac{\mathbf1_{b>x}}b[2ha\xi/R-\beta h(1+h)H_0].                  \tag{R14}
\]
Indeed upper minus lower hinge is affine with mean energy change \(-\beta R\). Its projected Hessian supplies \(-\beta h(1+h)H_0\) after the rate is factored out, canceled below \(x\) by the step. The support ends at \(S\). In the paired calculation, on bins entirely above \(x\) and \(S/2\) one can use upper hinges directly. In (R13) replace \(-(b-L)\) by \(D-b\), \(u-1\) by \(u+1\), and the final squared factor by \((D-b)^2\). Below \(L\) use \([2hQ_0/R+h(1-h)J_0'(b-A)]/b\) and above \(D\) use zero. Only \(h(1-h)J_0'(z-b)_+/b\) remains of (R14) in this representation.

The equivalent formulas for enclosures in \nolinkurl{levels.hpp} and \nolinkurl{extended.hpp} follow as follows. With \(D_0=(1-q)(x\text{ for }i=1,\ z\text{ for }i=2)+qap't\), \(D_0'=(1-q)a\mathbf1_{i=1}+qp't/2\), one has
\[
 L=D_0^2/D,\quad Z_0-U=(D_0/B)(D_0'-D_0 Z_0/D),\quad
 2BV_*=D_2(b'_1 z-a'_1x).
\]
Expand \(A^2-B^2=D_0^2\), differentiate in \(a\) with \(A_a=2Z_0,B_a=2U\), and expand the last identity directly. On the active bin, \(-\bar a/2\le P_*/b\le\bar a\) by \(|G_i|^2=a_iY_i\). More precisely \(j_1=(Z_0+Uu)^2/b,\ k_1=V_*^2(1-u^2)/b\) satisfy \(j_1+k_1\le\bar a\), by averaging the axial squares for the two extreme transverse choices \(\pm\sqrt{1-u^2}\). Thus \(P_*/b=j_1+(j_1+k_1-\bar a+k_1/2)/2\). When \(b\) reaches zero use just the crude bound and \(0\le(b-L)/b\le1\). The upper-hinge calculation is away from zero. The possible branches are combined by interval hull. If two valid enclosures on the active branch are disjoint, that branch is empty and may be given any dummy value, retaining the other possible branches.

\clause{R6}{Certified angular averaging}

The routines \nolinkurl{table.cpp}, \nolinkurl{half.cpp} and \nolinkurl{paired.cpp} compute the bounds in \hyperref[R5]{R5} for \(j=1,3/2,3/2\), respectively. Their input is a closed interval for \(q\), two choices of the larger speed, and a partition of the smaller speed into equal closed intervals covering \([0,1]\). They use the following rules.

\textbf{Exceptional incidence arcs.} Divide the incidence angle in \([0,\pi]\) into equal arcs with mass \((\cos\theta_--\cos\theta_+)/2\). An arc on which a lower bound for \(R\) is below \(2^{-16}\) or a lower bound for either \(B\) is at most \(2^{-30}\) is charged separately. Here are the absolute bounds for \((g,f_0)\) at fixed incidence without the factor \(R^h\):
\[
 (8.5+.375\log(S/x),\ 8.5S+.375z)\quad(j=1),\qquad
 (30,\ 8.5S+.375z)\quad(j=3/2).
\]
To check them, temporarily place the added step of \(H\) at \(S\), so lower hinges suffice up to \(S\). With \(s_0=\sqrt{S/2}\), each of the input and output energy pairs satisfies
\(\sum_i(\sqrt{y_i}-s_0)^2\le2S-2s_0\sqrt{2S-R}\le R\)
by momentum conservation and energy nonincrease. Also \(|\sqrt x-s_0|\le\sqrt{R/2}\) by the reverse triangle inequality on \((\sqrt x,\sqrt x),(\sqrt x,\sqrt z)\).

For the reciprocal weight the output atoms cost at most one by \(|G_i|^2=a_iY_i\), \(\sum a_i\le1\). Subtract the common indicator at \(s_0^2\) from each derivative of the lower hinge. The remaining common coefficient has size at most \(\sqrt R/2\), and the integral costs a factor \(\log2\). The indicator difference costs \(|\log(y/s_0^2)|\). For \(0\le y\le S\)
\[
 \sqrt y|\log(y/s_0^2)|\le2.5|\sqrt y-s_0|,\qquad
 y\log(y/s_0^2)-y+s_0^2\le2.5(\sqrt y-s_0)^2 .
\]
Indeed \(2u\log u/(u-1)\) is increasing on \((0,\sqrt2]\) and is below \(2.5\) there. Integrate this bound for the second inequality, using the derivative \(4u\log u\) of \(u^2\log u^2-u^2+1\). Zero arguments use limits. Thus by Cauchy--Schwarz the integrated gradient in (R2) costs at most \([.35+2.5(1+.71)]\sqrt R\). Subtracting the tangent at \(s_0^2\) in each hinge gives the nonnegative integrated remainder \(y\log(y/s_0^2)-y+s_0^2\). With the affine terms charged by the energy drop \(2dR\), the integrated increment costs at most \(5.35R\). Hence (R2) gives at most \(1+15h\le8.5\), and at most \(8.5S\) for the unit weight by support. Shifting the anchor back to \(x\) costs at most \(\beta h(1+h)\) times \(\log(S/x)\) and \(z\), respectively.

For \(j=3/2\) include the prefactor \(\sqrt x\). The conditional inverse square-root mean of a uniform energy interval of center \(A\) and half-width at most \(A\) is at most \(2/\sqrt A\). The centers in \hyperref[R3]{R3} are at least \(x/2,x/10\) by the same squares, so the atoms cost at most \(2(\sqrt2+\sqrt{10})\). An indicator difference now integrates to \(2|\sqrt y-s_0|/(\sqrt y\,s_0)\), multiplied by a vector bounded by \(\sqrt y\), zero at \(y=0\). The output and input parts of the gradient each cost at most \(2\sqrt R/s_0\), the common step at most \(\sqrt R/s_0\). The hinge tangent remainder integrates to \(2(\sqrt y-s_0)^2/s_0\), so together with the affine terms the increment costs at most \(5R/s_0\). These two terms in (R2) contribute at most \(5\sqrt2(2h+h(1-h))\). The anchor costs at most \(2\beta h(1+h)\), proving the bound 30. Multiply each exceptional estimate by arc mass and an upper bound on \(\max(1,\sqrt R)\). Use zero lower frequency and that same multiplier times \(.75\beta\) for the upper bound on \(xl(x,z)\). At \(R=0\) the rate-weighted contribution vanishes.

\textbf{Regular arcs.} We use Bernstein coefficients, i.e. coordinates in the basis \(\binom ni u^i(1-u)^{n-i}\). For \(0\le2h\le1\) write \(R^h=b_*e^{ys}\), using \(b_*=1,y=\log R/2,s=2h\) above one, \(b_*=\sqrt R,y=-\log R/2,s=1-2h\) below one. The degree-six Taylor polynomial has Bernstein coefficients \(b_*\sum_{k=0}^i y^k\binom ik/(k!\binom6k)\). The positive tail is \(s^6\) times a number bounded by its value at one. Thus it suffices to enlarge the last coefficient up to \(b_*e^y\). Reverse coefficients in the second case. On a cell straddling one every coefficient may use the interval square root of the whole cell. This encloses a choice giving the exact rate pointwise. Multiply by \(1,2h,h(1-h),h(1+h)\) using quadratic coefficients \((1,1,1),(0,1/2,1),(0,1/4,1/4),(0,1/4,3/4)\). For rate coefficients \(c_i\) and quadratic coefficients \(d_i\) the product coefficient at index \(i\) is
\[
 [(8-i)(7-i)c_i d_0+2i(8-i)c_{i-1}d_1+i(i-1)c_{i-2}d_2]/56
\]
with zero terms omitted, by multiplication of bases.

Enclose (R13)--(R14) on each incidence arc and response interval for each index, multiply by the arc mass, then sum the signed coefficient intervals over arcs before taking magnitudes. Response intervals use zero, the upper endpoint of \(S\), the endpoints of \(x,z\), and the upper endpoint of \(S\) times the squared nominal fractions as computed, sorted and deduplicated. Common rounded interior endpoints suffice. On \([l,u]\) multiply the magnitude bound by \(u-l\) for \(j=1\), by \(2\sqrt x(\sqrt u-\sqrt l)\) for \(j=3/2\), and by \((u-l)(u+l)/2\) for \(f_0\). Nonnegative basis functions make the resulting polynomials majorants at every exponent. The same construction gives lower frequency coefficients and upper coefficients of \(xl(x,z)\).

On the first speed bin when \(0<a\le a_*\le1/8,\ z=1\), there are no exceptional arcs (checked). Remove the step on \(b>x\) of (R14) from the density calculation. After restoring rates let \(L_i\) bound the modulus of coefficient \(i\) in the incidence average of \(2hR^{h-1}\xi\). The anchor coefficient after averaging is bounded \textbf{at the actual exponent} by \(.75\beta a^2\) using (R12). Hence add at every index \(a_*(L_i+.75\beta a_*)\) times \(\log(S_{\max}/a_*^2), 2, S_{\max}\) for reciprocal, three-halves, and unit weights. This uses monotonicity of \(a\log(S_{\max}/a^2)\) here, and \(\sqrt x\int_x^S b^{-3/2}\,db\le2\). When upper hinges are used on a terminal interval the step is absent there and this remains an upper bound.

To restrict a degree-eight polynomial to a power band \(\gamma\in[l,u]\), take for its \(i\)-th coefficient the sum of the old coefficients weighted by corresponding coefficients in \((1-l+lZ)^{8-i}(1-u+uZ)^i\). This follows by the binomial theorem. Bound each restricted polynomial by its extreme coefficients. For \(g_0,g_1\) subtract lower frequency coefficients before restriction, also taking the better upper bounds from \(n\ge1\). For \(\Lambda\) use (R12), also using the table upper bound for \(xl\) divided by \(x^h\) away from zero. Smaller speed subintervals may reuse enclosing angular rows. No estimate relies on interpolating values sampled only at the ends of a cell.

\clause{R7}{Global comparison and the single-energy local test}

We first prove the bound for the weight with \(j=1\) on the full moment region of \hyperref[R4]{R4}:
\[
 F_1(X)-w(c-HM_h)+.002\le0\qquad(X>0),\qquad 0\le w\le1.              \tag{R15}
\]
Both \(w\) and \(\rho\) are fixed on a parameter box, independent of time and energy. The same test is also used for some local comparisons, replacing the constant \(.002\) by \(h c+\epsilon\) and allowing \(0\le w\le1+h_{\min}\), where \(h_{\min}\) is the band's lower endpoint. The latter comparison uses stationary bounds from \hyperref[R8]{R8}. In formulas below take \(e_0=.002\) for (R15), and otherwise an upper endpoint of \(h C+\epsilon\), where \(C\) is a single upper bound for \(c\). Combining drift terms *\emph{before}* substituting \(C\) gives the nonnegative coefficient \((1-w)\rho+(2-w)X\) in the first case, \((1+h-w)\rho+(2+h-w)X\) in the second. The value \(C\) is the same in both parts even if \(1-w<0\).

For \(vP(dv)\), a probability of mean at most \(A\), the mean of \(1/v\) is at most one. Hence
\[
 \int v|\log(v/X)|\,dP\le\log(X+A/X).
\]
The mean step in (R3) before multiplication by the mean of \(l\) has norm at most \(J(X)=A+X+\rho\log(X+A/X)\). This uses the fact that the norm of \(v(I_v-I_X)\) is \(v|v-X|+\rho v|\log(v/X)|\), taken as zero at \(v=0\). There is a useful improvement. Write \(T_X=X+A/X\),
\[
 D_X(v)=\log T_X-1+(v/X+X/v)/T_X-|\log(v/X)|.
\]
For \(v>0\), \(D_X\ge0\) by the tangent bound for the logarithm. The bound on the norm can be reduced by \(\rho\int vD_X\,dP\), defining \(vD_X=0\) at zero, since the expectation of \(v(v/X+X/v)\) on positive energies is at most \(T_X\). Thus in the scaling of (R11) the step contributes at most \(\int[\Lambda J(X)-\rho k_* vD_X]\,dP\), where \(k_*\) is zero or a lower bound for \(\int\Lambda\,dP\) from (R12). The product of averages in (R3) is crucial here.

\textbf{Finite energy interval.} On each panel \(\ell\le X\le u\) of \([1/512,4096]\), add to the scaled comparison the nonnegative mean of
\((\rho+X)X^{-h}b_*(v^h-L)-j_*(v-1)-d(v^2-A)\)
with \(j_*\) real and \(b_*,d\ge0\). Substitute \(v=Xz/x\), multiply the pointwise test by \(x^2>0\), and put \(J_*=\max_{Y=\ell,u}\log(Y+A/Y)\), valid by convexity of the log argument. The tested expression is
\[
\begin{aligned}
 &\rho x^{2-h}g_0+Xx^{1-h}g_1+x^2\Lambda(A+X+\rho J_*)\\
 &+(\rho+X)(wH+b_*)x^{2-h}z^h\\
 &+x^2 X^{-h}\{[(1-w)\rho+(2-w)X]C+(\rho+X)(e_0-b_*L)\}\\
 &-\rho k_*XxzD_X(v)-j_*(Xzx-x^2)-d(X^2z^2-Ax^2).                
\end{aligned}
\tag{R16}
\]
Use \(D_X\ge0\) on a row meeting zero smaller speed. Otherwise use its nonnegative part in interval arithmetic, with \(v/X+X/v=r^2+r^{-2}\), \(|\log(v/X)|=-2\log r\) for the smaller speed \(r\). The optional positive \(k_*\) uses the lower endpoint \(\ell\) in (R12) with the band enclosure of its coefficients, only for \(\beta_->0,\ h_{\min}\ge1/4,\ u\ge1/32,\ell\le4\). The nonpolynomial factors are enclosed on the whole panel. The remaining expression is quadratic in \(X\) and the three Bernstein coefficients use \((X,X^2)=(\ell,\ell^2),((\ell+u)/2,\ell u),(u,u^2)\). All three upper bounds must be negative on every speed row, with fixed multipliers throughout the partner domain. This proves the desired bound after removing \(x^2\) \emph{before} integration.

\textbf{Large energies.} Use the verified row inequalities
\(g_1\le a_c z,\ g_1\le-a_h x+z,\ g_0\le T_0\)
with \(a_c,a_h>0\). Divide the target by \(X^h\). For \(X\ge Y=4096\) the tested upper bound is
\[
\begin{gathered}
 \frac{\rho(T_0)_+}{\rho+Y}(1+1/Y)-\frac{a_hY}{\rho+Y}
 +1/Y+A/Y^2+[(2-w)C+wH+e_0]Y^{-h}\\
 +K_0[1+A/Y+(\rho/Y)\log(Y+A/Y)].
\end{gathered}
\]
This follows from \(1\le x^{-h}\le1+v/X,\ Xz/x=v,\ M_h\le1\) and (R12), using the uncorrected \(J(X)\). The positive factors decrease there since \(A<20\) and \(\log(X+A/X)/X\) decreases. For the global test the routine checks the expression without \(e_0\) below \(-e_0\).

\textbf{Small energies.} For \(X\le e=1/512\) multiply the target by \(1+X/\rho\). The \(g_1\) part is at most \(a_c(1+A^h)/\rho\), using \(M^h\le X^h+v^h\) and concavity under energy tilt. Add \(d'(M_h-L)\ge0\) and use
\[
 H_e=wH(1+e/\rho)+d',\qquad P_e=[1-w+(2-w)e/\rho]C-d'L.
\]
Thus the \(g_0\), drift and comparison terms cost at most
\(P_e+e_0(1+e/\rho)+\int M^h(g_0+H_e z^h)\,dP\).
The combined drift coefficient argument at the beginning of \hyperref[R7]{R7} applies here too. Find \(F\ge x^{-h}(g_0+H_e z^h)\) for \(z\le36x\) and \(0<\Delta\le-g_0-H_e\) for \(z\ge36x\), including both choices on rows meeting the switch. On \(E=\{v\ge36X\}\) the integrand is at most \(-\Delta v^h\). Elsewhere it is bounded by \(X^h F\). Since \(\int_E v\,dP\ge1-36e\), Cauchy--Schwarz and moment interpolation give
\(P(E)\ge p_e=(1-36e)^2/A,\ \int_E v^h\,dP\ge v_e=(1-36e)^{2-h}/A^{1-h}\).

Put \(t=h\log(1/X)\ge t_*=h_{\min}\log512,\ m=\beta_+(1+h),\ D_e=h_{\max}[\log(A+e^2)+(A+e)/\rho]\).
By (R12) the uncorrected step costs at most \(e^{-t}m(t+D_e)\) in this scaling, with the extra factor \(36^{h-1}\) on \(E\), because \(\Lambda\le K_0(1+v/X)^{h-1}\). Put
\[
 W(F,m)=\sup_{t\ge t_*}e^{-t}[F+m(t+D_e)],\quad
 B_1=W(F,m),\qquad B_2=W(0,m36^{h-1}).
\]
Use upper endpoints of \(F,m,D_e\) and the second slope. The maximizer is \(\max(t_*,1-D_e-F/m)\) for \(m>0\). When outside the exponential routine use \(F_+e^{-t_*}+m(.370+D_e e^{-t_*})\) since \(1/\exp(1)<.370\). The required negative upper bound is
\[
 P_e+e_0(1+e/\rho)+(1-p_e)\max(B_1,B_2)+p_e B_2-\Delta v_e+a_c(1+A^h)/\rho.
\]
For (R15) \(2e_0\) may replace its second term. The choice \(d'\in\{0,.01,\ldots,.90\}\) requires just one successful test. The end tests and (R16) are replayed with the same \(\rho,w\).

\textbf{Dynamical consequence.} By (R5), (R10) and (R15), \(U M_p(P_1)^{-w/(2p)}\) contracts at rate \(.002\) wherever \hyperref[R4]{R4} applies and \(J=0\). On a complete bounded history \(M_p(P_1)\) is bounded away from zero by Jensen under energy tilt. \(U\) is bounded by the lower hinge at zero and the second energy moment at infinity. Send the initial time to minus infinity to get \(U=0\). The second distributional derivative of \(Z\) recovers \(f\) on \((0,\infty)\), and mass gives equality at zero. This proves rigidity, since a radial law is determined by its speed distribution. For a forward radial trajectory the same estimate after entry gives \(U\to0\). Tightness and uniform integrability pass each hinge to any subsequential limit, and the lower and upper hinge bounds give continuity of \(U\) on this moment-bounded family. The same uniqueness argument then gives narrow convergence, hence convergence in moments by higher bounds.

\clause{R8}{Stationary moment information and the joint comparison}

We now prove local decay strictly faster than \(h c(\Phi_x)\). In \hyperref[R8]{R8}--\hyperref[R10]{R10} we first test the columns at the stationary background \(P_1=P_2=\Phi_x\). In particular \(a=M_2,\ c=c(\Phi_x)\). We may sharpen \(A_1\) from \hyperref[R4]{R4}. Suppose \(a\ge t>1\), and let
\[
 R_a(y)=y^{1+h}-(1+h)a^h y+h a^{1+h},\qquad
 V(y)=1+h(y-1)-y^h .
\]
Then \(R_a\ge0,\ V(y)\ge h(\sqrt y-1)^2\) by tangency in \(\sqrt y\) for the second inequality. For \(y\ge a\) integration of the decreasing second derivative gives \(R_a(y)\ge h(1+h)y^{h-1}(y-a)^2/2\). Consequently
\[
 D'yR_a(y)+2HaV(y)\ge\delta(t)(y-1)^2
\]
for any common nonnegative lower bound \(\delta(t)\) for
\[
 \frac{2Hht}{(1+\sqrt t)^2},\qquad
 \frac{2Hh}{(t^{-1/2}+\sqrt u)^2}
 +\frac{D'h(1+h)t^h}2(1-1/u)^2,\quad u\ge1 .
\]
For \(y\le a\) use the first. For \(y=au\ge a\) use \((y-a)/(y-1)\ge1-1/u\). Averaging gives \(D'(M_{2+h}-a^{1+h})+2Ha(1-M_h)\ge\delta(t)(a-1)\). Thus (R9) and \(c\le H M_h\) imply
\[
 D'a^h-2H-(B_h)_+2^h a^{h-1}+\delta(t)(1-1/a)\le0.                 \tag{R17}
\]
The left side is increasing in \(a\). A strict positive lower bound at \(a=t\) therefore proves \(a<t\). In \nolinkurl{split.hpp} use the two opposite endpoints for the two terms on each interval \([i/32,(i+1)/32]\) from 1 to 3, dropping the first term and evaluating the second at 3 on the rest. The test must hold on eight equal closed subintervals of the original \(q\)-band. The selected upper bound \(A\) is \(A_1\) or an improvement so proved. Use
\[
 C=\min(H,\beta_+(A+5/3)^h),\qquad
 L_{\rm new}=\max(L,A^{h-1},\beta_-2^h/H)
\]
as upper bound on \(c\) and lower bound on \(M_h\), respectively, by \hyperref[R4]{R4}. Write \(L\) for this new lower bound in the local tests. These are already sufficient on the boxes passing \hyperref[R7]{R7} with \(\epsilon=5\cdot10^{-6}\) and \(h c\) added to the comparison.

\textbf{Two further constraints.} The stationary version of (R9) and tangency in \(a\) at 2 give
\[
 D'M_{2+h}\le s_0+s_2 M_2,\qquad
 s_0=(B_h)_+4^h(1-h),\quad s_2=2C_0+(B_h)_+4^h h/2,               \tag{R18}
\]
where either \(C_0=C\) or \(C_0=H\) suffices. We will also use
\[
 c\le\beta (M_{1+h}+C_h M_h),\qquad C_h=2^{1+2h}/(2+h)-1 .         \tag{R19}
\]
In fact this holds at all times, averaging the two radial laws separately. To prove it use the series \(F\) of \hyperref[R5]{R5}, where \(F(1)=2+2C_h,\ C_h\ge0\) by Jensen. We claim
\(F(y)\le1+y^{1+h}+C_h(y+y^h)\) on \([0,1]\). For \(y=e^{-t}\), multiply the right minus left side by \(e^t\), obtaining
\[
 E(t)=C_h(1+e^{(1-h)t})-d_1-\sum_{k\ge2}d_k e^{-(k-1)t}+e^{-ht}.
\]
Here \(E(0)=E'(0)=0\), since multiplication instead by \(e^{(1+h)t/2}\) gives an even expression, with the \(F\)-term equal to \(\mathbb E(2\cosh(t/2)-2\cos\theta)^{1+h}\) for the incidence angle \(\theta\). The second derivative of this term at zero is at most \((1+h)2^h/2\le(1+h)^2/2\) by concavity and the chord bound on \(2^h\). Differentiation is justified near zero since \(\sinh^2(t/2)\) is at most a constant times the base of that power. The other side has second derivative \(((1+h)^2+C_h(1-h)^2)/2\), hence \(E''(0)\ge0\). Termwise second derivatives of the negative series have a finite sum at zero by monotone convergence from \(t>0\) and this continuous derivative formula. Every negative term of \(E''\) decays at least as fast as \(e^{-t}\), each positive term at most as fast. Thus \(E''(t)\ge e^{-t}E''(0)\ge0\). This proves the claim, including zero by continuity. Multiply by the larger energy to the power \(1+h\) and take expectations with mean energy one to get (R19).

\textbf{Common partner law.} In the rest of the comparison put \(\epsilon=2\cdot10^{-6}\). The target at stationarity is
\[
 F_j(X)+h c+\epsilon M_h\le0 .                                       \tag{R20}
\]
Use \(T=\int\Lambda\,dP/K_0\in[0,1]\) from (R12). For fixed \(X\) let \(T\in[t_0,t_1]\) and let \(U_l(x,z)\) be a row upper bound for \(\Lambda/K_0\) by \hyperref[R6]{R6}. Set \(D_j=(2-j+h)\rho+(2+h)X^j\). Multiply the left side of (R20) by \((\rho+X^j)X^{-h}\). In addition to (R11) we need at most
\[
 t_1 K_0\int E_j(X,v)\,dP(v)
          +X^{-h}\{D_j c+\epsilon(\rho+X^j) M_h\},                    \tag{R21}
\]
\[
 E_1=v|v-X|+\rho v|\log(v/X)|,\qquad
 E_{3/2}=\sqrt X\,v|v-X|+2\rho|v-\sqrt{vX}|.
\]
Indeed the step in (R3) has multiplier \(X^{h-1}K_0T\), and \(E_j=X^{j-1}\|v(I_v-I_X)db\|_K\), zero at \(v=0\).

Use a fixed \(w\in[0,1]\) to substitute \(c\le (1-w)H M_h+w\beta_+(M_{1+h}+C_hM_h)\) in (R21), and bring the resulting moments into the integral. We may add to its integrand
\[
 j_*(1-v)+d(A-v^2)+s_*(s_0+s_2v^2-D'v^{2+h})
   +p_*X^{-h}(v^h-L)+t_*(U_l-t_0) .                                 \tag{R22}
\]
Here \(j_*\) is real, \(d,s_*,p_*,t_*\ge0\). These terms have nonnegative integrals by the mean, the bounds above and \(\int U_l\,dP\ge T\ge t_0\). All multipliers and \(w\) are fixed on a joint rectangle in \(X,T\) before integrating over partners.

For clarity the polynomial test is given explicitly. Put \(W=X^h\), \(v=Xz/x\), multiply the pointwise bound by \(x^{2+h}>0\), and use
\[
\begin{aligned}
 B_1&=x^h[X^2 z|z-x|+\rho Xxz|\log(z/x)|],\\
 B_{3/2}&=x^h[X^{5/2}z|z-x|+2\rho Xx|z-\sqrt{xz}|].
\end{aligned}
\]
At zero smaller speed interpret \(xz|\log(z/x)|=-y\log y\) by continuity, \(y=\min(x,z)\), using monotonicity on \([0,.1]\). The tested base is
\[
 \rho x^2 g_0+X^j xg_1+t_1K_0 B_j+[HD_j+\epsilon(\rho+X^j)]x^2z^h .
\]
The additional terms, in the order \(j_*,d,s_*,p_*,t_*,w\), are the multiples by these six numbers of
\[
\begin{aligned}
 &x^{2+h}-Xx^{1+h}z,\qquad Ax^{2+h}-X^2x^h z^2,\\
 &s_0x^{2+h}+X^2(s_2x^h z^2-D'W z^{2+h}),\\
 &x^2z^h-x^{2+h}L/W,\qquad x^{2+h}(U_l-t_0),\\
 &D_j[(\beta_+ C_h-H)x^2 z^h+\beta_+ Xxz^{1+h}].
\end{aligned}                                                        \tag{R23}
\]
Enclose \(W\) on the panel. For \(j=1\) use the three quadratic coefficients as in \hyperref[R7]{R7}. For \(j=3/2\) use six degree-five Bernstein coefficients in \(Y=\sqrt X\). On \([l,u]\) in \(Y\) the coefficient with index \(k\) for \(Y^i\) is the elementary symmetric polynomial of order \(i\) on \(k\) copies of \(u\) and \(5-k\) copies of \(l\), divided by \(\binom5i\), by expanding a product of five affine factors. The coefficient bounds must all be negative. The calculation with origin\_replay may subdivide the interval for \(y^h\) near zero, retaining the whole enclosures of the other factors. The pointwise factor \(x^{2+h}\) is removed before integration. The method named check uses the further improvement below.

\clause{R9}{Pairing the signed column with the cooling step}

This refinement uses \(j=3/2\). It has two components, a closed evaluation of the signed integrals and cancellation on the interval of negative drift feedback.

\textbf{Signed integrals.} Let \(m(b)=d\mu/(b\,db)\). The two signed integrals corresponding to \(g,f_0\) are computed by replacing \(|m|\) by \(m\) in the integrals against \(a b^{-1/2}db,\ b\,db\), respectively, with \(a=\sqrt x\). At fixed incidence suppress \(R^h\) as in \hyperref[R5]{R5}, and write \(\ell=\beta h(1+h)H_0\). For a test \(\phi''\) the signed evaluation of \(\mu\) at that incidence equals
\[
 \frac{\Pi:\partial_V^2(R^h\mathbb E_\sigma\Delta_\phi)}{4R^h}
       +x\phi''(x)+\ell\phi'(x).                                     \tag{R24}
\]
Indeed (R2) gives the first term and the removed input mass gives the second. The anchor supplies the third by integrating \(\phi''\) up to \(x\), including the affine correction at zero. More explicitly, reconstruct \(\phi\) from upper hinges and \(\phi(0)+y\phi'(0)\). Subtracting this affine part from \(\phi\) in the first term adds \(\ell\phi'(0)\) since \(\mathbb E_\sigma\Delta_y=-\beta R\). In the derivative the second velocity and projector are fixed.

For \(\phi(y)=y^2/2\), put \(C'=q(2-q)/2,\ E'=\beta-q^2/3,\ T_4=(q^2-4\beta^2)/3\). The conditional increment from \hyperref[R4]{R4} is \(-C'(x-z)^2/2-E'SR/2-T_4R^2/4\) on substituting \(2Z_0=S-R\). Since \(\partial_V x=2V,\ \partial_V R=2r\) and both Hessians are scalar, (R24) gives
\[
\begin{aligned}
 f_s={}&x(1+\ell)-C'[x+2h(x-z)a\xi/R-h(1-h)J_0'(x-z)^2/2]\\
 &-E'[S H_0 h(1+h)/2+(1+h)a\xi]-T_4(2+h)(1+h)H_0R/4 .
\end{aligned}
\]
For \(\phi(y)=-4\sqrt y\), multiply (R24) by \(a\). Put \(k=q/2\). The outgoing centers are \(c_i=b_iV+(1-b_i)W,\ b_1=1-k,\ b_2=k\), with radii \(k\sqrt R\). Order \(|c_i|^2,k^2R\) as \(U\ge D\), and their half-gradients \(b_i c_i,k^2r\) as \(u,v'\) in the same order. The conditional mean speed and two derivative expressions are
\[
\begin{gathered}
 B_i=\sqrt U+D/(3\sqrt U),\quad
 L_i=\frac{(3-D/U)\Pi(r,u)+2\Pi(r,v')}{6\sqrt U},\\
 P_i=\frac{(1-D/U)\Pi(u,u)+4\Pi(u,v')/3}{U^{3/2}} .
\end{gathered}
\]
For the first integrate \(\sqrt{U+D+2\sqrt{UD}\,t}\) against \(dt/2\), taking limits if \(D=0\). Its derivatives in \(U,D\) are \((3-D/U)/(6\sqrt U),1/(3\sqrt U)\), with second derivatives \((D-U)/(4U^{5/2}),-1/(6U^{3/2}),0\) in order \(UU,UD,DD\). They match across the switch after exchange. Scalar Hessians of the squared lengths vanish under projection, giving \(L_i=\Pi(r,\nabla B_i/2)\), \(P_i=-\Pi:\partial_V^2 B_i\). The second derivative of the input speed cancels the restored input mass, so
\[
 g_s=a\left[\sum_i P_i-\frac{8h}R(\sum_i L_i-\xi/2)
                  +4h(1-h)J_0'(\sum_i B_i-a-p_1)\right]-2\ell .
\]
At regular incidence one can justify the singular test by first replacing \(y\) by \(y+\varepsilon\) under its square root. In (R2), \(|\Pi(G_i,G_i)|\le Y_i,\ |G_i|\le\sqrt{Y_i}\), giving integrable bounds by a constant times \(1+Y_i^{-1/2}\). Locally the output energy intervals have lengths bounded below, and the part below \(\delta\) contributes \(O(\sqrt\delta)\) uniformly. Thus the regularized derivatives up to order two converge locally uniformly there, and the measure pairing converges by \hyperref[R6]{R6} or its regular-arc estimates prior to averaging. Exceptional arcs are charged separately. Restore the factor \(R^h\) and integrate over regular incidence.

In these computations all rate terms are linear in \(R^h\) times \(1,2h,h(1-h),h(1+h)\), using \((2+h)(1+h)=2+2h+h(1+h)\). The identities with the density formulas hold coefficientwise with \hyperref[R6]{R6}'s common Bernstein representation. Indeed after removal of \(R^h\) they are polynomial identities of degree at most two in \(h\). Represent them in degree two first, then multiply by the common degree-six coefficient list for the rate. The tail assignment can depend on the true exponent. All contributions then have the same nonnegative basis weights at that exponent.

\textbf{Cancellation.} The whole column (R3) is the partner mean of the dilations by \(M\) of
\[
 \frac{M^h}{x}
 \left[\mu+K_0TX x^{h-1} z(I_z-I_x)\,db\right] .                    \tag{R25}
\]
This follows by the Jacobian of dilation and \(v=Mz,\ X=Mx\). When \(x=1,\ z<b<1\) the step subtracts \(\delta z/b\) from \(m(b)\), with \(\delta=K_0TX\). On other intervals or on the other incident side keep the triangle bound.

For a regular aggregate coefficient enclosed by \([L',U']\), put \(N=\max(|L'|,|U'|)\). On a response bin wholly inside the indicated interval write \(d'=z/(2b)\). At zero intensity and at intensity \(1/2\), after subtracting the full step cost, the two quantities to enclose are \(|m|\) and \(|m-d'|-d'\), with \(m\) now the coefficient in question. Two pairs of upper bounds are
\[
 \left(N,\ N-2\min(d',(N+L')/2)\right),\qquad
 \left(m+2(-L')_+,\ m+2(-L')_+-2\min(d',L'_+)\right).
\]
For the first, use \(\max(m-2d',-m)\le\max(N-2d',-L')\). For the second use \(m-2\min(m,d')\). On other bins omit the subtractions. Integrate the first bounds by the bin rule of \hyperref[R6]{R6}, and the second by the signed evaluations above over the full response domain plus the indicated corrections on bins. Use the smaller integral upper bound separately at each intensity and for each norm. The first speed bin with \(a\) near zero uses just the unsigned method without cancellation. Add the exceptional arc absolute charge to both endpoints, which suffices by the triangle inequality.

Denote the resulting upper bounds by \(U_0,U_1\), respectively. The integrated absolute value less the full step cost is convex and nonincreasing in intensity by the triangle inequality. Thus the bound
\[
 U_0-2C'\min(1,2\delta)
\]
holds for any nonnegative lower estimate \(C'\) on \(((U_0-U_1)/2)_+\). Interpolate up to intensity \(1/2\), then use monotonicity. The step itself has the same value at every coefficient index, so averaging these bounds with the Bernstein weights is valid by convexity. Call the resulting lower estimates \(C_g,C_f\), zero on \(x<1\). Full triangle cost must still be included.

For a joint panel \(X\in[l_X,u_X],\ T\in[t_0,t_1]\) one may raise \(t_0\) up to the minimum of \(t_1\) and a lower enclosure of
\((\beta_-/\beta_+)d_*[l_X/(l_X+1)]^{1-h}\)
by (R12). Use this endpoint also in (R22). In the base polynomial of \hyperref[R8]{R8} replace \(t_1K_0B_{3/2}\) by
\[
 TK_0B_{3/2}
 -2\min(1/u_X,2K_0 T)\{\rho C_gY^2+C_fY^5\}.                         \tag{R26}
\]
Indeed \(\min(1,2K_0 TX)\ge X\min(1/u_X,2K_0 T)\) and only \(x=1\) has a saving. The bound is convex in \(T\), so it suffices to take the two endpoints. Use the larger of the two upper values separately in each of the six Bernstein coefficients. The integrated constraint on \(T\) remains exact under this choice.

\clause{R10}{Boundary estimates and passage to a neighborhood}

For \(j=1\) in the joint test use the two ends of \hyperref[R7]{R7} with their own common end multiplier \(0\le w\le 1+h_{\min}\) and the same \(\rho\) as in the middle. Use the allowance \(e_0\ge hC+2\cdot10^{-6}\). This proves (R20) there since \(M_h\le1\) and \(c-H M_h\le0\) at stationarity. The single-energy local branch of \hyperref[R7]{R7} uses its own \(5\cdot10^{-6}\) allowance throughout.

For \(j=3/2\) set \(e=1/4096,\ Y_0=4096\). Take maxima \(g_m,f_m\) of the angular bounds for \(g,f_0\), \(g_c\) of those for \(g\) on rows meeting \(x\le1/64\), and \(g_p\) for \((g-1)_+\). In addition to \(n\ge1\) the checker verifies \(g_1\le-.55x+z\) on all rows. No cancellation from (R26) is needed on either end.

For \(X\le e\),
\[
 M^h(g-n)\le(g_c-1)v^h+g_m(64X)^h .
\]
For \(v\ge64X\) the first term suffices. Otherwise \(M\le64X\), and \(M^h\ge v^h\) absorbs the negative contribution since \(g_c\ge0\) and \(n\ge1\). Returning from (R11) to (R20) multiplies this expression by \(\rho/(\rho+X^{3/2})\). With \(g_c<1\) the cost of removing this factor on the negative term after integration is at most \(e^{3/2}/\rho\) since \(M_h\le1\). The unit-weight term costs at most \(\sqrt e f_m(A+2)/\rho\) by \(\int M^{1+h}dP\le A+2\). The step uses \(\int v|v-X|\,dP\le A+X,\ \int\sqrt v\,dP\le1\). The drift with the additional rate costs at most \((.5+h+1.5e^{3/2}/\rho)H M_h\). Consequently the two sufficient checks are
\[
 \begin{aligned}
 N&=1-g_c-(.5+h+1.5e^{3/2}/\rho)H-\epsilon>0,\\
 0&>-NL+g_m(64e)^h+\sqrt e f_m(A+2)/\rho\\
  &\hspace{10mm}+K_0e^h[\sqrt e(A+e)/\rho+2(1+\sqrt e)]+e^{3/2}/\rho .
 \end{aligned}                                                        \tag{R27}
\]
For \(X\ge Y_0\), divide (R20) by \(X^h\). In (R11) use \(1\le x^{-h}\le1+v/X\), the bound on \(g_1\), and \(g_0\le g_p\). In (R21) use \(t_1=1\), the same two moment bounds for the step and \(c\le H\). Each resulting term is bounded above by its value at \(Y=Y_0\), giving the sufficient test
\[
 0>\frac{\rho g_p(1+1/Y)}{Y^{3/2}}+\frac1Y+\frac A{Y^2}
 -\frac{.55Y^{3/2}}{\rho+Y^{3/2}}
 +K_0[1+A/Y+2\rho(1+\sqrt Y)/Y^{3/2}]
 +[(2+h)H+\epsilon]Y^{-h}.                                           \tag{R28}
\]

Fix a pair of physical parameters and a successful local box. For laws tending to \(\Phi\) narrowly with sufficiently many moments, every scalar moment and both drifts used in \hyperref[R8]{R8}--\hyperref[R10]{R10} converge to their steady values. This follows by truncating the integrands and using, for example, a bounded sixth speed moment. Thus any violations of (R18), scalar moment bounds, and \(c\le H M_h\) are \(o(1)\). On the compact middle domain there are finitely many coefficients. The constraint \(\int U_l\,dP\ge t_0\) holds exactly on each applicable panel of \(X,T\), as does the unit mean. The signed-column estimates hold for the actual mean law and actual \(T\). After removing the positive pointwise factor \(x^{2+h}\), the errors from (R22) are errors of integrals, bounded uniformly by \(o(1)\) since \(X^{-h}\) is bounded. The factor \((\rho+X^j)X^{-h}\) is bounded away from zero. This argument needs no uniform lower bound on \(x\).

For the \hyperref[R7]{R7} middle test, increase \(A,C\) by \(\xi>0\) and decrease \(L\) by \(\xi\). The strict upper estimates persist for sufficiently small \(\xi\) by continuity with the same multipliers, including the upper and lower estimates for the logarithmic correction. For \hyperref[R7]{R7}'s two end tests keep the successful split, row bounds and auxiliary coefficient, including the same strict choice of \(\Delta\) or a slightly smaller one. All displayed bounds vary continuously under the relaxation, using the exact exponential supremum when necessary. Thus the strict inequalities persist on both ends. The term \(w(c-H M_h)\) is bounded above by \(o(1)\). In (R27)--(R28) one likewise allows the perturbed moment bounds and \(c\le H M_h+o(1)\). The positive \(N\) and both strict inequalities persist. In particular the error in dividing by \(X^h\) at infinity is covered inside a strictly negative upper bound for the divided expression.

These facts give, for some \(\eta>0\) and all sufficiently close radial laws,
\[
 \sup_{X>0} F_j(X)\le-h c(\Phi_x)-\eta .
\]
For example one can take \(\eta=10^{-6} M_h(\Phi_x)\) by shrinking the neighborhood. Then (R5) gives the second claim of \hyperref[R1]{R1} for the forced as well as the unforced equation. The fractional moment correction of \hyperref[R7]{R7} is used only for global entrance. This local estimate does not differentiate a fractional moment in the presence of a source.

\clause{R11}{Finite inequalities}

All inputs and source code are in the relative directory inputs/radial. First compress the distributed text table \nolinkurl{prices.txt} locally as in Appendix~\ref{REPLAY}. Then run the following there with Python 3, assertions enabled, and a C++17 compiler supporting the indicated floating point settings.

\begin{Verbatim}[fontsize=\small]
python3 -B verify.py 4
\end{Verbatim}

The final integer controls the number of worker threads for the scalar and angular calculations. The driver builds the necessary executables in a temporary directory and regenerates all angular tables before applying the checks. The files \nolinkurl{tables.txt}, \nolinkurl{prices.txt.gz} and \nolinkurl{moments.csv} provide text data, with the second gzip-compressed for reading by the verifier. No fitted coefficients are used without verification. The following specifies the reproducibility conditions and the finite inequalities checked.

\textbf{Arithmetic.} Use IEEE binary64 round to nearest, correctly rounded basic operations and square root, gradual underflow, no reassociation, no fused contraction, and round-trip parsing of 17 significant digits. The supplied build uses clang++ with -std=c++17 -O3 -ffp-contract=off -fno-fast-math -frounding-math. Printed interval endpoints use 17 significant digits. A coefficient read from the file is the binary64 value itself, shared across every partner row of its panel. Decimal text may be regarded as specifying that value by nearest conversion. Grid checks use integer or identical binary64 endpoints. All branches are checked with assertions.

For each rounded endpoint \(r\) of an elementary operation \nolinkurl{strict.hpp} expands upward by evaluating \((r+2^{-46}|r|)+2^{-200}\) and downward by sign reversal. This contains the exact result. Indeed for normal-size operations the error is at most \(2^{-53}\) times the exact magnitude, and across underflow one can always add \(2^{-1074}\) to this bound. In terms of the rounded result an error \(2^{-52}|r|+2^{-1073}\) suffices. The multiplication by \(2^{-46}\) is an exact shift apart from underflow, and the two additions together lose at most \(2^{-51}(|r|+2^{-200})+4\cdot2^{-1074}\). The expansion strictly dominates these errors. Ranges are checked finite with magnitude below \(10^{70}\), positive denominators are checked before reciprocal, and extrema or hulls of endpoint operations enclose ranges. Intersections with known ranges use the signs, supports and geometric identities established above.

For \(\log x\), exact binary scaling puts the mantissa in \([1,2]\). With \(z=(x-1)/(x+1)\) on this interval take \(2\sum_{j=1,3,\ldots,35}z^j/j\), adding an upper remainder \(2^{-56}\) since \(2(1/3)^{37}/(37(1-1/9))<2^{-56}\). The same series gives \(\log2\). For the exponential first check \(|x|\le32\), divide by 64, take degree 18 with absolute remainder \(2^{-65}\) by \(2(1/2)^{19}/19!\), and square six times. Powers follow by composition. At a base interval meeting zero and a positive exponent, use lower bound zero and upper base at least \(2^{-44}\), or handle an identically zero base directly. For the special rates in \hyperref[R3]{R3} at nearly zero base use the explicit root or nonnegative interval bound there.

Cosines in units of \(\pi\) reduce by reflection to \([0,1/2]\). The first and last points are exact. On this range the degree-20 polynomial has error at most \((\pi/2)^{22}/22!<2^{-52}\). The two hexadecimal endpoints for \(\pi\) in \nolinkurl{strict.hpp} enclose it by the identity \(\pi=16\arctan(1/5)-4\arctan(1/239)\) and 16 terms with the alternating remainder for each arctangent. Sine follows by reflection. For dimension three \nolinkurl{sphere.hpp} intersects the arc mass from the cosine difference with the angular length times the range of \(\sin\theta/2\), both valid. The incidence fractions are dyadic. Response bin interiors may be rounded because the common sorted endpoints cover the entire interval. No transcendental function from a system library other than square root is needed for the bounds.

\textbf{Generation.} Each of 121 lines in \nolinkurl{tables.txt} gives the generator, integer \(q\) endpoints in units \(1/4096\), incidence count, nominal response count, smaller-speed count, and a byte comparison digest of the resulting text. For generator table on \([2560,2564]/4096\) use the enclosing interval \([2556,2564]/4096\). Other intervals are used as given, including the corresponding narrow interval in paired. Each generator enumerates both sides and every smaller-speed row. Its outputs are the lower frequency, upper \(xl\), upper \(g,f_0\) coefficients of \hyperref[R6]{R6} for indices zero through eight, and in paired also the lower \(C_g,C_f\) coefficients of \hyperref[R9]{R9}. The check uses the newly computed numbers. The digest checks reproducibility only. It provides no mathematical bound.

The scalar checks are \nolinkurl{fraction.cpp} and \nolinkurl{moment.cpp} with grids and residuals in \hyperref[R3]{R3}. The driver checks every power-cell output against the quadratic or millionth bound, including the optional reduction of the slope. The class Band in \nolinkurl{cost.hpp} encloses \hyperref[R4]{R4} and restricts the angular polynomials. In the global test \(H\) is taken to be the upper endpoint of its interval, including when the full interval is retained for bounding subsequent expressions. Likewise \(C\) is the upper endpoint and \(L\) the lower. The driver compares the resulting stationary bounds with all rows of \nolinkurl{moments.csv} exactly. All local cases use the \(A_1,H,L\) of a containing global rectangle, with any improvement checked by (R17). Only the scalar region is inherited. Each local test also uses the angular rows assigned to its own parameter interval.

\textbf{Fixed multipliers and covers.} In \nolinkurl{prices.txt.gz} each block begins with the method, integer left and right \(q\) endpoints, panel count, integer lower and upper \(\gamma\) endpoints in units \(1/1024\), and \(\rho\). For replay the remaining entries are \(16w\), the optional \(H\) in millionths and the slope in millionths. For final they are \(16w\) and a proposed improved \(A\) or None. For unit\_replay and origin\_replay only the end multiplier \(16w\) follows. An entry \(-1\) for \(16w\) in the local tests denotes \(w=1+h_{\min}\). The other headers need no extra fields.

For replay and final each panel contains \(X\)-endpoints followed by \(16b_*,j_*,d\) of (R16). The end tests are in \nolinkurl{cost.hpp}. For the other methods each panel gives \(X\)-endpoints and \(T\)-endpoints, then \(1,j_+,j_-,d,s_*,p_*,t_*,w\) for \hyperref[R8]{R8}, with \(j_*=j_+-j_-\). The verifier checks nonnegativity of unsigned coefficients and the upper bound on the mixing coefficient. The joint panels cover the full \(T\) interval at every \(X\), verified on the slabs cut by all \(X\)-endpoints, using closed intervals. The \(X\)-interval is \([1/512,4096]\) for \(j=1\) and \([1/4096,4096]\) for \(j=3/2\). Each branch checks the two remaining half-lines as well. In the half\_replay branch the positive \(e^{3/2}/\rho\) in (R27) is added in \nolinkurl{half_replay.cpp} after the other terms. In check it is included directly in \nolinkurl{joint.cpp}.

The two parameter covers are verified separately. For every integer \(2048\le i<4096\), restrict to boxes containing \([i,i+1]/4096\) in \(q\). Their closed \(\gamma\)-intervals sorted by left endpoint must cover \([0,1]\) with no open gap. The verified counts and assignments are

\begin{center}\small\tabfit{\begin{tabular}{@{}llll@{}}\toprule
Method & Comparison & Boxes & Middle panels\\\midrule
replay & global \hyperref[R7]{R7} & 2967 & 69200\\
final & local \hyperref[R7]{R7} & 1105 & 31283\\
unit\_replay & \hyperref[R8]{R8}, \(j=1,\ C_0=H\) & 174 & 10067\\
origin\_replay & \hyperref[R8]{R8}, \(j=1,\ C_0=C\) & 804 & 131075\\
half\_replay & \hyperref[R8]{R8}, \(j=3/2,\ C_0=H\) & 67 & 7104\\
check & \hyperref[R8]{R8}--\hyperref[R9]{R9}, \(j=3/2,\ C_0=C\) & 1061 & 31605\\
\bottomrule\end{tabular}}\end{center}

The last five methods together form the local cover. The denominator for the added rate is one throughout. Thus both comparisons hold at every physical parameter pair, including shared boundaries. Combining \hyperref[R7]{R7} with \hyperref[R10]{R10} proves all three claims in \hyperref[R1]{R1}.

\section{Two representations of angular dissipation}\label{FORMS}
Fixing a partner $z$ and translating it to the origin restores homogeneity
in the relative velocity. Angular harmonics and a Fourier transform in log
radius then separate the collision form. The two resulting expressions in
\step{D3} emphasize different constraints. In physical space reflection
relates the distances to $z$ and $-z$. In Fourier space translation only
changes a phase, whose average over directions can be computed explicitly.
We give the normalizations because the estimates below use both expressions.

\clause{D1}{Spherical analysis}

The collision with a zero partner commutes with rotations. We use the
same basis to compute its action and to track translations of the partner.
Write \(n\in S^2\), use area \(dn\), and let \(\mu=n\cdot e_3\)
and \(\phi\) be the azimuth, so \(dn=d\mu\,d\phi\).
We give some details because the coefficients and signs will enter a
matrix inequality. Complex scalar products conjugate the first factor.
For integers \(l\ge0,\ |m|\le l\), use
\[
 Y_{lm}(n)=p_l^{|m|}(\mu)e^{im\phi}/\sqrt{2\pi},\qquad
 p_l^j(x)=\left(\frac{(2l+1)(l-j)!}{2(l+j)!}\right)^{1/2}
 (1-x^2)^{j/2}P_l^{(j)}(x),
\]
\[
 P_l(x)=\frac{(d/dx)^l(x^2-1)^l}{2^l l!}.
\]
Here the parentheses on the superscript of \(P_l\) denote differentiation.
In each fixed \(m\) put
\[
 a_l=\sqrt{\frac{(l+1)^2-m^2}{4(l+1)^2-1}}\quad(l\ge |m|),\qquad
 a_{|m|-1}=0 .
\]
Then
\begin{align}
 \mu Y_{lm}&=a_lY_{l+1,m}+a_{l-1}Y_{l-1,m},\label{angmul}\\
 (1-\mu^2)\partial_\mu Y_{lm}
 &=-l a_lY_{l+1,m}+(l+1)a_{l-1}Y_{l-1,m}.\label{angdiff}
\end{align}
Terms with zero coefficients are omitted.

Here are verifications. The defining derivative gives \(P_l(1)=1\) and
coefficients
\[
 [x^j]P_l=(-1)^{(l-j)/2}2^{-l}
       \binom l{(l-j)/2}\binom{l+j}j
 \quad (0\le j\le l,\ l-j\text{ even})
\]
with other coefficients zero. Substitution gives
\(((1-x^2)P_l')'+l(l+1)P_l=0\). After \(j\) differentiations the
equation for \(u=P_l^{(j)}\) reads
\[
 ((1-x^2)^{j+1}u')'=-(l-j)(l+j+1)(1-x^2)^j u .
\]
Integration by parts gives orthogonality in \(l\) for fixed \(j\) and
multiplies the squared weighted norm by \((l-j)(l+j+1)\) from \(j\)
to \(j+1\). For \(j=0\) the squared norm is \(2/(2l+1)\) by \(l\)
integrations by parts and
\(\int_{-1}^1(1-x^2)^l dx=2^{2l+1}(l!)^2/(2l+1)!\), the latter
by the ratio \(2l/(2l+1)\) from integration by parts. These computations
give orthonormality. For \eqref{angmul}, multiplication by \(x\) is
symmetric and increases the polynomial degree by one. Parity eliminates
the diagonal, and comparison of leading coefficients gives \(a_l\).
The angular differential operator
\(\Delta_S=\partial_\mu((1-\mu^2)\partial_\mu)+(1-\mu^2)^{-1}\partial_\phi^2\)
has eigenvalue \(-l(l+1)\) by the differentiated equation. Commuting it
with multiplication by \(\mu\) gives
\(2(1-\mu^2)\partial_\mu-2\mu\), proving \eqref{angdiff}.

In polar coordinates the Euclidean Laplacian is
\(\partial_r^2+2r^{-1}\partial_r+r^{-2}\Delta_S\), by the chain rule.
The solid extensions \(r^lY_{lm}(n)\) are harmonic polynomials, since
the azimuthal factor with \((1-\mu^2)^{|m|/2}\) produces powers of
\((x_1\pm i x_2)/r\) and the remaining powers of \(r\) are even.
Restrictions of all polynomials are spanned by the \(Y_{lm}\), as seen
by expanding monomials in \(x_1\pm i x_2,x_3\) on the sphere and using
the leading degrees above. For a continuous function \(f\) the polynomial
averages
\[
 \frac{N+1}{4\pi}\int_{S^2}((1+n\cdot v)/2)^N f(v)\,dv
\]
converge uniformly to \(f\). The kernel has mass one and uniformly vanishing
mass outside each fixed angular neighbourhood. Thus orthogonal expansions
and equality of the sum of squared coefficients with the squared norm
hold for continuous functions by least squares. This suffices for our uses
by approximation. The degree \(l\) space is rotation invariant, since the
angular operator commutes with rotations and the polynomial expansion is
finite. Averaging a degree \(l\) function over the circle at fixed cosine
\(x\) from an axis gives \(P_l(x)\) times its value at that axis. Rotate
the axis to the north pole and keep the \(m=0\) term.
The same argument shows that a linear endomorphism of a degree space
commuting with every rotation is scalar. Indeed evaluate at each axis
after averaging the input over rotations about the axis. This gives
a multiple of the evaluation there, independent of the axis by rotation.
In particular averaging the orthogonal projection onto the two azimuthal modes
\(m=\pm2\) over a uniform axis gives \(2/(2l+1)\) times the identity
for \(l\ge2\), by taking traces. This projection depends only on the
axis, since rotation around it preserves the two spaces. It can be
formed measurably by choosing polar frames away from the poles.

We also record the bounds
\begin{equation}\label{leg}
 |P_l(x)|\le1,\quad
 |\partial_\theta P_l(\cos\theta)|\le l,\quad
 (\sin\theta)^{1/2}|P_l(\cos\theta)|\le1/\sqrt l\quad(l\ge1).
\end{equation}
For the first two, the azimuthal mean of
\((\cos\theta+i\sin\theta\cos\phi)^l\) equals \(P_l(\cos\theta)\).
Indeed the underlying homogeneous polynomial \((x_3+i x_1)^l\) is harmonic
and equals one at the pole. Both the base and its derivative have modulus
at most one. For the last bound put \(f=\sqrt{\sin\theta}\,P_l(\cos\theta)\).
The differential equation gives \(f''+Vf=0\) with
\(V=(l+1/2)^2+1/(4\sin^2\theta)\). On \(0<\theta\le\pi/2\)
the derivative of \(f^2+(f')^2/V\) is \(-(f')^2V'/V^2\ge0\).
Use parity on the other half. At the midpoint
\(P_{2j}(0)^2=(\binom{2j}j/4^j)^2\le1/(3j+1)\) by induction,
\(P'_{2j+1}(0)=(2j+1)P_{2j}(0)\) by the coefficients.
For even \(l=2j\) use \(3j+1\ge l\), and for odd \(l=2j+1\)
use \(V(\pi/2)\ge l^2,\ 3j+1\ge l\).
Finally \((2j+1)P_j=P'_{j+1}-P'_{j-1}\) by coefficients
(with \(P'_{-1}=0\)). Telescoping gives \(|P_l'|\le l(l+1)/2\).

We also use the generating series
\[
 (1-2tx+t^2)^{-1/2}=\sum_{j\ge0}P_j(x)t^j .
\]
Near \(t=0\) this follows by differentiating in \(t\), multiplying by
\(1-2tx+t^2\) and comparing coefficients. Indeed the recurrence for
the coefficients \(c_j\) is
\((j+1)c_{j+1}=(2j+1)xc_j-jc_{j-1}\), with \(c_0=1,c_1=x\).
This is the degree recurrence just proved at order zero. For
\(x=\cos\theta\) factor the quadratic into \(1-te^{i\theta}\)
and \(1-te^{-i\theta}\). For each \(k\ge0\) the \(k\)-th derivative
in \(x\) is a positive constant times \(t^k\) times the same
quadratic to the power \(-1/2-k\). The binomial series of the two
factors have positive scalar coefficients, obtained by the recurrence
\(b_{j+1}/b_j=(j+1/2+k)/(j+1)\) from \(b_0=1\).
Their power series converge absolutely for \(|t|<1\).
Thus \(P_j^{(k)}(\cos\theta)\) has nonnegative Fourier coefficients
in the angle and is bounded in modulus by its value at zero angle.
The degree in the angle is at most \(j\), so differentiating the
undifferentiated Legendre polynomial in angle once and twice costs at
most \(j\) and \(j^2\) respectively.

\clause{D2}{Homogeneous integral}
For \(w\) with real part between 0 and 1 put \(E_w(t)=e^{it}-1\).
For real part between 1 and 2 put \(E_w(t)=e^{it}-1-it\).
In these two strips
\begin{equation}\label{power}
 \int E_w(x\cdot\xi)\rho^{-3-w}Y_{lm}(\xi/\rho)\,d\xi
 =A_l(w)|x|^w Y_{lm}(x/|x|),\qquad
 A_l(w)=i^l 2^{-w}\pi^{3/2}
 \frac{\Gamma((l-w)/2)}{\Gamma((l+3+w)/2)} .
\end{equation}
The right side at \(x=0\) is zero. Absolute convergence follows radially
from the subtractions. To derive the formula use the solid harmonic
\(P(\xi)=\rho^lY_{lm}(\xi/\rho)\) and represent
\(\rho^{-3-w-l}\) by integrating \(e^{-t\rho^2}t^{(3+w+l)/2-1}\) on
\(t>0\) and dividing by \(\Gamma((3+w+l)/2)\). Fubini applies by the same
absolute integral with \(w\) replaced in the power by its real part.
The Gaussian integral of \(P(\xi)e^{ix\cdot\xi}\) with this exponential
weight equals
\[
 (\pi/t)^{3/2}(i/(2t))^l P(x)e^{-|x|^2/(4t)} .
\]
Indeed the scalar transform follows by differentiating in \(x\),
integrating by parts in \(\xi\) and evaluating at zero by the squared
one-dimensional Gaussian integral in plane polar coordinates. Apply
\(P(-i\partial_x)\). All terms involving contractions of two indices of
\(P\) vanish by harmonicity (use its symmetric coefficient tensor).
Gaussian moments justify differentiation. The subtracted Taylor terms
remove the leading \(P(x)\) term precisely for \(l<\Re w\).
With \(v=|x|^2/(4t)\) the remaining scalar integral is the gamma integral
of order \((l-w)/2\), with \(e^{-v}-1\) replacing \(e^{-v}\) for
\(-1<\Re((l-w)/2)<0\). In that case integrate once by parts to get
the same gamma value by the recurrence. This proves \eqref{power}.

\clause{D3}{The two diagonal forms}

Use \(d=3,\ g=\gamma,\ 0<s<2,\ s\ne1,\ 1<s+g<2,\ p=2s+g\). Thus \(1<p<4\). The Fourier transform integrates \(e^{-ix\cdot\xi}\), with inverse using \(d\xi/(2\pi)^3\). When explicitly unitary both directions have factor \((2\pi)^{-3/2}\). In log radius use \(e^{-it\eta}/\sqrt{2\pi}\) unless the displayed measure is \(d\eta/(2\pi)\), when the forward factor is one. Either area or probability may be used provided both sides are divided by the same \(4\pi\) when using probability. Multiply \hyperref[D1]{D1}'s \(Y\) by \(\sqrt{4\pi}\) for probability.

Start with smooth compactly supported real \(H\) of vanishing mass and momentum. Put
\[
 B_p=\int|\widehat H|^2\rho^{-3-p}d\xi,\qquad
 G_H=\mathcal F_{\rm u}^{-1}(\rho^{-(3+p)/2}\widehat H),\qquad \rho=|\xi|.
\]
Then \(B_p=\int|G_H|^2\). Write \(D_z=-\Re (H,2Q(H,\delta_z))_{B_p}\). Translation by \(-z\) introduces the same phase on both transforms, so \(D_z(H)=D_0(H_z)\) with \(\widehat H_z=e^{iz\cdot\xi}\widehat H\). Set
\[
 f(t,n)=\rho^{-s-g}\widehat H_z(\rho n),\qquad
 V(t,n)=r^{(3+g)/2}G_H(z+rn),\qquad r=\rho=e^t .
\]
Use area harmonics, suppressing multiplicities. Put \(w=s+i\eta,\ c_j=(2j+3)/4,\ A=\sqrt{1-q(2-q)v},\ t_A=(1-qv)/A\).
\[
\begin{aligned}
 B_j&=\int_0^1 v^{w/2}P_j(\sqrt v)\,dv
 =\frac{2}{w+2+(j\bmod 2)}
   \prod_{\substack{0\le i<j\\i\equiv j\pmod 2}}\frac{w+1-i}{w+4+i},\\
 d_j&=1-\int_0^1 A^wP_j(t_A)\,dv-q^w B_j,\qquad c_j=(2j+3)/4,\\
 W_j&=2^g\frac{\Gamma((j-w)/2)\Gamma((j+3+w+g)/2)}
                  {\Gamma((j-w-g)/2)\Gamma((j+3+w)/2)},\\
 H_j&=2^g\left|\frac{\Gamma(c_j+g/4+i\eta/2)}{\Gamma(c_j-g/4+i\eta/2)}\right|^2,
 \qquad M_j=\Re(W_jd_j).
\end{aligned}
\]

For \(B_j\), substitute \(x=\sqrt v\), obtaining \(2\int_0^1 x^{w+1}P_j(x)dx\). Rodrigues' formula and \(j\) integrations by parts initially for real \(w>j\) give
\[
 \frac{(w+1)w\cdots(w+2-j)}{2^j j!}
 \int_0^1 u^{(w-j)/2}(1-u)^jdu .
\]
The integral equals \(j!/\prod_{a=1}^{j+1}(a+(w-j)/2)\) by integration by parts. The ratio on raising \(j\) by two is \((w+1-j)/(w+4+j)\). Both original integrals after polynomial expansion are rational in \(w\), hence this and the two initial values prove the product everywhere in use.

With unitary log transform we claim
\[
 D_z=\sum_j\int M_j|\widetilde f_j|^2d\eta
     =\sum_j\int (M_j/H_j)|\widetilde V_j|^2d\eta,\qquad
 \int|x-z|^g|G_H(x)|^2dx=\sum_j\int H_j|\widetilde f_j|^2d\eta .       \tag{D}
\]
Indeed the potential paired against incoming minus outgoing measures is
\(\int E_w(x\cdot\xi)\widehat H_z(\xi)\rho^{-3-p}d\xi\), with the subtraction chosen by \(s\) as in \hyperref[D2]{D2}. The subtracted terms cancel on each pair. This integral is absolute at zero since \(p<3\) when \(s<1\), and \(p<4\) otherwise, with two cancellations on \(\widehat H_z\). At infinity \(p>1\). It is bounded by \(C(|x|+|x|^2)\) on using the first or second Taylor bound globally. Inverting one harmonic of \(f\) with coefficient \(\widetilde f_j(-\eta)\) against \(e^{-i\eta t}\) leaves the power \(\rho^{-3-w}\). By \hyperref[D2]{D2} this gives \(A_j(w)|x|^wY_j(\hat x)\). At partner zero the uniform variable \(v=(1-\hat x\cdot\omega)/2\) gives relative lengths \(A,q\sqrt v\) with cosines \(t_A,\sqrt v\) by the forward rule. The circle mean in \hyperref[D1]{D1} thus multiplies this harmonic by \(d_j\) and the rate supplies \(|x|^g\). Applying \hyperref[D2]{D2} at \(w+g\) in the reverse direction gives
\[
 \int |x|^{w+g}Y_j(\hat x)dH_z(x)
 =\frac1{A_j(w+g)}\int_0^\infty \rho^{-1-w-g}
 \overline{(\widehat H_z)_j(\rho)}\,d\rho
 =\frac{\sqrt{2\pi}}{A_j(w+g)}\overline{\widetilde f_j(-\eta)} .
\]
The constant and linear subtractions at \(w+g\) vanish against \(H_z\) and the real measure explains conjugation. The ratio \(A_j(w)/A_j(w+g)\) is exactly \(W_j\). The absolute integral in \hyperref[D2]{D2} costs \(C_j |x|^{\Re w}\) independently of frequency, or \(C_j |x|^{s+g}\) for the reverse step. All log derivatives decay exponentially at both ends by the zero moments and repeated integration by parts. Hence log transforms are rapidly decreasing, justifying interchanges at finite angular cutoff. Remove the cutoff by spherical Cauchy--Schwarz at each radius and \hyperref[D1]{D1}, with the same polynomial majorant on the potential.

For the other form invert the homogeneous mode \(\rho^{-(3-g)/2-i\eta}Y_j\). Its unitary inverse is
\[
 (2\pi)^{-3/2}A_j(-(3+g)/2+i\eta)\,r^{-(3+g)/2+i\eta}Y_j .
\]
Here \(\Re[-(3+g)/2+i\eta]\in[-2,-3/2)\). The Gaussian proof of \hyperref[D2]{D2} works on rapidly decaying smooth tests without subtraction. The absolute majorants after integrating the Gaussian parameter are constants times the two locally integrable radial powers on the respective sides, integrated against rapidly decaying tests. The squared modulus of the coefficient is \(H_j\) by substitution. Translation gives the argument \(z+rn\). Explicitly, \(\rho^{-(3+p)/2}\widehat H_z=\rho^{-(3-g)/2} f\). Pair its homogeneous expansion with a rapidly decreasing test in a single spherical harmonic and use the polynomial coefficient bound below against the rapid log-frequency decay. On each compact annulus this identifies \(V_j\) with the log inverse of the reversed input transform times the displayed coefficient. Plancherel on the log line and summation prove the unweighted and weighted identities in (D). The real multiplier \(M_j\) is even in \(\eta\) by conjugation.

On a fixed right half-plane \(\Re z\ge a>0\), the Euler sum for \(\psi\) gives \(|\psi(z)-\log z|\le1/\Re z\) by comparing the sum through index \(N-1\) with \(\int_0^N(z+x)^{-1}dx\) and integrating \(|z+x|^{-2}\) to bound the sum of the errors. Indeed \(\log N-\log(z+N)\to0\) and the defining harmonic-number limit for Euler's constant cancels the corresponding real harmonic sum. A real shift \(h\in[0,1]\) in the gamma argument costs at most \(C_a(1+|z|)^h\) by integration. Shift the first quotient once by recurrence when \(j=0,1\), extracting \(1-g/(j-w)\), bounded for fixed noninteger \(s\). Thus \(H_j,|M_j|\le C(1+j+|\eta|)^g\). This justifies the weak inversion above. Orthogonality and Plancherel with one log derivative and \(\Delta_S f\) give absolute summability since these retain exponential tails. Integration by parts on the sphere uses \((1-\mu^2)\partial_\mu=O(\sqrt{1-\mu^2})\) at the poles for smooth inputs.

For a general finite fifth-moment measure with zero rotational average and the two cancellations, truncate radially. If its truncated momentum is \(b\), add \(b\cdot\nabla\chi\) for a fixed smooth compact radial density \(\chi\). Then convolve with compact smooth radial approximate identities. This preserves zero radial component and parity where required (the correction is zero in even parity). The approximants converge narrowly with uniformly vanishing absolute moment tails through order four. Their \(B_p\) convergence and that in the weight \(2s+2g<4\) follow by the cancellation majorant. For the collision pairing use pointwise convergence of the collision transform by continuity and the moment bounds, then the same majorant on each factor. This works for partner averages over a fixed sphere as well. Lower bounds involving \(\int|x-z|^g|G_H|^2dx\) pass by bounded truncations of that weight followed by monotone convergence, using unweighted \(L^2\) convergence.

\clause{D4}{Spherical averages}

With probability area the kernel of the orthogonal projector on degree \(j\) is \((2j+1)P_j(n\cdot n')\) by rotation invariance, evaluation at the pole in \hyperref[D1]{D1} and the trace. For degrees \(l,k\) the coefficient of \(P_j\) in \(P_lP_k\) is zero unless \(|l-k|\le j\le l+k\) with even \(l+k+j\), by integrating the three polynomials and using orthogonality. On the triangle it is
\[
 c_{lkj}=\frac{(2j+1)b_{t-l}b_{t-k}b_{t-j}}{(2t+1)b_t},\qquad
 t=(l+k+j)/2,\qquad b_v=\binom{2v}{v}.
\]
Indeed the \(k=0\) value is \(\mathbf1_{j=l}\). The three-term recurrence first in \(k\), then in \(j\), requires
\[
 (k+1)c_{l,k+1,j}=(2k+1)\left(\frac j{2j-1}c_{l,k,j-1}
 +\frac{j+1}{2j+3}c_{l,k,j+1}\right)-k c_{l,k-1,j}.
\]
Use zero at negative indices. To check put \(a=t-l,b=t-k-1,c=t-j,\ t=(l+k+1+j)/2\), hence \(j=a+b,\ k+1=a+c\). Divide by the common factor \(b_a b_b b_c/((2t+1)b_t)\). The identity becomes
\[
 (k+1)(2j+1)=(2k+1)(j X+(j+1)Y)-k(2j+1)XY,
\quad X=\frac{a(2t+1)}{(2a-1)t},\quad Y=\frac{(2b+1)c}{(b+1)(2c-1)} .
\]
This follows by multiplication, using \(t=a+b+c\), and covers \(a=0\) or \(c=0\) by zero factors. The other indices outside the triangle have zero coefficient by orthogonality. In particular the coefficients are nonnegative and sum to one.
Take \(a>0\), \(t=\log(a\rho),\ r=e^t,\ \rho=|\xi|\). Fix an input spherical degree \(l\ge1\), a single normalized harmonic and the scalar radial coefficient \(u(t)\) of \(\rho^{-s-\gamma}\widehat H\). Define
\[
 j_k(r)=\tfrac12 i^{-k}\int_{-1}^1e^{irx}P_k(x)\,dx,\qquad
 f_k(r)=\sqrt{2k+1}\,j_k(r),\qquad
 P_l P_k=\sum_j c_{lkj}P_j.
\]
The Legendre polynomials satisfy \(P_j(1)=1\). With unitary log transform the exact diagonalization is
\[
    \sum_{k\ge0}\int N_k(\eta)|\widetilde{f_k u}(\eta)|^2\,d\eta,
    \qquad N_k=\sum_j c_{lkj} M_j.                                   \tag{S2}
\]
The target in this normalization is \(c\int r^\gamma|u|^2dt\). In fact the average of the phase at \(r\) times the conjugate phase at \(s'\) has kernel \(\sum_k f_k(r)f_k(s')P_k(n\cdot n')\). Multiplying by the degree \(j\) projector and restricting to \(l\) gives \((2j+1)c_{jkl}/(2l+1)=c_{lkj}\), with zero cross terms between input harmonics. This computation is independent of the radial multiplier power. The nonnegative coefficients sum to one by the Gram kernel property and evaluation at one. They vanish outside the triangle condition. The translated multiplier grows at most linearly by \hyperref[D3]{D3}. For smooth compact inputs all sums and transforms are justified by Plancherel applied also to one angular and one log derivative of the phased input, using the moment cancellations at zero. Truncate first in both angular spaces, then use absolute convergence. Pass to measures as in \hyperref[D3]{D3}. At \(a=0\) use positivity for degrees at least one.

Set \(Z_k=(k+1/2)^2\). At each \(r\), under the probability \(f_k^2\), the first two moments of \(Z_k\) are
\[
 m_2=\tfrac23 r^2+\tfrac14,\qquad m_4=\tfrac8{15}r^4+\tfrac53r^2+\tfrac1{16}.   \tag{S3}
\]
Indeed the phase \(e^{irx}\) has unit squared norm for \(dx/2\). Its spherical gradient has squared norm \(r^2\int(1-x^2)dx/2=2r^2/3\), and its Laplacian has squared norm \(8r^4/15+4r^2/3\) by expanding \((-r^2(1-x^2)-2irx)e^{irx}\). The eigenvalues of the negative Laplacian are \(k(k+1)\). Adding \(1/4\) proves both formulas without any truncation.

\clause{D5}{Bounds for spherical Bessel functions}

The functions \(j_k\) of \hyperref[D4]{D4} obey
\[
 j_k(r)=\frac{r^k}{(2k+1)!!}
 \sum_{a\ge0}\frac{(-r^2/2)^a}{a!(2k+3)(2k+5)\cdots(2k+2a+1)}.
\]
Indeed Rodrigues' formula and \(k\) integrations by parts leave \(r^k/(2^{k+1}k!)\) times the integral of \(e^{irx}(1-x^2)^k\) over \([-1,1]\). Integrating the convergent exponential series by the beta integral gives the display. The integral itself bounds \(|j_k(r)|\le r^k/(2k+1)!!\) for \(r\ge0\). The recurrence of the series gives \(y''+(1-k(k+1)/r^2)y=0\) for \(y=rj_k\). For fixed \(k\), integration by parts in \hyperref[D4]{D4} with polynomial \(P_k\) gives a finite endpoint expansion, \(y=\sin(r-k\pi/2)+O_k(1/r)\), \(y'=\cos(r-k\pi/2)+O_k(1/r)\), since the remaining terms are trigonometric polynomials times negative powers. The derivative of \(y'^2+(1-k(k+1)/r^2)y^2\) is \(2k(k+1)y^2/r^3\ge0\). The energy tends to one, so
\[
 f_k(r)^2\le(2k+1)/(r^2-k(k+1))\quad (r^2>k(k+1)).
\]
When using the half-integer Bessel function, substitution in the series gives \(j_k(r)=\sqrt{\pi/(2r)}J_{k+1/2}(r)\) for \(r>0\) with the normalization of \href{https://dlmf.nist.gov/10.2#E2}{DLMF 10.2.2}. Equivalently all tests can use the series above. In \hyperref[D6]{D6} only, \(J_m\) denotes \(j_m\).

\clause{D6}{The monotone spherical energy}

Let \(P_j\) be the Legendre polynomials with \(P_j(1)=1\), let \(J_m\) be spherical Bessel functions, and write \(P_\ell P_m=\sum_j c_{\ell m j} P_j\). At phase radius \(r\ge0\), choose \(m\ge0\) with probabilities \((2m+1)J_m(r)^2\), then \(j\) with probabilities \(c_{\ell m j}\). This is the direction average of \hyperref[D4]{D4}, taking the equal-radius kernel. The coefficients are nonnegative by the Gram kernel product argument and sum to one. The plane-wave addition formula gives
\[
 \mathbb E_{\ell,r}P_j(u)=P_\ell(u)\operatorname{sinc}(r\sqrt{2-2u}),\qquad
 \operatorname{sinc}(t)=\sin(t)/t,\quad \operatorname{sinc}(0)=1.
\]
For \(0<\gamma\le1,\ h=\gamma/2\), set
\[
 F_h(j)=\frac{\Gamma(j+1+h)}{\Gamma(j+1-h)},\quad
 B_\ell(r)=\mathbb E_{\ell,r}F_h(j),\quad
 D_\gamma=\int_0^1(1-x^2)^h\,dx=\frac{\sqrt\pi\,\Gamma(1+h)}{2\Gamma(3/2+h)}.
\]

\textbf{Lemma.} \(B_\ell(r)\) increases with both \(\ell\) and \(r\) for \(\ell\ge0,\ r\ge0\). For all \(\ell\ge1\),
\[
             B_\ell(r)\ \ge\ \max\{F_h(\ell),D_\gamma r^\gamma\}.       \tag{1}
\]
Both constants are sharp. Equality with the first term holds at \(r=0\). For every fixed \(\ell\), \(B_\ell(r)/r^\gamma\to D_\gamma\) as \(r\to\infty\).

\textbf{Integral identity.} Put \(z=\sqrt{2-2u}\) and \(C_\gamma=\gamma 2^\gamma F_h(0)\). Rodrigues' formula followed by integration by parts gives
\[
 \int_0^1 P_j(1-2x)x^{a-1}\,dx
 =\frac1a\prod_{k=1}^j\frac{k-a}{k+a}.
\]
This follows first for \(a>j\) by integrating the \(j\)-th derivative of \(x^j(1-x)^j/j!\). The right side and the integral of the expanded polynomial are rational in \(a\). Subtract from \(1/a\) before evaluating at \(a=-h\), where the difference integral converges because \(1-P_j(1-2x)=O(x)\). Changing variables \(x=z^2/4\) gives
\[
 F_h(j)=F_h(0)+C_\gamma\int_0^2[1-P_j(1-z^2/2)]z^{-1-\gamma}\,dz.
\]
All terms under the integral are nonnegative. Tonelli and the generating identity yield
\[
 B_\ell(r)=F_h(0)+C_\gamma\int_0^2[1-P_\ell(1-z^2/2)\operatorname{sinc}(rz)]z^{-1-\gamma}\,dz .      \tag{2}
\]
The bracket is \(O(z^2)\) at zero for fixed \(\ell,r\).

\textbf{Positivity and monotonicity.} For every \(n\ge0,\ w\ge0\),
\[
 \int_0^2 P_n(1-z^2/2)\,z^{1-\gamma}\operatorname{sinc}(wz)\,dz>0.     \tag{3}
\]
Indeed \(z=|\omega-\omega'|\) on the unit sphere in three dimensions. The normalized direction measure gives \(du/2\) in \(u=\omega\cdot\omega'\). Use
\[
 z^{-\gamma}=\Gamma(h)^{-1}\int_0^\infty t^{h-1}e^{-t z^2}\,dt.
\]
For each \(t>0\), \(e^{-t z^2}\operatorname{sinc}(wz)\) is the Fourier transform of a nondegenerate Gaussian convolved with uniform probability on the sphere of radius \(w\). That convolution has a strictly positive density. Testing its kernel on a nonzero spherical harmonic gives an integral of the absolute square of the Fourier transform of the harmonic times sphere measure. The transform is continuous and not identically zero by uniqueness, so the integral is strictly positive. The projection addition formula gives (3) after integrating in \(t\). Fubini is justified by \(|P_n|\le1\) and \(\int_0^2 z^{1-\gamma}dz<\infty\).

The Legendre recurrence telescopes to
\[
 P_\ell(u)-P_{\ell+1}(u)
 =\frac{1-u}{\ell+1}\sum_{n=0}^\ell(2n+1)P_n(u).
\]
Subtract (2) at consecutive degrees and apply (3). For monotonicity in \(r\), differentiate (2) using
\[
 \partial_r[1-\operatorname{sinc}(rz)]
   =r z^2\int_0^1 \rho^2\operatorname{sinc}(\rho r z)\,d\rho .
\]
On bounded \(r\)-intervals the derivative is bounded by a constant times \(z^2\). Formula (3) gives strict increase for \(r>0\), proving the first lower bound.

\textbf{Sharp speed term.} The identity
\[
 C_\gamma\int_0^\infty(1-\operatorname{sinc} v)v^{-1-\gamma}\,dv
 =\frac{C_\gamma\pi}{2(1+\gamma)\Gamma(1+\gamma)\sin(\pi\gamma/2)}=D_\gamma
\]
follows by writing the sinc as \(\int_0^1\cos(\rho v)d\rho\). For \(1-\cos v\), the Laplace representation of \(v^{-1-\gamma}\) gives the beta integral \(\Gamma(1+\gamma)^{-1}\int_0^\infty t^{\gamma-1}/(1+t^2)\,dt\). All interchanges use nonnegative terms. The last equality follows from gamma reflection and duplication.

By degree monotonicity take \(\ell=1\). Since \(F_h(0)=C_\gamma\int_2^\infty z^{-1-\gamma}dz\), subtracting \(D_\gamma r^\gamma\) from (2) gives, for \(r>0\),
\[
 B_1(r)-D_\gamma r^\gamma
 =\frac{C_\gamma}{r}\int_0^\infty \sin(rz)
 \begin{cases}\tfrac12 z^{-\gamma},&0<z\le2,\\ z^{-2-\gamma},&z>2\end{cases}dz .
\]
The piecewise density decreases, including its downward jump at 2. Pairing adjacent positive and negative half-periods gives a positive integral, also at \(\gamma=1\) where the sine cancels the singularity at zero. For any fixed degree the analogous difference is bounded by
\(C_\gamma\int_0^2(1-P_\ell(1-z^2/2))z^{-1-\gamma}dz+C_\gamma\int_2^\infty z^{-1-\gamma}dz\), independent of \(r\). This proves sharpness.

\textbf{Comparison with ordinary powers.}

With \(Y=j(j+1)\), one has
\[
       (Y+1/4)^h\ \le F_h(j)\le\ (Y+1/3)^h .                         \tag{4}
\]
Indeed \(\log F_h(j)/(2h)\) is the symmetric average of \(\psi=\Gamma'/\Gamma\) about \(j+1\). The series for \(\psi''\) is strictly negative on the positive axis, so the average decreases in the half-width. At \(h=1/2\) the exponential of the average is \(j+1/2\). At zero it is \(\exp\psi(j+1)\). To bound the latter put \(G_j=\tfrac12\log(Y+1/3)-\psi(j+1)\). With \(x=1/(j+1)\),
\[
 G_{j+1}-G_j=\operatorname{arctanh}\big(x/(1+x^2/3)\big)-x<0 .
\]
The derivative of \((1+x^2/3)\sinh x-x\cosh x\) is \(x(x\cosh x-\sinh x)/3>0\), proving the sign. Since \(G_j\to0\) by the harmonic sum formula for \(\psi(j+1)\), (4) follows.

\section{Small powers and weak inelasticity}\label{STAIR}
We first treat a family of closed rectangles reaching every restitution
at small positive powers and every power at sufficiently large restitution.
For these rectangles the cost of the drift can be bounded by moments
along a complete history. The difficult angular terms occur in a few
low degrees after translation. Their cost depends on whether the partner
is fixed or averaged over directions. The estimates are organized by this
distinction. The remaining rectangles are treated in
Sections~\ref{BANDS}--\ref{EDGE}. The full cover is proved in Section~\ref{COVER}.

\clause{S0}{Scope and notation}

Fix the parameters of Section~\ref{TARGET} in the union of the rows of
\nolinkurl{inputs/stair/stair.csv}. Each row denotes a closed interval of restitutions
times the powers from zero to the indicated height, intersected with the
physical domain. No endpoint equation at zero power or at restitution zero
or one is used. We prove both angular estimates below. The verification uses
the elementary and special function interval arithmetic specified in \hyperref[S12]{S12}.

Use collision time throughout. In this section \(s\) is a local real Mellin exponent,
\(\sigma=s+\gamma/2\), \(p=2\sigma\), \(0<s<2,\ s\ne1,\ 1<s+\gamma<2,\ 1<p<4\).
Write \(\mathcal B=\mathcal B_p(H)=\int|\widehat H(\xi)|^2|\xi|^{-3-p}d\xi\).
The test measure \(H\), of finite fifth absolute moment and zero mass and
momentum, is either odd or even with vanishing spherical mean. Use
\hyperref[FORMS]{the common translated identities} in \hyperref[D3]{D3} for \(D_z(H)\), the
incoming minus outgoing pair potential against \(H\) at partner \(z\),
and \(I_z(H)=\int|x-z|^\gamma |G_H(x)|^2dx\) with
\(\|G_H\|_2^2=\mathcal B\). Write \(D_B=\int D_z\,dB(z)\) for a probability
partner \(B\). Let \(F\) be a complete normalized centered history with unit
energy and all moments uniformly bounded. Let \(P=(F+F^-)/2,\ A=\mathcal RF\)
where minus denotes reflection and \(\mathcal R\) denotes rotational averaging.
For the odd input take \(B=P\). For the even input take \(B=(P+A)/2\).
Let \(\Phi\) be a radial normalized stationary probability with the same
moment bounds. In each parity there are choices of exponent yielding

\point \textbf{On complete histories} one has
  \(D_B\ge(\sigma C(F)+\epsilon)\mathcal B\), with \(C(F)=\lambda(F)\)
  or \(C(F)=A_k(F)=-(k\,m_k(F))^{-1}\int |v|^k\,dQ(F,F)\) for one fixed \(1<k<2\).
\point \textbf{At the radial steady state} one has
  \(D_\Phi\ge((\sigma+\gamma)\lambda(\Phi)+\epsilon)\mathcal B\).

Here \(\epsilon>0\) is uniform in time at fixed parameters and fixed common
moment bounds. Parities and these two uses may have different exponents.
In the notation of \hyperref[synthesis]{the main argument},
\(D_B={\cal L}_{B,p}(H)\) and \(\mathcal B=B_p(H)\).
In the moment case \((\log m_k(F))'=k(\lambda(F)-A_k(F))\).
Use \(b=m_k(F)^{\sigma/k}\) for (C) in this case and \(b=1\)
in the case \(C(F)=\lambda(F)\). For (L) take
\(d_0=\gamma\lambda(\Phi)+\epsilon\).
In the moment case the complete-history inequality uses the norm
\(\mathcal B^{1/2}m_k(F)^{-\sigma/k}\), with the bounded factor justified by
interpolation of the second moment between orders \(k\) and four.
An estimate \(D_z\ge c I_z\) at every partner implies
\(D_B\ge c\inf_x\nu_B(x)\mathcal B\) for \(c\ge0\), where
\(\nu_B(x)=\int|x-z|^\gamma dB(z)\). When a direction average is taken first
at speed \(R\), use \(U_R\) for the uniform law at that speed, including
\(U_0=\delta_0\). Then \(D_{U_R}\ge c R^\gamma\mathcal B\) gives
\(D_A\ge c m_\gamma(F)\mathcal B\) by integration.

Subsection names are also used as local references. Formula labels, symbols
for scalar bounds (in particular \(p,s,g,H,T,A,B,k\)), and integer input
units are local to the indicated calculation. \(g\) is often the upper
power endpoint. All exponents used by the programs are specified below.
A loss refers to the negative part of a lower bound on a diagonal entry.
\hyperref[S1]{S1}--\hyperref[S6]{S6} handle the initial box list and its separate late comparisons.
\hyperref[S7]{S7}--\hyperref[S8]{S8} add three groups of rectangles and the upper rectangle.
\hyperref[S9]{S9}--\hyperref[S11]{S11} treat the intermediate powers and the lower restitution rectangle.
\hyperref[S12]{S12} gives the union of the rectangles and the verification procedure.

\clause{S1}{Moment bounds on complete histories}

\subclause{S1a}{Moment inequalities with a varying direction}

Write \(q=(1+\alpha)/2\), \(\beta=q(1-q)\), \(h=\gamma/2\). For independent \(v,w\) of law \(F\) set
\[
 x=|v|^2,\quad z=|w|^2,\quad u=v\cdot w,\quad S=x+z,\quad
 R=|v-w|^2,\quad T=\mathbb E x^2,\quad \Sigma=\mathbb E vv^\mathsf{T}.
\]
Put
\[
 A=1+2\operatorname{tr}\Sigma^2,\qquad
 L=\tfrac12\mathbb E R^{1+h},\qquad \lambda=\beta L/2.
\]

\paragraph{Tilted moment inequalities.}

By centering, \(\mathbb E R=2\), \(\mathbb E R^2=2(T+A)\), \(5/3\le A\le3\), and Jensen under density \(R/2\) gives \(L\le(T+A)^h\). Define
\[
 U=\tfrac12\mathbb E[(x-z)^2 R^h],\qquad
 V=\tfrac12\mathbb E[S R^{1+h}],\qquad
 W=\tfrac12\mathbb E R^{2+h},\qquad
 J=\mathbb E[(xz-u^2) R^h].
\]
Then
\[
 U\ge(T-1)^{1+h},\quad V\ge(T+1)^{1+h},\quad
 W\ge(T+A)^{1+h},\quad 0\le J\le (2T)^h.                             \tag{3}
\]
Indeed use the probability tilt \(|v+w|^2/2\) and the test \(Y=(x-z)^2/|v+w|^2\), set to zero at a zero denominator. The tilted mean of \(Y\) equals \(T-1\), including on the exceptional set since \(x=z\) there. Cauchy--Schwarz gives \(Y\le R\), so \(U\) dominates the tilted mean of \(Y^{1+h}\). Jensen proves the first estimate. For the next two use the densities \(S/2\) and \(R/2\) respectively, under which the means of \(R\) are \(T+1\) and \(T+A\) by centering. For the last estimate use \(xz-u^2\le xz\) and Jensen under the probability density \(xz\), where the mean of \(R\) is \(2T-2|\mathbb E[xv]|^2\le2T\).

\paragraph{The fourth moment.}

Put
\[
 C=q(2-q)/2,\qquad E=\beta-q^2/3,\qquad B=(q^2-4\beta^2)/3.
\]
The pair expansion gives
\[
 T'= -C U-E V-\tfrac12 B W+2\beta LT.                                \tag{4}
\]
To check the collision part before averaging, use \(S'=S-\beta R+\beta\sqrt R(v-w)\cdot\omega\) and \(x'-z'=(1-q)(x-z)+q\sqrt R(v+w)\cdot\omega\) for postcollision quantities. Since \(2[(x')^2+(z')^2]=(S')^2+(x'-z')^2\) and
\(\mathbb E_\omega \omega\omega^\mathsf T=I/3\), the outgoing minus
incoming sum of squared energies averaged over scattering is
\(-C(x-z)^2-E SR-BR^2/2\). Integrate with \(R^h/2\). The drift contributes \(4\lambda T\).

For \(E<0\) use \(2SR=R^2+(x-z)^2+4(xz-u^2)\), or \(V=(W+U)/2+J\). This keeps the new coefficient of \(W\) nonnegative since \(B+E=\beta(1-4\beta/3)\ge0\). In both regimes write
\[
\begin{gathered}
 E_+=\max(E,0),\quad E_-=\min(E,0),\qquad
 c=C+E_-/2,\quad b=B+E_-,\\
 \Delta=c+E_++b/2-2\beta=q^2[1-2(1-q)^2]/3.
\end{gathered}
\]
All \(c,b,E_+\) are nonnegative, \(c>0\), and \(\Delta\ge q^2/6\). By (3) and (4),
\[
 T'\le -c(T-1)^{1+h}-E_+(T+1)^{1+h}-\tfrac b2(T+A)^{1+h}
          -E_-(2T)^h+2\beta T(T+A)^h.                                \tag{5}
\]
Take a constant upper bound \(A_0\ge A\) along the trajectory. For the negative terms use tangency of \(t^{1+h}\) at \(T\), dropping the favorable \(bA\) contribution if desired. For the positive terms use \(2^h\le1+h\) and concavity \((T+A)^h\le T^h(1+hA/T)\). Thus
\[
 T'/T^h\le -\Delta T+
 (1+h)(c-E_+-E_-)+2\beta h A_0 .
\]
Since \(c-E_+-E_-=C-E+E_-/2\le 5q^2/6\), it follows that
\[
 T\le t(q,h,A_0):=\frac{(1+h)5q^2/6+2\beta h A_0}{\Delta}
             \le 5(1+h)+12h A_0.                                      \tag{6}
\]
Indeed, exceeding the first threshold at any time would force an increase at least linear in reverse time, contradicting the past bound. This uses \(T\ge1\) and the integrated differential inequality. Taking \(A_0=3\) gives \(T\le5+41h\). A sharper valid numerator in the first fraction is
\[
 (1+h)(c-E_+-5b/6)-E_-2^h+2\beta h A_0,
\]
by keeping \(A\ge5/3\) in the negative term of (5).

If \(q>3/4\), the sharper numerator following (6) can use \(-E_-2^h(2/3)^{1-h}\) in place of \(-E_-2^h\). Indeed the nonnegative weight \(xz-u^2\) has total mass \(1-\operatorname{tr}\Sigma^2\le2/3\), and its integral against \(R\) is at most \(2T\). Hölder gives \(J\le(2/3)^{1-h}(2T)^h\).

For a fixed unit direction \(e\), let \(d=e^\mathsf T\Sigma e\). Uniform scattering gives
\[
 d'=-\tfrac C2\mathbb E[(e\cdot(v-w))^2R^h]+(q^2/6+\beta d)L
     \le -C d(2d)^h+(q^2/6+\beta d)L.                                 \tag{7}
\]

For the equality expand the square of the outgoing relative component and use conservation of the pair sum. For the upper bound use \(R\ge(e\cdot(v-w))^2\), Jensen, and centering.

\subclause{S1b}{Bounds on the fourth moment and the covariance}

In scalar interval calculations \(q\in[l,r]\subset[1/2,1]\),
\(0<\gamma\le g\le1,\ H=g/2\), and \(V,W\) denote independent velocities.

Start with the bound \(k=1\) on the largest eigenvalue of \(\mathbb E VV^\mathsf T\), and set \(A_0=1+2k\). Let \(T\) be an upper bound on \(\mathbb E|V|^4\). Thus \(\mathbb E|V-W|^{2+\gamma}/2\le (T+A_0)^h\) by \hyperref[S1a]{S1a}. Compute \(T\) as the minimum of the two bounds in \hyperref[S1a]{S1a} (6) and its sharper variant. In detail, write
\[
\begin{gathered}
 E(x)=x(1-x)-x^2/3,\quad C=r(2-r)/2,\quad
 e=E(r),\quad m=\min(E(l),0),\\
 b=\max\{0,(l^2-4[l(1-l)]^2)/3+\min(e,0)\}.
\end{gathered}
\]
Then \(E\) is decreasing, \(C\) bounds the corresponding coefficient above and \(b\) bounds the coefficient in \hyperref[S1a]{S1a} (5) below. The two bounds for \(T\) are
\[
\begin{gathered}
 \frac{\tfrac52(1+H)+6(1-l)HA_0/l}{1-2(1-l)^2},\\
\quad
 \frac{(1+H)\max\{C+m/2-\max(e,0)-5b/6,0\}
       -\min(e,0)2\cdot3^H/3+2l(1-l)HA_0}
      {l^2(1-2(1-l)^2)/3}.
\end{gathered}
\]
The \(2\cdot3^H/3\) comes from the \(xz-u^2\) term in the last paragraph of estimates in \hyperref[S1a]{S1a}, using total weight at most \(2/3\) and Hölder. All favorable coefficients are retained only in their valid directions.

Check trial values \(1/3<x<k\). The new bound \(k=x\) is valid if
\[
 \frac{(2-l)x}{l/3+2(1-l)x}>
                \left(\frac{T+A_0}{2x}\right)^H .
\]
Indeed the left hand side increases in both \(x\) and \(l\) for \(x>1/3\), and the right hand base exceeds one. This proves strict negativity in \hyperref[S1a]{S1a} (7) whenever the directional variance exceeds or equals \(x\), uniformly for every power through \(g\). Use the complete past argument from \hyperref[S1a]{S1a}. The code performs three rounds of this improvement, recomputing \(T\) after each, and takes
\[
 D=T+2k,\qquad L=(D+1)^H .
\]

Put \(a=|y|,\ U=|v-y|^2/(1+a^2)\), so \(\mathbb E U=1,\ |v-y|^\gamma\ge U^h,\ \mathbb E U^2\le D\). For the last inequality let \(T=\mathbb E|v|^4\) and \(k\) be an upper bound on the maximal eigenvalue of the second moment matrix. Cauchy--Schwarz and centering give
\[
 \mathbb E |v-y|^4\le T+4\sqrt{k(T-1)}a+(2+4k)a^2+a^4
 \le (T+2k)(1+a^2)^2.
\]
Bound the linear term by \(2k+2(T-1)a^2\).

In this display the fourth moment upper bound may replace \(T\).
Jensen with density \(U\), applied to the convex function \(u^{h-1}\),
then gives \(\mathbb E U^h\ge D^{h-1}\). This works also if \(U\) has an
atom at zero, since this atom has zero mass under the tilt.

\subclause{S1c}{Collisions relative to a moving center}

Use a moving center \(y'=\lambda y\) in collision time. Translate the input velocities by \(y\), divide by the larger translated speed \(M\), and write \(t\in[0,1]\) for the ratio of the smaller speed to the larger, \(z\in[-1,1]\) for the cosine, and \(d=\sqrt{1+t^2-2tz}\). The case \(M=0\) has zero collision contribution. If one speed is zero any \(z\) applies. Let \(G_\gamma\) be the average of the two outgoing translated speeds to power \(\gamma\) after division by \(M\), averaged also over uniform scattering.

Each row in \nolinkurl{pair.py}, dividing all six integer entries by 1000, gives two endpoints for \(q\), a cap \(G\) on \(\gamma\), and numbers \(c,b_*,p\), \(p>2cG\). For the entire closed \(q\) interval and \(0<\gamma\le G\) it certifies
\[
 d^\gamma\left(G_\gamma-\frac{1+t^\gamma}2\right)
 \ \ge\ (p-2c\gamma)\frac{1-t^\gamma}2
             -c\gamma t^\gamma+b_*\gamma t z .                       \tag{2}
\]
This follows by a low-dimensional continuous comparison. Write \(u=q/2\). The outputs have common squared sphere radius \(D_0=u^2d^2\) and squared center lengths
\[
 S_1=(1-u)^2+u^2t^2+2u(1-u)tz,\qquad
 S_2=u^2+(1-u)^2t^2+2u(1-u)tz .
\]
By the spherical log series obtained by subtracting one in \hyperref[S2]{S2} (4), dividing by the power and passing to zero (the logarithmic singularity is integrable), for squared lengths \(S,D_0\) the mean log speed is bounded below by
\[
 P(S,D_0)=\tfrac12\log B+w/6+w^2/60,\quad
 B=\max(S,D_0),\quad w=\min(S,D_0)/B.
\]
It increases in each argument by differentiation. The code bounds \(P\) below using separate lower bounds for both arguments, subdividing if the larger lower bound vanishes. Take \(\kappa\) equal to minus the average of the two lower bounds. Jensen gives \(G_\gamma\ge e^{-\gamma\kappa}\ge1-\gamma\kappa\). Substitution into (2) and division by \(\gamma\) reduce the test to
\[
        (f-p)Z/2-f\kappa+c-b_*tz\ \ge0,\qquad
 f=d^\gamma,\quad Z=(1-t^\gamma)/\gamma.
\]
For a box with \(t\) in \([t_0,t_1]\) and cosine in \([z_0,z_1]\), the lower bound on \(d^2\) uses \(z_1\) and the closest point of the \(t\) interval to \(z_1\). The upper bound uses \(z_0\) and the larger endpoint evaluation. Each term in \(S_i\) uses its lower endpoints or a lower product bound, since \(u(1-u)\) increases. Use the two bounds on \(d^G\) and one as trials for \(f\), by affinity. Use an upper bound for \(tz\). For \(f>p\) use \(Z\ge (1-t_1^G)/G\), by monotonicity. Otherwise use the full interval up to \(-\log t_0\), subdividing if \(t_0=0\). Every leaf is accepted only for strict positivity at every trial. The subdivision direction can use a float since it does not decide acceptance.

\subclause{S1d}{Averaging the pair inequality}

Put \(X=|V-y|^\gamma,\ Y=|W-y|^\gamma,\ \mu=\mathbb E X,\ J=\mathbb E X(X-Y)_+\). Multiply (2) by \(M^{2\gamma}\) and take expectations. The direction term is nonnegative since
\[
 \mathbb E\big[M^{2\gamma-2}(V-y)\cdot(W-y)\big]
 =(2-2\gamma)\int_0^\infty R^{2\gamma-3}
  \left|\mathbb E\big[(V-y)\mathbf1_{|V-y|\le R}\big]\right|^2\,dR\ \ge0
\]
for \(0<\gamma<1\), taking the zero term at \(M=0\). Integrate the power from \(M\) to infinity and use independence. The absolute integral is bounded by \(\mathbb E M^{2\gamma}\). The other two terms use \(\mathbb E M^{2\gamma}(1-t^\gamma)=2J\) by symmetry and \(\mathbb E M^{2\gamma}t^\gamma=\mu^2\) by independence. Moving-center differentiation therefore yields
\[
 \mu'\ \ge\ \gamma(\beta/2)\mu+(p-2c\gamma)J-c\gamma\mu^2,               \tag{3}
\]
since \(\lambda\ge\beta/2\) by centering and Jensen.

For clarity, on any finite backward interval pull back the dilation
by \(a(t)=\exp\int_{t_0}^t\lambda\) in the normalized equation. The center is
then fixed in the pulled-back variables. Testing that integral equation
against the fixed power gives the collision contribution above. Multiplying
back by \(a(t)^\gamma\) gives precisely \(\gamma\lambda\mu\) in the derivative.
The moment hypothesis makes the integrals absolutely convergent even for
atoms at the center. Every terminal center can be followed into the past.
This proof works everywhere that a power moment is differentiated below.
At \(\gamma=1\) the directional contribution is
\(|\mathbb E(V-y)|^2\).

Suppose a row covers the entire parameter cell. Choose \(a>0\) and define
\[
 m=e^{-ag},\quad e=e^{-2a},\quad R=(D-e)/(1-e),\quad b=a+\tfrac12\log R.
\]
Here \(m\) is fixed for every \(0<\gamma\le g\). If \(\mu\le m\), use \(X\ge U^h\) to get
\[
 J\ge\mathbb E X(X-\mu)_+\ge \mathbb E (U^{2h}-m U^h)_+ .
\]
Write \(\epsilon=m^{1/h}\le e\). For \(u\ge\epsilon\), the continuous divided difference
\[
 f(u)=\frac{u^{2h}-m u^h}{u-\epsilon}
\]
is positive, decreasing and convex. Indeed the numerator \(B(u)\) vanishes at \(\epsilon\), and its third derivative has the sign of \(2(1-2h)(2-2h)u^h-(1-h)(2-h)m\), nonnegative since \(h\le 2/7\) in the table. Its second derivative increases to zero. Integrate \(B'\) along the segment to obtain these assertions. Under the tilt by \((U-\epsilon)_+\) of total mass at least \(1-\epsilon\), the mean of \(U\) is bounded above by
\[
 \epsilon+\frac{\mathbb E (U-\epsilon)^2}{1-\epsilon}
 \le\frac{D-\epsilon}{1-\epsilon}\le R .
\]
Thus Jensen gives \(J\ge(1-e)f(R)\). With \(\xi=ag+h\log R\ge\gamma b\) we infer
\[
 \frac{J}{\gamma\mu^2}\ \ge\ \frac{1-e}R
 \frac{e^\xi(e^\xi-1)}{\gamma}
 \ \ge\ \frac{1-e}R b\,e^{3\xi/2}.
\]
The last inequality uses \(2\sinh(\xi/2)\ge\xi\). The product of \(p-2c\gamma\) with \(e^{3\xi/2}\) is log-concave in \(\gamma\). Its minimum over the closed interval is at an endpoint.

In this last calculation \(h\le 2/7\) is used only for the first 17
rows or for a power frozen at most at \(4/7\). Indeed the displayed sign
at \(u=\epsilon\) follows from
\(2(1-2h)(2-2h)-(1-h)(2-h)=(1-h)(2-7h)\).

\clause{S2}{Lower bounds for the first family of rectangles}

Write \(K_H,K_S\) for the factors computed in \nolinkurl{sweep/prices.py} on
\([l,r]\times[g_0,g]\). They satisfy

\[
 \lambda(F)<\frac{\beta}{2}K_H\inf_y\nu_B(y),
 \qquad B=P,\ (P+A)/2,\qquad
 \lambda(\Phi)<\frac{\beta}{2}K_S\inf_y\nu_\Phi(y).
\]
The first inequality holds uniformly on the complete histories supplied by the compactness inputs at fixed parameters. The frequency is \(\nu_B(y)=\int |v-y|^\gamma\,dB(v)\). In particular the drift in the first inequality is that of the actual state \(F\).

For a desired exponent \(\rho\) equal to \(1,1/2,1/4\), use
\[
 c(\gamma)=\frac{l(1-l)}2
 \max\{K_H(s+\gamma/2),\ K_S(s+(1/2+\rho)\gamma)\}.                  \tag{1}
\]
For qualitative attraction alone retain just the first expression. A charge for complete histories only needs to eliminate direction dependence. The stronger decay threshold is needed once the solution is close to \(\Phi\), where the second bound applies. Since (1) is convex in the power, its endpoint chord gives a valid upper bound. Denote this chord by \(p_0(\gamma)\). Flags 3, 4 and 5 select respectively the three displayed exponents. Use only the conclusion from the first term for the latter two flags. \hyperref[S6]{S6} gives a separate late comparison there.

Write \(T\) for the fourth moment upper bound and \(k\) for the covariance bound. The function moment repeats the iteration of \hyperref[S1b]{S1b} three times. Each accepted new \(k\) follows from the strict directional differential inequality on the past. It returns \(T,D=T+2k,W=T+1+2k\), with
\[
 \mathbb E U=1,\quad \mathbb E U^2\le D,\quad
 U=\frac{|V-y|^2}{1+|y|^2},\qquad
 \beta 2^{h-1}\le\lambda(F)\le(\beta/2) W^h.
\]
For \(\Phi\) use \(k=1/3,\ y=0,\ D=T,\ W=T+5/3\). The frequency of a radial law is minimized at zero. Indeed the radial convolution of \((|x|^2+\varepsilon)^h\) has nonnegative Laplacian in three dimensions, so is nondecreasing in radius by the radial Laplacian formula. Pass to the limit by dominated convergence.

Tilting by \(U\) gives the first valid factor \(D(W/D)^{g/2}\) by Jensen. For either actual even partner the speed law is that of \(F\). Using
\((|v-y|^\gamma+|v+y|^\gamma)/2\ge 2^{\gamma-1}|v|^\gamma\)
and the energy tilt gives a second factor \(2T(W/(4T))^{g_0/2}\) since \(W\le4T\). This improvement uses evenness only in the two places where the partner is even.

\paragraph{A pair comparison on a closed power band.}

Use \(M,t,z,d,G_\gamma\) of \hyperref[S1c]{S1c}, for translated velocities at a moving center. In particular \(t\) is the ratio of smaller to larger translated speed, \(z\) their cosine, and \(d^2=1+t^2-2tz\). The comparison sought is
\[
 d^\gamma\left(G_\gamma-\frac{1+t^\gamma}{2}\right)
 \ \ge\ P_\gamma\frac{1-t^\gamma}2-c\gamma t^\gamma+b\gamma tz.       \tag{3}
\]
All input rows have bounds on \(q\) and \(\gamma\), \(c>0,\ b\ge0,\ P_\gamma>0\). Tables use integer thousandths except for the last indicator when present. Each invocation checks inclusion of the whole working box in a table row. Write \(u=q/2\). The squared center lengths \(S_1,S_2\) and squared radius \(D_0=u^2d^2\) are exactly as in \hyperref[S1c]{S1c}.

\point The 17 rows of pair give \(P_\gamma=p-2c\gamma\), using the proof in \hyperref[S1c]{S1c}.
\point The 27 rows of more have power endpoints \(G_0,G\) with \(G_0>0\), and use constant \(P_\gamma=P\). For a lower bound \(a_i\) on the mean logarithm of speed of each spherical output as in \hyperref[S1c]{S1c}, use \((e^{G_0 a_i}-1)/G_0\) as a lower bound for its mean of \((|\cdot|^\gamma-1)/\gamma\). This follows by Jensen and monotonicity of the exponential secant. If the average of the two bounds is \(-\kappa\), test
\[
 (f-P-2cG)X-f\kappa+c-btz>0,\quad f=d^\gamma,\quad X=(1-t^\gamma)/(2\gamma).
\]
Indeed \(ct^\gamma=c-2c\gamma X\). For fixed enclosed inputs the expression is affine in \(f\), and \(X\) is nonnegative and decreases in \(t,\gamma\). The code uses both power endpoints at both distance endpoints. If the coefficient of \(X\) is positive it uses just the lower endpoint for \(X\), otherwise an enclosure of the whole range. All products are enclosed outwards.

\point The 29 rows of isopair and 69 of extras use the following sharper lower bound. Put \(B=\max(S_i,D_0)\), \(x=\min(S_i,D_0)/B\). At power \(G_0\) the spherical mean of the speed power is at least
\[
 B^{G_0/2}\left[1+G_0(1+G_0)x
 \left(\frac16+\frac{(1-G_0)(2-G_0)x}{120}\right)\right].             \tag{4}
\]
For \(B=0\) use zero. Indeed after factoring out \(B^{G_0/2}\) the exact mean is
\[
 \frac{(1+\sqrt x)^{2+G_0}-(1-\sqrt x)^{2+G_0}}{2(2+G_0)\sqrt x}.
\]
Use its limiting value at zero. All remaining series coefficients after the terms displayed in (4) are nonnegative by the paired negative factors in the binomial coefficients. Continuity handles one. The lower bound increases in each squared length. For the larger variable differentiate \(B^{G_0/2}(1+a x+b_2 x^2)\). The potentially negative terms in the resulting bracket have size at most \(a+2b_2\le G_0/3+G_0/15<G_0/2\). Thus separate lower endpoints suffice. If \(k\) denotes the average of the two resulting lower bounds minus one, divided by \(G_0\), monotonicity of exponential secants again gives the comparison by checking
\[
                         f(X+k)-btz+ct^\gamma-PX>0.                  \tag{5}
\]
Use the same \(f,X\) as above. The smallest distance uses the largest cosine and the closest allowed \(t\) to that cosine. The largest distance uses the smallest cosine and one of the two endpoints of \(t\). For \(S_i\), take the lower bound of the nonnegative squares separately and use the appropriate extremum of \(u(1-u)\) for the lower bound of the cross term. For \(ct^\gamma\) take the smallest \(t\) and largest power. Use the upper endpoint for \(tz\). For either endpoint of \(X\) use the smaller product over the two bounds of \(f\). Affinity for a fixed actual \(f\) justifies interpolation between the endpoints of \(X\).

For last indicator zero, (5) is checked on the entire cosine range by subdivision. For last indicator one, only its average over uniform cosine is required. This is used \textbf{only at the radial steady with center zero}. Given the two radii the directions are independent and uniform. When one radius vanishes the pair law does not depend on the angle. For fixed \(t\) the same \(X\) is used for every cosine. Hence sum the lower bounds for each endpoint of \(X\) separately over equal cosine bins and divide by the bin count. Strict positivity at both endpoints suffices. No use is made of the radial stationary equation at an angular average of a general solution.

\paragraph{Two estimates for the positive part.}

Multiplying (3) by \(M^{2\gamma}\) and applying \hyperref[S1d]{S1d} gives
\[
 \mu'\ge\gamma\lambda\mu+P_\gamma J-c\gamma\mu^2,\qquad
 \mu=\mathbb E Z,\quad Z=|V-y|^\gamma,\quad J=\mathbb E Z(Z-Z')_+ , \tag{6}
\]
where \(Z'\) is an independent copy. At \(M=0\) the contributions vanish. The sign of the direction term follows from the square integral of \hyperref[S1d]{S1d}. At \(\gamma=1\) its expectation after scaling is simply \(|\mathbb E(V-y)|^2\). Use the moving center of \hyperref[S1]{S1}, with \(y=0\) for the radial test. The latter has \(\mu'=0\).

For \(a>0\) suppose \(\mu\le e^{-ag}\), and set
\[
 e=e^{-2a},\qquad R=(D-e)/(1-e),\qquad b_0=a+\tfrac12\log R,\qquad
 t_0=\min(g_0,4/7).
\]
We obtain the constant lower bound
\[
 \frac{J}{\gamma\mu^2}\ \ge\
 \frac{1-e}{R-e}
 \max\left\{\frac{\exp(t_0 b_0)(\exp(t_0 b_0)-1)}{t_0},
             \frac{\exp(2g_0 b_0)-1}{2g_0}\right\}.                 \tag{7}
\]
Both expressions have limit \(b_0\) at zero. Indeed conditional Jensen gives \(J\ge\mathbb E Z(Z-\mu)_+\). For \(U\ge e\), \(Z/\mu\ge(U/e)^{\gamma/2}\). For \(x\ge1\), \((x^t-x^{t/2})/t=\int_{1/2}^1x^{ut}\log x\,du\) increases in \(t\). Also \(x^t-x^{t/2}\ge(x^t-1)/2\). Bound the normalized integrand in the two ways by freezing \(t=t_0\) and \(t=g_0\), respectively. Divide by \(U-e\) and apply Jensen under the tilt by \((U-e)_+\). Its mass is at least \(1-e\) and its mean is at most \(R\) by the second moment argument in \hyperref[S1d]{S1d}. The first divided difference is decreasing and convex on \([e,\infty)\) by the third-derivative test of \hyperref[S1d]{S1d} with \(h=t_0/2\le2/7\). For the second, the same properties follow by integrating the decreasing convex derivative of \(x^{g_0}\) along a segment. The limits at zero preserve the inequalities. This proves (7).

For the first 17 rows an additional lower bound on \(P_\gamma J/(\gamma\mu^2)\) is
\[
 \frac{1-e}{R}b_0\min_{v=g_0,g}
 (p-2cv)\exp\!\left[\tfrac32(ag+\tfrac v2\log R)\right].
\]
This is the last inequality of \hyperref[S1d]{S1d} using both actual power endpoints in the log-concavity argument. The implementation takes the larger of this and (7) times \(p-2cg\). For constant \(P\) use just \(P\) times (7). Denote the result by \(L\).

For histories require \(L+r(1-r)2^{g_0/2}e^{ag}/2>c\). This gives uniform positive derivative in (6) under the supposition, since \(\mu\) is uniformly bounded below by its tilted-moment estimate. The complete past argument excludes the supposition and yields the factor \(W^{g/2}e^{ag}\). The same lower frequency holds pointwise after reflection or rotation of \(F\), hence for both actual mixtures.

For the radial steady we may instead test
\[
                      L+r(1-r) W^{g/2}e^{ag}/2>c .
\]
In fact if \(\lambda/\mu>(\beta/2)W^{g/2}e^{ag}\), the upper drift bound first gives \(\mu<e^{-ag}\). Now the assumed lower bound on \(\lambda/\mu\) in (6) contradicts stationarity. This implication licenses the stronger drift term only in this branch.

Each bisection starts with a verified upper witness, replacing it only after another strict successful test. Optimality or monotonicity of the tests is unnecessary. Minimize the resulting valid bounds together with the elementary estimates, then add \(10^{-10}\) for a uniform strict margin at each fixed physical parameter. The lower frequencies and \(\beta>0\) justify this use of strictness.

\clause{S3}{Mellin transform on the first power interval}

For the diagonal on the logarithmic radius of the Fourier variable
use the common translated formula. Write \(w=s+i\eta\), \(h=\gamma/2\),
\(x=(2j+3)/4,\ a=(j-w)/2,\ b=(j+3+w)/2,\ c=x-i\eta/2\). Then
\[
 H_j=2^\gamma\left|\Gamma(c+h/2)/\Gamma(c-h/2)\right|^2,\quad
 W_j=2^\gamma\frac{\Gamma(a)\Gamma(b+h)}{\Gamma(a-h)\Gamma(b)},\quad
 E_j=W_j/H_j,\quad M_j=\Re(W_j d_j),
\]
\[
 d_j=1-\int_0^1(A^wP_j(t_A)+C^wP_j(t_C))\,dv .
\]
The lengths and cosines are specified just below. \(P_j\) is Legendre,
normalized at one. The reciprocal \(1/\Gamma\) is entire in case a denominator
has a pole. Use the comparison \(M_j-p_0 H_j\) for a charge \(p_0\)
against \(I_z\). Negative frequencies follow from conjugation.

\subsubsection*{Digamma estimates}

Let \(\psi=\Gamma'/\Gamma\). In \(\Re z\ge1/2\) one has \(\Re\psi'(z)\ge0\) and \(|\Im\psi(z)|\le\pi/2\), with the sign of the imaginary part that of \(\Im z\). Indeed for \(\psi'(z)=\sum_{n\ge0}(n+z)^{-2}\) the boundary value \(\Re\psi'(1/2+iy)=\pi^2/(2\cosh^2(\pi y))\) follows by differentiating the gamma reflection formula. On large half circles in this domain \(|\psi'(z)|\to0\) uniformly, since the sum is bounded in modulus by \(1/|z|^2+\int_0^\infty |t+z|^{-2}dt\le1/|z|^2+\pi/(2|z|)\). Apply the harmonic minimum principle. The Euler series for \(\Im\psi(x+iy)=\sum_{n\ge0}y/((n+x)^2+y^2)\) for \(y\ge0\) decreases in \(x>0\) and equals \((\pi/2)\tanh(\pi y)\) at \(1/2\), again by reflection.

For \(\Re z>h/2\) define \(F(z)=\int_{-h/2}^{h/2}\psi(z+t)\,dt\). Writing \(L=3/4+(s+h)/2\), the gamma ratio \(E_j\) is the exponential of \(F(c-L)+F(\bar c+L)-2\Re F(c)\) when \(j\ge3\). The leftmost real part under the integral is \((j-s-\gamma)/2>1/2\). For \(j=0,1,2\) first use the recurrence twice, extracting \(R_j=(1-h/a)(1-h/(a+1))\). The first argument of \(F\) becomes \(c-L+2\), whose real part is at least that of \(c\). In all cases the imaginary parts from the two nonreal terms have opposite signs, so the phase of the exponential has modulus at most \(h\pi/2\).

For \(j\ge3\), the log modulus equals
\[
 -\int_0^\infty
 \frac{e^{-x r}(2\cosh(Lr)-2)\cos(\eta r/2)}{1-e^{-r}}
 \left(\int_{-h/2}^{h/2} e^{-tr}\,dt\right)dr.
\]
Sum the Euler series using Laplace integrals. The second difference supplies a double zero and \(x-L-h/2>1/2\), giving absolute convergence.

For \(j\ge J\ge3\), replace the cosine by one and \(x\) by
\((2J+3)/4\) to bound \(\log|E_j|\) below. The resulting bound decreases
as \(h\) increases at fixed \(s\) or fixed \(s+h\), since \(L\) is then
increasing or fixed, respectively. The real part of \(\psi(u+iy)\) also
increases in \(|y|\) by the Euler series. We use
\(\psi(1)\ge\log5-\sum_{i=1}^5i^{-1}>-\log2\), by bounding the
decreasing Euler-series tail by an integral.

\subsubsection*{Gains and interpolation}

For each row the integer \(s_i\) gives \(s=s_i/1000\). We require \(s\ge.75,\ s\ne1,\ 2s+g_0>2,\ s+g_0>1,\ s+g<2\). Thus \(2<p<4\). These are the initial strip conditions. Later comparisons specify their own ranges.

Let \(z=1-q,\ B=q(2-q),\ A^2=1-Bv,\ C=q\sqrt v\),
where \(v\) is uniform on \([0,1]\). The cosines in \hyperref[S3]{S3} are
\(t_A=(1-qv)/A,\ t_C=\sqrt v\).
Write
\[
 J_k=\int_0^1 A^{w+k}\,dv=\frac{2(1-z^{w+k+2})}{B(w+k+2)} .
\]
All powers of \(z\) here have strictly positive real exponent, including \(k=-2\).
For \(j=0,1,2\) the first gains are
\[
 J_0,\quad (zJ_{-1}+J_1)/(1+z),\quad
 J_0-\frac{3q^2}{2B^2}\{(1+z^2)J_0-J_2-z^2J_{-2}\},
\]
by \(1-qv=(z+A^2)/(1+z)\) and \(1-t_A^2=q^2v(1-v)/A^2\).
The second gains are \(q^w\) times \(2/(w+2),2/(w+3),3/(w+4)-1/(w+2)\).
Subtracting both from one gives dval.

For each monomial \((1-qv)^i A^{w-i}\), the second derivative in \(q\) has modulus at most the following product, with the bracket denoted by \(C(i)\)
\[
 A^{s-2}\left[i(i-1)+2i|w-i|+|w-i|(1+|w-i-2|)\right].
\]
Indeed \(0\le 1-qv\le A,\ |(A^2)'|/2=zv\le A\sqrt v,\ (A^2)''/2=v\).
The integral of \(A^{s-2}\) is bounded by \(2/s\) using \(A^2\ge1-v\).
These bounds also justify the one-sided extension to \(q=1\) by domination.
The second gain costs at most \(2|w(w-1)|\) because \(q^{s-2}2/(s+2)\le 2^{5/4}2/2.75<2\), retaining the integral of \(v^{s/2}\).
For the frequency derivative of order two the two gains together cost
at most \(8/(e^2s^2)<1.1/s^2\) by maximizing \(a^s\log^2 a\) on \([0,1]\).
The polynomial \(P_2\) requires the absolute coefficients \(3/2,1/2\).
All modulus bounds used here increase weakly with \(\eta\).
Linear interpolation has error at most the second derivative bound times
squared width divided by eight, for each real component. The two interpolation
operators commute and are contractions, so the sum of errors suffices in dbox.

Take the hull of the four corner evaluations and pad both real and imaginary components by this error.

\subsubsection*{Low degrees}

Let \(x=(2j+3)/4,\ a=(j-s)/2+2,\ b=(j+3+s)/2,\ y=\eta/2\).
The recurrence for \(E_j\) in \hyperref[S3]{S3} gives
\[
 E_j=R_j Z,\qquad R_j=\prod_{k=j,j+2}(1-\gamma/(k-w)),
\]
\[
 \log Z=\int_0^h
 [\psi(a-u-iy)+\psi(b+u+iy)-2\Re\psi(x+u-h/2+iy)]\,du .
\]
The logarithm denotes the integral branch. All real arguments are at least \(1/2\).
The real part of \(\psi\) increases with the real argument there and with \(|y|\)
by the Euler series and the reflection argument of \hyperref[S3]{S3}.
Replacing \(a-u\) by \(a-h+u\) in its integral shows \(|Z|\ge1\) by comparison
with the last argument. Splitting the last integral at \(h/2\) gives exactly the
endpoint bounds \(L\gamma\le\log|Z|\le U\gamma\) in factors, with the allowed
clipping \(L\ge0\). The phase lies in \([-\theta,0]\) with
\[
 \theta=g\min\{\pi/4,\ \eta_{\max}[(a-g/2)^{-1}+(a-g/2)^{-2}]/4\}.
\]
Use \(b+u>a-u\), the decreasing imaginary-part series and its elementary
bound \(\sum_{n\ge0}(a-g/2+n)^{-2}\le(a-g/2)^{-1}+(a-g/2)^{-2}\). The factors Hmax and Hmin bound \(\log H_j\) at
the full power \(g\) in the sense that the bounds at \(\gamma=tg\)
are their products with \(t\). Extremizing these linear bounds at both
endpoints is essential when the signs change.

For the coefficient of \(\gamma\) in the log modulus of \(Z\) use the following lower and upper bounds. In this display \(\Psi(v,t)=\Re\psi(v+it/2)\), and \([u,v]\) is the frequency bin.
\[
\begin{gathered}
 2L=\max\{0,\Psi(a-g/2,u)+\Psi(b,u)-\Psi(x+g/4,v)-\Psi(x,v)\},\\
\quad
 2U=\Psi(a,v)+\Psi(b+g/2,v)-\Psi(x-g/4,u)-\Psi(x,u).
\end{gathered}
\]
The arguments in the shifted numerator are at least \(1\). The splitting of the symmetric digamma integral for \(H_j\) at its midpoint yields lower and upper bounds on \(\log H_j\) equal to \(\gamma\) times
\[
 \log 2+\tfrac12[\Psi(x-g/4,u)+\Psi(x,u)],\qquad
 \log 2+\tfrac12[\Psi(x+g/4,v)+\Psi(x,v)] .
\]
Take the two power endpoints even when a coefficient is negative. The corresponding estimates for \(\log(H_j|Z|)\) use the pairs \(a-g/2,b\) at \(u\) and \(a,b+g/2\) at \(v\), respectively. Both coefficients are positive by \(\psi(1)>-\log 2\).

Set \(t_0=g_0/g\), let \(d=d_j\), and expand \(dR_j=d+tb_1+t^2e_1\).
Its quadratic Bernstein coefficients on \([t_0,1]\) are
\[
 d+t_0 b_1+t_0^2e_1,\quad d+(1+t_0)b_1/2+t_0e_1,\quad d+b_1+e_1 .
\]
For each complex coefficient \(c\), the function signed bounds the rotated
real part below by \(\min(\Re c,\cos\theta\,\Re c)+\sin\theta\min(0,\Im c)\).
This works also when the actual phase depends on \(t\), since the Bernstein
weights are nonnegative and each bound covers every allowed phase.
Call the resulting lower coefficients \(T,U_1,V\). A negative minimum may
be multiplied by the upper bound on \(|Z|\), then bounded using the larger coefficient.
For nonnegative coefficients multiply by \(1+Lg t\), with endpoints \(k,K\).
The cubic coefficients before subtracting the affine function are
\[
 kT,\quad (KT+2kU_1)/3,\quad (2KU_1+kV)/3,\quad KV .
\]
The affine coefficient has cubic coefficients \(p_0,(2p_0+p_1)/3,(p_0+2p_1)/3,p_1\).
This reproduces local, including its sign-dependent final multiplication by \(H_j\).

A parallel lower bound multiplies the minimum signed coefficient
directly by the appropriate bound on \(H_j|Z|\), then subtracts the upper
bound on \(H_j\) times the largest charge. Use the larger of these two
lower bounds. On a late row the steady charge alone is increasing
and affine in \(\gamma\), so the same interpolation applies.

For \(j=1,2\) the tail after \(T\) uses \(H_j\ge1\), since \(x-g/4\ge1\), and for \(j=0\) only positivity of \(H_0\) is needed. For a recurrence factor with \(k>s\) use
\[
 |1-\gamma/(k-w)|\ \ge\
 \left[\frac{(k-s-g)_+^2+T^2}{(k-s)^2+T^2}\right]^{1/2}.
\]
For \(k<s\) use one. Each phase costs at most \(g/T\), and the gains use the explicit decreasing majorants in tail. The adaptive frequency subdivision stores global positive lower bounds \(a_1,a_2\) for the first two positive degrees. For degree zero it sums every possible negative bin over the positive half-axis with its full length, obtaining an area bound \(A_0\) as well as a height bound \(B_0\). It can skip only bins already known nonnegative in that degree. The subdivision rules can change with a charge and need not vary monotonically with it.

Indeed, integrate the logarithmic derivative of each recurrence factor
in power at \(\eta\ge T\), and bound the modulus directly using its squared
rational expression. For each \(J_k\) with \(k\ge-2\), use
\(2(1+(1-l)^{s+2+k})/[l(2-l)\sqrt{(s+2+k)^2+T^2}]\).
The formulas above then give the tail by the triangle inequality, bounding
the second gain in degree two by \(4r^s/\sqrt{(s+2)^2+T^2}\). The bound for
the full sum of gains may always be capped at two. Require the total phase
bound below \(\pi/2\), a positive cosine minus gain bound, and positivity
after multiplication by the rational modulus bound and subtraction of the
largest charge. Only then can \(H_j\ge1\) be used for a constant lower
bound on the tail of a positive degree.

\clause{S4}{Higher degrees and cancellation}

\subclause{S4a}{Digamma differences}

Write \(m=s+\gamma\) and \(l=j\). Reverse the order of integration
in the first digamma integral to match equal displacements.

The phase of \(W_l\) has modulus at most \(.71\gamma\). Indeed for \(y=\eta/2\), its absolute value is the integral over length \(h\) of
\[
 \Im\psi(x+iy)-\Im\psi(x+d+iy),
 \quad x\ge(l-m)/2,\quad 0<d=(3+2m-\gamma)/2<3.5.
\]
For \(l=3\), \(x+d\le4\), so this difference is at most
\(\frac\pi2\tanh(\pi y)-\arctan(y/4)\)
by reflection and the Euler series versus its integral. It is below \(1.42\) by using the two endpoint bounds on \([0,.45],[.45,.65],[.65,\infty)\). For \(l\ge4\), \(x\ge1\) and comparing both sums with integrals gives
\[
 \frac1{2x}+\arctan(y/x)-\arctan(y/(x+d))
 \le\frac12+\arcsin(3.5/5.5)<1.42 .
\]
The maximum arctangent difference occurs at \(y^2=x(x+d)\).

For explicit elementary checks the three upper bounds at \(l=3\)
are less than \(1.396,1.407,1.410\), respectively. One can use
\(3.14159<\pi<3.14160,\ \arctan u\ge u-u^3/3\) and
\(\tanh v=1-2/(1+e^{2v})\), with the exponential bounded above by
its series through degree 25 plus twice the next term for \(2v\le4.1\).
For \(l\ge4\) one may use \(3.5/5.5<\sin(.9)\) from
\(\sin(.9)\ge.9-.9^3/6\).

For fixed power \(|W_j|\) increases with degree and absolute frequency by
digamma monotonicity. At \(j=J\ge3,\eta=0\), \(\log W_J(0,\rho)\)
has second derivative in power
\(\frac14[\psi'((J+3+s+\rho)/2)-\psi'((J-s-\rho)/2)]<0\)
by the positive term series. Together with the second difference
in \hyperref[S3]{S3} this proves the following bound for \(M_j-p_0H_j\).

Separate \(j=3\) and \(j\ge4\), with respective starting degrees \(J=3,4\). For each group use
\[
 \min_{\tau=g_0,g}|W_J(0,\tau)|
 \left(\cos(.71g)-U_J-\frac{p_0(g)}{E_J(0,g)}\right) ,              \tag{8}
\]
requiring a positive bracket. Here \(U_J\) bounds the modulus of the sum of the gains throughout the group. Take the smaller result as \(d\).

In collection, \(X=1-t_A^2=q^2v(1-v)/(1-Bv)\) increases with \(q\) and is
unimodal in \(v\), peaking at \(1/(2-q)\) with value \(q^2/(2-q)^2\).
The limiting corner \(q=v=1\) is immaterial and the upper bound there is one.
For the second gain \(1-t_C^2=1-v\). Both radial weights use their upper endpoints.
For \(3\le j\le12\), interpolation in the cosine variable uses
\(\max|P_j''|\le P_j''(1)=(j-1)j(j+1)(j+2)/8\).
This follows by applying twice the positive expansion of \(P_j'\) in the lower
Legendre polynomials, or by differentiating the Legendre recurrence.

For \(j\ge13\) put \(V=\sqrt{\sin u}P_j(\cos u)\),
\(D=(j+1/2)^2+1/(4\sin^2u)\). The equation \(V''+DV=0\) gives
\((V^2+V'^2/D)'=-D'V'^2/D^2\ge0\) up to \(\pi/2\).
At the endpoint its square root is \(|P_j(0)|\) for even \(j\)
and \(j|P_{j-1}(0)|/\sqrt{D(\pi/2)}\) for odd \(j\).
The even values \(\binom{2k}k/4^k\) decrease, and \(k=6\) gives \(231/1024\).
Consequently the last entry of envelope bounds all these degrees by
\(\min(1,(231/1024)X^{-1/4})\) with value one at zero.

The derivative expansion used here follows by telescoping
\(P'_{n+1}-P'_{n-1}=(2n+1)P_n\), using \(|P_n|\le1\) by the addition
formula. In addition to the absolute integral one can bound the modulus of
the integrated second gain. Define \(I_l=2\int_0^1 t^{w+1}P_l(t)dt\).
Direct integration gives

\[
 2I_3=\frac{4w}{(w+5)(w+3)},\qquad
 2I_4=\frac{4(w+1)(w-1)}{(w+6)(w+4)(w+2)} .
\]
Using \(|w-1|\le|w+2|\) and \(\sqrt{(X^2+A)(X^2+B)}\ge X(\sqrt A+\sqrt B)\) for \(X\ge0,\ A,B>0\), we obtain
\[
 |2I_3|\le\frac4{\sqrt{6s+9}+\sqrt{10s+25}},\qquad
 |2I_4|\le\frac4{\sqrt{6s+15}+\sqrt{10s+35}} .
\]
In the second inequality take \(X=|w+1|\).

The three-term recurrence and \((2j+3)P_{j+1}=P'_{j+2}-P'_j\), integrated by parts with weight \(t^{w+2}\), give
\[
 (w+j+4)I_{j+2}=(w+1-j)I_j.
\]
Boundary terms vanish and the ratio has modulus below one. Thus the estimates for \(|I_3|,|I_4|\) above propagate along the two parity classes. The last group takes the larger of the two bounds.

The corresponding bounds for \(q^w I_l\) are nonincreasing in
\(s\). Thus these bounds, and absolute integral bounds obtained using
lengths at most one, can also be used at a lower real exponent.

For a further bound in degree three signed retains the sum before taking the modulus. Put \(z=1-q\) and
\[
 J_k=\frac{2(1-z^{w+2+k})}{q(2-q)(w+2+k)},\qquad
 L_1=\frac{J_1+zJ_{-1}}{1+z},\qquad
 L_3=\frac{J_3+3zJ_1+3z^2J_{-1}+z^3J_{-3}}{(1+z)^3}.
\]
Products with negative subscripts are evaluated with the displayed powers of \(z\) included before setting \(z=0\). In particular \(z^3J_{-3}\) has numerator \(2(z^3-z^{w+2})\). The identity for the cosine in the first gain and \(P_3(t)=(5t^3-3t)/2\) give
\[
 1-d_3=\frac{5L_3-3L_1}2+q^w\frac{2w}{(w+5)(w+3)}.
\]
Evaluate the absolute value at the four endpoints for \(q,\eta\) on each bin up to \(\eta=24\). Use the chord remainder for the complex function first and then the triangle inequality, with monomial curvature \((5C(3)+3C(1))/2\) in the notation of \hyperref[S3]{S3} and the same second-gain and frequency remainders. For larger frequencies keep the first absolute bound and use \(2r^s\sqrt{1+(s/24)^2}/24\) for the second term. This proves the extra bound even at the right edge of the restitution square.

\clause{S5}{A fixed direction}

\subclause{S5a}{Translated angular projections}

Take the translated input \(f(t,\cdot)\) of the common identity at log frequency radius \(t\), with the axis parallel to the fixed partner \(z\). It is the product of an input of the stated parity and \(e^{ir\mu}\), where \(r=|z|e^t\), \(\mu\) is the latitude coordinate, and in the even sector the input has zero spherical mean. Use orthogonal harmonics \(f_j\) of degree \(j\), identifying the coefficient of the normalized constant with a scalar. With \(p_0\) from \hyperref[S2]{S2}, use \hyperref[S3]{S3} and \hyperref[S4]{S4} to obtain positive lower bounds \(a_1,a_2,d\) on \(M_j-p_0H_j\) in degrees \(1,2,\ge3\), respectively. Decrease \(a_1,a_2\) to at most \(d/2\) for convenience. Use an even upper bound \(b(\eta)\) for the negative part of \(M_0-p_0H_0\), with
\[
 \sup b\le B,\qquad \int_0^\infty b(\eta)\,d\eta\le A .
\]
This bound may be chosen separately at each parameter. Define
\[
 Q(t)=a_1\|f_1(t)\|^2+a_2\|f_2(t)\|^2+d\sum_{j\ge3}\|f_j(t)\|^2.
\]
Suppose \(|f_0(t)|^2\le h(r)Q(t)\) and \(E\) satisfies
\[
 \int_0^\infty (h(r)-1/d)_+\,\frac{dr}{r}\le E .
\]
Then the desired angular form comparison holds whenever
\[
                       B/d + AE/\pi \le 1.                              \tag{1}
\]

Indeed let \(\mathcal F\) be the unitary one-dimensional Fourier transform in \(t\). For any unit vector \(v\) in \(L^2(d\eta)\), \(u=\mathcal F^{-1}(\sqrt b\,v)\) satisfies
\(\|u\|_2^2\le B,\ \|u\|_\infty^2\le A/\pi\) by Plancherel and Cauchy--Schwarz. For \(z\ne0\) use \(dt=dr/r\). Then
\[
 |\langle \sqrt b\,\mathcal F f_0,v\rangle|^2
 \le \left(\int Q\,dt\right)\left(\int h(r)|u|^2\,dt\right)
 \le (B/d+AE/\pi)\int Q\,dt .
\]
For \(z=0\), \(f_0=0\). Taking the supremum over \(v\), applying Plancherel to the other degrees and using evenness of \(b\) in the translated formula proves the assertion. The two localizations occur in conjugate variables. There is no commutation assumption on the projection and Fourier transform.

\subclause{S5b}{The projection matrix}

The axis is parallel to the partner (arbitrary if zero), and \(r\) now denotes the nonnegative product of partner speed and frequency radius. Only azimuth zero can see a negative constant, since \(a_1,a_2,d>0\). Take \(e_j(\mu)=\sqrt{2j+1}P_j(\mu)\) for \(0\le j\le2\) with measure \(d\mu/2\). Project \(e^{-ir\mu}e_j\) to the prescribed parity class, and remove the constant in the even case. Up to individual constant phases the columns are real \(e_j\cos(r\mu)\) for the matching parity and \(e_j\sin(r\mu)\) for the opposite parity, with means removed when even. Let \(K(r)\) be their Gram matrix.

For evaluation use moments \(m_i(t)\) of \(\mu^i\cos(t\mu)\) for \(i\) even or \(\mu^i\sin(t\mu)\) for \(i\) odd. From \(m_0=\sin(t)/t\), integration by parts gives \(tm_i=\sin t-i m_{i-1}\) for positive even indices and \(tm_i=i m_{i-1}-\cos t\) for odd indices. Products use \(t=2r\), means \(t=r\).

For \(r\ge64\) ignore the subtraction of the means for an upper bound. For real unit coefficients a linear combination of these cosine and sine columns can be represented as the real part of \(P(\mu)e^{ir\mu}\) for a polynomial \(P\) with \(\|P\|_2=1,\ \|P'\|_2\le\sqrt{15},\ |P(\pm1)|\le3\), by orthogonality of the three normalized polynomials and of the two nonzero derivatives. Thus its squared norm is at most
\[
 \tfrac12+\tfrac12\left|\int_{-1}^1 P(\mu)^2 e^{2ir\mu}\,d\mu/2\right|
 \le\tfrac12+(9+2\sqrt{15})/(4r)<\tfrac12+17/(4r)
\]
by integration by parts. The Gram matrix is real, so the same comparison holds for complex coefficients.

\subclause{S5c}{The constant harmonic}

Only azimuth zero enters the estimate of the constant harmonic. All other azimuths cost nonnegative terms in \(Q\). Use the real Gram matrix \(K(r)\) in \hyperref[S5b]{S5b}, computed with the normalized latitude measure. Rescaling area by a constant does not change this matrix of the projection in the orthonormal basis. By the same weighted column argument, \(|f_0|^2\le hQ\) holds for \(h>0\) if
\[
 \operatorname{diag}\left(\frac{dh}{1+dh},\frac d{d-a_1},\frac d{d-a_2}\right)-K(r)
 \ \succeq\ 0.                                                        \tag{2}
\]
In fact the desired bound is equivalent to
\((1+1/(dh))|f_0|^2+\sum_{j=1,2}(1-a_j/d)|f_j|^2\le\|f\|^2\)
in this azimuth. Apply the estimate on the unshifted parity subspace.

\point For \(0<r\le1/16\), \(K_{00}\le r^2/3\) since the projection kills the constant and \(|e^{ir\mu}-1|\le r|\mu|\). Hence \(|f_0|^2\le\|f\|^2/768\) and \(Q\ge\min(a_1,a_2)(\|f\|^2-|f_0|^2)\). The code checks \(\min(a_1,a_2)>d/767\), so take \(h=1/d\).
\point For \(r\ge64\) the oscillatory bound from \hyperref[S5b]{S5b} gives \(K(r)\preceq cI\) with \(c=1/2+17/(4r)<1\). Use \(h=c/[d(1-c)]\) in (2). The contribution to \(E\) is \(-2\log(1-17/128)/d\), by integration of \(17/[d(r-17/2)]\) against \(dr/r\).
\point In between use a closed cell of length \(\Delta\) in \(r\). The Gram matrix is a compression of a fixed projection conjugated by the phase. The individual constant phase choices to make its columns real are independent of \(r\). Twice differentiating gives \(\|K''\|\le4\), since multiplication by \(\mu\) has norm at most one. Applying the scalar interpolation remainder to each unit vector, \(K\) is bounded above by the chord between its endpoint matrices plus \((\Delta^2/2)I\).

At each endpoint take \(U=K+(\Delta^2/2)I\), let \(D\) be the lower \(2\times2\) block of the diagonal in (2) minus the corresponding block of \(U\), and write \(v=(U_{01},U_{02})^\mathsf T\). Check \(D>0\) and
\[
 R=U_{00}+v^\mathsf TD^{-1}v<1 .
\]
The Schur complement gives (2) for this padded matrix when \(dh\ge R/(1-R)\). Use the same larger value at both endpoints, also raising \(dh\) to at least one. The chord comparison proves (2) everywhere in the cell. Thus the contribution to \(dE\) is bounded by the larger endpoint value of \((R/(1-R)-1)_+\) times the log of the right-to-left radius ratio. No inverse of a possibly singular projection is taken.

The file \nolinkurl{joint.py} takes adjacent dyadic nodes over the three
intervals with endpoints \(1/16,4,16,64\), with denominators
\(2^{7+m-1},2^{6+m-1},2^{4+m-1}\), respectively. Here \(m\ge0\) is
the row's refinement level. In \nolinkurl{strip.py} the incident bin count is
\(128\cdot2^m\), the smallest frequency bin is \(1/(64\cdot2^m)\),
and the additional degree-three frequency spacing is \(1/4\) for
\(m<2\) and \(1/8\) otherwise. The routine \nolinkurl{start.py} requires the
strict versions of (1) for both parities. \hyperref[S0]{S0} now follows on each initial
row for histories, and for the steady when the flag is 3.

\clause{S6}{Averaging directions at a fixed speed}

\paragraph{1. Fix the speed before averaging.}

Use uniform scattering in dimension three. Fix \(0<\alpha<1,\ 0<\gamma\le1,\ q=(1+\alpha)/2,\ \beta=q(1-q)\) and a real Mellin exponent \(s\ge .75,\ s\ne1,\ 2s+\gamma>2,\ 1<s+\gamma<2\). Time in the energy-one normalization is denoted by \(u\). Write \(p=2s+\gamma\). For a smooth compact signed input \(H\) of zero mass and first moment, let
\[
 h(t,\omega)=e^{-(s+\gamma)t}\widehat H(e^t\omega),\qquad
 f(t,\omega,n)=e^{ir n\cdot\omega}h(t,\omega),\qquad r=R e^t .
\]
Here \(R\) is the partner speed, \(n\) its direction, and both sphere measures are normalized to probability. This common normalization leaves the comparison unchanged. Write \(\Pi_j\) for orthogonal projection in \(\omega\) to harmonic degree \(j\). Inputs are either odd or even with zero spherical mean. The latter excludes degree zero before translation.

At the radial steady \(\Phi\), directions at nonzero speed are uniform. Keep \(R\) fixed and integrate first in \(n\). Use \(P_j\) for the Legendre polynomials, \(j_m\) for the spherical Bessel functions, and \(d\omega,dn\) for probability area. Then
\[
 \int \|\Pi_j f(t,\cdot,n)\|^2\,dn
 =\sum_{\ell\ge1}p_{\ell j}(r)\|\Pi_\ell h(t)\|^2,
\quad p_{\ell j}(r)=\frac{2j+1}{2}\int_{-1}^1
 P_\ell(v)P_j(v)\operatorname{sinc}(r\sqrt{2-2v})\,dv .
\]
Indeed the kernel of \(\Pi_j\) is \((2j+1)P_j(\omega\cdot\omega')\). The two phases average to the displayed sinc. Expanding this zonal kernel by Legendre orthogonality gives the eigenvalues above.

Define \(c_{\ell m j}\) by \(P_\ell P_m=\sum_j c_{\ell m j}P_j\). These are nonnegative and sum to one. The product of the two projection kernels after dividing out their dimensions is a Gram kernel of tensor products of their normalized evaluation vectors. Its eigenvalues \(c_{\ell m j}/(2j+1)\) are nonnegative. At \(v=1\) the sum is one. Applying the addition formula to the plane wave with coefficients \(i^m(2m+1)j_m(r)\) gives
\[
 \operatorname{sinc}(r\sqrt{2-2v})=\sum_{m\ge0}(2m+1)j_m(r)^2P_m(v),
 \qquad p_{\ell j}=\sum_m(2m+1)j_m(r)^2c_{\ell m j}.
\]
The coefficients of the plane wave follow from its Legendre integral, or Rodrigues' formula and integration by parts. Parseval gives \(\sum_m(2m+1)j_m^2=1\), so the sinc expansion converges absolutely and uniformly at each radius. This also justifies the multipliers on arbitrary square-integrable input at that radius.

\paragraph{2. A uniform estimate outside the dipole.}

For the charge \(c\) required at the radial limit take the endpoint chord of the steady term alone in \hyperref[S2]{S2} (1), with \(\rho=1\). The letter \(c\) without indices denotes that charge. The translated dissipation minus the charged spatial form has multipliers \(M_j-cH_j\). Let \(a_1,a_2,d\) be lower bounds in degrees \(1,2,\ge3\), with \(d>0\). Write \(a=a_1/d,\ b=a_2/d\). For degree zero bound the negative part by an even \(w(\eta)\ge0\) with \(\sup w\le B,\ \int_0^\infty w\le A\). At each \(t\), define
\[
 Q(t)=\int \left(a_1\|\Pi_1 f\|^2+a_2\|\Pi_2 f\|^2+
                       d\sum_{j\ge3}\|\Pi_j f\|^2\right)dn.
\]
Allow separate exponents in the two sectors. Require
\[
 \text{even}\quad a>-1,\ b>0,\qquad
 \text{odd}\quad a>0,\ b>-1/4 .
\]
The old common positive floors are a special case. With \(k=7/18\), for every even \(\ell\ge2\) in its sector and every odd \(\ell\ge3\) in its sector,
\[
 p_{\ell0}\le k\left(a p_{\ell1}+b p_{\ell2}+\sum_{j\ge3}p_{\ell j}\right). \tag{1}
\]
It suffices to use a single \(m\) at a time. The three-term Legendre recurrence and orthogonality give the following list.

\point If \(m=\ell\), then \(c_0=1/(2\ell+1)\), \(c_1=0\), and \(c_2/c_0=5\ell(\ell+1)/[(2\ell-1)(2\ell+3)]\), where \(c_j=c_{\ell m j}\). The ratio decreases since its denominator is \(4\ell(\ell+1)-3\). For even \(\ell\) the right parenthesis divided by \(c_0\) is at least \(2\ell-c_2/c_0\ge4-10/7=18/7\). For odd \(\ell\ge3\) it is at least \(2\ell-(5/4)c_2/c_0\ge6-5/3>18/7\).
\point For \(|m-\ell|=1\), only \(c_1\) among these three may be nonzero. With \(L=\max(\ell,m)\), \(c_1=3L/[(2L-1)(2L+1)]\le2/5\) for \(L\ge2\), so even \(a=-1\) costs at most the remaining mass.
\point For \(|m-\ell|=2\), only \(c_2\) may occur. For odd \(\ell\ge3\), \(c_2=15L(L-1)/[2(2L-3)(2L-1)(2L+1)]\le3/7\) for \(L\ge3\). Both inequalities follow by multiplying out at \(L\) and \(L+1\) to see that the fractions decrease. The even case uses \(b>0\).
\point For larger separations all three vanish.

In particular the signed sum defining \(Q\) is nonnegative on these harmonic degrees after taking the direction average. No positivity for a single direction is required here.

\paragraph{3. The single remaining harmonic.}

For \(\ell=1\) abbreviate \(J_m=j_m(r)\). The recurrence for \(vP_m\) gives
\[
 p_{10}=J_1^2,\quad p_{11}=J_0^2+2J_2^2,\quad
 p_{12}=2J_1^2+3J_3^2,\quad
 \sum_{j\ge3}p_{1j}=3J_2^2+4J_3^2+\sum_{m\ge4}(2m+1)J_m^2.
\]
The dimensionless positive-degree form is thus at least
\[
 2bJ_1^2+aJ_0^2+(2a+3)J_2^2+(4+3b)J_3^2 .
\]
Set \(D=4+3b,\ M=3(1+a),\ N=25D,\ x=r^2\). For \(r>0\) insert \(J_0=3J_1/r-J_2,\ J_3=5J_2/r-J_1\) and minimize the positive quadratic in \(J_2\). The result is \(\psi(x)J_1^2\), where
\[
 \psi(x)=2b+D+\frac{9a}{x}-\frac{(3a+5D)^2}{Mx+N}.
\]
There was no division by a possibly vanishing \(J_1\). Require \(\psi(x)>0\) for all \(x>0\). In the common positive case the original squares imply this.

The direct minimum below proves positivity also in the signed case.
At \(R=0\) there is no constant term of \(f\), and the unshifted
sectors have nonnegative cost.

By (1) and this calculation, \(Q\ge0\) and \(\int|\Pi_0 f|^2dn\le d^{-1}(k+e(r))Q(t)\), with \(e=0\) in the even sector and \(e=(1/\psi(r^2)-k)_+\) in the odd sector. The extra cost \(E_*=\int_0^\infty e(r)\,dr/r\) has compact support in log radius in the sense that the integrand vanishes at both ends. The decisive scalar test is
\[
                        (kB+A E_*/\pi)/d<1.                         \tag{2}
\]
Use the vector-valued version of \hyperref[S5a]{S5a}. Specifically for a unit vector \(v\) in \(L^2(d\eta\,dn)\), let \(u=\mathcal F_t^{-1}(\sqrt w\,v)\). Then \(\|u\|_2^2\le B\) and \(\sup_t\|u(t,\cdot)\|_2^2\le A/\pi\) by Cauchy--Schwarz in \(\eta\). Integrating first in \(n\) and then in \(t\) bounds the square of the pairing by \((kB+AE_*/\pi)\int Q\,dt/d\), since \(dt=dr/r\) at fixed \(R>0\). Taking the supremum proves that the negative part is paid for by the positive-degree lower bound. Plancherel applies termwise to signed constant floors as well. This proves the charged form inequality averaged over uniform directions at every speed.

The file \nolinkurl{layers/direct.py} uses positive upper sums.

It checks vanishing outside \([2^{-20},2^{14}]\) by bounding the negative term below by \(-(3a+5D)^2/N\) at the left and \(-(3a+5D)^2/(M2^{14}+N)\) at the right, keeping \(9a/x\) only on the left. The derivative has one critical point at
\[
 x_*=\frac{3\sqrt a N}{\sqrt M(3a+5D)-3\sqrt a M}
\]
when the denominator is positive, as checked in this replay. The minimum there is positive. On an equal-log grid the larger endpoint contribution bounds each monotone panel. One additional whole panel at the maximum pays for the panel containing \(x_*\).

The two recurrences used in the minimization are instances of
\(j_{m-1}(r)+j_{m+1}(r)=(2m+1)j_m(r)/r\), obtained by integrating
the Legendre derivative identity against the plane wave.
The row parity indicator 0 asks for both tests, 1 for odd, 2 for even.
The common positive case still requires both tests on a row with indicator 0.
\hyperref[S3]{S3} and \hyperref[S4]{S4} with the radial charge and the same subdivision rules give
\(a_1,a_2,d,B,A\). The signed floors are checked including on the positive
frequency tails. Integrating the charged comparison in speed against
\(\Phi\) and using \hyperref[S2]{S2} proves the steady estimate on all remaining
initial boxes.

\clause{S7}{Extension to the next family of rectangles}

Use the three lists \nolinkurl{rows.txt}, \nolinkurl{advance.txt} and \nolinkurl{front.txt} under
'sweep/entrance/continuum'. In each row, after the role, read
\(q_{\min},q_{\max},\gamma_{\min},\gamma_{\max},\sigma,C,a_1,a_2,d_*,B\)
in thousandths and the positive integer mesh parameter. These lists
use fixed \(\sigma\), so \(s=\sigma-\gamma/2\) varies with the power.
Roles 'first' and 'late' are for histories and the steady respectively,
both parities. The roles 'odd' and 'even' are separate steady tests.

\subclause{S7a}{The fractional moment}

Let \(F\) be a centered probability, \(m_j=\int|v|^j\,dF(v)\). At positive times of interest the moments used below are finite, with \(m_2=1\). Introduce
\[
 A_k=-\frac{\langle |v|^k,Q(F,F)\rangle}{k m_k},\qquad 1<k<2 .
\]
For the choice of \(k\) on each row we will have
\[
 A_k< C\inf_y\nu_D(y),\qquad
 \nu_D(y)=\int |v-y|^\gamma\,dD(v),                                      \tag{1}
\]
for every reflection-symmetric \(D\) with the speed law of \(F\). A late row only needs the corresponding strict estimate on \(F=D=\Phi\), the radial steady in unit-energy variables. In collision time,
\[
 F'=Q(F,F)-\lambda(F)\operatorname{div}(vF),\qquad
 \lambda(F)=\frac{\beta}{4}\iint |v-w|^{2+\gamma}\,dF(v)dF(w).
\]
Consequently \((\log m_k)'/k=\lambda(F)-A_k\). In particular \(A_k(\Phi)=\lambda(\Phi)\) for each choice of \(k\). Testing follows by truncation or the pulled-back equation on compact time intervals, since the test and its dilation derivative grow like \(|v|^k\) and the collision contribution is bounded by a constant times \(1+|v|^{k+\gamma}+|w|^{k+\gamma}\).

For each nonzero pair, scale the two speeds \(r\ge l\) to \(r+l=2\). Put \(r=1+d,\ l=1-d,\ t=(1-\cos\theta)/2\), where \(\theta\) is the incoming angle. Define
\[
 z=d^2+(1-d^2)t,\qquad W=rl(r^{k-1}+l^{k-1}),\qquad
 \Delta=r^k+l^k-\mathbb E_\omega(|v'|^k+|w'|^k).
\]
The pair enclosures below give
\[
                  \Delta \le k W t(a-mz).                              \tag{2}
\]
The coefficients \(a,m\) include the full scale of the inequality. In particular the first row below absorbs the factor .059 multiplying the coefficients 1.635 and .664 in the program.

\begin{center}\small\tabfit{\begin{tabular}{@{}lllll@{}}\toprule
Lower \(q\) & \(k\) & \(a\) & \(m\) & Use\\\midrule
.940 & 1.79 & .096465 & .039176 & rows\\
.920 & 1.74 & .1243 & .049 & rows\\
.900 & 1.69 & .1506 & .058 & rows\\
.890 & 1.66 & .1643 & .063 & advance\\
.880 & 1.64 & .1757 & .066 & front, general entrance\\
.880 & 1.64 & .1673 & .055 & front, entrance through .54\\
.885 & 1.65 & .1677 & .062 & front, entrance where the lower \(q\) is .885\\
\bottomrule\end{tabular}}\end{center}

For each \(a,m\), put \(U(\gamma)=\max_{0\le z\le1} z^{\gamma/2}(a-mz)\). This is nonincreasing. The maximizing argument on the employed bands is \(z_*=\gamma a/[(2+\gamma)m]\in(1/4,1)\), verified at both endpoints. For \(B_0=r^kl^\gamma+l^kr^\gamma,\ B_1=rl(r^{k+\gamma-2}+l^{k+\gamma-2})\), we have \(B_0\ge B_1\) by
\[
 B_0-B_1=(r^{k-1}-l^{k-1})(rl^\gamma-lr^\gamma).
\]
Moreover \(B_0+B_1=W(r^{\gamma-1}+l^{\gamma-1})\ge 2W\) by convexity. Thus \(B_0-\cos\theta B_1\ge 2tW\). At zero speed use continuity of the products, with (2) giving \(\Delta\le0\). Restoring homogeneity in (2) therefore yields
\[
 |v-w|^\gamma\Delta\le k\,2^{\gamma-1} U(\gamma)
 \left(B_0-(v\cdot w)(r^{k+\gamma-2}+l^{k+\gamma-2})\right).
\]
Here \(r,l\) again denote the original speeds. In the integral over two independent samples from \(F\), the dot-product terms vanish by centering, and the weak factor cancels the 2 in the integral of \(B_0\). Hence \(A_k\le2^{\gamma-1} U(\gamma)m_\gamma\). For (1) use the evenness of \(D\) and
\(|v-y|^\gamma+|v+y|^\gamma\ge(2|v|)^\gamma\).
The entrance rows take \(C>U(\gamma)\). In late rows for \(q\ge.89\), use \(\inf\nu_\Phi=m_\gamma(\Phi)\) as in \hyperref[S2]{S2}. This follows by applying the radial Laplacian identity to the average of \((|x-v|^2+\epsilon)^{\gamma/2}\), then passing to the limit. Take \(C>2^{\gamma-1} U(\gamma)\), checked at the upper endpoint since the logarithmic derivative of this expression is \(\log(2\sqrt{z_*})>0\).

\paragraph{The radial bound at the lowest restitution.}

On \(.88\le q\le.89\) use \(k=1.64\) and
\[
 \Delta\le kW\{t(a-mz)-d^2(c_0+c_1t)\},\qquad
 (a,m,c_0,c_1)=(.1687,.057,.014,.012).                               \tag{3}
\]
The radial interval check below verifies (3). For the radial partner \(t\) is uniform on \([0,1]\) at fixed positive speeds. Write \(h=\gamma/2\). The function \(f(z)=z^h(a-mz)\) is concave on \([0,1]\). For \(t>0\) use its tangent at \(t\), together with \(z-t=(1-t)d^2,\ z^h\ge t^h\). We get
\[
\begin{gathered}
 \int_0^1 z^h\{t(a-mz)-d^2(c_0+c_1t)\}\,dt
 \le \frac a{2+h}-\frac m{3+h}+d^2\\
 {}\cdot \left[\frac{ha}{(1+h)(2+h)}-\frac{(1+h)m}{(2+h)(3+h)}
             -\frac{c_0}{1+h}-\frac{c_1}{2+h}\right].
\end{gathered}
\]
The bracket is negative on \([0,1/2]\) by 100 rational subintervals in front\_batch. The tangent has an integrable product with \(t\) at zero. Since \(B_0\ge W\), restoring the speeds and integrating gives
\[
 A_k(\Phi)\le 2^\gamma \left(\frac a{2+h}-\frac m{3+h}\right)m_\gamma(\Phi).
                                                                         \tag{4}
\]
The coefficient is increasing in \(\gamma\). Its derivative divided by \(2^\gamma\) is at least \((\log 2)(a/2.5-m/3)-a/8>0\). At 1 the coefficient is \(2(.1687/2.5-.057/3.5)<.10239\). Each late row rounds the upper endpoint strictly upwards. This calculation bounds the average by the constant of its comparison function at equal speeds. It does not assert a maximizer for the true collision integral.

\subclause{S7b}{Enclosing the pair integral}

All rows use the same lower bound on the spherical mean of each outgoing power. For \(b=k/2,\ X=q^2 z,\ S_\pm=1+d^2-2q(1-q)z\pm2(1-q)d\), this bound is
\[
 S_\pm^b(1-4c(X/S_\pm)(1-X/S_\pm)),\qquad c>1-\frac{2^b}{1+b}.
\]
Indeed the squared outgoing speeds have means \(S_\pm\) and uniform deviations of half-width \(2\sqrt{X(S_\pm-X)}\). The coefficients of positive powers of the relative squared half-width in the integrated binomial expansion are negative. Their sum is \(2^b/(1+b)-1\) by continuity, which gives the bound including a zero outgoing speed. We have \(0\le X\le q^2\le S_\pm\le4\) by completing a square in \(d\).

The five columns of \nolinkurl{pair.txt}, \nolinkurl{finepair.txt} and \nolinkurl{transverse.txt}
give lower \(q\) in thousandths, \(k\) in hundredths, \(a,m\) in
ten-thousandths and \(c\) in millionths. The first row of \nolinkurl{pair.txt}
at .940 is the exception with \(a,m\) in millionths, checked by
\nolinkurl{price/price179.py}. The remaining rows use \nolinkurl{moments.py}. The upper
endpoint for these tests is one. The routine \nolinkurl{radial.py} verifies (3)
on \([.88,.89]\) with \(c=.029997\). The programs check the strict
lower bound required on \(c\).

The tested gap is the right side of the proposed inequality minus the incoming powers plus the two \textbf{lower} outgoing bounds. In each cell the midpoint gap pays the supremum derivative magnitudes times the respective half widths. The manual version can first move monotone coordinates to minimizing endpoints. Near \(d=t=0\) the gap and its first \(d\)-derivative vanish on that line. Positivity of the \(t\)-derivative on the full cell and of the second \(d\)-derivative at \(t=0\) suffices. At \(d=1\) use the bounded first derivatives of the incoming powers and the form \(W=(1-d)(1+d)^k+(1+d)(1-d)^k\). Branch decisions use numerical sizes, but every bisection covers two closed children and every accepted sign is checked by interval arithmetic. Equation (3) is used only for the radial \textbf{late} rows in front. The front driver uses the second .880 line for first rows through .54 and the .885 line for right-hand subintervals with that lower endpoint.

To see the derivative formulas explicitly, with \(L=S_\pm,\ x=X/L\),
\(P(x)=1-4cx(1-x)\), differentiate \(L^bP(x)\) in \(L,X\) to get
\(L^{b-1}(bP-xP',P')\). At \(t=0\) put
\(x'=(X'-xL')/L,\ x''=(X''-xL''-2x'L')/L\) in the second derivative
with respect to \(d\), where \(X=q^2d^2\). Since \(L\ge1/4\) all these
terms are regular. The binomial argument above also works for the extra
pair rows introduced in \hyperref[S8]{S8} and \hyperref[S9]{S9}. The routines \nolinkurl{batch.py} and
\nolinkurl{front_batch.py} test the endpoint coefficients strictly against \(C\).
Since \(m_\gamma\) is bounded below by the energy tilt on histories,
all these strict inequalities give uniform excess at fixed parameters.

\subclause{S7c}{Subtracting the weighted norm}

\point On a first row we need \(D_z(H)\ge P I_z(H)\) for every \(z\) and both classes, with \(P=\sigma C\).
\point On late, odd or even rows we need the inequality \textbf{averaged over the direction of} \(z\) at every fixed speed, in the designated sectors, with \(P=(\sigma+\gamma)C\). A late row covers both parities. Different \(s\) are allowed.

All these rows have \(0<s<1\), and satisfy the conditions of \hyperref[S0]{S0}.
Some steady even rows have \(p<2\). Use the common translated identity
with \(L_j=M_j-PH_j\).

\subclause{S7d}{Direction average at two log radii}

The uniform direction average diagonalizes the quadratic form at two log radii, including for a frequency-dependent charge. Write \(h_\ell=\Pi_\ell h\) and \(\mathcal F\) for the unitary Fourier transform in log radius. For fixed partner speed \(R\) the exact average of the charged translated form is
\[
 \sum_{\ell,m}\int
 (2m+1)\left(\sum_j c_{\ell m j} L_j(\eta)\right)
 \big\|\mathcal F[j_m(R e^t)h_\ell(t)]\,(\eta)\big\|^2\,d\eta .            \tag{1}
\]
Indeed pair the kernel at \(t\) against the one at \(u\). The averaged phase is now \(\operatorname{sinc}|R e^t\omega-R e^u\omega'|\). Its Legendre coefficients are \((2m+1)j_m(R e^t)j_m(R e^u)\), by integrating the two plane waves in the same direction. The addition formula and Legendre orthogonality give exactly the \(c_{\ell m j}\) of \hyperref[S6]{S6}. This proves (1) first at a fixed degree \(j\) and frequency using two log integrations. Absolute summation in the phase expansion follows by Cauchy--Schwarz and \(\sum (2m+1)j_m^2=1\), with \(\|h(t)\|_2\) integrable in \(t\) on smooth compact tests. For the multiplier integration and summation first use \(|L_j|\) and Tonelli on the resulting squared terms. The original absolute form is finite by the estimate below and the finite translated spatial integral, uniformly over directions at fixed speed. Subtract the two signs afterwards. Conjugation allows either frequency sign.

Here are general bounds justifying this step and the later steady
comparisons. At fixed physical parameters and fixed \(s\) as in \hyperref[S0]{S0},
\[
 |M_j|\le C H_j,\qquad M_j\ge c_0 H_j-K,\qquad c_0>0.
\]
Indeed the absolute value of the second difference integral in \hyperref[S3]{S3} for
\(j\ge3\) is bounded by its absolute integral at degree three, with
cosine replaced by one. Thus \(|E_j|\) is bounded above and away from
zero there. The phase is at most \(\pi/4\). The two gains tend to zero
uniformly in absolute frequency as \(j\to\infty\), by dominated
convergence using the Legendre ODE bound of \hyperref[S4]{S4}, whose coefficient for
\(j=2k,2k+1\) tends to zero by the product
\(\prod_{i=1}^k(1-1/(2i))\). The exceptional endpoint cosines have
incident measure zero. For each fixed degree the gains also tend to
zero at large frequency by expanding the polynomial and integrating
powers as in \hyperref[S3]{S3}. The first gain is then evaluated at \(1-q>0\).
A zero exponent after integration at \(\eta=0\) has a logarithmic limit.
For the three low degrees shift twice. The residual phase is bounded by
\(\pi/4\), the rational factors tend to one at infinity and have no poles
on the line, and the residual log modulus is bounded by integrating
\(|\psi'(x+iy)|\le x^{-1}+x^{-2}\) over the bounded real displacements
in \(x\ge1/2\). Thus the ratio is bounded and uniformly positive off
a compact set of frequencies and finitely many degrees. Continuity on
the remaining compact set proves both estimates. Applied before or
after direction averaging these bounds justify the absolute integrations.
For smooth tests put \(N=\int\|h(t)\|^2dt\) in the angular normalization
used for the quadratic forms. The same inequalities imply
\[
 |D_z|\le C I_z,\qquad D_z\ge c_0 I_z-KN
\]
by the two diagonal identities, since the translation phase is unitary.

For input degree one and plane-wave degree \(m\),
\((2m+1)\sum_j c_{1mj}L_j=mL_{m-1}+(m+1)L_{m+1}\),
omitting the negative index. This follows directly by multiplying by
\(P_1\). It explains why the combined loss below uses \(L_0+2L_2\).

\paragraph{Paying for an adverse frequency interval.}

Here is the extra localization used in advance and front. Let \(f_0\) denote the adverse component and suppose
\[
 |f_0(t)|^2\le (h_0+e(t))Q(t),\qquad e\ge0,\quad \int e\le E.
\]
The positive terms pay \(\int Q\,dt\). For the nonnegative even multiplier \(b\) charging that component, \(b\le B\), assume
\[
       h_0 B<1,\qquad
       \frac{E}{\pi}\int_0^\infty \frac{b(\eta)}{1-h_0 b(\eta)}\,d\eta<1 . \tag{5}
\]
For any unit vector \(v\) on the frequency line put \(u=\mathcal F^{-1}(\sqrt b\,v)\). Weighted Cauchy--Schwarz gives
\[
 \|u\|_\infty^2\le\frac1\pi\int_0^\infty\frac{b}{1-h_0 b}\,
            \int_{\mathbb R}(1-h_0 b)\|v\|^2 .
\]
The two integrals are multiplied. The same bound holds for Hilbert-valued transforms. Therefore \(h_0\|u\|_2^2+E\|u\|_\infty^2\le 1\) by Plancherel. Pair with \(f_0\), apply the displayed pointwise bound and Cauchy--Schwarz, and take the supremum in \(v\). This proves \(\int b|\mathcal F f_0|^2\le\int Q\). The rows group instead uses the sufficient unweighted version \(h_0B+(E/\pi)\int_0^\infty b<1\).

For first rows, \(b=(-L_0)_+\). With the translated projections of \hyperref[S5a]{S5a} use \(a_1,a_2,d_*\) as positive floors in degrees 1, 2 and all higher degrees. Their squared-norm sum with these weights is \(Q\). \hyperref[S5c]{S5c} supplies \(h_0=1/d_*\) and the integral of the excess from the three-column Gram calculation, separately for both parities. For a nonzero partner the change of variable \(r=|z|e^t\) gives \(dt=dr/r\). At zero partner the adverse component vanishes.

\paragraph{The late comparison.}

Use the notation \(c_{\ell m j}\) and \(J_m=j_m(r)\) of \hyperref[S6]{S6} \S{}\S{}1--3. The direction average at two log radii in \hyperref[S7d]{S7d} gives the exact coefficient
\[
                  (2m+1)\sum_j c_{\ell m j}L_j
\]
on \(\mathcal F[J_m h_\ell]\) at each input degree \(\ell\). At all positive degrees use the same floors \(a_1,a_2,d_*\), possibly signed for one of the low degrees. In the even sector \(a_1>-d_*,\ a_2\ge0\). In the odd sector \(a_1>0,\ a_2>-d_*/4\). For \(\ell\ge2\) the argument of \hyperref[S6]{S6} \S{}2 applies with \(k_0=7/18\) and \(k_0 B<d_*\) on the ordinary rows. The weak inequality \(a_2\ge0\) suffices because only nonnegativity of the corresponding sum is needed. At zero speed the unshifted floors suffice.

For the separate even tests in advance and front we use one additional bound \(L_4\ge d_4\ge d_*\). Only \(m=\ell\) charges \(L_0\). At \(\ell=m=2\), the product \(P_2^2\) has coefficients \(1/5,2/7,18/35\) in degrees \(0,2,4\). Thus \(B<(18/7)d_4\) suffices. For even \(\ell=m\ge4\) the positive weight, divided by the constant coefficient, is at least
\[
 d_*\left(2\ell-\frac{5\ell(\ell+1)}{(2\ell-1)(2\ell+3)}\right)
 \ge d_*(8-100/77)>\frac{20}3 d_*.
\]
We check \(3B<20d_*\). When \(|\ell-m|=1\), the degree-one coefficient is at most \(2/5\), so \(a_1>-d_*\) suffices. All other separations have nonnegative terms in this sector. This explains why the degree-four floor materially changes the comparison at small \(s\).

For \(\ell=1\), use \(b=(-L_0-2L_2)_+\) on \(J_1 h_1\) as in \hyperref[S7d]{S7d}. Write \(a'=a_1/d_*, b'=a_2/d_*, D=4+3b'\). The other terms pay at least
\[
 Q(t)=d_*\left[a'J_0^2+(2a'+3)J_2^2+D J_3^2\right]\|h_1(t)\|^2.
\]
Minimizing in \(J_2\) after the Bessel recurrences gives \(Q\ge d_* \psi(r^2)\|J_1 h_1\|^2\) for
\[
 \psi(x)=D+9a'/x-\frac{(3a'+5D)^2}{3(1+a')x+25D}.
\]
The checks give positivity and bound \(E_*=\int_0^\infty(1/\psi(r^2)-k_0)_+\,dr/r\). Apply (5) with \(h_0=k_0/d_*,\ E=E_*/d_*\), or the unweighted version for rows. The sector with no dipole has no such integral.

\subclause{S7e}{Interpolation and phase bounds}

Write \(w=s+i\eta,\ c_j=(2j+3)/4,\ u=(j-\sigma)/2+\mathbf1_{j<2},\ v=(j+3+\sigma)/2\). Put \(F(z)=\log\Gamma(z+\gamma/4)-\log\Gamma(z-\gamma/4)\). Use
\[
 W_j=2^\gamma e^{F(u-i\eta/2)+F(v+i\eta/2)}
           (1-\gamma/(j-w))^{\mathbf1_{j<2}},\qquad
 H_j=2^\gamma e^{2\Re F(c_j-i\eta/2)},\qquad L_j=\Re(W_jd_j)-PH_j .
\]
The logarithms have positive-real-part arguments. On each row the checker explicitly bounds the sum of four trigamma estimates \(x^{-2}+x^{-1}\) by 128 for the first exponential. Thus 32 and 8 bound the absolute pure second derivatives of its logarithm in \(\eta,\gamma\) before the \(2^\gamma\) factor. For the normalized \(H_j\) logarithm use 6 and 2 since \(c_j-\gamma/4\ge1/2\). Componentwise corner ranges padded by the sum of the pure curvature bounds times squared widths divided by eight follow by iterated chord interpolation.

Let \(e=1-q\), \(J_k=2(1-e^{w+2+k})/[q(2-q)(w+2+k)]\), where the power of \(e\) is a power of the scalar \(1-q\). With \(A^2=1-q(2-q)y,\ T=q\sqrt y\) for uniform \(y\), the gain is
\[
 1-d_j=\mathbb E\left[A^w P_j\left(\frac{A+e/A}{1+e}\right)
                         +T^w P_j(\sqrt y)\right].
\]
The degree-four first term is \((35p_4-30p_2+3J_0)/8\), where \(p_n=\sum_{i=0}^n\binom ni e^iJ_{n-2i}/(1+e)^n\). The second is \(2q^w(w-1)(w+1)/[(w+2)(w+4)(w+6)]\). The others use latecorner.gains. No row includes \(q=1\) or \(s=1\).

As in \hyperref[S3]{S3}, an order \(i\) monomial in the first gain costs at most \(2K_i/s_{\min}\) in the second \(q\)-derivative, where
\[
 K_i=i(i-1)+2i|w-i|+|w-i|(1+|w-i-2|).
\]
Indeed it is \((1-qy)^i A^{w-i}\), with \(1-qy\le A,\ |A'|\le1,\ |(A^2)''|\le2\). The integrated factor satisfies \(\int_0^1 A^{s-2}dy\le2/s\) for \(0<s<2\). Sum absolute Legendre coefficients. The second gain costs at most \(2|w||w-1|\) since \(q^{s-2}<2\) here. Write \(Q\) for the sum. The two pure frequency derivatives cost at most \(1.1/s_{\min}^2\) from \(2\sup_{0<x\le1}x^s\log^2 x\), and the second power derivative costs one quarter as much. The full recurrence factor is evaluated with complex balls.

In advance and front near the first-harmonic pole use the divided difference \(D_1=d_1/(1-w)\) before reassembling \(d_1-\gamma D_1\). The momentum identity gives \(d_1(1)=0\) for every \(q\), so
\[
 D_1=-\int_0^1 d_1'(1+y(w-1))\,dy.
\]
The second derivative in frequency is bounded by \(2(3/\exp(1))^3/(3s_{\min}^3)<1/s_{\min}^3\) using the third log moment and \(\int_0^1y^2dy=1/3\). The bound in \(\gamma\) is a quarter of that. The second derivative in \(q\) costs at most \(Q/(1-s_{\max})\). This avoids separately bounding a small numerator and a nearly singular factor.

On \(0\le\eta\le128\) the tree enforces the charged floors and \(L_0\ge-B\). For the dipole test it also enforces \(L_0+2L_2\ge-B\). A lower bound for the adverse symbol gives an upper bound \(b\) for its negative part. For (5) integrate the increasing transform \(b/(1-h_0b)\) by upper sums, checking its denominator. For rows integrate \(b\) itself. On a frequency split add the two areas. On a parameter split take their maximum. This controls every parameter without requiring a common maximizing parameter at different frequencies. Even-only rows use no area. Every box uses exact rational endpoints.

\subclause{S7f}{Omitted frequencies and degrees}

For \(j=0,1,2\), \(|\eta|\ge128\), strip.tail bounds the gains by their primitive moduli. The recurrence shifts the first gamma argument twice. The two resulting gamma pairs after the shifts start to the right of the centered pair for \(H_j\). Consequently the residual modulus in \(W_j/H_j\) is at least one by the digamma half-plane bound of \hyperref[S3]{S3}. Its phase is bounded by \(\pi\gamma/4\), since the two imaginary digamma terms have opposite signs and modulus at most \(\pi/2\). Each rational recurrence factor changes the phase by at most \(\gamma/|\eta|\), by integrating along a horizontal segment. A factor with \(y=|j+2i-s|,\ i=0,1\), has modulus at least one if \(j+2i<s\) and otherwise at least
\[
 \sqrt{((y-\gamma)_+^2+128^2)/(y^2+128^2)} .
\]
For the positive degrees \(H_j\ge1\), since the leftmost real part is at least 1 and \(\psi(1)>-\log2\). Degree zero has a positive tail. For the odd joint loss the tail of degree two is \textbf{positive} as well. This last detail is important when its finite-range floor is negative.

For \(j\ge3\) set \(u=(j-\sigma)/2,\ v=(j+3+\sigma)/2\). Use the ratio modulus lower bound \(E\) at zero frequency, the first degree in the group and the largest \(\gamma\) in the row. The log-modulus integral in \hyperref[S3]{S3} applies since \(s+\gamma<2\). It gives this bound with fixed displacement \(3/4+\sigma/2\). The following phase bound applies since \(v-u=1.5+\sigma<3\). It telescopes the imaginary digamma series at displacement three, giving
\[
 \theta\le\frac{\gamma_{\max}}4\sum_{k=0}^2
                  (u-\gamma_{\max}/4+k)^{-1}.
\]
For \(|\eta|\ge128\) the same sum of three Euler terms is at most \(3/(|\eta|/2)\) before integration, giving the smaller phase \(3\gamma_{\max}/128\). For degrees three and four in advance and front the bound for \(|W_j|\) there uses the real digammas at \(u-\gamma_{\max}/4+i64,\ v-\gamma_{\max}/4+i64\). Monotonicity in \(|\Im|\) by the Euler sum and in real part on \(\Re\ge1/2\) gives this lower bound on the integrand. The code verifies positivity of \(\log2\) plus half their sum before multiplying by \(\gamma_{\min}\). For the rows group at degrees three and four, and in every group at \(j\ge5\), use zero frequency and the smallest power and starting degree. The derivative of the log modulus in power there is positive since the program checks positivity of \(\log2+[\psi(u-\gamma_{\max}/4)+\psi(v-\gamma_{\max}/4)]/2\), a lower bound from the symmetric integral.

At degrees three and four and \(|\eta|\ge128\), the primitive terms are bounded by replacing the denominators \(|w+2+k|\) by 128 and using \(1+(1-q)^{s+2+k}\) for the numerator when the exponent is positive. For the weighted negative powers with \(k=-3,-4\) use \((1-q)^{-k}+(1-q)^{s+2}\) before bounding. The second-gain bounds are \(2\sqrt{1+(s_{\max}/128)^2}/128\) and \(2/128\), respectively. For all \(j\ge5\) use strip.gains at the lower rounded exponent, with the Legendre envelopes and signed second gain recurrence of \hyperref[S4]{S4} and \hyperref[S4]{S4}. The recurrence ratios have modulus below one for \(s>0\), and the base estimates use \(|w-1|\le |w+2|\) and the elementary product bound of \hyperref[S4]{S4}, still valid for the smaller \(s\). Thus a bound \(U\) on the absolute gain and a lower bound \(W\) on \(|W_j|\) yield the checked positive floor \(W(\cos\theta-U-P/E)\).

\subclause{S7g}{One-dimensional bounds}

The dipole integral uses the direct upper sums of \hyperref[S6]{S6}, substituting the current floors. On \(2^{-20}\le x\le2^{14}\) a uniform mesh in \(\log_2 x\) and the one positive critical point of \(\psi\) suffice. The maximum is charged once in addition to the larger endpoint on each bin, with the factor \(1/2\) converting \(\log x\) to log radius. The two outside regions have zero excess by direct bounds.

For the first rows the Schur complement is exactly that in \hyperref[S5c]{S5c} using the matrix in cert.gram. On front we improve its \(r\ge64\) tail. Ignore removal of the mean for an upper matrix bound. In this larger Gram matrix \(K_{00}\le1/2+1/(4r)\). Let \(v=(K_{01},K_{02})\). With \(t=2r\), the oscillatory moments of degrees 0 through 2 give
\[
 |v_1|\le \frac{\sqrt3}{2t}(1+1/t),\qquad
 |v_2|\le \frac{\sqrt5}{4t}(2+6(1+1/t)/t).
\]
These follow by integrating the first two Legendre polynomials against sine or cosine. In particular \(\|v\|\le1/r\). The lower block in the Schur complement is bounded below by \(1/2-17/(4r)\) times the identity by \hyperref[S5b]{S5b}. Hence
\[
 R\le\tfrac12+\frac1{4r}+\frac{1}{r^2(1/2-17/(4r))}
 \le\tfrac12+\frac{.29}{r}.
\]
Using the larger matrix to test positive semidefiniteness is sufficient. This makes the tail of \(d_* E\) at most \(-2\log(1-.58/64)\) in place of the earlier \(-2\log(1-17/128)\). The front implementation also halves the interior mesh relative to each ordinary run.

In the telescoping estimate each of the three Euler terms
\(y/((u-\gamma_{\max}/4+i)^2+y^2)\), \(i=0,1,2\), is bounded
by \(1/[2(u-\gamma_{\max}/4+i)]\) or \(1/y\), with \(y=|\eta|/2\).
The degrees three and four tail formulas use
\(|(w-1)(w+1)|\le |(w+2)(w+4)|\) for the second gain in degree four.
When using the direct positive sums for the combined dipole loss,
omit \(2b'\) from the constant term of \hyperref[S6]{S6} as specified in \hyperref[S7c]{S7c}.
The program \nolinkurl{relax.py} uses the unweighted area. The programs
\nolinkurl{divided.py} and \nolinkurl{edge.py} use (5), and set
\(d_4=\max(d_*,7B/18)+1/32\) rounded outwards for even-only rows.
For all three programs the low-degree tail is required strictly
positive before multiplying by \(H_j\ge1\), even when \(a_2<0\).

\clause{S8}{The upper rectangle}

Here \(.82\le q\le.88,\ .90\le\gamma\le1\). All numerical inequalities
are justified in \hyperref[S8c]{S8c} below.

\subclause{S8a}{The two parities on complete histories}

\paragraph{1. Cost of normalization.}

Use the moment of order \(k=1.53\). The pair estimate (2) of \hyperref[S7a]{S7a} with \(a=.2378,\ m=.0800\) gives
\[
 A_k(F)\le 2^{\gamma-1}U(\gamma)m_\gamma(F),\qquad
 U(\gamma)<.159,\qquad 2^{\gamma-1}U(\gamma)<.158.
\]
Here \(U\) is the maximum of \(z^{\gamma/2}(a-mz)\) over \([0,1]\). The first bound on \(U\) follows at .9. The second follows at 1 since the maximizer stays above \(1/4\). No radial symmetry of \(F\) is used. For the odd input \(O=(F-F^-)/2\), the partner is \(P_F=(F+F^-)/2\). For the even input \(J=P_F-\mathcal RF\), after removal of \(O\), the partner is the equal mixture of \(P_F\) and \(\mathcal RF\). Both have the same speed law as \(F\). The asymmetry between these two equations is useful.

\paragraph{2. A weighted inequality for several adverse multipliers.}

We use the fixed-partner translated representation of \hyperref[S7c]{S7c}. Project onto one azimuthal order about the partner axis, with the usual complex harmonics. Parity is imposed before translation. Let \(u(t)\) be the unshifted angular input in this azimuth, \(f=e^{ir\mu}u\) with \(r=|z|e^t\), and \(f_j\) its translated scalar coefficient at degree \(j\). Keep only admissible degrees \(j\) in the azimuth. Suppose the charged multipliers \(L_j=M_j-PH_j\) satisfy
\[
 L_j(\eta)\ge a_j-b_j(\eta),\qquad
 Q(u)=\sum_j a_j|f_j|^2,\qquad a_j>0 .
\]
The functions \(b_j\) are nonnegative, even and zero except on a finite set of degrees \(S\). Take a positive diagonal matrix \(G=\operatorname{diag}(g_j)_{j\in S}\) with \(g_j\sup b_j<1\). Let
\[
 \frac1\pi\int_0^\infty\frac{b_j(\eta)}{1-g_j b_j(\eta)}\,d\eta\le A_j,\qquad
 \mathcal A=\operatorname{diag}(A_j)_{j\in S},\qquad A_j>0.
\]
Assume that for each \(r>0\) and coefficient vector \(v\)
\[
 \left|\sum_{j\in S}\overline{v_j} f_j\right|^2
 \le Q(u)\,v^*(G+c(r)\mathcal A^{-1})v,\qquad
 c\ge0,\quad\int_0^\infty c(r)\,\frac{dr}{r}<1.                         \tag{1}
\]
Then \(\sum_{j\in S}\int b_j|\mathcal F_t f_j|^2\le\int Q\,dt\). Indeed take arbitrary unit vector functions \(w=(w_j)\) of total squared \(L^2\)-norm one in frequency and \(v_j=\mathcal F_t^{-1}(\sqrt{b_j}w_j)\). Cauchy--Schwarz in frequency gives
\[
  \|v_j\|_\infty^2\le A_j\int(1-g_j b_j)|w_j|^2 .
\]
By Plancherel the integrated \(G\)-term is \(\sum_j\int g_j b_j|w_j|^2\). The integrated correction in (1) is bounded by the complementary sum, since \(dt=dr/r\) at nonzero partner speed. Integrate the unsquared pairing using (1) and Cauchy--Schwarz in time, then take the supremum over \(w\). This proves the asserted estimate. In particular only the largest eigenvalue of the weighted matrix excess is integrated. Simultaneously taking worst values for the two adverse multipliers before using the time constraint would lose this estimate.

\paragraph{3. Odd comparison at each partner.}

Choose \(\sigma=1.28,\ P=.159\sigma\), and
\[
 (a_0,a_1,a_2)=(.65,.135,.10),\qquad a_{j\ge3}=d=.81,\qquad
 S=\{0,2\},\quad b_j=(a_j-L_j)_+\quad(j\in S).
\]
Restrict \(S\) to the degrees present in the azimuth. The lower bounds \(L_j\ge a_j\) for \(j\notin S\) and \(L_0>-.55,\ L_2>-.38\) hold at every frequency. For \(g_j=(d+a_j)^{-1}\) the integral bounds have \(A_0=.72,\ A_2=.15\). Degree two can carry a negative charged coefficient. Since only odd inputs are tested, both adverse components vanish at zero partner. They are absent also when the absolute azimuthal order exceeds two.

Here is the matrix in (1). At fixed \(r\), let \(T\) send \(u\) to the vector of its translated coefficients at degrees at most two in the azimuth. Write \(K=TT^*\) and \(D=\operatorname{diag}(d-a_j)\) on these degrees. Then
\[
 Q(u)=d\|u\|^2-\langle Tu,D Tu\rangle,\qquad
 C(K)=T(dI-T^*DT)^{-1}T^*=(dI-KD)^{-1}K.
\]
Indeed \(\|T\|\le1\) and \(0\le D<dI\). This calculation uses no inverse of \(K\). The smallest matrix in the pointwise dual bound in (1) is the principal submatrix \(C(K)_{SS}\). For a common positive definite matrix \(B\), the bound \(C(K)_{SS}\preceq B\) is equivalent to
\[
 K\preceq d\big(D+\iota_S B^{-1}\iota_S^*\big)^{-1},                 \tag{2}
\]
where \(\iota_S\) is coordinate inclusion. This follows by comparing the squared norms of \((D+\iota_S B^{-1}\iota_S^*)^{1/2}T\) and its adjoint. All omitted degrees have positive cost \(d\). The same equivalence holds for any positive semidefinite upper matrix \(K_+\) satisfying \(dI-D^{1/2}K_+D^{1/2}>0\), by factoring \(K_+\). Thus a single value of \(c\) that works for the two padded endpoint matrices in (2) also works for their chord. This avoids interpolating a matrix inverse.

For each such endpoint take
\[
 c=\max\big(0,\lambda_{\max}(\mathcal A^{1/2}(C(K_+)_{SS}-G)\mathcal A^{1/2})\big).
\]
The two endpoint costs are bounded by their maximum. Including both tails, each of the three integral upper bounds is strictly below one. The enclosures of the whole phase line and the two frequency integrals are in \hyperref[S8c]{S8c}. Conjugate azimuths have the same real Gram matrix after constant phase choices.

\hyperref[S8a]{S8a}, part 2, Plancherel and summation now yield
\[
 D_z(O)\ge1.28\cdot.159\, I_z(O).
\]
Integrate against \(P_F\) and use \(\nu_{P_F}\ge2^{\gamma-1}m_\gamma(F)\). Together with part 1 of \hyperref[S8a]{S8a} the resulting coefficient of \(\mathcal B_p(O)\) strictly exceeds \(1.28 A_k(F)\) by a constant times \(m_\gamma(F)\).

\paragraph{4. Even comparison and the original target.}

Set \(\sigma=1.05,\ P=.050\sigma\) for the fixed partner. The charged floors in degrees \(1,2,\ge3\) are \(.250,.120,1.350\). Degree zero has \(L_0>-1.22\). Use the single adverse estimate \hyperref[S7c]{S7c}, (5) with \(b=(-L_0)_+,\ h_0=1/1.35\). The upper bound on the weighted frequency integral divided by \(\pi\) is 2, and the phase excess integral is below .5 on even inputs with zero spherical mean. This gives \(D_z(J)\ge.0525 I_z(J)\) at every partner. In the radial half of the partner use \hyperref[S8b]{S8b} (1) at this same \(\sigma\). After averaging over the speed law of \(F\), discarding the extra \(N\)-term, and passing to measures by the common translated identity, the half-derivative collision dissipation is at least
\[
  \tfrac12\left(.0525\,2^{\gamma-1}+.293\right)m_\gamma(F)\mathcal B_p(J).
\]
The coefficient is at least \((.0525\,2^{-.1}+.293)/2>1.05\cdot.158\), so part 1 of \hyperref[S8a]{S8a} gives a strict excess over \(1.05 A_k(F)\mathcal B_p(J)\). The speed estimate uses the radial half present in the exact polarized equation. It requires no assumed closeness to symmetry.

\subclause{S8b}{Spherical partners}

\paragraph{1. A fixed-speed estimate.}

Let \(U_R\) be uniform probability on the sphere of speed \(R\ge0\), interpreted as the origin at zero. Use \(\sigma=s+\gamma/2,\ p=2\sigma\), the signed tests \(H\), and the forms \(\mathcal B_p,I_z,D_z\) of \hyperref[S7c]{S7c}. For a smooth compact test write
\[
 h_\ell(t,n)=e^{-(s+\gamma)t}\Pi_\ell[\widehat H(e^t\cdot)]\,(n),\qquad
 r=R e^t,\qquad N=\sum_{\ell\ge1}\int_{\mathbb R}\|h_\ell(t)\|^2\,dt.
\]
Here \(\Pi_\ell\) denotes orthogonal projection on the spherical harmonics of degree \(\ell\) with ordinary area measure. The degree zero input vanishes. The two moment cancellations and \(s+\gamma<2\) give \(N<\infty\). For these tests,
\[
 \sum_{\ell\ge1}\int r^\gamma\|h_\ell(t)\|^2\,dt=R^\gamma\mathcal B_p(H).
\]
With some \(\epsilon>0\) we claim
\[
 \int D_z(H)\,dU_R(z)\ \ge\ .293 R^\gamma\mathcal B_p(H)+\epsilon N.       \tag{1}
\]
The following rows specify the required parities and the constants used in the proof.

\begin{center}\small\tabfit{\begin{tabular}{@{}llll@{}}\toprule
Use & \(\sigma\) & Inputs & \(a_0,a_1,a_2,a_3,a_4,a_5\)\\\midrule
Late & .85 & Both & \(-2.66,.235,.30,1.68,2.80,1.78\)\\
Entrance & 1.05 & Even & \(-1.20,.340,.26,1.54,2.80,1.76\)\\
\bottomrule\end{tabular}}\end{center}

For \(j\ge6\) put \(a_j=.45[j(j+1)]^{h}\) where \(h=\gamma/2\). The uncharged multiplier satisfies \(M_j(\eta)\ge a_j\) for every real \(\eta\). Notice that the right side proportional to \(R^\gamma\) vanishes at a zero partner.

\paragraph{2. The adverse dipole contribution.}

Write \(J_m\) for the spherical Bessel function of order \(m\) and \(P_\ell P_m=\sum_j c_{\ell m j}P_j\) for the product of Legendre polynomials normalized at one. The coefficients are nonnegative and sum to one by the positive kernel argument in \hyperref[S6]{S6} \S{}1. The two-radius phase identity \hyperref[S7d]{S7d} expresses the left side of (1) as
\[
 \sum_{\ell\ge1,m\ge0}\int (2m+1)\sum_j c_{\ell m j}M_j(\eta)
          \big\|\mathcal F_t[J_m(r)h_\ell(t)]\,(\eta)\big\|^2\,d\eta ,
\]
where \(\mathcal F_t\) is unitary. The absolute estimate in \hyperref[S7d]{S7d} applies with the exponents here by \hyperref[S7c]{S7c}. It justifies separating the two signs as in \hyperref[S7d]{S7d}.

Set \(T_{\ell m}=(2m+1)\sum_j c_{\ell m j}a_j\), replacing \(T_{11}\) by \(3\) in the late row. Define
\[
 Q_\ell(r)=\sum_{m\ge0}T_{\ell m}J_m(r)^2-.293 r^\gamma .
\]
The bounds in part 3 of \hyperref[S8b]{S8b} and \hyperref[S8c]{S8c} give
\[
  \inf_{\ell,r}Q_\ell(r)>0,\qquad
  E=\int_0^\infty\frac{J_1(r)^2}{Q_1(r)}\,\frac{dr}{r}<1.14                  \tag{2}
\]
for the indicated input degrees, with the integral needed only in the late row. The replacement costs at most the multiplier
\[
 b(\eta)=(3-M_0(\eta)-2M_2(\eta))_+,\qquad
 A=\int_0^\infty b(\eta)\,d\eta<2.75
\]
on \(\mathcal F_t[J_1 h_1]\), since \(P_1^2=(P_0+2P_2)/3\). Apply Plancherel to the constant coefficients. For \(R>0\), Fourier Cauchy--Schwarz with weight \(Q_1\) bounds the squared transform pointwise by \(E\int Q_1\|h_1\|^2\,dt/(2\pi)\). Hence the integral loss is at most \(AE/\pi\) times this available quadratic integral. We have \(2.75\cdot1.14<\pi\). For \(R=0\) the loss is zero. This proves (1), with the strict minimum in (2) reduced by at most the indicated fraction. For even input there is no dipole.

\paragraph{3. Uniform bounds on the two infinite tails.}

Choose an integer \(m\) with probability \((2m+1)J_m(r)^2\), and then \(j\) with conditional probabilities \(c_{\ell m j}\). Write \(Y=j(j+1),\ L=\ell(\ell+1),\ B=2r^2/3\). The generating identity is
\[
 \mathbb E P_j(u)=P_\ell(u)\operatorname{sinc}(r\sqrt{2-2u}).
\]
It follows from the addition formula for the two plane waves with equal radii. At \(u=1\) it gives total mass one. At fixed \(r\), integration by parts in the plane wave representation using Rodrigues' formula gives \(|J_m(r)|\le (r/2)^m/m!\). This justifies the two derivatives at one, since \(j\le\ell+m\) and the derivatives grow at most polynomially. Using \(P'_j(1)=Y/2\) and \(P''_j(1)=Y(Y-2)/8\) gives
\[
 \mathbb E Y=L+B,\qquad \mathbb E Y^2=L^2+4LB+6B^2/5+2B .
\]
Jensen for \(x^{h-1}\) under the \(Y\)-tilted probability gives
\[
 \mathbb E Y^h\ge(\mathbb E Y)^{2-h}/(\mathbb E Y^2)^{1-h}.                 \tag{3}
\]
For positive \(j\) both rows have \(a_j\ge .45Y^h-.86\). By orthogonality \(\Pr(j=0)=J_\ell^2\le1/(2\ell+1)\). For \(\ell\ge2\) the total subtraction from \(.45\mathbb E Y^h\) is at most \(.86+(|a_0|-.86)/5\le1.22\). For \(\ell=1\) the replacement increases the sum by \((3+2.66-.60)J_1^2\), so subtraction of .86 suffices.

For \(r\ge56\), put \(x=L/B\). The positive quadratic remainder test in \hyperref[S8c]{S8c} gives
\[
 1.2+4x+x^2+3/56^2\le1.25(1+x)^{2.8}.
\]
Since \((2-h)/(1-h)\ge2.8\), (3) gives \(\mathbb E Y^h\ge(2/3)^h(.8)^{1-h}r^\gamma>.728r^\gamma\). Thus \(Q_\ell\ge(.45\cdot.728-.293)56^{.9}-1.22>0\), with \(Q_1>.40\) from the smaller subtraction. For \(\ell\ge60,\ r\le56\), one has \(L\ge3660\), so \(\mathbb E Y^2\le1.6(\mathbb E Y)^2\) by the quadratic test in \(B/L\). Then \(\mathbb E Y^h>.77 L^h\), giving \(Q_\ell\ge(.45\cdot.77-.293)60^{.9}-1.22>0\). The remaining compact region \(0\le r\le56,\ 1\le\ell<60\) is enclosed directly, dropping only nonnegative terms.

\paragraph{4. Late partners and the endpoint rate.}

For the steady \(\Phi\), use (2) of \hyperref[S7a]{S7a} with \(k=1.53,\ a=.2378,\ m=.0800\). As checked in \hyperref[S8c]{S8c},
\[
 \lambda(\Phi)=A_k(\Phi)\le .158m_\gamma(\Phi),\qquad
 (\sigma+\gamma)\lambda(\Phi)\le .29230m_\gamma(\Phi)
\]

for \(\sigma=.85\). Thus (1) has strict slack in the rate required
at the radial steady. The passage to late partners is recorded in \hyperref[S12]{S12}.

\subclause{S8c}{Finite comparisons}

\paragraph{1. Input cover and moment comparison.}

Take \(q\in[.820,.880]\) in 12 closed strips of width .005. All multiplier tests cover \(\gamma\in[.90,1]\) in each strip. The phase tests after replacing multipliers by their floors need no \(q\) subdivision. For those involving \(\gamma\), take four closed bands of width .025. The pair inequality of \hyperref[S7a]{S7a} uses \(q\in[.820,1],\ k=1.53,\ a=.2378,\ m=.08,\ c=.037185\), in the notation of \hyperref[S7b]{S7b}. This extra test uses the arguments of \hyperref[S7b]{S7b} in the pairs stage. The scalar coefficient checks appear in the two symbol scripts below. The maximum of \(z^{\gamma/2}(.2378-.08z)\) occurs at \(\gamma\cdot.2378/[(2+\gamma).08]\) on this entire band.

\paragraph{2. Multiplier enclosures.}

All four tests use \nolinkurl{edge.py} for the low-degree boxes and the omitted ranges in \hyperref[S7e]{S7e}--\hyperref[S7f]{S7f}. Each process has a single value of \(\sigma\). The scripts check \(q^{-2}<2\), all real exponent conditions and the logarithmic curvature bound on their own ranges. The formulas for the lower degrees in \hyperref[S7e]{S7e} apply down to this value of \(q\). The fixed-partner columns subtract \(P H_j\), with \(P=\sigma C\) in the table.

\begin{center}\small\tabfit{\begin{tabular}{@{}lllll@{}}\toprule
Test & \(\sigma\) & \(C\) & Floors for \(j=0,1,2,3,4\) & Checker\\\midrule
Late radial & .85 & 0 & \(-2.66,.235,.30,1.68,2.80\) & \nolinkurl{wide_symbol.py}\\
Even radial & 1.05 & 0 & \(-1.20,.340,.26,1.54,2.80\) & \nolinkurl{even_symbol.py}\\
Odd fixed & 1.28 & .159 & \(-.55,.135,-.38,.81,.81\) & \nolinkurl{pair_symbol.py}, argument 1\\
Even fixed & 1.05 & .050 & \(-1.22,.250,.120,1.35,1.35\) & \nolinkurl{pair_symbol.py}, argument 0\\
\bottomrule\end{tabular}}\end{center}

In the fixed rows the degree-three floor covers all larger degrees by the grouped estimates. For the radial rows the degree-five floor is respectively 1.78 or 1.76. For each \(j=5,\ldots,63\) and \(\gamma_0=.90,.91,\ldots,.99\) use the minimum of \(|W_j|\) at zero frequency and \(\gamma_0\), verifying positive power derivative by the two real digamma lower bounds in \hyperref[S7f]{S7f}. Use the upper phase from the three Euler terms with \(\gamma_{\max}=1\). The gain bound \(U_j\) is strip.gains at the minimum real exponent .35 or .55, with 2,048 subintervals. The elementary recurrence and Legendre envelope of \hyperref[S7f]{S7f} apply. Compare \(|W_j|_{\min}(\cos\theta-U_{\min(j,13)})\) with the required floor at \(\gamma_0+.01\).

For \(j\ge64\), write \(b=\sigma+.5\). The left real argument in the gamma quotient is at least \((j-b)/2\), the right at least \((j+1)/2\). For \(x>0\), \(\psi(x)\ge\log x-1/x\) follows by bounding the Euler sum for \(\psi(x+1)\) by the integral of \(1/(x+t)\). The real digamma grows with absolute imaginary part by the same sum. Integrating these bounds over the gamma increments gives
\[
 \frac{|W_j|}{[j(j+1)]^{\gamma/2}}
 \ge\sqrt{1-b/64}\exp\{-1/(64-b)-1/64\}.
\]
Use \(\theta\le3/[2(64-b)]\) and \(U_{13}\) to verify the factor .45 in \hyperref[S8b]{S8b}. The uniform positive ratio to \(H_j\) outside a compact set also follows from \hyperref[S7d]{S7d}.

At \(|\eta|\ge128\) each symbol needed for an adverse integral exceeds one. For this stronger claim multiply the lower ratio from strip.tail by
\[
 \exp\left(.9\{\log2+\Re\psi((2j+3)/4-1/4+64i)\}\right)
\]
as a lower bound on \(H_j\), using monotonicity on \(\Re\ge1/2\) and checking the sign. For the late dipole this gives \(M_0+2M_2>3\). On the compact interval, the integrals are computed by sums over frequency intervals and maxima over parameter children as in \hyperref[S7e]{S7e}. All frequencies in \([0,128]\) are checked for the individual floors, even where the integrand vanishes. The late radial integral in \hyperref[S8b]{S8b} uses the positive part with no denominator. The two fixed rows use \(b_j/(1-g_jb_j)\) for the specified losses with strictly positive denominators. For the even row \(g_0=1/1.35\).

\paragraph{3. Phase bounds at a radial partner.}

\nolinkurl{wide_radius.py} and \nolinkurl{even_radius.py} implement \hyperref[S8b]{S8b} \S{}\S{}2--3. The two elementary inequalities for the omitted region reduce to positivity for \(x\ge0\) of
\[
 1.25(1+2.8x+2.8\cdot1.8 x^2/2)-(1.2+4x+x^2+3/56^2),\qquad
 1.6(1+x)^2-(1+(4+2/3660)x+1.2x^2).
\]
The leading terms are positive and both discriminants are negative. The first polynomial uses the nonnegative third derivative of \((1+x)^{2.8}\). The other tail inequalities and low-degree penalties are checked directly.

For each retained \(\ell\) multiply \(P_\ell P_m\) by the Legendre three-term recurrence in \(m\), using the exact rational expansion of \(uP_j(u)\). Verify nonnegativity and unit sum of the resulting coefficients at each step. Use \(m<80\) at 112 bits. For omitted \(m\), \(m>\ell\) eliminates \(j=0\), leaving nonnegative costs. For \(j\ge6\) use the lower power endpoint in the positive floor. The negative charge on a radius interval ending at \(r_+\) uses \(r_+^{\gamma_{\min}}\) below 1 and \(r_+^{\gamma_{\max}}\) otherwise.

Compute \(J_m(r)=\sqrt{\pi/(2r)}J^{\rm cyl}_{m+1/2}(r)\) at rational endpoints with its exact value at zero. The plane-wave integral with \(|P_m|\le1\) gives \(|J_m''|\le1/3\). Pad the endpoint hull by \(\Delta^2/24\) on a radius interval of length \(\Delta\). The initial step is \(1/64\). Multiply lower or upper squared endpoints by the signed coefficient floors according to sign. This bounds all \(Q_\ell\) in (2) of \hyperref[S8b]{S8b} from below. For the late dipole integral use the upper squared value of \(J_1\), the lower bound on \(Q_1\) and the log width. On the initial interval use \(|J_1(r)|\le r/3\) from the plane-wave integral. Above 56, \(|J_1|\le2/r\) and \(Q_1>.40\) give an additional upper bound \(2/(56^2\cdot.40)\).

\paragraph{4. Fixed direction and the two adverse degrees.}

\nolinkurl{paired_projection.py} implements (1)--(2) of \hyperref[S8a]{S8a}. For azimuth zero the entries come from the exact trigonometric moments of \hyperref[S5b]{S5b} and joint.vertex. For absolute azimuth one use the two real columns
\[
 \sqrt{3/2}\sqrt{1-\mu^2}\cos(r\mu),\qquad
 \sqrt{15/2}\,\mu\sqrt{1-\mu^2}\sin(r\mu).
\]
For absolute azimuth two use \(\sqrt{15/8}(1-\mu^2)\sin(r\mu)\). These are obtained by restricting to odd unshifted inputs, up to constant phases, with normalized latitude \(d\mu/2\). In particular their product integrals reduce to the same five oscillatory moments at \(2r\). This angular normalization multiplies the entire comparison by a common constant if ordinary area is used.

For \(r\le1/16\) each adverse projected column has squared norm at most \(r^2\) since it carries a sine factor. Thus the sum of both squared outputs is bounded by \(2r^2\|u\|^2\), paid by the constant \(G\) in (1) because \(2/16^2<.10\min g_j\). On \([1/16,256]\) the phase projection satisfies \(\|K''\|\le4\) as in \hyperref[S5c]{S5c}. Add half the squared cell width to each endpoint diagonal for an upper chord. The four subranges ending at \(4,16,64,256\) have respective widths \(2^{-8},2^{-7},2^{-5},2^{-4}\) at 112 bits. Each maximum of the two endpoint bounds is integrated with the exact log width.

For clarity, at absolute azimuth zero write the upper Gram entries as \(x,p,q,y,z,w\) in row-major upper triangular order, as local variables only. Eliminate degree one with \(k=(d-a_1)/(d-(d-a_1)y)\). The resulting matrix is
\[
 S_0=\frac1d\begin{pmatrix}x+kp^2&q+kpz\\ q+kpz&w+kz^2\end{pmatrix}
 =\begin{pmatrix}X&Q\\Q&W\end{pmatrix}.
\]
With \(D_0=XW-Q^2,\ a=a_0,\ b=a_2\), the needed inverse expression in \hyperref[S8a]{S8a} is
\[
 C(K)_{SS}=
 \frac1{1+(a-d)X+(b-d)W+(a-d)(b-d)D_0}
 \begin{pmatrix}X+(b-d)D_0&Q\\Q&W+(a-d)D_0\end{pmatrix}.
\]
This follows by two successive low-rank updates or direct multiplication by \(dI-KD\). Check positivity of the first pivot, \(1+(a-d)X\), and the final denominator. This is the positive definiteness test in (2) of \hyperref[S8a]{S8a}. The analogous scalar update after degree one handles the other two azimuths. The largest eigenvalue in \hyperref[S8a]{S8a} is evaluated by the two-by-two quadratic formula.

For \(r\ge256\), \(K\preceq(1/2+k/r)I\) with \(k=17/4\) for azimuth zero by \hyperref[S5b]{S5b} and \(k=12\) otherwise. Indeed the moments of degrees zero through four at \(2r\) are bounded by \(1/(2r)\) at zero degree and \(2/(2r)\) otherwise by integration by parts. Inserting these in the other columns above gives row sums of the oscillatory part below \(12/r\). Using (2) of \hyperref[S8a]{S8a} with this scalar upper bound yields for each adverse coordinate a correction bounded by
\[
 \frac{4dk A_j}{(d+a_j)^2(1-2k/256)}\,\frac1r.
\]
Take the maximum coefficient before integrating, giving that maximum divided by 256. The even fixed-partner test uses the previous single-phase excess of \hyperref[S7g]{S7g} for even inputs.

\clause{S9}{Odd components at intermediate powers}

\subclause{S9a}{Retaining the incoming angle}

\paragraph{1. Statement.}

Use the collision law and the notation of \hyperref[S7a]{S7a}. Let \(3/2\le k<2,\ 0<\gamma\le.90,\ a>m>0,\ m/(a-m)\le.51\). Suppose every pair of speeds scaled to \(r+l=2\), \(r\ge l\), satisfies
\[
 \Delta\le kW t(a-mz),\quad
 W=rl(r^{k-1}+l^{k-1}),\quad t=(1-u)/2,\quad
 z=d^2+(1-d^2)t,\quad d=(r-l)/2,                                    \tag{1}
\]
where \(u\) is the incoming angular cosine. Here \(\Delta\) is the expected decrease of the sum of the two \(k\)-powers. Let \(F\) be a centered probability of positive finite second moment and finite \(k+\gamma\) moment, and \(P_F=(F+F^-)/2\). Then
\[
 \boxed{\displaystyle
 A_k(F)=-\frac{\langle |v|^k,Q(F,F)\rangle}{k m_k(F)}
 \le (a-m)\inf_y\int |v-y|^\gamma\,dP_F(v).}                            \tag{2}
\]
One may replace \(P_F\) by \((P_F+\mathcal RF)/2\), by averaging its frequency over rotations. This conclusion is specific to these partners. An arbitrary even law with the same speed histogram need not preserve the transverse moment in part 3 of \hyperref[S9a]{S9a}.

\paragraph{2. A pair inequality retaining the incoming angle.}

Let \(h=\gamma/2,\ \delta=1-\gamma,\ \rho=2^\delta-1\). Set
\[
 A=r^kl^\gamma,\quad B=l^kr^\gamma,\quad B_0=A+B,\quad
 B_1=rl(r^{k+\gamma-2}+l^{k+\gamma-2}),\quad K=\min(A,B).
\]
For all physical incoming speeds, we claim
\[
 |v-w|^\gamma\Delta\le k\,2^{\gamma-1}(a-m)
 \big[B_0-u B_1+\rho K(1-u^2)\big].                                    \tag{3}
\]
Use continuity at a vanishing speed, with the \(B_1\)-product written with positive powers. It suffices to work with \(r=1+d,\ l=1-d>0\) by homogeneity. Write \(b=k-1\) and \(M_j=(r^j+l^j)/2\). Define
\[
 D=\frac{B_0+B_1}{2W}-1=M_{-\delta}-1,\qquad
 Z=\frac{B_0-B_1}{2W}=\frac{(r^b-l^b)(l^{-\delta}-r^{-\delta})}{2(r^b+l^b)},
 \qquad H=\frac{2K}{W}=\frac{l^b r^{-\delta}}{M_b}.
\]
The even binomial coefficients of the negative power give \(D\ge\delta(1+\delta)d^2/2\). By concavity \(M_b\le1\). Each of \(r^b-l^b\) and \(l^{-\delta}-r^{-\delta}\) is bounded below by \(2bd\) and \(2\delta d\), respectively, by averaging the convex positive derivative magnitudes on the symmetric interval. Thus \(Z\ge b\delta d^2\ge\delta d^2/2\). Also \(l^b\ge1-d,\ r^{-\delta}\ge1-\delta d\), giving \(H\ge1-(1+\delta)d\).

For \(0<t<1\) these bounds give
\[
 \begin{aligned}
 \frac{B_0-u B_1+\rho K(1-u^2)}{2Wt}
 &=1+(1-t)\left(\frac D{1-t}+\frac Zt+\rho H\right),\\
 \frac D{1-t}+\frac Zt+\rho H
 &\ge\delta(2+\delta/2)d^2+\rho(1-(1+\delta)d)\\
 &\ge\rho-\frac{\rho^2(1+\delta)^2}{4\delta(2+\delta/2)} .
 \end{aligned}
\]
The first inequality uses \(1/t+1/(1-t)\ge4\). For clarity, the last expression is at least \(.51-h\). To see this put \(x=\rho/\delta\), with \(.69+.23\delta\le x\le1\) by the exponential series and its chord. The function \(x-x^2(1+\delta)^2/(8+2\delta)\) is increasing on this range. Substitute \(x_0=.69+.23\delta\) and subtract \(.5+.01/\delta\). The result is concave on \([.1,1]\). Indeed \(x_0(1+\delta)\) is positive and convex, and its square divided by \(8+2\delta\) is convex by the quadratic perspective, which is increasing in the positive numerator argument. The endpoint values of the difference are strictly positive by rational substitution. This proves the claimed bound since \(\delta(.5+.01/\delta)=.51-h\).

Finally \(z^h(a-mz)\) is concave. Its tangent at one gives
\[
 z^h(a-mz)\le(a-m)\big[1+(m/(a-m)-h)(1-z)\big]
 \le(a-m)\big[1+(.51-h)(1-t)\big].
\]
The last step uses \(z\ge t\) and \(.51-h>0\). Combine with (1) and \(|v-w|^\gamma=2^\gamma z^h\), extending to \(t=0,1\) by continuity. This proves (3).

\paragraph{3. Integration against a centered law.}

For any unit vector \(e\), put \(P_v=\hat v\hat v^T,\ \hat v=v/|v|\) at positive speed, \(P_e=ee^T\) and \(b_e(v)=1-(\hat v\cdot e)^2\). Any unit direction can be chosen at zero. The identity
\[
 1-u^2=b_e(v)+b_e(w)-\langle P_v-P_e,P_w-P_e\rangle_{\rm F}
\]
is the polarization identity for rank-one projections. A pointwise absolute value estimate of the cross term would lose a factor. Instead, the speed kernel
\[
 K(r,l)=(rl)^\gamma\min(r^{k-\gamma},l^{k-\gamma})
 =\int_0^\infty r^\gamma{\bf1}_{x<r^{k-\gamma}}\,
                    l^\gamma{\bf1}_{x<l^{k-\gamma}}\,dx
\]
has a nonnegative quadratic form. Integrating the cross term with this kernel gives an integral of squared Frobenius norms. All exchanges are justified by \(K\le A,B\) and bounded projections. Hence
\[
 \iint K(1-u^2)\,dF(v)dF(w)
 \le 2m_k(F)\int |v|^\gamma b_e(v)\,dF(v).
\]
The \(uB_1\) term integrates to zero by centering, and \(B_0\) integrates to \(2m_k m_\gamma\). By (3) and the weak pair factor,
\[
 A_k(F)\le(a-m)2^{\gamma-1}\left(m_\gamma+\rho\int |v|^\gamma b_e(v)\,dF(v)\right). \tag{4}
\]

Choose \(e=y/|y|\) at a nonzero point \(y\). The function
\[
 x\mapsto\tfrac12[(r^2+|y|^2+2r|y|\sqrt x)^h+
                    (r^2+|y|^2-2r|y|\sqrt x)^h]
\]
is concave on \([0,1]\). All its positive-degree coefficients in the expansion in \(x\) are nonpositive by the binomial series, and the endpoint follows by continuity. Its value at zero is at least \(r^\gamma\). At one it is at least \(2^{\gamma-1}r^\gamma\) by subadditivity. The chord evaluated at \(x=(\hat v\cdot e)^2\) gives the lower bound \(2^{\gamma-1}r^\gamma(1+\rho b_e(v))\). At \(y=0\) the bound holds for every \(e\). The frequency of \(P_F\) thus dominates the right side of (4) after dividing by \(a-m\). This proves (2).

\paragraph{4. Six continuous scalar comparisons.}

Use the rows with \(k=1.53,\ c=.037185\) and the conventions in \hyperref[S7b]{S7b}. Each row is valid up to \(q=1\). Apply the smallest available coefficient. The upper bound concerns the instantaneous normalization cost per unit of frequency.

\begin{center}\small\tabfit{\begin{tabular}{@{}lllll@{}}\toprule
Lower \(q\) & Lower \(\alpha\) & \(a\) & \(m\) & \(a-m\)\\\midrule
.820 & .640 & .2372 & .0800 & .1572\\
.825 & .650 & .2330 & .0785 & .1545\\
.830 & .660 & .2285 & .0770 & .1515\\
.840 & .680 & .2180 & .0730 & .1450\\
.850 & .700 & .2100 & .0695 & .1405\\
.860 & .720 & .2010 & .0650 & .1360\\
\bottomrule\end{tabular}}\end{center}

\subclause{S9b}{Odd angular dissipation}

Take uniform spherical scattering in dimension three with
\[
 .820\le q=(1+\alpha)/2\le .880,\qquad .3355\le\gamma\le .900,
 \qquad \beta=q(1-q).
\]
Use energy one and zero momentum. Let \(F\) be a complete normalized limit trajectory satisfying the uniform moment assumptions of \hyperref[S0]{S0}. Write \(F^-\) for reflection, \(P_F=(F+F^-)/2\), \(O=(F-F^-)/2\) and \(\nu_D(x)=\int|x-z|^\gamma\,dD(z)\). Choose one closed parameter cell containing the actual parameters and keep that choice at \textbf{every} time. In particular there is no differentiation across a change of exponent or method.

For a real odd signed measure \(H\) of finite absolute fifth moment and zero momentum write \(\mathcal B_p(H)=\int |\widehat H|^2|\xi|^{-3-p}\,d\xi\). Let \(G_H\) be the unitary inverse transform of \(|\xi|^{-(3+p)/2}\widehat H\) and \(I_z(H)=\int|x-z|^\gamma |G_H(x)|^2\,dx\). The collision form \(D_z\) is incoming minus outgoing paired with the potential in the common translated identity. We seek
\[
                    D_z(H)\ge\sigma C I_z(H)\qquad(z\in\mathbb R^3),        \tag{1}
\]
where \(p=2\sigma\) and \(s=\sigma-\gamma/2\). The constant \(C\) is a dimensionless comparison with the minimum collision frequency. It includes any required factor of \(\beta\).

\subclause{S9c}{Choice of coefficient}

Take a rectangle from a power interval in \nolinkurl{odd/strips.txt} and a
\(q\)-interval of width .005 beginning at \(.820,.825,\ldots,.875\).
The program computes one \(C\) (an integer cost in ten-thousandths)
for this whole rectangle. Subdivide the power interval into cells
of length at most .01, with the additional cuts specified by 'cells'
in \nolinkurl{schedule.py}. All 744 resulting cells are checked by \nolinkurl{rates.py}
using \nolinkurl{ledger.py} against the actual coefficient passed to the symbol
routine. This direct check needs no optimality of the chosen coefficient.

\textbf{Complete history (313 rectangles).} Use
\[
 \lambda(F)=\tfrac14\beta\iint|v-w|^{2+\gamma}\,dF(v)dF(w).
\]

We use the sixteen extra rows given by the concatenation of
\(R\) in \nolinkurl{extra_price.py} and \(P\) in \nolinkurl{schedule.py}. Each has seven
entries in thousandths followed by a zero specifying the full cosine
range. The first four entries enclose \(q,\gamma\) and the next three
are \(c,b_*,P_*\) of \hyperref[S2]{S2} (3) with constant \(P_\gamma=P_*\).
The pairs stage verifies all sixteen with 'isopair.prove', thus using
\hyperref[S2]{S2} (4)--(5) at every translated speed ratio and direction.

For a parameter cell \([l,r]\times[b,g]\), take \(D,W\) returned by moment with the nonradial flag and upper power \(g\). These are the bounds of \hyperref[S2]{S2} using \hyperref[S1b]{S1b} with three covariance refinements. For the listed \(a>0\), put \(e_0=e^{-2a}, R_a=(D-e_0)/(1-e_0), \xi=a+\tfrac12\log R_a,\ t=\min(b,4/7)\). The program directly verifies
\[
 \begin{split}
 P_*\frac{1-e_0}{R_a-e_0}
 \max\left\{\frac{e^{t\xi}(e^{t\xi}-1)}t,\frac{e^{2b\xi}-1}{2b}\right\}
 +\frac{r(1-r)}2\,2^{b/2}e^{ag}&>c,\\
 C_H=\frac{l(1-l)}2 W^{g/2}e^{ag}&<C.
 \end{split}                                                         \tag{2}
\]
Under the supposition \(\nu_F(y)\le\exp(-ag)\), \hyperref[S2]{S2} (6)--(7) and the first inequality force uniformly positive derivative along the moving center \(y'=\lambda(F)y\). Indeed the frequency has a uniform positive lower bound from the tilted second moment. Following the center backwards the frequency would remain under the threshold and become negative. This is impossible. The drift bound and reflection then give \(\lambda(F)\le C_H\inf\nu_{P_F}\). Only this implication uses the full past to bound the coefficient.

\textbf{Moment comparison on 431 rectangles.} Let \(k=1.53,\ m_k=\int |v|^k\,dF,\ A_k=-\langle |v|^k,Q(F,F)\rangle/(k m_k)\). One uses a row with the requisite lower \(q\) in thousandths in \nolinkurl{transverse.txt}. The upper endpoint is one. We use \hyperref[S9a]{S9a} (2) for the actual reflected partner
\[
                      A_k\le C_T\inf\nu_{P_F},\qquad C_T<C.             \tag{3}
\]
The six values of \(C_T=a_{\rm pair}-m_{\rm pair}\) are .1572, .1545, .1515, .1450, .1405, .1360. Each satisfies \(m_{\rm pair}/C_T\le.51\). The speed-pair comparison uses the 128-bit interval test of \hyperref[S7b]{S7b}. Its transverse remainder is controlled by positivity of the kernel \((rl)^\gamma\min(r^{k-\gamma},l^{k-\gamma})\) as in \hyperref[S9a]{S9a}. This step depends on the direction distribution of \(P_F\).

The calculation starts from a trial positive \(a\) in thousandths,
then checks both inequalities in (2) on all history cells.
The moment cells instead check the strict rational comparisons in (3).

\paragraph{3. Fixed partner and frequency enclosure.}

For the ten rows of \nolinkurl{strips.txt}, use the following exact data. The columns after the power interval in the file are in thousandths. In the table the last two columns additionally report the rounded upper bounds at 112 bits for the two integrals in (4).

\begin{center}\small\tabfit{\begin{tabular}{@{}llllllll@{}}\toprule
Power interval & \(\sigma\) & \(a_1\) & \(d\) & \(a_0\) & \(a_2\) & \(A_0\) & \(A_2\)\\\midrule
.3355--.405 & 1.50 & .022 & .570 & .200 & .310 & .21088 & .08704\\
.405--.465 & 1.50 & .024 & .563 & .200 & .310 & .21224 & .12016\\
.465--.500 & 1.50 & .029 & .557 & .195 & .305 & .20287 & .14376\\
.500--.540 & 1.45 & .025 & .573 & .260 & .255 & .29389 & .12171\\
.540--.575 & 1.45 & .035 & .578 & .275 & .230 & .29671 & .12083\\
.575--.620 & 1.45 & .047 & .584 & .280 & .235 & .29729 & .14400\\
.620--.680 & 1.45 & .062 & .592 & .295 & .270 & .29040 & .20435\\
.680--.740 & 1.30 & .072 & .718 & .350 & .290 & .45114 & .15338\\
.740--.820 & 1.30 & .099 & .740 & .356 & .295 & .41601 & .18786\\
.820--.900 & 1.30 & .137 & .770 & .514 & .160 & .52821 & .13358\\
\bottomrule\end{tabular}}\end{center}

Here \(0<s<2,\ 1<s+\gamma<2,\ 2<p<4\). In the first seven rows \(s>1\), in the last three \(s<1\).

Write \(M_j,H_j\) for the real collision and positive spatial weight multipliers, \(L_j=M_j-\sigma C H_j\). The tests are
\[
\begin{gathered}
 L_1>a_1,\quad L_j>d\ (j\ge3),\quad L_0,L_2>-d,\\
 \frac1\pi\int_0^\infty\frac{b_j}{1-g_jb_j}\,d\eta<A_j,\quad
 b_j=(a_j-L_j)_+,\quad g_j=(d+a_j)^{-1}\quad(j=0,2).                 
\end{gathered}\tag{4}
\]
The last pair of strict pointwise bounds, compactness of the low-frequency interval and positivity at high frequencies ensure \(g_j\sup b_j<1\).

The symbol checker uses \nolinkurl{edge.py} and the derivations of \hyperref[S7e]{S7e}--\hyperref[S7f]{S7f} with these changes.

\point For \(0\le\eta\le128\) and \(j\le4\), use the exact gain primitives and one shift at \(j<2\). The shifted first argument has real part at least \((2-s-\gamma)/2>0\). In the logarithm of the gamma ratio, the checked sum of the four bounds \(x^{-1}+x^{-2}\) on trigamma is below 256. Thus the two pure curvature bounds are 64 and 16 for frequency and power. For the positive weight logarithm use 6 and 2 as before. The gain curvature calculation needs only \(0<s<2\) and \(q^{-2}<2\). Interpolate on each box by chords in the three variables successively, paying each pure second derivative times the squared width divided by eight.
\point For degree one through frequency one, use \(w=s+i\eta\) and \(d_1(w)/(1-w)=-\int_0^1 d_1'(1+t(w-1))\,dt\). The identity \(d_1(1)=0\) is momentum conservation. The bound on the second frequency derivative now uses \(\min(1,s_{\min})^{-3}\) since the segment runs to one. The power bound is one quarter of this. Divide the second \(q\) derivative bound for \(d_1\) by the distance of the whole real exponent interval to one. Reassemble \(d_1-\gamma d_1/(1-w)\) before multiplication. No row straddles the pole.
\point For degrees zero through two above frequency 128, the two-shift estimate of \hyperref[S7f]{S7f} and strip.tail gives a lower ratio to \(H_j\). The second shift places both gamma pairs to the right of the centered pair, since \(5/4-\sigma/2>0\). For a lower bound on \(H_j\) use \(\exp(b(\log 2+\Re\psi((2j+3)/4-1/4+64i)))\), with lower power endpoint \(b\). The digamma monotonicities on the half-plane of real part at least one half in \hyperref[S3]{S3} apply. The resulting product is checked above one.
\point For degrees three and four above frequency 128 and all frequencies in degrees at least five, use the three Euler terms in \hyperref[S7f]{S7f}. Indeed the two real arguments are separated by \(3/2+\sigma\le3\). Equality uses the same telescoping sum. The smallest unshifted real argument in degree three is \((3-s-\gamma)/2>1/2\). The modulus comparison and the high-frequency gain bounds of \hyperref[S7f]{S7f} apply. For degrees five and above, strip.gains bounds absolute first gains by Legendre envelopes and second gains by the smaller of their absolute integral bounds and the signed integral recurrence estimates. Rounding the lower real exponent down preserves the absolute bounds. In the recurrence the successive ratios have modulus below one for \(s>0\), and the base bounds decrease in \(s\). The incident mesh has 1,024 bins.
\point In each of 12 closed \(q\)-intervals use a single upper charge from \hyperref[S9c]{S9c}. The three-dimensional box tree starts by splitting the frequency interval to width at most \(1/4\). For a surviving positive loss it additionally requires frequency width at most \(1/64\) and power width at most \(1/128\). Each successful leaf uses the increasing transform in (4) with positive denominator. Add the two bounds after a frequency split, take their maximum after a parameter split. Take maxima over the twelve intervals, divide by \(\pi\) and verify the proposed rounded bounds in units of \(10^{-5}\) by strict ball comparisons.

\paragraph{4. Projecting both losses and returning to the flow.}

For a fixed partner of positive speed, let \(r=|z|e^t\) where \(t\) is log Fourier radius. Use \(a_j=d\) above degree two. In an azimuth let \(T\) be the projection onto the available degrees at most two after the phase \(e^{ir\mu}\), restricted to odd inputs. Set \(K=TT^*\) and \(D=\operatorname{diag}(d-a_j)\). The two loss coordinates present are denoted by \(S\subseteq\{0,2\}\). In the notation of \hyperref[S8a]{S8a} the integral to check is
\[
 \int_0^\infty
 \left[\lambda_{\max}\left(
 \mathcal A^{1/2}\left([(dI-KD)^{-1}K]_{SS}-G\right)\mathcal A^{1/2}
 \right)\right]_+\,\frac{dr}{r}<1,                                     \tag{5}
\]
where \(\mathcal A=\operatorname{diag}(A_j)\) and \(G=\operatorname{diag}(g_j)\) on \(S\). If \(S\) is empty there is no cost. At \(z=0\) both adverse coordinates vanish by oddness.

\nolinkurl{phase.py} reads the integer upper bounds of each symbol run. It follows the Gram formula and Schur elimination in \hyperref[S8c]{S8c}. No ordering between \(a_1\) and \(a_2\) is needed. Below radius \(1/16\) the two sine columns are paid by \(G\) since \(2/16^2<\min_{j\le2}a_j\min_{j\in\{0,2\}}g_j\). From \(1/16\) to 256 use the upper chord for \(K\), with the half squared width added to both endpoint diagonals. A common endpoint cost also works for the chord by \hyperref[S8a]{S8a} (2). The code checks the positive pivots, computes the weighted largest eigenvalue at both endpoints and uses their maximum times the log width. At radius at least 256, use \(K\preceq(1/2+k_*/r)I\), with \(k_*=17/4\) for azimuth zero and 12 otherwise. This costs at most
\[
 \max_{j\in S}\frac{4d k_* A_j}{(d+a_j)^2(1-2k_*/256)\,256}
\]
in the integral.

The strict test (5) is performed in each of the three absolute
azimuths zero, one and two. Higher absolute azimuths have no loss.

Apply the dual Cauchy--Schwarz inequality of \hyperref[S8a]{S8a} \S{}2 with (4)--(5) separately in each azimuth. This controls both adverse terms by the form with floors \(a_j\), giving (1) after Plancherel. Pass to odd measures by symmetric truncation, odd first moment correction and radial mollification. Convergence of the potential on compact sets, the uniform quadratic majorant of the common translated identity and the fifth moment bound give convergence of \(D_z\) at each fixed \(z\). Fourier norm convergence and Fatou give the lower semicontinuity of \(I_z\).

Integrating (1) at \(P_F\) now gives \hyperref[S0]{S0} in the odd sector.
In each cell take \(C(F)=\lambda(F)\) in (2) or \(C(F)=A_k(F)\)
in (3). The strict residual is bounded below by the coefficient
gap times \(\sigma\inf\nu_{P_F}\), which has a uniform positive
lower bound by \hyperref[S1]{S1}.

\clause{S10}{Even components and the two stationary comparisons}

\subclause{S10a}{Even angular dissipation}

Take the kernel \(|v-w|^\gamma\) and
\[
 .820\le q=(1+\alpha)/2\le .880,\qquad .3355\le\gamma\le .900,
 \qquad \sigma=1.05,\quad s=\sigma-\gamma/2,\quad p=2\sigma.
\]
All endpoints are included. In particular \(0<s<1,\ 1<s+\gamma<2,\ 1<p<4\). For every real finite even signed measure \(H\) with finite absolute fifth moment, zero mass and first moment, and zero spherical average, write
\[
 \mathcal B_p(H)=\int_{\mathbb R^3}|\widehat H(\xi)|^2|\xi|^{-3-p}\,d\xi.
\]
Use the incoming minus outgoing collision form \(D_z(H)\) of \hyperref[S7c]{S7c}. For \(U_R\) uniform probability on the sphere of radius \(R\ge0\), including unit mass at the origin when \(R=0\), our estimates are
\[
 D_z(H)\ge0 \quad (z\in\mathbb R^3),\qquad
 \int D_z(H)\,dU_R(z)\ge c R^\gamma\mathcal B_p(H).                       \tag{1}
\]
The constant \(c\) in the last column lets the radial half alone pay the entire normalization term. All decimals in the table are exact.

\begin{center}\small\tabfit{\begin{tabular}{@{}llllllllll@{}}\toprule
Band & \(\gamma\) & \(a_0\) & \(a_1\) & \(a_2\) & \(a_3\) & \(a_4\) & \(\kappa_5\) & \(d\) & \(c\)\\\midrule
0 & [.3355,.450] & \ensuremath{-}.550 & .080 & .300 & .880 & 1.150 & .480 & .830 & .244\\
1 & [.450,.600] & \ensuremath{-}.670 & .115 & .300 & 1.000 & 1.380 & .465 & .950 & .261\\
2 & [.600,.750] & \ensuremath{-}.830 & .170 & .278 & 1.165 & 1.800 & .445 & 1.100 & .283\\
3 & [.750,.900] & \ensuremath{-}1.030 & .250 & .270 & 1.340 & 2.270 & .410 & 1.300 & .311\\
\bottomrule\end{tabular}}\end{center}

Take \(F'=Q(F,F)-\lambda(F)\operatorname{div}(vF)\) with \(F\) a centered probability of energy one and the moment bounds of \hyperref[S7]{S7}. Write \(m_j=\int |v|^j\,dF\) and \(A_k=-\langle|v|^k,Q(F,F)\rangle/(k m_k)\) at \(k=1.53\). The pair estimate for \(q\in[.820,1]\) bounds the collision defect before multiplication by \(|v-w|^\gamma\). The centered integration in \hyperref[S7a]{S7a} gives
\[
 A_k\le 2^{\gamma-1}U(\gamma)m_\gamma,\qquad
 U(\gamma)=\max_{0\le z\le1}z^{\gamma/2}(.2378-.08z).                     \tag{2}
\]
When \(k+\gamma<2\), the dot product times a negative power in that argument still extends continuously at zero speed since \(k+\gamma-1>0\). The maximizer \(z_*=\gamma\cdot .2378/((2+\gamma).08)\) lies in \((1/4,1)\) throughout. The logarithmic derivative of \(2^\gamma U(\gamma)\) is \(\log(2\sqrt{z_*})>0\). At the upper endpoint of each band \nolinkurl{powers.py} verifies
\[
 c-\sigma 2^\gamma U(\gamma)>.0007.
\]
This uses the speed bound (2) directly.

The first inequality in (1) handles \(P_F\). The second handles
\(\mathcal RF\) with the same speed law. Their equal mixture has
dissipation at least \(c m_\gamma(F)\mathcal B_p(H)/2\), which therefore
gives \hyperref[S0]{S0} with \(C(F)=A_k(F)\).

\paragraph{2. Lower bounds on the translated multipliers.}

Let \(h=\gamma/2\), \(\kappa=.48\), \(a_5=\kappa_5\,30^h\) and \(a_j=\kappa [j(j+1)]^h\) for \(j\ge6\). For the uncharged symbols of \hyperref[S7c]{S7c} the enclosures give
\[
 M_j(\eta)\ge a_j\quad(j\ge0),\qquad a_j\ge d\quad(j\ge3),\qquad
 M_0(\eta)>0\quad(|\eta|\ge2).                                          \tag{3}
\]
The same bounds serve both parts of (1). Here are the changes in range and enclosures relative to \hyperref[S7e]{S7e}--\hyperref[S7g]{S7g} and \hyperref[S8c]{S8c} \S{}2. The real exponent varies with power at fixed \(\sigma\). All splits have exact rational endpoints.

\point For \(j=0,\ldots,4\) on \([0,128]\), \nolinkurl{powers.py} runs edge.box with charge zero. The twelve closed \(q\) strips have width .005. The gain curvature bounds apply since \(q^{-2}<2\). The sum of the four trigamma bounds of \hyperref[S7e]{S7e} is checked to be less than 128 before logarithm interpolation. The harmonic-one divided difference is used in the small denominator regime of \hyperref[S7e]{S7e}. The frequency tree first subdivides to width \(1/4\), then bisects one coordinate on a failed bound. No accepted cell straddles 2. The additional positivity test applies from 2 onward. The symbols are even in \(\eta\).
\point For \(|\eta|\ge128\) use edge.high\_check. In degrees zero through two strip.tail bounds \(M_j/H_j\). The ratio suffices for positivity at degree zero. For \(j=1,2\), \(H_j\ge1\) since \((2j+3)/4-\gamma/4\ge1\), the real digamma increases with absolute imaginary part and \(\log2+\psi(1)>0\). For degrees three and four use the high-frequency gain and phase bounds of \hyperref[S7f]{S7f}. The degree-three minimum is checked against \(a_3\) separately from the grouped bound \(d\).
\point For \(5\le j\le63\), put \(u=(j-\sigma)/2,\ v=(j+3+\sigma)/2\) and let \([b,g]\) be a band. Here \(v-u=2.55<3\). Use \(\theta=\tfrac g4\sum_{i=0}^2(u-g/4+i)^{-1}<\pi/2\) from the three Euler terms in \hyperref[S7f]{S7f}. The modulus bound on the gain is \(U_{\min(j,13)}\) from strip.gains, with the minimum real exponent rounded down to a thousandth and 2,048 incident bins. This uses the Legendre envelopes and the signed second-gain integral recurrence of \hyperref[S7f]{S7f}. The derivative lower bound \(\log2+(\psi(u-g/4)+\psi(v-g/4))/2>0\) is checked. Thus, on each power subinterval \([b',g']\) of length at most \(1/100\), the lower bound for \(M_j/[j(j+1)]^h\) is
\[
 \frac{2^{b'}(\cos\theta-U_{\min(j,13)})}{[j(j+1)]^{g'/2}}
 \prod_{x\in\{u,v\}}\frac{\Gamma(x+b'/4)}{\Gamma(x-b'/4)}.
\]
It exceeds \(\kappa_5\) for \(j=5\) and \(\kappa\) otherwise.
\point For \(j\ge64\) the elementary lower ratio of \hyperref[S8c]{S8c} \S{}2 with \(\sigma+.5=1.55\) gives the test
\[
 \sqrt{1-1.55/64}\,e^{-1/(64-1.55)-1/64}
 \left(\cos\frac{3}{2(64-1.55)}-U_{13}\right)>\kappa .
\]

\paragraph{3. Fixed partner.}

Start with smooth compact tests. As in \hyperref[S7c]{S7c}, translate the weighted Fourier input \(e^{-(s+\gamma)t}\widehat H(e^t n)\) by the phase \(e^{ir\mu}\), where \(r=|z|e^t\) and \(\mu\) is the latitude relative to the partner axis. Denote the translated harmonic coefficients by \(f_j\). Only azimuth zero can have a degree-zero loss. Define
\[
 Q(t)=a_1\|f_1\|^2+a_2\|f_2\|^2+d\sum_{j\ge3}\|f_j\|^2,\qquad B=-a_0 .
\]
By (3) the only adverse multiplier is \(b_0=(-M_0)_+\le B<d\), supported in \([-2,2]\). For a nonzero partner the projected even Gram estimate of \hyperref[S5c]{S5c} gives \(|f_0|^2\le(1/d+e(t))Q(t)\), where \(e\ge0\). The bound \(E\) on \(\int e(t)\,dt\) is obtained from edge.excess with parity zero. For \(r\le1/16\) the check is \(\min(a_1,a_2)>d/767\). On the three intervals cut at \(1/16,4,16,64\), the 112-bit steps are \(1/256,1/128,1/32\). At both endpoints of a cell of length \(\Delta\), add \(\Delta^2 I/2\) to the projected Gram matrix. The chord bound and the Schur complement in \hyperref[S5a]{S5a} apply. At \(r\ge64\) the improved tail from \hyperref[S7g]{S7g} contributes at most \(-2\log(1-29/3200)/d\). Here \(dt=dr/r\).

The constant bound on the adverse integral suffices. In every band the code verifies
\[
 \frac E\pi \int_0^\infty\frac{b_0(\eta)}{1-b_0(\eta)/d}\,d\eta
 \le\frac{2EB}{\pi(1-B/d)}<.292<1.
\]
The weighted Fourier inequality (5) of \hyperref[S7c]{S7c} absorbs this loss in \(\int Q\). When \(z=0\), \(f_0=0\). This proves the first part of (1).

\paragraph{4. Radial partner and an estimate for low output degrees.}

Use the radial identity of \hyperref[S8b]{S8b} \S{}\S{}1--3 with \(r=R e^t\) and \(h_\ell(t)=e^{-(s+\gamma)t}\Pi_\ell\widehat H(e^t\,\cdot)\) on the sphere. Only even \(\ell\ge2\) occur. Write \(J_m\) for the spherical Bessel function and \(P_\ell P_m=\sum_j c_{\ell m j}P_j\) for the Legendre product normalized at one. With the nonnegative unit-sum probabilities
\[
 p_{\ell j}(r)=\sum_{m\ge0}(2m+1)J_m(r)^2c_{\ell m j},
 \qquad Q_\ell(r)=\sum_j p_{\ell j}(r)a_j-c r^\gamma,
\]
the two-radius identity, (3), and Plancherel bound the difference between the two sides of the radial inequality in (1) below by
\(\sum_\ell\int Q_\ell(r)\|h_\ell(t)\|^2\,dt\). Indeed \(\sum_\ell\int r^\gamma\|h_\ell\|^2dt=R^\gamma\mathcal B_p(H)\). The absolute-integrability argument of \hyperref[S7c]{S7c} and \hyperref[S8b]{S8b} \S{}2 applies in this exponent range. There is no input dipole.

The gain in the tails comes from the bound
\[
 p_{\ell j}(r)\le (2j+1)\min\{1/r,1/(2\ell+1)\}.                         \tag{4}
\]
At \(r=0\) use only the second term. For the first term, project the generating identity of \hyperref[S8b]{S8b} \S{}3 onto degree \(j\), giving
\[
 p_{\ell j}(r)=\tfrac{2j+1}{2}\int_{-1}^1 P_\ell(u)P_j(u)
                     \operatorname{sinc}(r\sqrt{2-2u})\,du .
\]
Use \(|P_k|\le1\), \(|\operatorname{sinc}x|\le1/|x|\) and \(\tfrac12\int_{-1}^1(2-2u)^{-1/2}\,du=1\). For the second term, symmetry of the triple product gives \(c_{\ell m j}=(2j+1)c_{jm\ell}/(2\ell+1)\). Use \(c_{jm\ell}\le1\) and \(\sum_m(2m+1)J_m^2=1\).

For \(Y=j(j+1)\) with law \(p_{\ell j}\), set \(L=\ell(\ell+1), B_r=2r^2/3\). The first two derivatives in \hyperref[S8b]{S8b} \S{}3 and Jensen under the \(Y\)-tilt give
\[
 \mathbb E Y=L+B_r,\quad
 \mathbb E Y^2=L^2+4LB_r+6 B_r^2/5+2B_r,\qquad
 \mathbb E Y^h\ge \frac{(\mathbb E Y)^{2-h}}{(\mathbb E Y^2)^{1-h}} .
\]
Hence in a band \([b,g]\)
\[
 Q_\ell(r)\ge \kappa\mathbb E Y^h-c r^\gamma
  -P\min\{1/r,1/(2\ell+1)\},
\]
where
\[
 P=\sum_{j=0}^4(2j+1)(\kappa[j(j+1)]^{g/2}-a_j)_+
             +11(\kappa-\kappa_5)30^{g/2}.
\]

For \(r\ge32\), take \((u,v)=(1.45,2.2)\) in bands 0 through 2 and \((1.32,2.6)\) in band 3. At \(x=L/B_r\) use
\[
 1.2+4x+x^2+3/32^2\le u(1+x)^v,\qquad v\le(2-h)/(1-h).
\]
For the first inequality replace \((1+x)^v\) by its quadratic Taylor lower bound at zero, valid by the positive third derivative. The resulting difference has positive leading coefficient and negative discriminant. This gives \(\mathbb E Y^h\ge (2u/3)^h r^\gamma/u\). Since \(u<1.5\), \nolinkurl{phase.py} verifies
\[
 Q_\ell(r)\ge\big(\kappa(2u/3)^{g/2}/u-c\big)32^b-P/32>.09939 .
\]
For \(\ell\ge32,\ r\le32\), at \(x=B_r/L\) use
\(1+(4+2/1056)x+1.2x^2\le1.6(1+x)^2\) by the same discriminant test. Thus \(\mathbb E Y^h\ge1.6^{h-1}L^h\), so
\[
 Q_\ell(r)\ge\big(\kappa\,1.6^{b/2-1}-c\big)32^b-P/65>.195.
\]

For \(\ell=2,4,\ldots,30,\ r\in[0,32]\), \nolinkurl{phase.py} uses 8 equal power subintervals per band. In all growing positive floors use the lower power endpoint. For \(c r^\gamma\), use the right radius endpoint with the lower power endpoint below unit radius and the upper power endpoint otherwise. Compute the Legendre product by the exact recurrence through \(m<56\). All omitted terms are nonnegative since \(m>\ell\) excludes \(j=0\). Evaluate \(J_m(r)=\sqrt{\pi/(2r)}J^{\rm cyl}_{m+1/2}(r)\) with balls at rational endpoints of steps \(1/32\), using the limiting values at zero. The plane-wave integral gives \(|J_m''|\le1/3\). Pad the endpoint hull by \(\Delta^2/24\) and multiply signed lower coefficient bounds by lower or upper squared values as appropriate. The checked minimum exceeds .1149. This proves the radial estimate.

Approximation as in \hyperref[S12]{S12} extends (1) from smooth compact tests to the stated signed measures. Radial truncation and radial mollification preserve evenness and zero spherical average. The potentials converge locally uniformly with a common quadratic growth bound, allowing the collision pairing and its fixed-speed average to pass to the limit. The Fourier norms converge by the two cancellations.

\subclause{S10b}{Comparison at the stationary law}

On the same intermediate rectangle use

\[
 \sigma=1.15,\qquad p=2\sigma=2.30,\qquad s=\sigma-\gamma/2\in[.700,.98225].
\]

\paragraph{1. Statement and price.}

Use the notation of \hyperref[S7c]{S7c}. A real signed measure \(H\) with finite absolute fifth moment has zero mass and first moment, and is either odd or even with zero spherical mean. The form \(D_z(H)\) is the incoming minus outgoing quadratic collision term at partner \(z\). Put
\[
 \mathcal B_p(H)=\int |\widehat H(\xi)|^2|\xi|^{-3-p}\,d\xi,\quad
 G_H=\mathcal F^{-1}(|\xi|^{-(3+p)/2}\widehat H),\quad
 I_z(H)=\int |x-z|^\gamma |G_H(x)|^2\,dx ,
\]
with unitary inverse transform. For smooth compact tests write
\[
 h_\ell(t,\omega)=e^{-(s+\gamma)t}\Pi_\ell[\widehat H(e^t\cdot)]\,(\omega),
 \quad N=\sum_{\ell\ge1}\int_{\mathbb R}\|h_\ell(t)\|^2\,dt .
\]
Here \(\Pi_\ell\) is the degree-\(\ell\) spherical harmonic projection using ordinary area. The degree-zero term vanishes. The cancellations imply \(N<\infty\) since \(s+\gamma\le1.60<2\). With \(R\) the partner speed and \(r=Re^t\), the sum with the extra factor \(r^\gamma\) equals \(R^\gamma\mathcal B_p(H)\). Let \(U_R\) be uniform probability at that speed, with \(U_0=\delta_0\).

For each closed band in the table, we obtain
\[
 \boxed{\displaystyle
 \int D_z(H)\,dU_R(z)\ \ge\ cR^\gamma\mathcal B_p(H)+.00276N \quad(R\ge0).} \tag{1}
\]
The constants \(V_0,\ldots,V_4,a_*,H_*\) are used only in the proof. The integer table uses ten-thousandths for both band endpoints and \(c\), thousandths for the remaining columns.

\begin{center}\small\tabfit{\begin{tabular}{@{}lllllllll@{}}\toprule
\([b,g]\) for \(\gamma\) & \(V_0\) & \(V_1\) & \(V_2\) & \(V_3\) & \(V_4\) & \(c\) & \(a_*\) & \(H_*\)\\\midrule
.3355--.375 & \ensuremath{-}.371 & .130 & .334 & .912 & 1.218 & .1721 & 1.150 & 1.430\\
.375--.425 & \ensuremath{-}.397 & .143 & .328 & .946 & 1.299 & .1808 & 1.100 & 1.415\\
.425--.500 & \ensuremath{-}.439 & .161 & .319 & .990 & 1.408 & .1951 & 1.150 & 1.395\\
.500--.575 & \ensuremath{-}.483 & .190 & .310 & 1.061 & 1.586 & .2112 & 1.200 & 1.368\\
.575--.650 & \ensuremath{-}.530 & .221 & .299 & 1.136 & 1.782 & .2290 & 1.350 & 1.341\\
.650--.725 & \ensuremath{-}.579 & .257 & .288 & 1.216 & 1.998 & .2487 & 1.550 & 1.315\\
.725--.800 & \ensuremath{-}.629 & .295 & .275 & 1.302 & 2.235 & .2704 & 1.800 & 1.291\\
.800--.850 & \ensuremath{-}.663 & .338 & .266 & 1.393 & 2.494 & .2860 & 1.950 & 1.269\\
.850--.900 & \ensuremath{-}.697 & .368 & .256 & 1.457 & 2.681 & .3028 & 2.200 & 1.256\\
\bottomrule\end{tabular}}\end{center}

For the unit-energy radial steady \(\Phi\), use \(m_\gamma(\Phi)=\int |v|^\gamma\,d\Phi(v)\) and the energy drift \(\lambda(\Phi)\) of \hyperref[S0]{S0}. The input is (2) of \hyperref[S7a]{S7a} with \(k=1.53,\ a=.2378,\ m=.0800\), as checked for \(.82\le q\le1\) in \hyperref[S8c]{S8c} \S{}1. The centered-pair integration there gives
\[
 \frac{\lambda(\Phi)}{m_\gamma(\Phi)}
 \le 2^{\gamma-1}\max_{0\le z\le1} z^{\gamma/2}(a-mz).
\]
Indeed \(A_k(\Phi)=\lambda(\Phi)\) by stationarity. The maximizer \(z_*=\gamma a/[(2+\gamma)m]\) increases between the endpoint values in \((1/4,1)\). The full right side has logarithmic derivative \(\log(2\sqrt{z_*})>0\). Checking the upper endpoint \(g\) in \nolinkurl{support.py} therefore gives
\[
 (\sigma+\gamma)\lambda(\Phi)<(c-.0002)m_\gamma(\Phi).                 \tag{2}
\]
This estimate uses the radial limit and the moment comparison against \(m_\gamma\). It does not assert an estimate against the minimum collision frequency of an arbitrary nonradial partner.

\paragraph{2. Keeping the dipole symbol until after the direction average.}

Let \(J_m\) be a spherical Bessel function and \(P_\ell P_m=\sum_j c_{\ell m j}P_j\) the product expansion of Legendre polynomials normalized at one. As shown in \hyperref[S6]{S6} \S{}1, the coefficients are nonnegative and sum to one. The two-radius average \hyperref[S7d]{S7d} writes the left side of (1) as
\[
 \sum_{\ell\ge1,m\ge0}\int_{\mathbb R}
 (2m+1)\left(\sum_j c_{\ell m j}M_j(\eta)\right)
 \|\mathcal F_t[J_m(r)h_\ell(t)]\,(\eta)\|^2\,d\eta ,
\]
where \(\mathcal F_t\) is unitary and \(M_j\) is the uncharged multiplier of \hyperref[S7c]{S7c}. Indeed the average of the product of phases has kernel \(\operatorname{sinc}|Re^t\omega-Re^u\omega'|\), whose Legendre coefficients are \((2m+1)J_m(Re^t)J_m(Re^u)\). Absolute summation at fixed radii follows from \(\sum_m(2m+1)J_m(r)^2=1\) and Cauchy--Schwarz. The integral of the absolute multiplier is controlled as in \hyperref[S7d]{S7d}, allowing both signs separately. In this strip \(0<s<1,\ 1<s+\gamma<2\), so the two inversions and moment subtractions of \hyperref[S7c]{S7c} apply even when \(s<.75\).

Extend the table by \(V_5=.40\cdot30^{\gamma/2}\) and \(V_j=.49[j(j+1)]^{\gamma/2}\) for \(j\ge6\). Part 3 of \hyperref[S10b]{S10b} checks \(M_j(\eta)\ge V_j\) for all \(\eta\). Set
\[
 T_{\ell m}=(2m+1)\sum_j c_{\ell m j}V_j
 \quad\text{except that }T_{11}=a_*,\qquad
 Q_\ell(r)=\sum_{m\ge0}T_{\ell m}J_m(r)^2-c r^\gamma .
\]
Since \(P_1^2=(P_0+2P_2)/3\), the actual multiplier for \(\ell=m=1\) is \(M_0+2M_2\). Each chosen \(a_*\) exceeds \(V_0+2V_2\). The replacement costs at most the even multiplier \((a_*-M_0-2M_2)_+\) on \(\mathcal F_t[J_1h_1]\). Put
\[
 A=\int_0^\infty(a_*-M_0-2M_2)_+\,d\eta,\qquad
 E=\int_0^\infty\frac{J_1(r)^2}{Q_1(r)}\,\frac{dr}{r}.
\]
The checks below give \(Q_\ell(r)>.012\) for all \(\ell\ge1,\ r\ge0\) and \(AE/\pi<.77\). Apply Plancherel to the constant coefficients. For \(R>0\) the squared transform of \(J_1 h_1\) at each frequency is bounded by
\[
 \frac E{2\pi}\int_{\mathbb R} Q_1(r)\|h_1(t)\|^2\,dt
\]
by Fourier Cauchy--Schwarz using \(dt=dr/r\). The total adverse cost is at most \(AE/\pi\) times the integral on the right without its prefactor. For \(R=0\), \(J_1(0)=0\). This proves (1) since \(.012(1-.77)=.00276\).

\paragraph{3. Bounds on the Mellin frequency line.}

The ball computations \nolinkurl{symbols.py} and \nolinkurl{support.py} use the formulas of \hyperref[S7e]{S7e}--\hyperref[S7f]{S7f} with rate charge zero. Endpoints are rational. The tests use \(q^{-2}<2\), \(s<1\), and the four positive-real-argument trigamma bounds of \hyperref[S7e]{S7e} with sum below 128 after shifting the first gamma argument once for \(j=0,1\). In particular \((2j+3)/4-\gamma/4\ge.525\). The following details specify the changes to \hyperref[S8c]{S8c} \S{}2.

\point For \(0\le\eta\le128,\ 0\le j\le4\), edge.box uses corner interpolation with bounds on the pure second derivatives and the divided degree-one formula near \(s=1\). The latter follows from \(d_1(1)=0\), with \(d_j\) the loss minus the two integrated gain coefficients. Each row starts with the whole \(q,\gamma\) rectangle. The maximum frequency widths are \(1/4\). If a floor fails, bisect a side. If the upper bound on the adverse multiplier is positive, also refine to widths at most \(1/125,1/50\) in \(q,\gamma\) and \(1/32\) in frequency. To bound \(A\), each leaf contributes its frequency width times the positive part formed from the lower bounds for \(M_0, M_2\). Add frequency children and take the maximum over parameter children. This uses induction on the subdivision tree. Negative frequencies follow by conjugation.
\point Divide the \(q\) interval into six closed strips of width .01 for the unbounded tests. For \(j=0,1,2,\ |\eta|\ge128\) use strip.tail to obtain a lower bound on \(M_j/H_j\), with \(H_j\) the positive spatial weight multiplier. Multiply it by
\[
 \exp\{b(\log2+\Re\psi((2j+3)/4-g/4+64i))\}
\]
as a lower bound for \(H_j\), using real digamma monotonicity on the half-plane \(\Re z\ge1/2\) and in absolute imaginary part as in \hyperref[S7f]{S7f}. The tested product exceeds one. The adverse multiplier vanishes there since \(a_*<3\). For \(j=3,4\) on this tail the phase bound \(3g/128\) and the primitive bounds in edge.high\_check give the table floors. The same grouped check supplies a uniform positive phase-minus-gain bound for \(j\ge5\) at all frequencies.
\point For growth in \(5\le j<96\) use \(u=(j-\sigma)/2,\ v=(j+3+\sigma)/2\) and \(\theta=(g/4)\sum_{i=0}^2(u-g/4+i)^{-1}<\pi/2\). The latter bounds the phase by the Euler telescoping argument of \hyperref[S7f]{S7f} since \(v-u=1.5+\sigma<3\). Use strip.gains at \(s_{\min}\) rounded down to thousandths, with 2,048 integration cells. Its bound \(U_{\min(j,13)}\) controls the modulus of the sum of the two integrated gains using the Legendre envelopes and second gain recurrence of \hyperref[S7e]{S7e}. Subdivide \([b,g]\) into intervals \([a,z]\) of width at most \(1/250\). For \(G(x,a)=\Gamma(x+a/4)/\Gamma(x-a/4)\), the lower bound for \(M_j/[j(j+1)]^{\gamma/2}\) is
\[
 \frac{2^aG(u,a)G(v,a)(\cos\theta-U_{\min(j,13)})}{[j(j+1)]^{z/2}} .
\]
Here the gamma modulus factor is smallest at zero frequency by the real digamma comparison and increases in the power. The lower derivative test is \(\log2+(\psi(u-g/4)+\psi(v-g/4))/2>0\). Test the displayed quotient against .40 for \(j=5\) and .49 for the rest.
\point For \(j\ge96\), let \(d=\sigma+.5\). The digamma inequality \(\psi(x)\ge\log x-1/x\) gives the same bound as \hyperref[S8c]{S8c} with 96 in place of 64. The lower bound on the normalized coefficient is
\[
 \sqrt{1-d/96}\exp\{-1/(96-d)-1/96\}
 \big(\cos(3/[2(96-d)])-U_{13}\big)>.49 .
\]
The growth comparison thus holds without a truncation of harmonic degrees.

\paragraph{4. All partner speeds and input degrees.}

For \(\ell\ge1\), choose \(m\) with probabilities \((2m+1)J_m(r)^2\) and then \(j\) with probabilities \(c_{\ell m j}\). Set \(Y=j(j+1),\ L=\ell(\ell+1),\ B=2r^2/3,\ h=\gamma/2\). As in \hyperref[S8b]{S8b} \S{}3, the generating function is \(P_\ell(u)\operatorname{sinc}(r\sqrt{2-2u})\). Its first two derivatives at one give
\[
 \mathbb E Y=L+B,\qquad \mathbb E Y^2=L^2+4LB+1.2B^2+2B,\qquad
 \mathbb E Y^h\ge\frac{(\mathbb E Y)^{2-h}}{(\mathbb E Y^2)^{1-h}},
\]
the last by Jensen under the \(Y\)-tilted probability. At fixed \(r\), \(|J_m(r)|\le(r/2)^m/m!\) justifies these derivatives. Write
\[
 P=\max\big\{-V_0,\ \max_{1\le j\le4}(.49[j(j+1)]^{g/2}-V_j),\ .09\cdot30^{g/2}\big\}.
\]
The increase of \(T_{11}\) ensures \(Q_\ell\ge.49\mathbb E Y^h-P-c r^\gamma\). The arithmetic is in \nolinkurl{phase.py}.

For \(r\ge56\) put \(x=L/B,\ p_*=(2-b/2)/(1-b/2)>2\). The quantity \(\mathbb E Y^2/B^2\) is bounded above by
\[
 1.2+4x+x^2+3/56^2
 \le H_*(1+p_*x+p_*(p_*-1)x^2/2)
 \le H_*(1+x)^{(2-h)/(1-h)} .
\]
The first step is a quadratic minimum test on \(x\ge0\), using \(H_*p_*(p_*-1)/2-1>0\). The second uses the sign of the third derivative and monotonicity of the exponent. Thus
\[
 \mathbb E Y^h\ge (2/3)^{g/2}H_*^{b/2-1}r^\gamma .
\]
For \(\ell\ge60,\ r\le56\), \(L\ge3660\). The positive quadratic \(1.6(1+x)^2-[1+(4+2/3660)x+1.2x^2]\) at \(x=B/L\) gives \(\mathbb E Y^2\le1.6(\mathbb E Y)^2\), hence \(\mathbb E Y^h\ge1.6^{b/2-1}60^\gamma\). Subtract \(c r^\gamma\le c60^\gamma\) in this case. Substitution in each range gives \(Q_\ell>.1\) on every band, including the subtraction of \(P\).

On \(1\le\ell\le59,\ 0\le r\le56\) use \(m<80\). Omitted terms have \(m>\ell\), so \(c_{\ell m0}=0\) and their coefficients are nonnegative. For retained terms use the exact rational Legendre recurrence of \nolinkurl{wide_radius.py}, with nonnegativity and unit sum checked at each step. Use the power \(b\) in \(V_j\) for \(j\ge5\). For a radius interval ending at \(r_+\), bound the charge by \(cr_+^g\) if \(r_+\ge1\), otherwise \(cr_+^b\).

Enclose each \(J_m\) by its endpoint hull padded by \(\Delta^2/24\) for width \(\Delta\). Indeed \(|J_m''|\le1/3\) by the plane-wave integral. Endpoints use the cylindrical Bessel formula of \hyperref[S8c]{S8c} \S{}3 and the exact value at zero. For positive and negative coefficient bounds multiply by lower and upper squared values, respectively. The resulting lower bound exceeds .012 on all intervals with initial step \(1/64\). To bound \(E\), use the upper square of \(J_1\) times the log width over this lower \(Q_1\). On the first interval replace the numerator integral by \(r_+^2/18\) from \(|J_1|\le r/3\). Above 56, \(|J_1|\le2/r\) and \(Q_1>.1\) give the tail bound \(20/56^2\).

\clause{S11}{The lower restitution rectangle}

Take \(.78\le q\le.82,\ .25\le\gamma\le.40\), equivalently
\(.56\le\alpha\le .64\) in restitution.

\paragraph{1. History versus steady.}

The angular variables are as in \hyperref[S9b]{S9b} with \(p=2\sigma,\ s=\sigma-\gamma/2\). Write \(m_\gamma(F)=\int|v|^\gamma\,dF\). At the odd step the history inequality is needed with \(\inf\nu_{P_F}\). For the even step we need only
\[
           \lambda(F)< C m_\gamma(F).
\]
Indeed \(\inf\nu_{P_F}\le \nu_{P_F}(0)=m_\gamma(F)\). At the radial steady \(\Phi\) use a sharper variant for \(\lambda(\Phi)/m_\gamma(\Phi)\). This avoids extrapolating the instantaneous moment bound of the previous region.

\begin{center}\small\tabfit{\begin{tabular}{@{}llll@{}}\toprule
Power band & Maximum history \(C\) & Even radial \(c_E\) & Late radial \(c_L\)\\\midrule
.25--.28 & .1301 & .261 & .2225\\
.28--.31 & .1357 & .272 & .2348\\
.31--.34 & .1414 & .284 & .2470\\
.34--.37 & .1476 & .296 & .2602\\
.37--.40 & .1538 & .309 & .2733\\
\bottomrule\end{tabular}}\end{center}

Use 240 closed cells of width .005 in each of \(q,\gamma\).
The same fifteen rows in \nolinkurl{odd/seeds.txt} are available for each
of the two coefficient bounds. Each has the units of the sixteen \hyperref[S9b]{S9b} rows
and the same flag zero. The pairs stage verifies their pair comparisons
at every direction. In each small cell the history exponent gives
precisely \hyperref[S9b]{S9b} (2). In each of the five power bands and each of the
eight \(q\)-slices use a common history coefficient for all six
subintervals in power, checked by \nolinkurl{odd/rates.py} against the actual
coefficient passed to \nolinkurl{odd/pilot_symbol.py}.

For the steady, let \(g\) be the upper power of the small cell and \(g_B\) the upper power of its parent band. Use \(D=T,\ W=T+5/3\) of \hyperref[S2]{S2} with radial flag and the second exponent \(a\) tested by the radial routine in \nolinkurl{pilot/verify.py}. In \hyperref[S9b]{S9b} (2) replace \(2^{b/2}\) in the first line by \(W^{g/2}\) and replace \(C\) in the second line by \((c_L-.0002)/(1.5+g_B)\). The same history row formula for the lower term applies with the selected row constants, as all the rows are valid without angular averaging. To see the distinction in the drift test, suppose \(\lambda(\Phi)/m_\gamma(\Phi)> (\beta/2)W^{g/2}\exp(ag)\). The moment bound on \(\lambda\) forces \(m_\gamma(\Phi)<\exp(-ag)\). In \hyperref[S2]{S2} (6) at zero center, the normalized moment derivative vanishes. Under the supposition the lower bound from (7) plus \(\lambda(\Phi)/m_\gamma(\Phi)\) exceeds the adverse coefficient by the first modified test. This contradicts stationarity. The second test therefore gives
\[
                 (1.5+\gamma)\lambda(\Phi)<(c_L-.0002)m_\gamma(\Phi).    \tag{1}
\]

The strict inequalities are checked directly using the indicated
bands. No witness table from a prior run is needed.

\paragraph{2. Entrance.}

\textbf{Odd part.} Use \hyperref[S9b]{S9b} \S{}\S{}3--4 with the five rows at \(\sigma=1.50\) and the history branch alone. All five rows have \(1<s<s+\gamma<2\) and \(q^{-2}<2\). The same divided difference, doubled logarithmic curvatures, three Euler terms and two-coordinate phase integral apply. \nolinkurl{pilot_symbol.py} uses the same low-frequency function and the same tail checks with the smaller \(q\) range and new coefficients. The three absolute azimuths pass \hyperref[S9b]{S9b} (5). This proves the odd estimate in \hyperref[S0]{S0}.

\textbf{Even part.} Use \hyperref[S10a]{S10a} with the new bands and \(\sigma=1,\ p=2\). The interval \(s\in[.80,.875]\) avoids the singularity and \(1<s+\gamma<2\). The potential subtractions in \hyperref[S12]{S12} use \(1<p<4\). In particular the bound \(C(2+|x|\rho)\rho^{-1-p}\) at high frequency remains integrable at \(p=2\). The low-frequency second order bound and both Fourier cancellations are unchanged.

The five rows of \nolinkurl{bands.py} specify the power endpoints in ten-thousandths, followed by \(a_0,\ldots,a_4,\kappa_5,d,c_E\) in thousandths in the notation of \hyperref[S10a]{S10a}. The growing floor at \(j\ge6\) is \(.48[j(j+1)]^{\gamma/2}\). \nolinkurl{powers.py} takes the uncharged estimate on each of eight \(q\)-intervals, and checks the fixed-partner absorption product below .22. Thus \(D_z(J)\ge0\). \nolinkurl{even_phase.py} checks the radial estimate with coefficient \(c_E\). For both tails of \hyperref[S10a]{S10a} \S{}4 replace the radius and input threshold 32 by 64. The quadratic test there uses \((u,v)=(1.49,2.14)\) through .34 and \((1.43,2.2)\) above, using the second pair on the whole band starting at .34. The residual bounds are above .01. For even input degrees 2 through 62 and radii up to 64, the interval sums retain 76 spherical Bessel terms, subdivide the powers 8 times into equal pieces, and take radius widths \(1/24\). Omitted terms have no degree-zero component and are nonnegative. The compact radial floor exceeds .025.

The radial half of the partner \((P_F+\mathcal RF)/2\)
alone pays \(c_E m_\gamma(F)/2\). Thus
\[
 D_{(P_F+\mathcal RF)/2}(H)\ge
 \big[\lambda(F)+\tfrac12(c_E-2C)m_\gamma(F)\big]\mathcal B_2(H).
\]
The difference \(c_E-2C\) exceeds .0004 on every band.
This gives \hyperref[S0]{S0} with \(C(F)=\lambda(F)\) for the even sector.

\paragraph{3. Late comparison.}

Use \hyperref[S10b]{S10b} with \(\sigma=1.50\) for both parities, \(p=3\) and \(1<s<s+\gamma<2\). The homogeneous integrations now use two subtractions in both orders as in \hyperref[D3]{D3}. The charged term is introduced after the partner direction average. \nolinkurl{bands.txt} has the same units and column order as \hyperref[S10b]{S10b}. The finite symbol lower bounds and the upper sum for \((a_*-M_0-2M_2)_+\) use the larger curvature bound of \hyperref[S9b]{S9b} in \nolinkurl{late_freq.py}. The incident ranges are four adjacent intervals of width .01 for the tails and the full strip for the finite tree. The three-term argument permits equality in the displacement. The growing floors for degrees five and above and the cut at degree 96 are exactly as in \hyperref[S10b]{S10b}. For the absolute bound on \(M_j/H_j\) use \hyperref[S7d]{S7d} with the two shifts through degree two, since \(s\) stays strictly between 1 and 2. The smallest unshifted real argument for degree at least three is at least .65. The same arguments outside the compact set give a uniform positive lower ratio there. For the low-degree high-frequency test, positivity of the ratio follows from the explicit two-shift lower bound. At degrees three and above the Euler phase and gain bounds and the positive modulus ratio apply.

There is one change to the radial tails. In the notation of \hyperref[S10b]{S10b} take
\[
 P=\sum_{j=0}^4(2j+1)(.49[j(j+1)]^{g_B/2}-V_j)_+
                  +11(.09)30^{g_B/2}.
\]
Then \(Q_\ell(r)\ge.49\,\mathbb E Y^{\gamma/2}-c_L r^\gamma-P\min(1/r,1/(2\ell+1))\) by \hyperref[S10a]{S10a} (4), omitting the first term of the minimum at zero. Indeed the increased coefficient \(T_{11}=a_*\) only improves this bound. Use the two quadratic estimates of \hyperref[S10b]{S10b} \S{}4 with the new \(H_*\), subtracting \(P/56\) above radius 56 or \(P/121\) from input degree 60 at smaller radius. Both tails give \(Q_\ell>.01\). Thus the upper bound on the tail of the dipole integral becomes \(200/56^2\). On the compact range \nolinkurl{late_phase.py} checks \(Q_\ell>.008\) using the same steps and degrees as \hyperref[S10b]{S10b}. The resulting upper bound for \(AE/\pi\) is below .65 on every band. Consequently
\[
          \int D_z(H)\,dU_R(z)\ge c_L R^\gamma\mathcal B_3(H)+.0028N
\]
with \(N\) defined at the current exponent as in \hyperref[S10b]{S10b}. The remainder follows from \(.008(1-.65)=.0028\). Combine with a sufficiently small fraction of the full spatial bound exactly as in \hyperref[S12]{S12}, using (1) for strictness. The resulting late input for the strong transfer has angular rate greater than \(\gamma\lambda(\Phi)\) in both parities.

\clause{S12}{Strictness and verification}

\subsubsection*{Uniform strictness and passage to measures}

Every full-history bound was checked at one fixed exponent and, where
applicable, one fixed moment order per parameter pair and parity. Strict
margins against the partner frequency or speed moment yield the additive
\(\epsilon\) of \hyperref[S0]{S0} by \hyperref[S1]{S1} and by
\(m_\gamma(F)\ge m_4(F)^{\gamma/2-1}\) (tilt by energy).
Only limits already in the complete-history class are used for these
coefficients. No time derivative of an optimizing exponent or center is taken.
For the frequency barrier at a terminal center, following the corresponding
linear equation backwards is sufficient. More explicitly, if a threshold
were attained at a single time, continuity alone would not imply it held
on earlier times. For each strict test in \hyperref[S2]{S2}, decrease \(a>0\) slightly by
continuity, retaining strictness and increasing the threshold. Thus a
violation at the original threshold is a strict sublevel at the enlarged
one. On the connected sublevel interval ending there, the derivative is
uniformly positive almost everywhere. Its left endpoint cannot be finite
by integration and continuity, and integrating into the infinite past is
impossible for a nonnegative frequency. This proves the barrier also
for the strict tests in \hyperref[S9]{S9} and \hyperref[S11]{S11}.

The bounds at \(\Phi\) can all be strengthened to
\[
 D_\Phi\ \ge\ ((\sigma+\gamma)\lambda(\Phi)+\epsilon')\mathcal B
             +c'\int \nu_\Phi(x)|G_H(x)|^2\,dx,\qquad \epsilon',c'>0 .
\]
On frequency comparisons this follows by retaining a small fraction of
the strict positive charge, since \(\inf\nu_\Phi=m_\gamma(\Phi)>0\).
For the direct speed comparisons of \hyperref[S8b]{S8b}, \hyperref[S10b]{S10b} and \hyperref[S11]{S11}, first integrate
the fixed-speed estimate in \(R\). Each gives
\(D_\Phi\ge c m_\gamma(\Phi)\mathcal B+\epsilon_0 N\), with
\(c m_\gamma(\Phi)>(\sigma+\gamma)\lambda(\Phi)\) and \(\epsilon_0>0\).
Take a sufficiently small fraction \(\theta>0\) of the second bound
at the end of \hyperref[S7d]{S7d}, averaged against \(\Phi\), and \(1-\theta\)
of this estimate. Require
\((1-\theta)\epsilon_0>\theta K\) and
\((1-\theta)c m_\gamma(\Phi)>(\sigma+\gamma)\lambda(\Phi)\).
This gives the claim for smooth tests. In particular the bound is stable
under replacing the partner by a sufficiently close probability in
\(X_\gamma\). Indeed \(\nu_\Phi(x)\ge c_1(1+|x|^\gamma)\) by its positive
minimum and \(|x-z|^\gamma\ge |x|^\gamma-|z|^\gamma\), and
\[
 |D_B-D_\Phi|\le C\|B-\Phi\|_{X_\gamma}
     \int (1+|x|^\gamma)|G_H(x)|^2dx
\]
by the absolute estimate of \hyperref[S7d]{S7d}. This observation also applies if
the actual solution is singular at each finite time.

For passage from smooth compact tests to the measures in \hyperref[S0]{S0}, use the
moment-preserving approximation of the common translated identity.
Explicitly, radial truncation preserves parity and zero spherical mean
in the even class. In the odd class correct the small first-moment error
with fixed odd derivatives of a compactly supported smooth radial
probability, then convolve with a radial approximate identity. The
resulting Fourier transforms converge pointwise and are bounded by a
common multiple of \(\min(1,|\xi|^2)\), ensuring convergence in the
quadratic norm. The potentials with both Taylor subtractions have the
integrable majorants \(C|x|^2\rho^{3-p}\) below unit frequency radius
\(\rho\) and \(C(2+|x|\rho)\rho^{-1-p}\) above. They converge locally
uniformly with a common quadratic growth bound. Consequently the
collision pairings pass to the limit by weak convergence, uniform
integrability from the fifth absolute moments and the partner moments,
and the continuous forward rule. Pass the weighted spatial norm by
Fatou after extracting an almost everywhere convergent subsequence from
the unweighted \(L^2\) convergence. This proves both inequalities in
\hyperref[S0]{S0} with the stated hypotheses.

\subsubsection*{Reproduction}

All inputs are under 'inputs/stair'. In that directory run the following
with Python 3.13, python-flint 0.9.0 and NumPy 2.5.4, with assertions on.
Use a fresh output directory outside the source directory.

\begin{Verbatim}[fontsize=\small]
python3 -B run.py /absolute/path/to/new-output-directory
\end{Verbatim}

This runs seven stages. The command may also be split by appending a
nonempty sublist of 'pairs early late continued top odd shell' to the
command, covering each stage once. The sublists can share a directory
since the stages use disjoint output names. The driver requires successful
exit of each job, checks the output format and writes each report to
a new file. Only reports generated by the current stage are consumed.
Each requested stage or group of stages must end in 'PASS' followed by
the requested names. The mask alone and partial runs do not check all
inequalities.

\point \textbf{pairs} checks the 17, 27, 29 and 69 pair comparisons of \hyperref[S1]{S1}--\hyperref[S2]{S2},
  the 16 and 15 extra rows used in \hyperref[S9]{S9} and \hyperref[S11]{S11}, and all moment rows
  of \hyperref[S7]{S7}--\hyperref[S10]{S10}. The latter include the special .940 row and the improved
  radial inequality (3), and the extra row at .820 in \hyperref[S8c]{S8c}.
\point \textbf{early} reads the 4,368 closed boxes in \nolinkurl{sweep/witness.csv}.
  Read \(q\) in thousandths, power in ten-thousandths, rate as
  specified in \hyperref[S2]{S2}, \(s\) in thousandths and the integer refinement level.
  \nolinkurl{sweep/start.py} checks the two strict ratios in \hyperref[S5]{S5} for every row.
\point \textbf{late} reads \nolinkurl{sweep/late.csv}. Its first integer is the zero-based
  index of a row of the preceding list. The remaining units are the
  same except that the flag gives parity as in \hyperref[S6]{S6}. The 2,383 records
  pay for both late sectors on every one of the 2,017 initial rows
  whose rate flag is 4 or 5.
\point \textbf{continued} checks all 84 rows of \hyperref[S7]{S7}. The files \nolinkurl{relax.py},
  \nolinkurl{divided.py} and \nolinkurl{edge.py} test the three groups respectively. Coefficients
  are checked on every driver invocation, with the special case at .940
  bound to its integer inputs in 'pairs'.
\point \textbf{top} verifies \hyperref[S8]{S8}. Run the two fixed-direction and two shell
  symbol comparisons for each of twelve closed strips, then the eight
  radial phase tests and the joint projection test.
\point \textbf{odd} evaluates the ten \hyperref[S9b]{S9b} and five rows of \hyperref[S11]{S11} from \nolinkurl{strips.txt}
  and \nolinkurl{pilot.txt} in the 'extension/odd' directory relative to
  'sweep/entrance/continuum'. It passes the rounded integer bounds of
  the two frequency integrals to the matching projection test, then
  verifies the coefficients on all 744 and 240 small cells, respectively.
  The latter check includes the five radial steady budgets in \hyperref[S11]{S11}.
\point \textbf{shell} verifies the two even history comparisons (fixed and
  radial) in each of the four \hyperref[S10a]{S10a} bands and the five bands of \hyperref[S11]{S11}.
  It then verifies the late shell estimates on the nine \hyperref[S10b]{S10b} bands
  and five bands of \hyperref[S11]{S11}. The last step, \nolinkurl{extension/late/check.py},
  checks the row assignments and bounds the products \(AE/\pi\)
  using the two independently bounded integers specific to each row.

The numerical proof uses exact integers, fractions and enclosing real
or complex ball operations. Its computational assumptions are correct
execution of the listed inputs and the enclosure specifications of the
arithmetic library, including powers, gamma, log gamma, digamma, Bessel,
trigonometric and matrix operations. Comparisons deciding a strict
inequality use exact rationals or separated enclosures. Lower and upper
endpoints returned by ball operations are taken outwards. Wherever a
split is needed, the closed children meet at or overlap across the cut.
An undecided test requires refinement or failure. The bounded-depth
trees report failure if they cannot certify a leaf. Binary floating
point may choose a subdivision direction, propose an integer witness,
or display a diagnostic. The actual inclusion and cost comparisons
are checked with rational or ball operations. In particular the rounded
integers representing upper bounds on \(A\) and \(E\) in the 'shell'
stage are each checked before multiplication, in units of \(10^{-5}\).
Fresh processes isolate the different values of the fixed exponent.
The driver uses 112 bits for the main enclosures, 128 for the general
moment comparisons, 192 for the driver coefficient and product arithmetic,
and 224 for the 2,383 separate late records. Mesh and curvature bounds
in this section refer to these choices.

\subsubsection*{Exact set comparison}

The driver also runs \nolinkurl{cover.py}. Represent a closed rectangle with
endpoints on the grid \(q=i/1000,\gamma=j/10000\) by the set of closed
elementary rectangles it contains. Represent these elementary rectangles
by their lower-left indices. Boolean masks suffice because every rectangle
used here has positive width and height. The initial list covers
1,580,425 elementary rectangles. For each rate-4 or rate-5 row the
two masks of late records are verified to fill that whole row.
For each continued box set the appropriate bits for first, late odd,
and late even tests. Take only the intersection of these three masks
before adjoining it to the initial union. This gives 1,904,325 cells.
Adjoin the full \hyperref[S8]{S8} rectangle and the rectangles
\([.82,.88]\times[.3355,.9]\) of \hyperref[S9]{S9}--\hyperref[S10]{S10} and
\([.78,.82]\times[.25,.40]\) of \hyperref[S11]{S11}. The program checks that the
odd strips tile their power ranges and that both the even and the
late shell lists cover the matching intervals. Finally it compares
the resulting mask for equality with the 58 closed slabs of \nolinkurl{stair.csv}
after the exact substitution \(\alpha=2q-1\). The count is 2,308,600
of 5,000,000 elementary rectangles. Adjacent edges are included.
The counts are redundant checks. The equality of the masks, the sector
tests and the analytic implications above prove the assertion of \hyperref[S0]{S0}
on this union of rectangles.

\section{Angular dissipation for intermediate powers}\label{BANDS}
In the middle of the parameter range, bounding the loss in each
translated harmonic separately can discard the benefit of reflection.
We retain the low angular projections together and bound a quadratic
form. A second estimate averages the partner over a sphere. We first
show how the two estimates combine, with proofs in
Sections~\ref{PAIR}--\ref{SHELL}. The constants in these comparisons are
sufficient bounds on closed sets, with no assertion of optimality.

\clause{B1}{Parameter ranges and notation}

The domains are those of Section~\ref{COVER}. Use the middle rectangle or one of the 38 matched closed rectangles. Here \(s\) always refers to the Mellin exponent in Section~\ref{FORMS} \hyperref[D3]{D3}. It is .95 in the middle, and is the common field s divided by 10000 in a match. Put \(p=2s+g,\ \sigma=s+g/2\). The ranges have \(0<s<2,\ s\ne1,\ 1<s+g<2,\ 2<p<4\). The finite inequalities in the connecting ranges are checked with the corresponding endpoints in \nolinkurl{inventory.py} and \nolinkurl{guarded.py}. Use measures \(H\) with finite absolute fifth moment, zero mass and momentum and zero spherical projection as in \hyperref[P1]{P1}.

We use \hyperref[TAIL]{the scalar tail estimates} and \hyperref[SYMBOL]{the two symbol bounds}. The two normalizations in Section~\ref{FORMS} \hyperref[D3]{D3} let us use the same collision form in two ways. For an arbitrary partner, the constants below the favorable part of the multiplier can be recovered by a quadratic comparison in physical space, using reflection about the origin. For partners uniform on a sphere the grouped multiplier can be used directly in frequency space. The second comparison will be used even before the normalized shape is known, because the even angular equation has a radial partner in half the interaction. All finite arithmetic, including interval subdivision, signs, matrix enclosures and the parameter tests below, is specified in Appendix~\ref{REPLAY}.

\clause{B2}{Complete histories}

Use the projections defined in \hyperref[P1]{P1}. On a complete unit-energy trajectory put \(k=154/125,\ b=m_k^{\sigma/k}\). The moment is locally absolutely continuous by Section~\ref{FLOW}. Both \(m_k\) and \(m_g\) are bounded above and bounded away from zero by interpolation with the unit second moment and a bounded fourth moment. By Section~\ref{PAIR},
\[
 \sigma\lambda(F)-(\log b)' \le \sigma 2^g C_\alpha m_g(F),\qquad
 C_\alpha=.154703-.08\alpha^2 .
\]
Use Section~\ref{ENTRY} with its \hyperref[GRAM]{integration lemma} and Section~\ref{SHELL} to obtain, with \(B=B_p\),
\[
 D_z(H)\ge \rho P_\varepsilon(g)|z|^g B(H),\qquad
 \int D_{r\omega}(H)\frac{d\omega}{4\pi}\ge c r^g B(H).
\]
Only the first inequality requires parity \(\varepsilon\). Thus the coefficients of \(m_g(F)B(H)\) in the lower bounds for \(\mathcal L\) for odd and even inputs are \(\rho P_-\) and \((\rho P_++c)/2\), respectively.

In the middle put \(\rho=1\). For \(\alpha\le .36\) in the first two groups take \(P_-\) to be the regular odd coefficient. For the last two groups, \(\alpha\ge .36\), take the reduced odd coefficient, since it is no larger than the coefficient on the other azimuthal orders. Here \(C_\alpha\le .144335\). The regular coefficient exceeds \(\sigma 2^g\cdot .154703\) and the reduced one exceeds \(\sigma 2^g\cdot .144335\) at all knots by \nolinkurl{rollup.py}. Each difference is concave on a power cell by affinity of the relevant coefficient and convexity of \((s+g/2)2^g\). The even average exceeds the regular odd coefficient by the same check at both ends of each spherical row, since such a row lies within one power cell and the two coefficients are affine.

On the connecting rectangles put \(\rho=1-.51\alpha^2\). At the two endpoints of each entry row and both ends of each match, respectively, \nolinkurl{inventory.py} checks
\[
 P_- -\sigma2^g\cdot .154703>.000101,\qquad
 (P_++c)/2-\sigma2^g\cdot .154703>.000101 .
\]
Concavity extends both inequalities. Since \(\rho\ge.791104,\ c>0\) and
\(.154703\rho-C_\alpha=.00110147\alpha^2\ge0\), both required coefficients exceed \(\sigma 2^g C_\alpha\) by more than .000079. This proves (C) in all these regions.

\clause{B3}{Steady partner}

Use the 2967 closed cells from Section~\ref{RADIAL} \hyperref[R1]{R1}(3), with the half coefficient rounded up as specified there. A shared boundary may be assigned to a cell approached from within the spherical rectangle. The comparison may include all restitutions up to .64 even when only part of that range is needed. The row checks in \nolinkurl{rollup.py} and \nolinkurl{price/check.py} bound \(c-(s+3g/2)\lambda(\Phi)/m_g(\Phi)\) below by .000112 in the middle and .00010277 in the connecting rectangles. They charge the upper power endpoint in each spherical row and the largest moment bound on any intersecting radial cell with interior overlap. The endpoints of the retained intersections cover the boundary by closure of a finite union. Hence the spherical inequality integrated against the speed law of \(\Phi\) gives (L) with \(d_0=c m_g(\Phi)-\sigma\lambda(\Phi)>g\lambda(\Phi)=R_*\).

\section{The cost of rescaling by a fractional moment}\label{PAIR}
The factor $b$ in (C) lets us change the moment used to measure
the cost of the dilation. The following two-particle bound gives the
coefficient needed in \step{B2}.

\subsection*{1. Pair reduction}

Take \(k=154/125,\ q=(1+\alpha)/2,\ 0\le\alpha\le1,\ C=.154703-.08\alpha^2\). For two velocities \(v,w\) in three dimensions use \(v'=v+(q/2)(|v-w|\sigma-(v-w)),\ w'=v+w-v'\), with uniform probability for \(\sigma\) on the sphere. Write \(r=|v|,s=|w|\), and \(u\) for their angle cosine when both are nonzero. Use any \(u\in[-1,1]\) at a zero speed. Put
\[
 \Delta=r^k+s^k-\mathbb E_\sigma(|v'|^k+|w'|^k),\qquad
 D=\frac{|r-s|}{r+s}.
\]
The joint zero pair is trivial. The continuous claim tested below is
\[
 \boxed{\quad \Delta\le
 2kC\,\frac{rs}{r+s}\,
 (r^{k-1}+s^{k-1})(1-u) .\quad}               \tag{1}
\]

Rescale so that \(r+s=2\) and exchange particles if necessary. Use \(r=1+d,\ s=1-d,\ t=(1-u)/2,\ z=|v-w|^2/4=d^2+(1-d^2)t\), for \(d,t\in[0,1]\). The two outgoing vectors have deterministic centers with a uniform offset of squared length \(X=q^2 z\). Their mean squared lengths are
\[
 S_\pm=1+d^2-2q(1-q)z\pm2(1-q)d.
\]
In particular \(X\le S_\pm\le4\) and \(S_\pm\ge 1-2q(1-q)-(1-q)^2=q^2\). For either \(S=S_\pm\), a squared length has the law \(S(1+\sqrt\eta\,U)\), \(U\) uniform on \([-1,1]\), \(\eta=4X(S-X)/S^2\).

Set \(b=k/2,\ a=b(1-b)/6,\ c=1-2^b/(1+b)-a,\ P(\eta)=1-a\eta-c\eta^2\). Then
\[
 \mathbb E(1+\sqrt\eta U)^b\ge P(\eta).
\]
In the binomial expansion the coefficient at \(\eta^j\) is \(\binom{b}{2j}/(2j+1)<0\) for \(j\ge1\). The first one is \(-a\). Evaluation at one by monotone convergence of the subtracted series and dominated convergence of the integrand gives the remaining coefficient magnitude \(c\) by direct integration. For these terms \(\eta^j\le\eta^2\).

It therefore suffices to enclose the following smooth expression away from the speed endpoint, with continuous first derivatives through that endpoint.
\[
 \begin{split}
 B(S,X)&=S^bP(4X(S-X)/S^2),\\
 H(d)&=(1+d)^k+(1-d)^k,\\
 W(d)&=(1-d)(1+d)^k+(1+d)(1-d)^k,\\
 G(d,t,q)&=B(S_+,X)+B(S_-,X)-H(d)
               +2kC\,t W(d)\ \ge0 .
 \end{split}                                                         \tag{2}
\]
In particular \(W=(1-d^2)((1+d)^{k-1}+(1-d)^{k-1})\). This reformulation removes the divergent derivative of a separate fractional power at \(d=1\).

\subsection*{2. Continuous enclosure of (2)}

The pair check \nolinkurl{inputs/bands/reach/endpoint/zeroprice/quadratic.py} starts with the entire closed \((d,t,q)\) box. The following details specify its real-variable test. The derivative of \(B=S^b P(4x(1-x))\), \(x=X/S\), with respect to \(S,X\) equals
\[
 S^{b-1}\left(bP-xP_x,P_x\right)
\]
where the subscript denotes differentiation of the composition in \(x\). The code uses the bounds on \(S,x\) just proved, exact rational endpoints, interval arithmetic and monotone endpoint enclosures of the two powers with exponent \(k-1\). The midpoint value minus the sum of the three supremum absolute partials times the respective half widths is a lower bound. A component with a fixed derivative sign can also be minimized at its favorable endpoint, followed by the midpoint test in the remaining coordinates. Boxes touching \(d=t=0\) can be closed by \(G_t>0\) on the box and \(G_{dd}(d,0,q)>0\) on the base. This uses \(G(0,0,q)=G_d(0,0,q)=0\) from (2) and symmetry. The second derivative of \(B\) on the base uses \(x'=(X'-xS')/S,\ x''=(X''-xS''-2x'S')/S\). At \(d=1\) that base test is disabled. All other boxes are bisected at an exact midpoint without omission. Float values only guide the choice of split axis.

The derivative of \(C\) with respect to \(q\) is \(-.32(2q-1)\). The 128-bit check gives 25012 midpoint, 1622 face and 57 origin boxes, with 26690 bisections. Only strict certified signs close each of the first two types. In the last type equality at the origin is treated symbolically.

\subsection*{3. Elimination of the incident angle}

Now take \(0<\gamma\le1\). For \(s/r=x\in(0,1]\) define \(B_0=x^k+x^\gamma,\ B_1=x+x^{k+\gamma-1}\). Since \(B_0-B_1=(x^\gamma-x)(1-x^{k-1})\ge0\),
\[
 B_0-uB_1\ge(1-u)(B_0+B_1)/2
     =(1-u)(1+x^{k-1})(x+x^\gamma)/2.
\]
Also
\[
 4x(1+x)^{\gamma-1}\le 2^\gamma(x+x^\gamma).
\]
To see this, divide by \(x\). The right side after division is at least \(2^{1+\gamma}x^{(\gamma-1)/2}\) by AM--GM, and \(1+x\ge 2\sqrt{x}\) bounds the left side. Inserting (1), using \(|v-w|\le r+s\) on its nonnegative right side, gives
\[
 |v-w|^\gamma\Delta\le k C 2^\gamma
 [r^k s^\gamma+s^k r^\gamma-(v\cdot w)(r^{k+\gamma-2}+s^{k+\gamma-2})]. \tag{3}
\]
At zero speed, terms involving the direction have value zero by continuity since \(k+\gamma>1\). For independent velocities of the same centered law \(F\), the last two terms vanish after integration by centering. This cancellation is needed even if the law has no reflection symmetry.

For a complete normalized history the moment equation therefore gives
\[
 \lambda(F)-\frac{m_k'}{k m_k}
 =-\frac{\langle |v|^k,Q(F,F)\rangle}{k m_k}
 \le 2^g C m_g .
\]
Use the two equal product moments after integration, the factor \(1/2\) of the weak operator, and the dilation formula for the moment in Section~\ref{FLOW}. Absolute integrability uses bounded moments through order \(k+g\). There is an instructive check on the choice of \(C\). At zero restitution for the centered law equally supported at two opposite unit vectors, half the pairs have opposite signs and for those pairs each outgoing squared speed is uniform on \([0,1]\). Hence the value required for the general coefficient is at least \(1/(2(k+2))=125/808\).

\section{Large frequencies and angular orders}\label{TAIL}
The estimates for the connecting rectangles use finitely many angular
degrees and a bounded interval of log frequencies. We first bound both
omitted ranges analytically and specify the remaining finite tests.

\subsection*{Statement and conventions}

Use dimension three and uniform probability on the scattering sphere. Put \(q=(1+\alpha)/2,\ z=1-q,\ K=q(2-q)\), so \(1/2\le q\le41/50\). Take \(g=\gamma,\ 0<g\le1,\ .55\le s\le1.95,\ 1<s+g<2,\ w=s+i\eta\). With probability variable \(v\) uniform on \([0,1]\) and Legendre polynomials normalized by \(P_j(1)=1\), use
\[
 A=(1-Kv)^{1/2},\quad p=(1-qv)/A,\quad
 d_j=1-\int_0^1 A^w P_j(p)\,dv-q^w B_j,\qquad
 B_j=\int_0^1 v^{w/2}P_j(\sqrt v)\,dv .
\]
The two post-collision speeds for unit relative velocity and a partner at rest are \(A,q\sqrt v\). Their cosines with the incoming direction are \(p,\sqrt v\). Use the homogeneous multipliers from \hyperref[D3]{D3},
\[
 r=g/2,\quad Y=\eta/2,\quad a=(j-s-g)/2,\quad b=(j+3+s)/2,\quad c=(a+b)/2,
\]
\[
 W_j=2^g\frac{\Gamma(a+r-iY)\Gamma(b+r+iY)}
                    {\Gamma(a-iY)\Gamma(b+iY)},\quad
 H_j=2^g\left|\frac{\Gamma(c+r+iY)}{\Gamma(c+iY)}\right|^2,\qquad
 M_j=\Re(W_jd_j).
\]
At a removable singularity in a gamma quotient one can take the continuation. The estimates below only use points with all factors defined. By complex conjugation take \(\eta\ge0\).

For \(0\le j\le6,\ |\eta|\ge160\) the bounds are
\[
                  M_j>.85\cdot160^g,\qquad M_j/H_j>.82.             \tag{T1}
\]
For all real \(\eta\), subject to the preceding conditions and each of the following rows,
\[
 M_j/H_j>h\quad(j\ge5),\qquad
 M_j/[j(j+1)]^{g/2}>u\quad(j\ge7,\ u\text{ specified}).             \tag{T2}
\]
\begin{center}\small\tabfit{\begin{tabular}{@{}lllll@{}}\toprule
row & \(s\) & \(g\) & \(h\) & \(u\)\\\midrule
0 & [.55,1.2] & [.80,1] & .480 & ---\\
1 & [.55,.80] & [.80,1] & .480 & .715\\
2 & [1,1.95] & [.0435,.35] & .550 & .645\\
3 & [1.20,1.95] & [.0435,.25] & .570 & ---\\
4 & [1.45,1.95] & [.0435,.15] & .595 & ---\\
5 & [1.65,1.95] & [.0435,.10] & .605 & ---\\
6 & [1.75,1.95] & [.0435,.07] & .615 & ---\\
\bottomrule\end{tabular}}\end{center}

Here Z refers to the auxiliary estimates immediately below. The constants are absolute. There is no additional factor depending on \(\alpha\). We use \hyperref[Z2]{Z2} for the gamma factors, \hyperref[Z3]{Z3} and \hyperref[Z5]{Z5} for the product formula and its bound on \(B_j\), and \hyperref[Z4]{Z4} for the large-degree Legendre inequality. Those ingredients do not use \(q\).

\subsection*{Auxiliary estimates Z}

\subclause{Z2}{Estimates on the gamma factors}

For a positive real part \(z>0\), Euler's formula gives
\[
 f_Y(z)=\Re\psi(z+iY)-\psi(z)=
 \sum_{n\ge0}\frac{Y^2}{(n+z)((n+z)^2+Y^2)} .
\]
This is nonnegative, decreasing and convex in \(z\). Indeed the summand with \(n=0\) has second derivative
\(2Y^2(6z^4+3z^2Y^2+Y^4)/[z^3(z^2+Y^2)^3]\).
The integral from \(n=0\) to infinity gives \(f_Y(z)\ge\tfrac12\log(1+Y^2/z^2)\). For \(j\ge5\), integrate \(f_Y(a+t)+f_Y(b+t)-2f_Y(c+t)\ge0\) from 0 to \(r\). Thus \(|W_j|/H_j\) is at least its value at zero frequency. Also
\[
 \frac{|W_j|}{W_j(0)}\ge
 [(1+Y^2/(a+r)^2)(1+Y^2/(b+r)^2)]^{g/4}.
\]

Write \(U_H(s,g)=W_j(0)/H_j(0)\), \(U_L(s,g)=W_j(0)/[j(j+1)]^{g/2}\). Both decrease in \(s\), since \(\psi(x+r)-\psi(x)\) decreases. The derivative \(2\partial_g\log U_H=\psi(a)+\psi(b+r)-\psi(c)-\psi(c+r)\) is nonpositive by concavity of \(\psi\). Also \(4\partial_g^2\log U_L=\psi'(b+r)-\psi'(a)<0\). These facts follow directly from the Euler series on the positive axis. Hence on an enclosure \(\ell\le s\le t,\ g_0\le g\le g_1,\ x\le\eta\le y\), use
\[
 U_H(t,g_1),\qquad \min_{g=g_0,g_1}U_L(t,g)
 \left[(1+x^2/(j-\ell)^2)(1+x^2/(j+3+t+g_1)^2)\right]^{g_0/4}
\]
as lower bounds for the moduli in (T2). The second estimate can omit its bracket. The arguments of these endpoint estimates stay positive even at corners lying outside \(s+g<2\).

For \(a>0\) write the phase of \(W_j\) as \(-P\). The function \(\Im\psi(z+iY)=\sum_{n\ge0}Y/((n+z)^2+Y^2)\) decreases in the positive real variable \(z\). Integrating the difference from the two gamma increments and bounding \(b-a\) by an integer \(k\) gives a telescoping sum. With \(a_*=(j-t-g_1)/2\) and \(k\ge 1.5+t+g_1/2\), this yields
\[
 0\le P\le p_*=\frac{g_1}2\sum_{m=0}^{k-1}
 \min\left\{\frac1{2(a_*+m)},\frac y{2(a_*+m)^2},\frac2x\right\}.
\]
Omit the last term of the minimum at \(x=0\). A frequency-independent bound uses only the first term. In particular \(P\le4/\eta\) for \(\eta>0\) and \(s+g<2\).

\subclause{Z3}{Large frequencies}

For \(j=0,1\) first shift \(a\) to \(a+1>0\), extracting \(1-g/(j-w)\), which has modulus at least \(1-1/\eta\) and argument of magnitude at most \(2/\eta\) for \(\eta\ge160\). The shifted separation is smaller and positive. Thus in these two degrees the total absolute phase is at most \(6/\eta\). The difference between the Euler sum for the digamma and its integral is bounded by \(\int_0^\infty |z+t+iY|^{-2}dt\le\pi/\eta\) for real \(z>0\). Consequently for \(\eta\ge160,\ j\le6\),
\[
 |W_j|\ge(\eta e^{-\pi/\eta})^g(1-1/\eta)^2,\qquad
 H_j\le(\eta\sqrt{1+81/\eta^2}\, e^{\pi/\eta})^g ,
\]
using \(2(c+r)\le9\). Without the shift the first bound holds for all positive frequencies and all \(j\ge5\) with the final factor omitted.

The phase allowance for \(j\le6\) here uses the telescoping argument with at most four terms after any shift. The loss factor \(1-1/\eta\) from a single recurrence can always be replaced by its square. Formula \hyperref[D3]{D3} gives \(B_j\). In each parity sequence its modulus decreases in steps of two, since the extra ratio has modulus at most one.

\subclause{Z4}{Legendre and modulus bounds}

At \(j\ge48\), the estimate \(|P_j(\cos\theta)|\le.82/\sqrt{j\sin\theta}\) holds. For completeness, \(y=\sqrt{\sin\theta}P_j(\cos\theta)\) satisfies \(y''+Vy=0\) with \(V=(j+1/2)^2+1/(4\sin^2\theta)\). Thus \(y^2+(y')^2/V\) increases up to \(\pi/2\). At the midpoint, for \(j=2n\) or \(2n+1\), this quantity is at most \((\binom{2n}n/4^n)^2\), using \(P_{2n+1}'(0)=(2n+1)P_{2n}(0)\). Integrate \(\sin^k x\) over \([0,\pi/2]\) and denote the result by \(I_k\). Then \(I_{2n}I_{2n-1}=\pi/(4n)\), \(I_{2n}<I_{2n-1}\), and \(\binom{2n}n/4^n=2I_{2n}/\pi\). The square is below \(1/(\pi n)\) with \(j/(\pi n)\le49/(24\pi)<.82^2\). Reflection covers the other half.

The proof also works at \(j\ge22\), using \(23/(11\pi)<.82^2\). For real \(x>1/2\),
\(\log(x-1/2)\le\psi(x)\le\log x\). Indeed compare the sum of \(1/(x+n)\) in the Euler formula with integrals on the intervals centered at \(n\) (convexity) and starting at \(n\) (decrease), then take limits. Thus at zero frequency
\[
 W_j(0)\ge[(j-s-g-1)(j+2+s)]^{g/2},\qquad H_j(0)\le (j+3/2)^g
\]
when \(j>s+g+1\). Use the lower endpoints of the two increments for the first inequality, and Jensen on the centered interval for the second. In particular replace the product by \((j-3)(j+2.55)\) for \(s+g<2,\ s\ge.55\), and use \(g\le1\) on ratios below one. Both resulting ratios rise with \(j\), as direct differentiation shows. By the four-term phase bound in \hyperref[Z2]{Z2}, using \(g\le1\), \(P\le2/(j-2)\) for the large degrees.

\subclause{Z5}{Product bound}

For \(|B_j|\) take \(X=\eta^2\) with grid 0, \((11/10)^i,\ -8\le i\le96\), and 10000. The modulus squared of the prefactor uses the left endpoint and \(s=\ell\). In each product ratio bound its squared modulus by \((X+m^2)/(X+d^2)\) where \(m=\max(|1+\ell-i|,|1+t-i|),\ d=4+\ell+i\) for the product index \(i\). Since \(d>m\), take the right endpoint. Beyond 10000 the prefactor alone bounds \(|B_j|\) by .02. These steps are in \nolinkurl{block.py}.

\subsection*{1. The angular variation and the large frequencies}

The identity
\[
 \sin\theta=q\sqrt{v(1-v)}/A,\qquad \theta=\arccos p
\]
and differentiation show that \(p\) decreases with \(q\) at fixed \(v\), and reaches its minimum at \(v=1/(2-q)\) at fixed \(q\). Thus \(\theta\) runs from 0 to \(\arcsin(q/(2-q))\) and back to zero. The angle lies in \([0,\Theta]\) where \(\Theta=\arcsin(41/59)\). The generating function
\[
 (1-t e^{i\theta})^{-1/2}(1-t e^{-i\theta})^{-1/2}
\]
gives nonnegative Fourier coefficients of \(F_j(\theta)=P_j(\cos\theta)\) with sum one and frequencies in \([-j,j]\). Hence \(|F_j|\le1,\ |F'_j|\le j,\ |F''_j|\le-F''_j(0)=P'_j(1)=j(j+1)/2\), using the differentiated generating function at one.

Let \(V_j\) be the total variation of \(F_j\) on \([0,\Theta]\). Split into \(n\) equal intervals of length \(h_0\). On each one the integral of \(|F_j'|\) is at most the absolute change in \(F_j\) plus \(j(j+1)h_0^2/4\). Indeed replacing \(F_j'\) by its midpoint value in the absolute and the signed integral costs at most \(j(j+1)h_0^2/8\) each. Summation by \nolinkurl{frequency.py} gives \(V_j<1.691\) for \(j\le6\) at \(n=128\). Substitute \(A\) in the first gain to obtain
\[
 \frac2K\int_z^1 A^{1+w}P_j((A+z/A)/(1+z))\,dA .
\]
Integration by parts with primitive \(A^{2+w}/(2+w)\) and \(|q^w B_j|\le2/\eta\) give
\[
 |1-d_j|\le\frac{(2/K)(2+2V_j)+2}{\eta}.
\]
For \(j\le6\) use \(K\ge3/4\). With \(\eta\ge160\) the bounds of \hyperref[Z3]{Z3} give the respective lower comparisons
\[
 \left(\cos(6/\eta)-\frac{(8/3)(2+2V_j)+2}{\eta}\right)
 e^{-\pi/\eta}(1-1/\eta)^2,\qquad
 \text{the same quantity times }\frac{e^{-\pi/\eta}}{\sqrt{1+(9/\eta)^2}}
\]
for \(M_j/160^g\) and \(M_j/H_j\). They increase with \(\eta\). The checked lower bounds at 160 exceed .8687 and .8504, proving (T1). 

At any \(j\) we can instead bound the cost on any interval \(q_L\le q\le q_R\) by \(C_j/\eta\), where
\[
 C_j=\frac{2}{q_L(2-q_L)}
       \left(2+2j\arcsin\left(\frac{q_R}{2-q_R}\right)\right)+2 .
\]
The subroutine ibp takes the maximum of these bounds on eight equal subintervals. For \(\eta>0,\ j\ge5\), \hyperref[Z2]{Z2} gives the phase \(-P\) of \(W_j\) with \(0\le P\le4/\eta\).

\subsection*{2. The unbounded degree range}

For \(j\ge50\), the estimate \(|P_j(\cos\theta)|\le.82/\sqrt{j\sin\theta}\) of \hyperref[Z4]{Z4} bounds the first gain by
\[
 .82\sqrt{2/j}\,(1-.525\cdot3/8)\operatorname{Beta}(3/4,3/4),
\]
since \(q\ge1/2,\ A^{s+1/2}\le1-.525(3/4)v\). The second gain costs at most \(.82^{.55}\max_{k=50,51}\sup |B_k|\). Here use the finite grid in \(\eta^2\) of \hyperref[Z5]{Z5} and its product recurrence at larger degrees. The implementation is Bbound in the inherited module. Denote the sum of the two costs by \(U_j\). By \hyperref[Z2]{Z2} and \hyperref[Z4]{Z4}, lower bounds for the left sides of (T2) are
\[
 \big(\cos(2/(j-2))-U_j\big)\frac{\sqrt{(j-3)(j+2.55)}}{j+1.5},
 \qquad
 \big(\cos(2/(j-2))-U_j\big)\sqrt{\frac{(j-3)(j+2.55)}{j(j+1)}} .
\]
These increase with \(j\). At 50 the bounds exceed .7314 and .7460.

\subsection*{3. Finite degrees by absolute gains}

Split \(1/2\le q\le41/50\) into \(k_0\) equal closed cells. On each, subdivide \(0\le v\le1\) into \(N\) equal closed intervals. For \(q\) in its current cell and \(v\) in each interval, the range of \(p\) has endpoints given by the two monotonicities of \S{}1. For its minimum include the critical point at \(q=q_R\) if it belongs to the interval. For the resulting angle interval \([\theta_1,\theta_2]\), bound \(|P_j(p)|\) by
\[
 \min\left(1,\max_{k=1,2}|P_j(\cos\theta_k)|
                +\frac{j(j+1)}{16}(\theta_2-\theta_1)^2\right).
\]
This is the linear chord bound using \S{}1. For a row \(\ell\le s\le t\), \(g_0\le g\le g_1\), multiply by \(A^\ell\) at the left endpoints of both \(v\) and \(q\). Sum with weights \(1/N\), add \(q_R^\ell\sup|B_j|\) as in \S{}2 and call the resulting upper bound \(U\).

For \(5\le j\le49\) the absolute comparison uses \hyperref[Z2]{Z2}, with \(U_H,U_L\) as defined there. Put \(a_*=(j-t-g_1)/2\), and choose \(k=3\) if \(1.5+t+g_1/2\le3\), otherwise 4. The code checks \(1.5+t+g_1/2\le4\). Take
\[
 H=U_H(t,g_1),\quad L=\min_{g=g_0,g_1} U_L(t,g),\quad
 p_*=\frac{g_1}4\sum_{m=0}^{k-1}\frac1{a_*+m}.
\]
The direct lower bounds are \(H(\cos p_*-U)\) and \(L(\cos p_*-U)\) whenever the bracket is positive. Any unresolved pair of row and degree on this cell is sent to \S{}4.

\subsection*{4. Frequency-dependent comparisons}

First check \(\eta\ge256\) by \S{}1 with \(\cos(4/256)-C_j/256\), where \(C_j\) denotes the uniform bound obtained from the eight subintervals. Multiply this positive lower bound by \(H\) for the first comparison. For the second one, multiply by
\((256e^{-\pi/256}/\sqrt{j(j+1)})^{g_0}\), using the digamma integral in \hyperref[Z3]{Z3} with the unshifted arguments. The base exceeds one since \(j\le49\).

On \(0\le x\le\eta\le y\le256\) refine in \(s,g,\eta,q\) as needed with closed bisected children. Cells with \(\ell+g_0>2\) are outside the target. Lower \(t\) to at most \(2-g_0\) and \(g_1\) to at most \(2-\ell\). Recompute \(H,L\) on these cells using \hyperref[Z2]{Z2}, now multiplying \(L\) by
\[
 [(1+x^2/(j-\ell)^2)(1+x^2/(j+3+t+g_1)^2)]^{g_0/4}.
\]
Use the phase bound
\[
 p_*=\tfrac{g_1}2\sum_{m=0}^{k-1}
 \min\{1/(2(a_*+m)),\,y/(2(a_*+m)^2),\,2/x\},
\]
omitting the third term at zero. Its replacement there by 100 is inactive since \(j\ge5\). For \(x\ge16\) the bound \(\cos p_*-C_j/x\) can suffice. Otherwise use the following enclosure.

Evaluate \(d_j\) at the eight corners in \(s,\eta,q\). For the first integral in \S{}1 expand the polynomial in \(A+z/A\), using powers of \(A\) in the primitive. At exponent \(-1\), use \(-\log z\). For the second gain use the product in \hyperref[Z3]{Z3}. Both pure second derivatives in \(s,\eta\) have modulus at most
\[
 C(\ell)=\frac4{(3/4)(\ell+2)^3}+\log^22+\log 2+\frac12.
\]
Indeed extend the transformed first integral to \(A=0\) \textbf{after} replacing the polynomial by its bound one, and integrate \((\log A)^2 A^{\ell+1}\). In the second integral bound by \(\int_0^1(\log 2-\tfrac12\log v)^2\,dv\).

For \(q\), write the first vector in its plane as \(1-q b_0\), with \(|b_0|=\sqrt v,\ \Re b_0=v\). The first two derivatives of its complex log are bounded by \(1/A,1/A^2\) in modulus. Differentiating \(A^wF_j(\theta)\) twice, the bound in \S{}1 gives cost at most \((|w|+j)(|w|+j+1) A^{s-2}\). The factor \(q^w\) costs at most \(|w|(|w|+1)q^{s-2}\), and \(|B_j|\le1\). As \(A^2\ge1-v\) and \(s<2\),
\[
 \int_0^1 A^{s-2}\,dv+q^{s-2}\le 2/s+2^{2-s}<7
\]
throughout the given range. Thus the error in complex trilinear interpolation is bounded by
\[
 E=\tfrac18 C(\ell)((t-\ell)^2+(y-x)^2)
        +\tfrac78 (3+j+y)^2(q_R-q_L)^2
\]
with the current \(q\)-cell endpoints. This follows by successively interpolating one variable, since each interpolation operator has norm one. For \(0\le P\le p_*<1\), the minimum
\[
 \min_{\rm corners}\{\cos(p_*)\Re d_j+p_*\min(\Im d_j,0)\}-E
\]
bounds \(\Re(e^{-iP}d_j)\) from below when each corner has positive real part, checked explicitly. The error is subtracted once because rotation preserves modulus. Multiply this bound by \(H,L\) and require both applicable lower comparisons to be strict.

\subsection*{5. Exact range tested}

Use the connecting directory's \nolinkurl{tail/frequency.py}, \nolinkurl{tail/certify.py} with 160 bits, 32 restitution cells and 256 incidence cells, and \nolinkurl{tail/bind.py}. The finite degree comparison covers each of the seven rows and all 45 degrees 5 to 49. There are 10080 combinations of row, degree and restitution interval. Of these 9746 close by the absolute comparison and 334 require the frequency-dependent comparison. In the latter every initial subcell and both children of every required split must pass. Binding means that the appropriate row supplies the degree bounds for each of the 24 and 26 comparisons, and (T1) pays for all the low-degree ceilings beyond 160. In particular for the first table the tail lower bound only has to exceed \(a\), since \(0<\rho\le1\). For the second table each listed grouped ceiling is checked separately. See Appendix~\ref{REPLAY} for the exact file list.

\section{Lower bounds for the two multipliers}\label{SYMBOL}
We bound the multipliers of \step{D3} from below. In low degrees the
bound depends on frequency. Keeping this dependence produces the
derivative term in the dual estimate of Section~\ref{ENTRY}.

\subsection*{Middle rectangles}

Use
\[
 s=19/20,\qquad 1/2\le q=(1+\alpha)/2\le41/50,\qquad .35\le g=\gamma\le .80 .
\]
In particular \(1<s+g<2,\ 2<p=2s+g<4\). The proof of the translated identities, the shift in degrees 0 and 1, the gain primitives and the moment-corrected limiting argument in Section~\ref{FORMS} \hyperref[D3]{D3} apply verbatim. We give the changed bounds below. All decimal constants in comparisons are rational.

\subsubsection*{Claimed inequalities}

For the four \textbf{closed} restitution ranges with successive endpoints \(0,.2,.36,.50,.64\), indexed from zero, use \nolinkurl{params.txt}. For each power knot \(g=n/100,\ n=35,40,\ldots,80\) the first two fields are \(n\) and the range index. The next five entries divided by 10000 give \(D_j\) and the last five divided by 1000 give \(K_j\), \(0\le j\le4\). Between knots interpolate \textbf{the two coefficients}
\[
 a_j=1/D_j,\qquad b_j=1/(D_j K_j^2)
\]
linearly, and define \(D_j=1/a_j,\ K_j=\sqrt{a_j/b_j}\) there. These letters for the quadratic form are separate from the gamma-function arguments in \hyperref[D3]{D3} and Section~\ref{TAIL} \hyperref[Z4]{Z4}. Then
\[
 M_j/H_j\ \ge\ .49-\frac{1}{a_j+b_j\eta^2}\quad (j\le4),\qquad
 M_j/H_j\ge .49 \quad(j\ge5).                                      \tag{1}
\]
For the other comparison use \nolinkurl{atlas.json}. A band has endpoints l,h in thousandths of power. Put \(V_j\) equal to the entries of V divided by 1000 for \(j\le6\). In higher degrees put
\[
 V_j=L_j[j(j+1)]^{g/2},\qquad
 L_7=.728,\quad L_8=.818,\quad L_{9:21}=.838,\quad L_{j\ge22}=.645 .
\]
Each row \([i,k,v,A,T]\) denotes \(u_{ik}=v/1000,\ e_{ik}=A/1000,\ t_{ik}=T/10\), also usable with \(i,k\) exchanged. For \(C_{ikj}\) the Legendre product probabilities,
\[
 M_j\ge V_j,\qquad
 \sum_j C_{ikj}M_j\ge u_{ik}+e_{ik}\frac{\eta^2}{t_{ik}^2+\eta^2}.     \tag{2}
\]
This second inequality is a separate lower bound for a group at the same frequency. It replaces the sum of the individual floors on that group.

\subsubsection*{Bounded boxes}

Use \nolinkurl{symbol.py}, \nolinkurl{multipliers.py}, \nolinkurl{latecheck.py} for \(0\le\eta\le160,\ 0\le j\le6\). For \(7\le j\le21\) \nolinkurl{middle.py} tests the second comparison after division by \([j(j+1)]^{g/2}\) up to \(\eta=5j\). Evenness covers negative frequencies. All grids and adaptive splits have exact rational endpoints. The programs use the following chord bounds with curvature times squared length divided by eight, also for complex values by the integral remainder.

\par\smallskip\noindent\textbf{1.} The second frequency derivative of the defect costs at most 2 by Section~\ref{TAIL} \S{}4 since the second derivative bound there at s=.95 is less than 2. In its second \(q\) derivative the first gain costs at most
\((j+2+|\eta|)^2\int_0^1 v A^{s-2}\,dv\).
Indeed in the plane of \(e-q b\), the first and second derivatives of the complex logarithm cost \(\sqrt v/A\) and \(v/A^2\), since \(|b|=\sqrt v\). Differentiate the homogeneous factor and angular polynomial, whose first two angle derivatives cost \(j,j^2\) by the positive Fourier expansion. The integral is at most \(1/[(s/2)(1+s/2)]\) by \(A^2\ge1-v\). The second gain costs at most the same polynomial times \(2^{2-s}2/(s+2)\), using \(|B_j|\le2/(s+2)\). The two scalar coefficients sum to less than 3.
\par\smallskip\noindent\textbf{2.} Write the multiplier factor as \(R\exp F\) with \(R=1-g/(j-w)\) for \(j<2\), otherwise 1. The log \(F\) is the shifted log in \nolinkurl{bounds.py} minus, as appropriate, zero, \(\log H_j\) or \((g/2)\log(j(j+1))\). Let \(u=(j-s)/2+\mathbf1_{j<2},\,v=(j+3+s)/2,\,c=(2j+3)/4\). For \(\eta\in[x,y]\) bound the trigamma at real part \(z>0\) and imaginary part \(\pm\eta/2\) by
\[
 T(z)=\min\{z^{-2}+z^{-1},\,4/x^2+\pi/x\}
\]
with the second bound disabled at zero. This is the Euler series bounded by the first summand and an integral. Thus a frequency curvature bound for \(F\) is
\([T(u)+T(u-g/2)+T(v)+T(v+g/2)]/4\),
plus \([T(c-g/4)+T(c+g/4)]/2\) when subtracting \(\log H_j\). Over \(g\in[l,r]\), a power curvature bound \(d_2\) is \([T(u-r/2)+T(v+l/2)]/4\), plus \([T(c-r/4)+T(c+l/4)]/8\) in the same case. The code also pays the latter additions for the linear normalization. All real arguments are at least \(1/8\). For the first derivative in \(g\), the digamma estimate in \hyperref[D3]{D3} gives \(|\psi(z)|\le\log82+\pi/2+1/\Re z\) here, since \(1/8\le|z|<82\). For the two variable arguments use \(\Re z\ge1/8,1.975\) respectively, with coefficient \(1/2\) each. A subtraction of \(\log H_j\) cancels the \(\log 2\) term and uses two further half coefficients with \(\Re z\ge .55\). The linear normalization costs less than 3.1 instead. In every case \(|F_g|\le20\).
\par\smallskip\noindent\textbf{3.} At fixed frequency let \(F_l,F_r\) denote its two endpoint values enclosed over the frequency cell by the previous chord. With \(\Delta=r-l\), put
\[
 U=\max_{i=l,r}|\exp F_i|\,e^{d_2\Delta^2/8},\quad
 J=\min\{20\Delta,|F_r-F_l|+d_2\Delta^2/2\},\qquad R_*=\max_{i=l,r}|R(i)|.
\]
Then \(U\) bounds \(|\exp F|\), \(J\) bounds \(\Delta|F_g|\) by comparison with the average derivative, and \(R_*\) bounds \(|R|\) by convexity. At either \(q\) endpoint, the power interpolation charge is at most
\[
 \tfrac18 |d_j|U\{R_*(J^2+d_2\Delta^2)+2|R_g|J\Delta\}.
\]
At the actual power use the \(q\)-interpolation charge \(3UR_*(j+2+y)^2(\Delta q)^2/8\). On the right in (1) take the upper frequency \(y\), then add the concavity error \((P-Q)^2/(4\min(P,Q)^3)\) for the negative reciprocal, where \(P,Q\) are \(a_j+b_jy^2\) at the two power endpoints. The right side of (2) increases in frequency. Add the grouped lower bounds at each power endpoint with nonnegative weights before taking the smaller one. Only strictly positive residuals are accepted. A grouped row with \(k=0\) includes the corresponding single-degree floor by the checked equality \(u_{i0}=V_i\).

\subsubsection*{Unbounded regions}

\nolinkurl{high.py} uses the following estimates at \(\eta=160\) with lower power .35, upper .8 and \(q\) split at .65. All factors used for the lower bounds improve with frequency. They give \(M_j/H_j>.49,\ M_j>3.5\) for \(j\le6\). Every grouped ceiling is at most 3.5.

For \(j\ge7\), the same estimates give a phase at most
\(\sum_{i=0}^2 .2/((j-s-.8)/2+i)\), since the two centers are separated by \(1.5+s+g/2<3\). Put \(U=(j-2.75)(j+2.95)\). Integrating \(\psi(x)\ge\log(x-1/2)\) at the lower ends of the increments and using the zero-frequency minimum for the modulus ratio gives
\[
 |W_j|/H_j\ge[U/(j+1.5)^2]^{.4},\qquad
 |W_j|/[j(j+1)]^{g/2}\ge[U/(j(j+1))]^{.4}.
\]
The second gain integral \(|B_j|\) is at most .100, .056, .036 from degrees 7, 13, 21 respectively. For the first two degrees of each parity pair clear the squared denominators of the product in \hyperref[D3]{D3} and Section~\ref{TAIL} \hyperref[Z4]{Z4}, in the variable \(\eta^2\). The program checks positive Bernstein coefficients on a subdivision of \([0,10000]\) and positive coefficients after translation on the remaining half-line. The product recurrence propagates the bounds. Use the same first-gain rectangles in panel by Section~\ref{TAIL} \S{}4 since the second derivative bound there at s=.95 is less than 2 for \(7\le j\le21\). They all cost below .30. For (1) multiply the modulus ratio by the cosine of the phase bound less the two gain bounds, retaining \(q^s\le.82^s\) on the second. For (2) in these degrees above \(5j\), use the lower modulus \((\eta e^{-\pi/\eta})^g\), with no recurrence, phase below .18 and combined gain at most .40, checked in \nolinkurl{middle.py}.

For \(j\ge22\) improve the Legendre estimate to \(.82/\sqrt{j\sin\theta}\). In the midpoint proof in \hyperref[D3]{D3} and Section~\ref{TAIL} \hyperref[Z4]{Z4} write \(j=2n\) or \(2n+1\). For \(I_k=\int_0^{\pi/2}\sin^k x\,dx\), integration by parts gives \(I_{2n}I_{2n-1}=\pi/(4n)\) and \(2I_{2n}/\pi=\binom{2n}n/4^n\). Since \(I_{2n}<I_{2n-1}\), the squared midpoint bound is at most \(1/(\pi n)\) for both parities. Now \(j/(\pi n)\le23/(11\pi)<.82^2\). Hence the first gain costs at most
\[
 .82(1-.725\cdot3/8)\operatorname{Beta}(3/4,3/4)\sqrt{2/22}.
\]
With this bound both required comparisons follow at 22 and then for larger degrees by monotonicity of the two rational ratios and phase bound. This completes (1) and (2) subject to the specified inputs and enclosures.

For clarity, the auxiliary estimates used in this part follow here. The two gamma increments in Section~\ref{TAIL} have imaginary parts of opposite signs by the Euler series. Each phase at \(\eta\ge160\) costs at most \(g(\pi/2+\pi/\eta)/2\) by the digamma integral bound of Section~\ref{TAIL} \hyperref[Z3]{Z3}. The recurrence adds at most \(2g/\eta\), with modulus at least \(1-g/\eta\). Apply the modulus estimates there with the latter improvement, and the first-gain integration by parts in Section~\ref{TAIL} \S{}1 with the crude variation \(j\arcsin(q_R/(2-q_R))\). This is the test in \nolinkurl{high.py}. Section~\ref{TAIL} \hyperref[Z2]{Z2} and \hyperref[Z4]{Z4} give the modulus and phase bounds for \(j\ge7\). The power \(g/2\) in the two large-degree lower ratios may be replaced by .4 because the bases are below one, as is clear on expanding. For the first-gain rectangles split the \(q\) range into 32 equal cells and \(v\) into 512. Use the endpoint rule of Section~\ref{TAIL} \S{}3 for the cosine, interpolate \(P_j\) in the cosine, and charge \((j-1)j(j+1)(j+2)/64\) times the squared cosine width. Indeed differentiating the Legendre generating function twice gives nonnegative Fourier coefficients in the angle, hence \(\sup|P_j''|=P_j''(1)=(j-1)j(j+1)(j+2)/8\). This follows directly by expanding the two factors with exponent \(-5/2\) after differentiation. The Bernstein check of a polynomial \(\sum_{a=0}^N f_a t^a\) transported to \([0,1]\) uses the coefficients \(\sum_{a\le b}f_a\binom ba/\binom Na\) at index \(b\), since the binomial expansion reproduces each monomial as the average of these binomial ratios. Positive coefficients imply positivity. The phase and modulus estimates for the other degree ranges are precisely Section~\ref{TAIL} \hyperref[Z2]{Z2}--\hyperref[Z4]{Z4}. The upper bound on \(|z|\) in the digamma test uses \(\eta\le160\) only for \(j\le6\) and \(\eta\le5j\) for the others.

\subsection*{Connecting rectangles}

\subsubsection*{2. Scalar comparisons}

In the connecting rectangles the scale is
\[
                  \rho=1-.51\alpha^2,\qquad .791104\le \rho\le1.
\]
For the first table read lc and hc as the two endpoint values of \((g,a,P_-,P_+)\) in ten-thousandths. Use affine interpolation of each coefficient. Read each pair of integers in left and right as \(D_j,K_j\) in the same units. Interpolate \textbf{the coefficients} \(a_j=1/D_j,\ b_j=1/(D_jK_j^2)\) affinely in \(g\) between the two endpoints. The test is
\[
 \frac{M_j}{H_j}\ \ge\ \rho L_j,\qquad
 L_j=\begin{cases}
 a-(a_j+b_j\eta^2)^{-1},&0\le j\le4,\\
 a,&j\ge5 .
 \end{cases}                                                        \tag{1}
\]
The second table requires both the individual lower bounds \(M_j\ge V_j\) and the grouped inequalities of (2) below, with \textbf{no} factor \(\rho\). In the latter \(P_iP_k=\sum_j C_{ikj}P_j\), and the right side is \(V+B_0\eta^2/(T^2+\eta^2)\) in the units specified there. The coefficients are nonnegative and sum to one. The \(k=0\) inequalities also supply the corresponding individual floors. The order of taking the weighted sum and bounding from below matters.

The uniform tail estimates give (1) at all \(j\ge5\), the second table at \(j\ge7\), and both tables at \(0\le j\le6,\ |\eta|\ge160\). See the binding test for the row-by-row substitution. It suffices to cover \(0\le j\le6,\ 0\le\eta\le160\), with some redundancy in (1).

\subsubsection*{3. Interpolation on closed cells}

The following gives details for \nolinkurl{guarded.py}. Use a log-frequency interval \([x,y]\subset[0,160]\), a power interval \([b,h]\) within the current row and a restitution interval in the coordinate \(q\in[l,r]\). Each split makes two closed children sharing a rational endpoint. At the frequency and restitution corners evaluate the first integral in \(d_j\) by substituting \(t=(A+(1-q)/A)/(2-q)\), \(dv=-2A\,dA/[q(2-q)]\). All denominators of the power primitives are nonzero since \(s\) is nonintegral. Evaluate \(B_j\) by the displayed product. Use the ball formulas and shifted logarithms.

\textbf{Frequency and power.} At each endpoint in \(q\), enclose \(d_j\) over frequency by its endpoint chord, enlarged in each complex coordinate by \(e^{-2}(y-x)^2/s^2\). This follows from \(2\sup_{0<t\le1}t^s\log^2 t=8e^{-2}/s^2\) for the second derivative. Write the full complex multiplier as \(d_j R\exp F\), with \(R=1-g/(j-w)\) for \(j=0,1\), and \(R=1\) otherwise. Shift the first gamma quotient once for \(j=0,1\) and subtract \(\log H_j\) only for (1). More explicitly, put
\[
 u=(j-s)/2+\mathbf1_{j<2},\quad v=(j+3+s)/2,\quad
 T_0(z)=\min(z^{-2}+z^{-1},4/x^2+22/(7x))
\]
with the second option omitted for \(x=0\). The Euler series for the trigamma function and a decreasing integral give \(T_0\) as an upper bound on its absolute value at \(z\pm i\eta/2\). For \(F_{\eta\eta}\) use
\[
 [T_0(u)+T_0(u-g/2)+T_0(v)+T_0(v+g/2)]/4
\]
plus \([T_0(c_j-g/4)+T_0(c_j+g/4)]/2\) for (1). This gives the frequency chord enclosure of \(F\) at each power endpoint. Evaluate \(R\) directly over frequency. For \(F_{gg}\) take the bound \(d_2=[T_0(u-h/2)+T_0(v+b/2)]/4\), adding \([T_0(c_j-h/4)+T_0(c_j+b/4)]/8\) for (1). The shifted real arguments are at least \(1/20\), and the digamma estimate in the cited calculation gives \(|F_g|\le40\).

With \(\Delta=h-b\) and the frequency enclosures \(F_b,F_h\), define
\[
 U=\max_{i=b,h}|\exp F_i|e^{d_2\Delta^2/8},\quad
 J=\min(40\Delta,|F_b-F_h|+d_2\Delta^2/2),\quad R_0=\max_{i=b,h}|R(i)|.
\]
The real chord and comparison of a derivative to its mean give \(|R\exp F|\le m=R_0U\) and \(\Delta|F_g|\le J\). Thus a power chord for the multiplier costs at most
\[
 G_j= |d_j| U\,[R_0(J^2+d_2\Delta^2)+2|R_g|J\Delta]/8.
\]
The code uses the larger value from the two \(q\) endpoints. All right sides increase with frequency, so fix frequency \(y\) there. For \(j\le4\) in (1) with denominator values \(P,Q>0\) at the power endpoints, add \((P-Q)^2/(4\min(P,Q)^3)\) for the power interpolation of the reciprocal. This follows from its second derivative and \(\rho\le1\).

\textbf{Restitution.} For the first gain write the outgoing planar vector as \(1-qb_0\), with \(\Re b_0=v,\ |b_0|=\sqrt v\). The first two \(q\) derivatives of its complex logarithm are bounded in modulus by \(\sqrt v/A,\ v/A^2\). By the positive cosine expansion of Section~\ref{TAIL} \S{}1, the first two angle derivatives of \(P_j(\cos\theta)\) are bounded by \(j,j^2\). The product rule bounds the second \(q\) derivative of the first integrand by
\[
 (|w|+j)(|w|+j+1)v A^{s-2}.
\]
Use \(A^2\ge 1-v\), integrate \(v(1-v)^{s/2-1}\), and bound the product in \(B_j\) by the prefactor since each quotient has modulus at most one. Writing \(u_0=\sqrt{s^2+y^2},\ u_1=\sqrt{(s-1)^2+y^2}\) gives
\[
 |(d_j)_{qq}|\le C_j=
 \frac{(u_0+j)(u_0+j+1)}{(s/2)(1+s/2)}
 +\frac{2u_0 u_1\,2^{2-s}}{\sqrt{(s+2)^2+x^2}} .
\]

For the power derivative bound here use \(|\psi(z)|\le\log82+\pi/2+1/\Re z\) by \hyperref[D3]{D3} with \(1/20\le|z|<82\). The two arguments in the half-weighted power derivatives of the shifted quotient have real parts at least \(1/20,3/2\), and those from the normalization at least \(1/2\). Even adding the \(\log 2\) term gives a bound below 40. As usual a chord on an interval of length \(h\) incurs at most \(h^2/8\) times a second derivative bound by integrating the piecewise-linear Dirichlet Green kernel.

\textbf{Actual interval test.} The replay uses the entire interval up to 160 and then (T1). In this replay replace \(C_j\) by \(7(3+j+y)^2\) using \(2/s+2^{2-s}<7\), and the frequency padding on \(d_j\) by \(11(y-x)^2/40\) using the upper second derivative bound \(4/[(3/4)(s+2)^3]+\log^22+\log 2+1/2<2.2\) of Section~\ref{TAIL} \S{}4. At each power endpoint bound the product \(\rho L_j\) from above by the larger of its two \(q\) endpoint values, regardless of sign. Interpolate the left side in \(q\) alone and take the power chord of the residual for the actual \(q\), retaining the reciprocal charge. The later change to the variable Q in \nolinkurl{guarded.py} affects the splitting decision only.

For each group first add the real lower bounds at common \(q,g\) corners with their nonnegative Legendre weights, then take the minimum and subtract the weighted interpolation costs. Here the true \(\rho\) is held fixed in the interpolation of the threshold. Its two endpoint values bound it as \(q\ge1/2\). The upper threshold at \(y\) works on the entire frequency interval. Thus no mixed derivative estimate is needed. The bound 2.2 on the frequency curvature follows at \(\ell=.55\) and above from Section~\ref{TAIL} \S{}4. Start from all unit frequency intervals and full closed rows, including the complete \(q\)-range of each row, and bisect on failure. The depth limit raises failure and does not close a cell.

The following are hypotheses for the radius verification. They must be checked with the \textbf{new} table, at every real log frequency \(\eta\) and throughout its closed rectangles. The symbol \(M_j\) here is the Fourier multiplier without division by \(H_j\). Require \(M_j\ge V_j\), where for \(0\le j\le6\) the values are the entries of V divided by \(1000\). For \(j\ge7\) take
\[
 V_j=L[j(j+1)]^{g/2},\qquad L=.645\ \text{on the lower bands},\quad L=.715\ \text{on the upper bands}.
\]
For the positive Legendre product probabilities \(P_iP_k=\sum_j C_{ikj}P_j\), each entry \([i,k,v,A,T]\) of rows requires
\[
 \sum_j C_{ikj}M_j(\eta)\ \ge\
 u_{ik}+e_{ik}\frac{\eta^2}{t_{ik}^2+\eta^2},\qquad
 (u_{ik},e_{ik},t_{ik})=(v/1000,A/1000,T/10).
 \tag{2}
\]
For these finite tests \(\max\{V_j\ (j\le6),\,u_{ik}+e_{ik}\}<.79\cdot160^l\) on each band. The grouping uses (2) for \(1\le i\le3,\ 0\le k\le 6-i\), using \(C_{ikj}=C_{kij}\) when needed. For all remaining pairs use \(u_{ik}=\sum_j C_{ikj}V_j,\ e_{ik}=0\). In particular high input degrees never need a missing grouped estimate.

\section{Reflection and quadrature in the meridional plane}\label{GRAM}
The comparison at a fixed partner will use reflections about the origin.
We give the integration rule for its Gram matrix here. In particular the
two radii of a reflected pair belong to the same integral.

\subsection*{Integral and panel geometry}

For the order \(m\), use complex azimuth \(e^{im\varphi}\) and a consistent common sign for the associated Legendre functions. In \(x=y-z\) coordinates with \(z=e_3\), \(r=|x|\) and \(R=|x+2z|\),
\[
 \mu=(R^2-r^2-4)/(4r),\qquad Z=r^2(1-\mu^2).
\]
The perpendicular distance squared \(Z\) is unchanged on exchanging the two radii. The harmonic, omitting the azimuthal factor, is
\[
 \sqrt{\frac{(2j+1)(j-m)!}{(j+m)!}}\ P_j^{(m)}(\mu)\, Z^{m/2}/r^m
\]
where the superscript denotes differentiation. The reflected value interchanges \(r,R\) and multiplies by \((-1)^m\) from the azimuth. Each term in the parity average has factor \(1/2\) and the second has the extra \(\varepsilon\). Azimuthal integration of \(dy/(4\pi)\) gives \(rR\,dr\,dR/4\), since \(d\mu=R\,dR/(2r)\). Fold across \(r=R\) for \(rR\,dr\,dR/2\). In the even order-zero sector the radial correction is unchanged by this folding. Its sign can be absorbed into its free coefficients.

The geometry is exactly \(\ell\le r\le R\le L,\ R-r\le2\le R+r\). On each log cell pair the boundaries are clipped against \(R\ge r,2-r\) and \(R\le 2+r\). The changes of affine branch are among 1 and the intersections with the two horizontal cell edges, since the log cells are either identical or disjoint up to endpoints. The generators \nolinkurl{geometry.py} and \nolinkurl{forms.py} gives 504 nonempty trapezoids, including triangles. Integrate using \(r\) affine on its interval, \(R\) affine between the two edges at \(r\), giving a bilinear map of the square and its nonnegative Jacobian. Let \(a_0,b_0\) be the lower radii of the full original cell pair. They satisfy \(a_0\le b_0,\ a_0+b_0\ge16/9\) because the upper radii sum to at least two. The full rectangle has positive \(W_i\), even at the lower corner, by the knot tests in Section~\ref{ENTRY}. Use the bilinear corner chord of \(1/W_i\) in \(r,R\). It is an upper bound by separate convexity. Multiplying the entire absolute square by that chord preserves the direction of comparison.

The code assembles all squares against the local affine log hats and, where needed, the 15 radial functions of Section~\ref{ENTRY}. It includes \(Z^m\) in the weight when taking products. For economy the harmonic vectors always use \(D_j^{(0)}=(.770,.292,.412,.230,.080)_j\). To represent the current \(I\) the nodal coordinate is \(I_j/\sqrt{D_j^{(0)}}\). Thus the energy per component in these coordinates must be multiplied by \(D_j^{(0)}/D_j\), with the \textbf{current} \(K_j\).

\subsection*{Quadrature error including the thin cells}

Use the positive Gauss--Legendre product rule of orders \(n=32\) and \(33\) with interval nodes and weights. Here is an explicit deliberately loose error bound. Treat one variable in \([-1,1]\) as complex in the disk of radius 10, keeping the other real. Both coordinates are affine in the variable under consideration. Their relative deviations from their real midvalues are at most \(10/17\) because the ratio of upper to lower radius in either cell is \(9/8\). Their real parts are positive and the real part of either squared coordinate is at least .15 times the squared midvalue, by \(1/2-(10/17)^2>.15\). The log hats have modulus below 11, by the log power series at the midpoint and the end ratio.

The quantity \(r\mu\) is a polynomial of degree at most two in this variable. Its absolute values at \(-1,0,1\) are at most \(9a_0/8\). Thus the disk bound by interpolation is \((1+10+200)9a_0/8\). The other numerator uses \(b_0\). It follows that both incident cosines have modulus below 600 and \(|1-\mu^2|^{1/2}<601\). A harmonic with the azimuth removed has modulus bounded in the product estimate by \(3\cdot9\cdot4!\cdot601^4<10^{14}\), since the Legendre coefficient absolute sum through degree four is at most 9 for each polynomial. The paired product is analytic also at \(Z=0\), because its total factor is \(Z^m\), and radial corrections occur only for \(m=0\). For the correction denominators \(1+((r^2+R^2)/2-1)/S_i^2\), the real part exceeds .1 if \(S_i=1\), by \(.15(a_0^2+b_0^2)/2>.1\), and is at least .75 otherwise. No branch choice is made on a nodal zero.

Each single basis factor with the radial power and hat is consequently bounded by \(10^{16}(1+a_0^{-\nu})\) in this product estimate. The bilinear chord has modulus below \(10^5\) from the corner bound and linear coordinates (each affine fraction and its complement has modulus at most 11). With both changes of variable to unit intervals, the folded volume including Jacobian is bounded by \(100 a_0^2 b_0^2\), since the real panel widths are at most \(a_0/8,b_0/8\) and the affine width in the disk is bounded by \(11b_0/8\). Thus a bound \(10^{57}\) on a local integrand entry suffices, using \(a_0^{2-2\nu}<210000,\ b_0<12500,\ \nu=1.325\) in the middle or \(1.5\) in the connections. Here all analytic extensions of real products use their real polynomial expressions. No complex conjugation is applied to the varying coordinate.

The Bernstein ellipse of parameter 19 is inside the disk. The change \(t=(w+w^{-1})/2\) and the Laurent coefficient bound on \(|w|=19\) bound the Chebyshev coefficients by \(2\cdot10^{57}19^{-k}\). Truncate after degree \(2n-1\). Both the positive quadrature and the integral for each unit interval have norm one, and agree on the truncation. Applying the one-variable error twice gives at most \(12\cdot10^{57}19^{-2n}\) per entry per panel. Each global entry aggregates at most four such entries per panel due to shared hats. The total per entry is less than \(2^{-44}\). The rounded integers in each saved Gram array represent multiples of \(2^{-48}\) within a further \(2^{-44}\) of the interval quadrature. Both estimates are absolute, also for nearly vanishing entries.

The bound for the piecewise linear function on the log scale follows from \(1+\log(17/7)/\log(9/8)<11\), including the distance of the midpoint to the cell boundaries in log coordinates. For the reciprocal chord the corner reciprocals are at most 100. The radial-factor bound allows \(11\cdot10^{14}(17/7)^{3/2}<10^{16}\) and covers the correction factors as well. For the final product use
\[
 100\cdot 10^5\cdot10^{32}\cdot4\max(210000,12500^2)\cdot12500^2<10^{57}.
\]
The chord bound does not require the chorded reciprocal to equal the true reciprocal at noncorner nodes. On real panels integrate an upper bound on a nonnegative square.

The Gauss nodes are the \(n\) roots of \(P_n\), all simple and interior since otherwise multiplying by the product of the sign-changing linear factors gives a nonzero one-sign integral contradicting orthogonality. Weights are integrals of the Lagrange cardinal functions. Division by \(P_n\) proves exactness up to degree \(2n-1\), and integration of the squares of the cardinal functions proves positivity. Equivalently the reproducing kernel up to degree \(n-1\) gives the weights: summing the three-term recurrence after multiplying by \(P_j(y)\) and antisymmetrizing gives
\[
 (x-y)\sum_{j<n}(2j+1)P_j(x)P_j(y)
 =n[P_n(x)P_{n-1}(y)-P_{n-1}(x)P_n(y)].
\]
At a root \(x\) the diagonal equals \((1-x^2)P_n'(x)^2\) by the Legendre derivative identity, so its reciprocal is the probability weight. The code uses the weights for Lebesgue measure and affine changes of interval. See Appendix~\ref{REPLAY} for enclosure conventions.

\section{Dissipation at a fixed collision partner}\label{ENTRY}
We prove the first lower bound used in \step{B2}. The positive part
of the multiplier acts on all degrees. To control the possible deficits
in degrees zero through four, we estimate a dual quadratic form separately
in each azimuthal order.

\subsection*{Common dual estimate}

Use the bounds of Section~\ref{SYMBOL} and \hyperref[D3]{D3}, with \(G=G_H\), \(B=B_p\). For the connecting regions divide \(D_z\) by \(\rho\) throughout this argument and denote the quotient by \(D_z^{\circ}\). In the middle set \(D_z^{\circ}=D_z\), \(a=.49\). The coefficient in the middle can depend on the azimuthal order for odd parity. A uniform coefficient there means the smallest allowed coefficient. One may make all reductions first on smooth compact inputs. For \(z\ne0\), the transformation \(S_\beta\) on \(H,z\) scales \(D_z\) by \(\beta^{p+g}\) and \(B\) by \(\beta^p\), directly by the collision rate and Fourier substitution. Align \(z\) with the polar axis. The projections in log frequency commute with azimuthal rotations around this axis, so that different signed azimuthal orders are orthogonal. Conjugation gives identical bounds for the two signs. At zero partner speed use the spherical floors for all \(j\ge1\).

For each of the 24 closed connecting rectangles in \nolinkurl{weights.json} write \(l,h,s,a\) for the fields of these names divided by 10000. The four fields in lc and hc denote respectively the power, \(a\), odd coefficient \(P_-\), and even coefficient \(P_+\) at the two knots, with the same denominator. The coefficients are interpolated linearly in \(g\) on this band. For each \(0\le j\le4\) the two integers in row \(j\) of left or right give \(D_j,K_j\) at that knot, again divided by 10000. Interpolate the following \textbf{coefficients} linearly and recover \(D_j,K_j\) by the same relations.
\[
       a_j=1/D_j,\qquad b_j=1/(D_j K_j^2).
\]
Different bands need not agree on their shared boundary. Use one band throughout at a given power.

For a signed input \(H\) as in Section~\ref{SYMBOL} with parity \(\varepsilon=\pm1\) and zero spherical mean we claim, at every partner \(z\in\mathbb R^3\),
\[
                 D_z^\circ(H)\ \ge\ P_\varepsilon(g)|z|^g B(H).            \tag{E1}
\]
For \(z=0\) this follows from positivity for all nonconstant harmonics by the individual late bounds at the same \(s,g\). Otherwise the homogeneity and rotation reduction of the preceding paragraph give \(z=e_3\). Put
\[
 r=|y-z|,\quad R=|y+z|,\quad P=P_\varepsilon,\quad
 W_g(y)=a(r^g+R^g)/2-P(g),\quad \Pi f=(f(y)+\varepsilon f(-y))/2 .
\]
By the triangle inequality and subadditivity, \(r^g+R^g\ge2^g\). The checks below give \(W_g>.01\). Work separately on each absolute azimuthal order \(m\), with probability area on spheres. For \(m>4\) the constant part of the scalar lower bound suffices by parity. For \(m\le4\) put
\[
 E_g(v)=\sum_{j=m}^4\int_{\mathbb R}(a_j|v_j|^2+b_j|v_j'|^2)\,dt,
 \qquad f_g(y)=r^{(g-3)/2}\sum_{j=m}^4v_j(\log r)Y_{jm}((y-z)/r).
\]
The angular functions here are from one signed azimuthal order. The opposite sign follows by conjugation. By completing the square in log frequency, the negative part allowed by the scalar lower bound in Section~\ref{SYMBOL} is the supremum over tuples of \(H^1\) functions of \(2\Re\langle G,f_g\rangle-E_g(v)\) with consistent normalization \(dy/(4\pi)\). Here \(G\) is the physical input in Section~\ref{FORMS} \hyperref[D3]{D3}. The integral of the constant term minus the target is \(\int W_g|G|^2\) in this normalization, since \(G\) has the input parity. Its spherical mean about the origin vanishes. Consequently it is sufficient to choose a radial \(\phi_g\), zero unless \(m=0,\varepsilon=+1\), satisfying
\[
                \int\frac{|\Pi f_g-\phi_g|^2}{W_g}\frac{dy}{4\pi}
                      \le E_g(v).                                    \tag{E2}
\]
Indeed the pairing is unchanged after this replacement, and weighted Cauchy gives (E1).

For the square completion, use the log transform of \(r^{(3+g)/2}G(z+rn)\) in the second identity of \hyperref[D3]{D3}. For each of the first five angular degrees maximize \(2\Re(\overline X u)-(a_j+b_j\eta^2)|u|^2\) at \(u=X/(a_j+b_j\eta^2)\). If \(X\in L^2\) this gives an \(H^1\) inverse tuple. Integrating the pairing back in physical variables gives precisely \(f_g\). Parity and zero rotational mean of \(G_H\) follow since the Fourier weight is radial. Replacing \(f_g\) by \(\Pi f_g-\phi_g\) thus preserves the pairing. Use \(2xy\le x^2+y^2\) after weighted Cauchy. Test the integral comparison first for smooth tuples, then by \(H^1\) approximation or directly using their continuous representatives. Cutoff and convolution give this approximation in both function and derivative norms. Absolute values in these comparisons also cover complex tuples by splitting into real and imaginary parts.

\subsection*{M. Middle rectangles}

For \(0\le\alpha\le.64,\ .35\le g\le.80\), use
\[
 D_z(H)\ge P(g)|z|^g B(H).                                           \tag{3}
\]
At \(z=0\) use (2) of Section~\ref{SYMBOL} and no degree zero. Otherwise rescale to \(z=e_3\) and separate azimuthal orders \(m\ge0\). The coefficient \(P\) is the linear interpolant of costs in \nolinkurl{geometry.py}, on the ten knots of Section~\ref{SYMBOL}. Take code 1 for even parity, code \(-1\) for odd parity except that for \(m=0\) and restitution groups 2 and 3 take \(-2\). At shared restitution endpoints either full choice works.

Put \(r=|y-z|,\ R=|y+z|,\ W_g=.245(r^g+R^g)-P(g)\) and \(\Pi f(y)=(f(y)+\varepsilon f(-y))/2\) with the chosen parity \(\varepsilon\). The denominator exceeds .06 by \(r+R\ge2\), subadditivity and the chord bound on \(.245\,2^g\) checked in \nolinkurl{rollup.py}. For \(m>4\) the duality is unnecessary. In each remaining order absorb \(\sqrt{D_j}\) into the trial function, writing
\[
 E_g(v)=\sum_{j=m}^4\int_\mathbb R(a_j|v_j|^2+b_j|v'_j|^2)\,dt,\qquad
 h_g[v](y)=r^{(g-3)/2}\sum_{j=m}^4 v_j(\log r)Y_{jm}((y-z)/r),
\]
where harmonics are orthonormal on probability area, \(v_j\in H^1(\mathbb R)\), and \(a_j,b_j\) are the interpolated reciprocal coefficients of (1). In particular the energy of a fixed function is \textbf{affine} between power knots. By the Fourier square and duality in the common dual estimate it suffices to show
\[
 \int|\Pi h_g[v]-\phi|^2/W_g\,\frac{dy}{4\pi}\le E_g(v),              \tag{4}
\]
where \(\phi=0\) except that for even \(m=0\) it can be any radial correction. We write \(E_{-,g}, E_{c,g}, E_{+,g}\) for the restrictions to radii below, in and above \([\ell,L]\) with \(\ell=(9/8)^{-104},L=(9/8)^{80}\). The central domain requires \textbf{both} radii in this interval.

\subsubsection*{1. Nodal comparison and its validation}

Fix one power knot \(i\) and let \(I\) interpolate \(v\) affinely on the log mesh, with spacing \(h=\log(9/8)\). Use the correction \(\phi_i=\sum z_k S_k^{-5/4}(1+|y|^2/S_k^2)^{-2}\), \(S_k=2^k,\ k=0,\ldots,14\) where allowed. Write \(u_k=S_k^{-5/4},\,w_k=u_k(1+(L-1)^2/S_k^2)^{-2}\), and
\[
 T(\phi_i)=2\sum_k |z_k|^2\left\{
 \frac{4\ell^3u_k\sum u_l}{3\cdot .06}
 +\frac{4(L+1)^2w_k\sum w_l}{.47(L-2)^{.35}}\right\}.
\]
The nodal calculation in \nolinkurl{geometry.py} and \nolinkurl{verifygrid.py} supplies, for each order, parity, group and knot, a number \(c_0\) and an allowed correction with
\[
 \int_c|\Pi h_i[I]-\phi_i|^2/W_i\,\frac{dy}{4\pi}+T(\phi_i)
 \le c_0 E_{c,i}(I).                                                   \tag{5}
\]
Here and below \(i\) as a subscript means the actual power, not the integer file index.

Use the folded trapezoids, normalization, upper bilinear chord of \(1/W_i\) in the two radii and product Gauss error proof in Section~\ref{GRAM} with these changes.

\point On each of the 504 panels the full lower corner has \(a_0+b_0\ge16/9\). By subadditivity and the checks on every knot, \(.245(a_0^i+b_0^i)-P(i)>.02\). The same separate convexity gives the chord majorant. The log hats are for \(v\), and the nodal vector uses \(I_j/\sqrt{d_j}\) with fixed \(d=(.770,.292,.412,.230,.080)\). Thus the energy block there uses \(d_j/D_j\) and the current \(K_j\). These \(d_j\) are scaling constants, unrelated to the collision defect.
\point For either radius the factor formerly of exponent \(-5/4\) now has exponent in \([-1.325,-1.1]\). The disk proof in Section~\ref{GRAM} still gives a single-factor bound \(10^{16}(1+a_0^{-1.325})\) using the smaller radius, since the real part is at least \(7a_0/17\). The chord bound \(10^5\) holds by the .02 margin. The volume bound \(100a_0^2b_0^2\) and \(\ell^{-.65}<3000,\ L<12500\) keep the local product below \(10^{57}\) (see \nolinkurl{rollup.py}). The ellipse argument there gives entry error at most \(12\cdot10^{57}\cdot504\cdot4/19^{2n}<2^{-44}\) at \(n=32\). The second \(2^{-44}\) allowance for rounding the interval sum to units \(2^{-48}\) is checked separately.
\point \nolinkurl{knots.py} proposes the linear rule \(z=Z_c I_{\rm coord}\) in multiples of \(2^{-22}\). With each entry below 8 in absolute value, the two entry errors on its graph cost at most \(121^2\,2^{-43}\) per transformed entry, or \(2^{-43}\) without the correction. The charge is included with ball arithmetic. A floating eigenvalue only proposes \(c_0\). The verifier scales the proposed Cholesky problem on both sides by \(\operatorname{diag}(2^{-e_l})\), \(0\le e_l\le12\), and rounds a factor in units \(2^{-27}\). Each integer row has squared norm below \(2^{62}\), checked with unbounded integers. Thus the signed 64-bit matrix product is exact, even in partial sums by Cauchy. The factor is unscaled by exact shifts in unbounded integers, its Gram matrix is subtracted from the unscaled residual, and interval diagonal dominance pays the full entry allowance times dimension. This proves (5) even if the proposed factor is inaccurate. 

\subsubsection*{2. From the nodes to arbitrary functions at a knot}

Let \(e=v-I\) on the central log interval. Derivative orthogonality on each cell, the elementary inequality \(2ab\le\delta a^2+b^2/\delta\), and \(\int |e_j|^2\le(h/\pi)^2\int |e_j'|^2\) give
\[
 E_{c,i}(v)\ge(1-\delta)E_{c,i}(I)+q_\delta E_{c,i}(e),\qquad
 q_\delta=1-(h\max_{j\ge m}K_j/\pi)^2/\delta .
\]
The error has squared projected cost at most \(e_0 E_{c,i}(e)\) with
\[
 e_0=(h/\pi)^2\max_{j\ge m}(D_jK_j^2)/(.245-P(i)2^{-i}).
\]
Indeed drop the projection by symmetry and use \(r^i/W_i\le1/(.245-P(i)2^{-i})\) by \(r^i+R^i\ge\max(r^i,2^i)\). Use the triangle inequality in the direct sum with the correction cost, giving the error zero correction. By Cauchy the full cost on the left of (5) for \(v\) in place of \(I\) is bounded by \(c_1 E_{c,i}(v)\), where
\[
 c_1=\min_{\delta}\{c_0/(1-\delta)+e_0/q_\delta\}.
\]
The minimum is over \(4,\ldots,59\) thousandths with positive \(q_\delta\).

\subsubsection*{3. Between knots}

Write \(\langle\cdot\rangle\) for linear interpolation at \(g\) between adjacent powers \(l,r_1\) separated by .05. Put \(Y=\max(1,|y|)\), \(x_1=r/Y,\ x_2=R/Y\), and
\[
 w_g=W_g/Y^g=.245\sum x_k^g-P(g)Y^{-g},\qquad
 \delta_k=x_k^{g/2}-\langle x_k^{i/2}\rangle .
\]
Each \(x_k\) lies in \([0,2]\), their sum is at least 2, and at most one is below one. Put \(b=.004\), \(W=\min_{i=l,r_1}(.245\,2^i-P(i))\), and
\[
 X_0=\frac{.245[(2/(l\mathrm e))^2+2^{r_1}\log^2 2]+P'^2/P(l)}{3200},
 \qquad
 X_1=\frac{(4/(l\mathrm e))^4+2^{r_1}\log^4 2}{2b\cdot12800^2}.
\]
When both \(x_k\ge1\), the same bounds apply since \(2^{r_1}\log^2 2\le(2/(l\mathrm e))^2\) and \(2^{r_1}\log^4 2\le(4/(l\mathrm e))^4\). For \(0<x<1\), \(\sup x^a\log^2 x=(2/(a\mathrm e))^2\). The charge for the second derivative of \(-P(g)Y^{-g}\) from above is \(P'^2/P(l)\) by completing the square in \(\log Y\). Hence \(w_g\ge\langle w_i\rangle-X_0\) and \(\sum\delta_k^2/(2b)\le X_1\), including at zero by limits. Since \(\langle w_i\rangle\ge W\), we get
\[
 w_g\ge(1-\epsilon)\langle w_i\rangle+\sum_k\delta_k^2/(2b),
 \qquad\epsilon=(X_0+X_1)/W<1.                                       \tag{6}
\]
On \(|y|\le L+1\) use \(\phi_g=Y^{g/2}\langle Y^{-i/2}\phi_i\rangle\). Divide the numerator before squaring by \(Y^{g/2}\). It equals the chord of the two divided endpoint numerators plus the two errors
\[
 \tfrac12\delta_1 r^{-3/2}\sum v_j(\log r)Y_{jm}((y-z)/r)
\]
and its reflection with parity sign and \(\delta_2\). Weighted Cauchy with (6), followed by full angular integration for the errors, bounds the central cost by the chord of the endpoint costs divided by \(1-\epsilon\), plus \(b\int_c\sum|v_j|^2\,dt\). The same inequality holds with \(\langle T(\phi_i)\rangle\) added on the left and the endpoint charges included on the right. The verification checks \textbf{both} endpoint estimates
\[
      c_1/(1-\epsilon)+b\max_{j\ge m}D_j < .996 .
\]
Thus the central cost plus the interpolated charge is at most \(.996 E_{c,g}(v)\) by affinity. No regularity in \(g\) of an optimal correction is assumed.

\subsubsection*{4. Exterior}

On \(|y|\le L+1\) outside the central region use twice each squared term. Here \(|\phi_g|^2\le2\langle|\phi_i|^2\rangle\) since \((L+1)^{.05}<2\). As in C \S{}4 below, the union of the small balls has volume at most \(2\ell^3/3\) in normalized measure and the large-radius part lies on \(L-1\le|y|\le L+1\), of normalized volume at most \(2(L+1)^2\). The lower bounds on \(W_g\) are .06 and \(.47(L-2)^g\), respectively. Weighted Cauchy in the correction coefficients pays these costs from the interpolated charge already counted.

Drop parity on this symmetric region for the other term. On \(r<\ell\) it costs at most \(2\cdot.90\ell^{.35}E_{-,g}/.06<.42 E_{-,g}\). Otherwise enlarge the thin-shell projections to full spheres. The bound \(\|v_j\|_\infty^2\le D_jK_j E_{g,j}/2\) follows by the one-dimensional Fourier square. The thin-shell coefficient against the full energy is bounded by
\[
 2.1\left[\frac{(2+\ell)^{.8}}{.06}\log\frac{2+\ell}{2-\ell}
 +\frac{[(L+2)/(L-2)]^{.8}}{.47}\log\frac{L+2}{L-2}\right]<.003 .
\]
On \(|y|>L+1\), subtract the unshifted radial term \(|y|^{(g-3)/2}v_0(\log|y|)\) if \(m=0\) (it vanishes under odd projection). For \(0\le t\le1\), \(W_g\ge .47|y-tz|^g\). The full-sphere bound for \(j\ge1\) and the integrated translation derivative for \(j=0\), as proved in C \S{}4 below, give a total coefficient against \(E_{+,g}\) at most
\[
 \frac{.453}{.47}+\frac{.9}{.47 L^2}(1.325^2+1.1^2)<.97 .
\]
All coefficient maxima extend from knots by convexity of the reciprocal constraints, including \(K_j^2=a_j/b_j\). The three disjoint energy ranges and the thin shells give (4) with coefficient at most .999. This proves (3) under the stated dependencies.

\subsection*{C. Connecting rectangles}

Use the notation of the common dual estimate, including the division by \(\rho\).

\subsubsection*{2. Nodal calculation}

Put \(\ell=(9/8)^{-104},\,L=(9/8)^{80},\,H_0=\log(9/8)\). Use the energy of \(v\) on the small, central and large log-radius intervals, split at \(\log\ell,\log L\), denoted \(E_{-,g},E_{c,g},E_{+,g}\). The central spatial region requires \textbf{both} radii in \([\ell,L]\). For a knot \(i=l,h\) let \(I\) be the nodal linear interpolant of \(v\) on the central log mesh. Where permitted take
\[
 \phi_i(y)=\sum_{k=0}^{14}z_k S_k^{-5/4}(1+|y|^2/S_k^2)^{-2},
 \qquad S_k=2^k,\quad u_k=S_k^{-5/4},\quad v_k^*=u_k(1+(L-1)^2/S_k^2)^{-2}.
\]
Charge its coefficients
\[
 T_i=\sum_k |z_k|^2\left(
 \frac{12\cdot4\ell^3 u_k\sum_j u_j}{3\cdot .01}
 +\frac{2\cdot4(L+1)^2 v_k^*\sum_j v_j^*}{.39(L-2)^{.04}}\right).
\]
\nolinkurl{forms.py} and \nolinkurl{nodesplus.py} verify on each knot, parity and azimuth a rational number \(c_0\) and a linear rule for the correction such that
\[
 \int_c\frac{|\Pi f_i[I]-\phi_i|^2}{W_i}\frac{dy}{4\pi}
          +T_i\le c_0 E_{c,i}(I).                                      \tag{E3}
\]
Here and below the subscript \(c\) on the integral means the central spatial region. The sign of a correction coefficient is free, so the plus sign in the auxiliary Gram columns corresponds to the negative of the displayed coefficient.

The integral uses the folded panel geometry and Gauss proof. To specify the changes, fold the two radii at \(r=R\), put \(\mu=(R^2-r^2-4)/(4r)\) and \(Z=r^2(1-\mu^2)\), and integrate with \(rR\,dr\,dR/2\). Combine the two harmonic terms with sign \(\varepsilon(-1)^m\), each with coefficient \(1/2\). The azimuthal factor is common. Use the log hat basis with scaling \(\sqrt{d_j}\) where \(d=(.770,.292,.412,.230,.080)\), so the coordinates are \(I_j/\sqrt{d_j}\). The energy has block multiplier \(d_j/D_j\) and derivative length \(1/K_j\). The positive reciprocal of \(W_i\) is separately convex in each radius, so its bilinear chord over the full rectangle is an upper bound, including on a cut panel.

There are 504 folded panels. Their full lower corners \(a_0,b_0\) satisfy \(a_0+b_0\ge16/9\), and \(a(16/9)^i/2-P(i)>.01\) at every knot. Thus the common complex-disk estimates in Section~\ref{GRAM} hold with the reciprocal chord bounded by \(10^5\): the two affine weights in either variable have modulus at most 11 there. Each factor with varying radial power is bounded by \(10^{16}(1+a_0^{-3/2})\) with \(a_0\) the smaller lower radius. Indeed the real part of either radius is at least \(7a_0/17\), its exponent is between \(-3/2\) and zero and the harmonic and hat bounds in Section~\ref{GRAM} apply unchanged. The factor \(Z^m\) in the product removes all square-root singularities. The volume bound \(100a_0^2 b_0^2\), \(\ell^{-1}<210000\) and \(L<12500\) bound each local product by \(10^{57}\). Thus the ellipse of parameter 19 gives total entry error
\(12\cdot10^{57}\cdot504\cdot4/19^{2n}<2^{-44}\)
for Gauss order \(n=33\), with another \(2^{-44}\) checked in the conversion to multiples of \(2^{-48}\).

The verifier uses a graph with 15 correction rows, dyadic step \(2^{-22}\) and entries below 32 in modulus. Thus one transformed entry costs at most \(481^2 2^{-43}\) in additional error, or \(2^{-43}\) without correction. The penalty and graph multiplication are evaluated with balls. The proposed factor of the scaled matrix \(c_0 E-G_{\rm Gram}\) is rounded in units of \(2^{-27}\), scaling each index down by a power of two through \(2^{12}\). Every integer row has squared norm below \(2^{62}\), checked in arbitrary precision. By Cauchy the signed 64-bit row products are exact, including partial sums. After undoing the scaling by integer shifts and subtracting the product, strict interval diagonal dominance pays the entry allowance times dimension. This proves (E3) without any eigenvalue or conditioning assumption on the proposed correction or factor.

\subsubsection*{3. Between nodes and between powers}

The argument uses the common energy of the middle band, with improved constants. At a knot \(i\) let \(e=v-I\). The derivative parts are orthogonal, and \(\int|e_j|^2\le(H_0/\pi)^2\int|e_j'|^2\) on every log cell. For \(0<\delta<1\) and \(q_\delta=1-(H_0\max K_j/\pi)^2/\delta>0\), Young's inequality gives
\[
 E_{c,i}(v)\ge(1-\delta)E_{c,i}(I)+q_\delta E_{c,i}(e).
\]
We need a more accurate bound on \(r^i/W_i\) near the smallest powers. For \(r\le 2-\ell\), use \(R\ge 2-r\). The derivative in \(r\) of
\((a/2)((2-r)/r)^i-P(i)r^{-i}\)
has the sign of \(P(i)-a(2-r)^{i-1}<0\), since \(P(i)<a2^{i-1}\). For \(r\ge2-\ell\) use \(R\ge\ell\). Therefore
\[
 W_i/r^i \ge J_i:=a/2+\frac{\min(0,a\ell^i/2-P(i))}{(2-\ell)^i}>0 .
\]
Dropping the parity projection on the symmetric region and extending each angle to a full sphere bounds the squared error cost by \(e_0 E_{c,i}(e)\), with
\(e_0=(H_0/\pi)^2\max(D_j K_j^2)/J_i\).
Use the norm triangle inequality, including the correction cost as a direct summand for the interpolant, followed by Cauchy. This proves (E3) for \(v\) in place of \(I\) with
\[
               c_1=\min_\delta\{c_0/(1-\delta)+e_0/q_\delta\}.
\]
Here and in the code, component maxima run from \(m\) to 4. The trial values of \(\delta\) are \(1,\ldots,180\) divided by 2000 with \(q_\delta>0\).

For variable \(g\in[l,h]\), write \(\langle\cdot\rangle\) for linear interpolation between the endpoints, \(\Delta=h-l\), \(Y=\max(1,|y|)\), \(x_1=r/Y,\ x_2=R/Y\), and
\[
 w_g=W_g/Y^g,\qquad \delta_k=x_k^{g/2}-\langle x_k^{i/2}\rangle.
\]
On the central region \(x_1+x_2\ge2,\ x_k\le2,\ x_k\ge\ell/(1+\ell)\ge.99\ell\). The last inequality uses \(Y\le1+r,1+R\). By concavity of positive powers up to one, the smallest sum at a fixed total is at an extreme allocation. Hence
\[
 \langle w_i\rangle\ \ge W:=\frac a2\{(2-\ell)^l+(.99\ell)^h\}-\max(P(l),P(h)).
\]
Put \(C_j=2^h\log^j2\), and use
\[
 \begin{split}
 X&=\frac{\Delta^2}{8}
 \left[\frac a2\left(C_2+\max(C_2,(2/(l\mathrm e))^2)\right)
     +\frac{(P')^2}{\min(P(l),P(h))}\right],\\
 Z&=\frac{\Delta^4}{2\cdot32^2}\left(C_4+\max(C_4,(4/(l\mathrm e))^4)\right).
 \end{split}
\]
At most one \(x_k\) is below one. Use \(\sup_{0<x\le1}x^l\log^j x=(j/(l\mathrm e))^j\) for \(j=2,4\), and for the coefficient term complete the square in \(\log Y\) to bound the second derivative of \(-P(g)Y^{-g}\) from above. The chord errors give \(w_g\ge\langle w_i\rangle-X,\ \sum\delta_k^2/2\le Z\). Thus for an admissible \(\xi>0\)
\[
 w_g\ge(1-\theta)\langle w_i\rangle+\sum_k\delta_k^2/(2\xi),
 \qquad \theta=(X+Z/\xi)/W<1 .
\]
On \(|y|\le L+1\) take \(\phi_g=Y^{g/2}\langle Y^{-i/2}\phi_i\rangle\). After dividing the numerator in (E2) by \(Y^{g/2}\), subtract the linearly interpolated divided numerators. The difference consists of the two terms with coefficients \(\delta_k/2\), radial power \(-3/2\) and the two harmonic sums with parity. Weighted Cauchy first for these terms and then for the interpolated part shows that the cost of the errors is bounded by \(\xi\int_c\sum|v_j|^2 dt\) after full angular integration. The interpolated part costs at most the chord of the two knot costs divided by \(1-\theta\). The positive allowance \(\langle T_i\rangle\) can be included on the left if each \(T_i\) is included in the knot cost on the right.

In particular it suffices that for each endpoint
\[
                c_1/(1-\theta)+\xi\max D_j < .995 .                  \tag{E4}
\]
The value of \(\xi\) must work at both endpoints in this argument. \nolinkurl{common.py} reads the exact nodal \(c_0\) values and recomputes the bounds in balls. On each band it minimizes the maximum in (E4) over the same \(\xi\) for both endpoints, both parities and all azimuthal blocks. Trial values are \(1,\ldots,120\) divided by 2000. The largest resulting upper bound is below .99144 in the indicated replay. Thus by affinity of the energy the central cost plus the interpolated charge is at most \(.995 E_{c,g}\). The separately minimized endpoint summaries from \nolinkurl{nodesplus.py} are diagnostic for this step.

\subsubsection*{4. The exterior regions}

Set \(P_{\max}=\max(P(l),P(h))\) and
\[
 W_s=\tfrac a2(2-\ell)^l-P_{\max}>.01,\qquad
 V=a\left(\frac L{L+2}\right)^h-P_{\max}L^{-l}>.39 .
\]
Use upper bounds \(D^*_j,K^*_j\) from the maxima at the two knots. These are valid throughout by positivity and affinity of \(a_j,b_j\) and \(K_j^2=a_j/b_j\). Write \(D_K=\max_j D_j^*K_j^*\). On \(|y|\le L+1\), \(|\phi_g|^2\le 2\langle|\phi_i|^2\rangle\) since \((L+1)^{h-l}<2\). The small region consists of the two disjoint balls \(r<\ell\) or \(R<\ell\), of normalized total volume \(2\ell^3/3\). It has \(W_g\ge W_s\). The other region outside the center with \(|y|\le L+1\) satisfies \(L-1\le|y|\le L+1\), with volume at most \(2(L+1)^2\) and \(W_g\ge .39(L-2)^g\) by the check \(a-P_{\max}(L-2)^{-l}>.39\). In the first region pay factors \(12/11\) and \(12\) for the squares of the parity average and the correction. In the second pay factors 2 and 2. Cauchy with the positive profiles bounded by \(u_k\) and \(v_k^*\), respectively, pays the corrections from \(\langle T_i\rangle\).

On the small balls keep the two members of each parity pair together. On \(r<\ell\) combine the two reflected integrals and use
\[
 \tfrac{12}{11}\cdot\tfrac12|f_g(y)+\varepsilon f_g(-y)|^2
             \le .6|f_g(y)|^2+6|f_g(-y)|^2 .
\]
Since \(W_g\ge W_s+a r^g/2\), the first term costs at most
\(.6\max D_j^*/(a/2+W_s/\ell^l)<.90\)
times \(E_{-,g}\). The second lies in the thin shell \(2-\ell<R<2+\ell\). In the other exterior region drop parity and use \(L-2\le r\le L+2\). The one-dimensional estimate \(\sup|v_j|^2\le D_j K_j E_{g,j}/2\), from the Fourier square, bounds both thin shells by
\[
 D_K\left[
 \frac{3(2+\ell)^h}{W_s}\log\frac{2+\ell}{2-\ell}
 +\frac{((L+2)/(L-2))^h}{.39}\log\frac{L+2}{L-2}
 \right]E_g < .004 E_g.
\]

For \(|y|>L+1\) subtract the centered radial term \(|y|^{(g-3)/2}v_0(\log |y|)\) when \(m=0\), projecting it out in odd parity. This amounts to a new choice of \(\phi_g\) on this radial set only. The projection can then be dropped. Along the segment \(y-tz,\ 0\le t\le1\), both \(r,R\) are at least \(L/(L+2)\) times \(|y-tz|>L\), giving \(W_g\ge V|y-tz|^g\). Bound the nonconstant harmonics by full-sphere integration at \(t=1\). For the radial difference integrate the derivative along this segment and use Cauchy. Its radial derivative contains \(v_0'+(g-3)v_0/2\) and an extra inverse radius. Cauchy on the two energy groups gives the coefficient
\[
 \left(\max_{j\ge1}D_j^*+D_0^*(9/4+(K_0^*)^2)/L^2\right)/V<.97
\]
on \(E_{+,g}\), omitting absent components. Smooth approximation suffices for the derivative argument. \nolinkurl{inventory.py} checks all exterior inequalities. Combining the three disjoint energy ranges and the thin shells gives at most \(.999E_g\). This proves (E2) subject to the common-value check, and hence (E1).

In both M and C, the mass matrix on a cell of log width \(h\) has diagonal \(h/3\) and mixed entry \(h/6\), as follows by integrating two linear hats. The derivative matrix has diagonal \(1/h\) and mixed entry \(-1/h\). Assemble using adjacent cells and the stated diagonal scales. A residual strictly diagonally dominant with positive diagonal after charging the full error is positive definite by \(2|x_i x_j|\le |x_i|^2+|x_j|^2\). The tested factor contributes a nonnegative square for every input. The auxiliary dyadic graph is used only when the correction is allowed. A radial correction which changes its definition at \(L+1\) need only be square integrable with the reciprocal weight, since no derivative of it occurs. The estimate for the unshifted derivative at large distance uses the Cauchy inequality with the two weights \(1/D_0\) and \(1/(D_0 K_0^2)\). For the sup norm on a thin shell use Plancherel and
\(\int_{\mathbb R} d\eta/(2\pi(a_j+b_j\eta^2))=D_jK_j/2\).

\section{Dissipation averaged over a sphere of partners}\label{SHELL}
For the second lower bound in \step{B2} the direction of the partner
is uniform. The same estimate is needed in \step{B3} with the speed
distribution of the stationary law.

Use \(l,h\) for the endpoints of a spherical row, \(s\) for the Mellin exponent, and \(c\) for the positive field c divided by 10000. In the middle table the power endpoints have denominator 1000, in the connecting table the denominator is 10000 for power, restitution and \(s\). Put \(\epsilon=10^{-4}\). For every partner speed \(a\ge0\), for the inputs specified in Section~\ref{BANDS} we prove
\[
 \int_{S^2} D_{a\omega}(H)\,\frac{d\omega}{4\pi}
 \ge c a^g B_p(H)+\epsilon\int|\widehat H(\xi)|^2|\xi|^{-3-2s-2g}\,d\xi . \tag{L1}
\]
The two sets of individual and grouped hypotheses are in Section~\ref{SYMBOL} (2) for the respective bands. In the following formulas (L3) denotes that grouped inequality and \(C_{ikj}\) denotes the product coefficients from Section~\ref{FORMS} \hyperref[D4]{D4}. First take the connecting bands. Then change the specific constants as detailed in \S{}4.

\subsection*{1. The line of log frequencies}

For \(a=0\), only \(j\ge1\) occurs and the individual bounds imply (L1). For \(a>0\), take \(r=a|\xi|,\ t=\log r,\ f_k(r)=\sqrt{2k+1}\,j_k(r)\), where \(j_k\) is the spherical Bessel function. For a single input harmonic of degree \(i\ge1\), let \(u(t)\) be its coefficient in \(|\xi|^{-s-g}\widehat H(\xi)\). The exact phase calculation (S2) of Section~\ref{FORMS} \hyperref[D4]{D4} gives
\[
  \sum_{k\ge0}\int_{\mathbb R}\sum_j C_{ikj} M_j(\eta)\,
                     |\widetilde{f_k u}(\eta)|^2\,d\eta
\]
for the left side on this component. The tilde denotes unitary Fourier transform in log radius. The target is \(\int(cr^g+\epsilon)|u|^2dt\). There are no cross terms between different input harmonics. For smooth inputs the two cancellations and \(s+g<2\) ensure integrability at the origin. The growth of the shifted gamma ratios is at most order \(g\) for fixed parameters by the digamma bounds. One angular and one log derivative control the phase expansion. The usual moment-corrected smooth approximation of the symbol argument then passes the inequality to measures. The extra integral on the right is finite by the same cancellations.

Use (L3) for \(i=1,2,3\) and \(0\le k\le6-i\). For every other pair write \(u_{ik}=\sum_j C_{ikj} V_j,\ e_{ik}=0\). Crucially, use a \textbf{single} decomposition on the whole line. The constant \(u_{ik}\) on a listed pair can fall slightly below \(\sum_j C_{ikj} V_j\) because its decimal rounding is independent. The largest such difference under (L3) is \(9/11000\). Thus
\[
 u_{ik}\ge\sum_j C_{ikj}V_j-.001
\]
uniformly. This loss is paid once wherever the individual comparison is used on a listed pair, since \(\sum_k f_k^2=1\). It is not needed in the central finite calculation, which uses the actual listed constants.

\subsection*{2. Radius ends and large angular orders}

The monotone angular energy inequalities (1) and (4) of Section~\ref{FORMS} \hyperref[D6]{D6} give
\[
 D_g r^g\le \sum_{k\ge0} f_k^2 \sum_j C_{ikj}
                 [j(j+1)+1/3]^{g/2},\qquad
 D_g=\frac{\sqrt\pi\,\Gamma(1+g/2)}{2\Gamma(3/2+g/2)} .
\]
For \(y=j(j+1)\), put \(b=c/D_h\), and bound \(V_j-(c/D_g)(y+1/3)^{g/2}\) below by a rational \(d_j\). At \(j\le6\) round down from \(V_j-b(y+1/3)^{h/2}\), using \(l/2\) instead at zero. For \(j\ge7\), round down from
\[
 [L-b(1+1/(3y))^{h/2}]\,y^{l/2}.
\]
The bracket is checked positive, so this expression increases with \(y\). Keep \(d_{22}\) for every \(j>22\). Let \(d_*=\min_{7\le j\le22} d_j\) and \(I=\max(i,k)\).

\point If \(I\ge201\), use \(C_{ikj}\le(2j+1)/(2I+1)\) by triple-product symmetry. A lower bound on \(\sum_j C_{ikj}d_j\) is \(d_*-\sum_{j\le6}(2j+1)(d_*-d_j)_+/401\).
\point Otherwise \(|i-k|>6\) suffices for \(d_*\). For the remaining pairs above a threshold \(M\) use exact coefficients through degree 21 with remainder charged at \(d_{22}\) for \(I\le40\). For larger \(I\) subtract the first seven weighted positive deficits from \(d_*\). The threshold \(4\le M\le10\) used by the radius calculation is checked on every band. The resulting uniform lower bound \(d\) on pairs with \(I\ge M\) exceeds .0388.

This controls all input degrees \(i\ge M\) and permits discarding unlisted \(k\ge N>M\) in the local part on the central interval. For \(i<M\) and \(r\ge e^{15/4}>40\), a lower bound before paying .001 is
\[
 d-\sum_{k<M}\left(d-\sum_j C_{ikj}d_j\right)_+
              \frac{2k+1}{40^2-k(k+1)} > .00801.
\]
Indeed \(b_k=rj_k\) solves \(b_k''+(1-k(k+1)/r^2)b_k=0\), so \((b'_k)^2+(1-k(k+1)/r^2)b_k^2\) increases to one by its sine asymptotic. At \(r\le e^{-6}\), use \(f_0^2\ge(1-e^{-12}/6)^2\), and charge its complementary mass at \(\min(0,\min_j V_j)\). The bound before payment is
\[
 \min_{1\le j\le6}V_j (1-e^{-12}/6)^2+
 \min(0,\min_{0\le j\le6}V_j)e^{-12}/3 - c e^{-6l} > .01852.
\]
For the finite degrees \(i<M\) with \(i\ge7\), the high-degree floor is at least the low-degree minimum used here. Each endpoint test covers the .001 loss and \(\epsilon\).

\subsection*{3. Interior radius interval}

On \(J=[-6,15/4]\), freeze each unlisted high-degree power \([j(j+1)]^{g/2}\) in the local coefficient at \(g=l\). Keep \(k<N\). For each listed term,
\[
 \int e_{ik}\frac{\eta^2}{t_{ik}^2+\eta^2}
      |\widetilde{f_k u}|^2d\eta
 =\inf_{v_k\in H^1(\mathbb R)}
  \int_{\mathbb R}\left(|\sqrt{e_{ik}}f_k u-v_k|^2+
                         |v'_k|^2/t_{ik}^2\right)dt .
\]
This follows by completing the Fourier square. Discard the nonnegative integrand outside \(J\). Set
\[
 d(t)=\sum_{k<N}(u_{ik}+e_{ik}) f_k^2-c\max(r^l,r^h)-\epsilon,
 \qquad w_k(t)=\sqrt{e_{ik}}f_k,\qquad Q=\operatorname{diag}(t_{ik}^2)
\]
with the vector and matrix restricted to listed indices. A continuous piecewise affine real symmetric matrix \(R\) with \(R(-6)=0,\ R(15/4)\ge0\) suffices if
\[
 \begin{pmatrix}d(t)&-w^*\\-w&I-R'-RQR\end{pmatrix}\ge0.              \tag{L4}
\]
Indeed the identity obtained by completing the square in \(Q^{-1/2}v'-Q^{1/2}Rv\) leaves exactly the derivative of \(v^*Rv\) and the quadratic form in (L4). Without grouped coordinates only \(d(t)\ge0\) is needed.

\nolinkurl{radii.py} verifies (L4) by testing both ends of each log step of length \(1/n\) with an identity subtraction
\[
 (123r_++243r_+^2)/(8n^2)
\]
where \(r_+\) is the larger radius on that step. The coefficients \(u_{ik}+e_{ik}\) are positive and below 60, and \(\sqrt{e_{ik}}<3\). The vector \(f\) and its first two radius derivatives have norm at most one by Parseval on \(e^{irx}\). The local diagonal second derivative in log radius, excluding the concave drift term, is bounded by \(120r+240r^2\) and that of the off-diagonal block by \(3r+3r^2\). The negative affine matrix square \(-RQR\) is concave in matrix order. The chord bound now proves (L4) throughout. Each proposal is made symmetric by mirroring its lower triangle. The exact floating entries are then used in ball arithmetic. Acceptance requires strictly positive pivots of the padded Schur complement at each end of the same step, and separate positive pivots at the terminal node. No convergence of the proposal ODE is assumed.

To see the sign of the boundary term directly, put the auxiliary variables in a column \(v\). Then
\[
 v'^*Q^{-1}v'=\|Q^{-1/2}v'-Q^{1/2}Rv\|^2+(v^*Rv)'-v^*(R'+RQR)v .
\]
Use the same \(R\) at the shared endpoint of adjacent cells. The cell boundary terms telescope. Positivity at both ends after the same subtraction is enough because the second derivative error in any unit direction is bounded by the sum of the diagonal and off-diagonal norm errors. The term \(-c\max(e^{lt},e^{ht})\) is concave, and the difference between the chord of \(RQR\) and its value is a nonnegative multiple of \((R_1-R_0)Q(R_1-R_0)\). Subtracting \(w w^*/(d-\mathrm{pad})\) in the second block is equivalent to completing the square in the first variable with \(d>\mathrm{pad}\). The subsequent positive-pivot checks repeat this completion one scalar at a time. With \(n=464,\ N=60\) there are 117624 steps across the 26 connecting bands. The estimates at the radius ends and large orders, including the independent .001 subtraction, use \nolinkurl{shell/check.py}. This proves (L1) in the connecting regions.

\subsection*{4. The middle region}

Apply the same proof with the following substitutions. Use the middle individual constants of Section~\ref{SYMBOL} and its four possible high-degree factors \(L_j\) in place of \(L\). In the end estimates and large degrees use each factor through 22, with the constant factor at 22 thereafter. The code \nolinkurl{rounding.py} checks positivity of all the brackets in \S{}2 and pays the .001 loss for each use of the individual comparison on a listed pair, by a separate check of each pair. Here \(4\le M\le7\), so only the first six positive degrees need the small-radius test. The large end starts at \(e^{7/2}>33\) and uses \(33\) in place of \(40\). In place of the three numerical lower bounds in \S{}2 the tests require, in every case, strict surplus over \(.001+\epsilon\) before the subtraction. The threshold \(M\) is computed from rational downward bounds and used consistently with the finite comparison. One can also require the value of \(M\) printed by the finite check in the end check.

On \([-6,7/2]\) keep \(k<N\). The discarded local contributions are nonnegative by the preceding argument applied at each such \(k\). For \(i=1,2\) use the grouped rows of (2) on \(0\le k\le6-i\). For \(i=3\) do so also if \(l\ge.65\). Everywhere else use \(u_{ik}=\sum_j C_{ikj}V_j\) with \(g\) frozen at \(l\) for \(j\ge7\), \(e_{ik}=0\). Let
\[
 d(t)=\sum_{k<N}(u_{ik}+e_{ik})f_k^2-c\max(r^l,r^h)-\epsilon,\quad
 w_k=\sqrt{e_{ik}}f_k,\quad Q=\operatorname{diag}(t_{ik}^2)
\]
where only grouped coordinates enter \(w,Q\). The rational terms are represented by minimizing \(\int(|\sqrt{e_{ik}}f_k u-v_k|^2+|v'_k|^2/t_{ik}^2)dt\) over \(H^1\) on the full line by the Fourier square. Their costs outside the interval are nonnegative. As in the preceding finite comparison, a continuous piecewise affine symmetric matrix \(R\) suffices if it begins at zero, ends positive semidefinite and satisfies
\[
 \begin{pmatrix}d&-w^*\\-w&I-R'-RQR\end{pmatrix}\ge0 .
\]
Indeed the derivative of \(v^*Rv\) leaves a nonnegative boundary term after completing the derivative square. With no grouped coordinates only \(d\ge0\) is needed.

The verified local coefficients lie in \((0,20)\) and each \(\sqrt{e_{ik}}<2\). The vector \(f\) and its first two derivatives in \(r\) have norms at most one by the plane-wave identity. Thus the log curvature in the top diagonal apart from the concave drift term is bounded by \(40r+80r^2\), and in the off-diagonal by \(2r+2r^2\). The negative matrix square is concave. On a step of length \(1/n\), require positive ball pivots in the Schur complement at \textbf{both} endpoints after subtracting \((42r_++82r_+^2)/(8n^2)\) times the identity, using the upper radius for the step. This implies the full-cell inequality. The symmetric binary proposals for \(R\) are represented exactly by their floating entries when imported into the verifier. No ODE convergence or rounded eigenvalue decision is used. The terminal matrix is checked separately. The comparison uses \(n=416,N=54\) on all 24 bands, giving 94848 steps. Thus (L1) holds here too. The additional term is not needed for (L) in either region.

\section{Powers near the hard-sphere law}\label{EDGE}
Near $g=1$ we compare directly with the hard-sphere multipliers.
We retain the direction of the partner for (C) and exploit the spherical
average for (L). In this section, as in \step{P1}, these two inequalities
serve different purposes.

\clause{E0}{Scope and conventions}

We prove the two inequalities (C) and (L) of \hyperref[P1]{P1} throughout the closed strip
\[
 \tfrac12\le q\le\tfrac{41}{50},\qquad
 \gamma_0=1239/1250\le\gamma\le1
\]
intersected with the parameter range of Theorem~\ref{cooling}. The estimates on the angular forms also include \(q=1/2\). All finite decimals in inequalities are exact. In this section \(s=3/5\) denotes a Mellin exponent, \(p=2s+\gamma\), \(\sigma=p/2\), \(\delta=1-\gamma\) and \(\delta_*=1-\gamma_0=.0088\). We use \(B_p,D_z,G_H\), the area-normalized harmonics and the unitary log-radius Fourier transform of \step{D1}--\step{D5}. Use the multiplier names \(W_{j,\gamma},M_{j,\gamma},H_{j,\gamma}\) of \hyperref[D3]{D3}, making dependence on the power explicit. All three use the same \(w=s+i\eta\) and \(d_j(w)\) independent of \(\gamma\). Put \(J_j=j+1/2,\ L_j=(J_j^2+\eta^2)^{1/2}\).

For fixed parameters take a signed real \(H\) of finite absolute fifth moment with zero mass, zero momentum and zero spherical average. The inequalities on a bounded complete normalized history use the parity alternatives in (C). The comparison at the radial steady state will hold without a parity restriction. We work first on smooth compactly supported \(H\). Each final angular inequality passes to the stated measures by \hyperref[D3]{D3}. In particular at fixed axis each azimuthal orthogonal projection has norm at most one in the space defining \(B_p\), so the sums of projected squared norms with bounded coefficients also pass. The singular frequency weight causes no difficulty since \(0<p<4,\ 1<s+\gamma<2\).

The computation in \nolinkurl{inputs/edge/} uses the outward enclosures specified in \hyperref[E1]{E1}. Each finite test is used only for the indicated inequality on its closed cells. The reductions below include all frequencies, angular degrees and translation lengths.

\clause{E1}{Arithmetic used throughout}

Run \texttt{python3 -B inputs/edge/run.py} from the directory containing the paper source, with assertions enabled, Python-FLINT (tested with 0.9.0), and a C++17 compiler (tested with Apple Clang). The script builds in a new temporary directory and requires zero exit status of every component. \nolinkurl{orders.py} uses the radial moment file \nolinkurl{inputs/radial/moments.csv} as in \hyperref[R1]{R1}(3). The checks use exact Python integers and rational arithmetic, FLINT real and complex balls with their inclusion semantics (including elementary functions, gamma and the analytic log gamma in the right half-plane), and the following binary64 enclosures. The ball libraries are required to enclose their specified functions. Complex logarithms in chord approximations follow one continuous branch. No sign in the Python checks depends on converting a ball to a floating display. A floating choice of which variable to subdivide does not change the closed cover, since both children are tested. Interval endpoints of real balls are used for comparisons or directed extremization.

Use IEEE 754 binary64 rounding to nearest, gradual underflow and correctly rounded square root, without reassociation or fused contraction. In \nolinkurl{interval.hpp} an endpoint result \(x\) is padded outwards by \(10^{-15}(1+|x|)\) in each direction. This dominates the error of the endpoint operation and the final addition of the pad. Each relative error on normal results is at most \(2^{-53}\), subnormal absolute rounding errors are at most \(2^{-1075}\), and the pad itself incurs less than \(5\cdot10^{-16}\) relative error. Products use all endpoint combinations, division checks positive denominators, and complex division uses the squared modulus. All integer parameters of the comparisons enter by exact integer values and padded division. The accepted calculations have finite endpoints. Approximate proposals of trial matrices and choices of subdivisions are separate from the tests of the inequalities.

The elementary functions in \nolinkurl{special.hpp} have the following verification. Reduce \(x\) by factors of two to \([1/2,1]\) for \(-\log x\). With \(u=(1-x)/(1+x)\), the 19 terms of \(2\sum_{j\ge0}u^{2j+1}/(2j+1)\) leave at most \(2(1/3)^{39}/(39(1-1/9))<10^{-18}\) by the geometric series. Use \(0\le e^{-x}\le5\cdot10^{-18}\) at \(x\ge40\). Otherwise divide the allowed argument by 128, use the degree 18 Taylor polynomial with error bounded by \(e^{1/2}2^{-19}/19!<10^{-19}\), and square seven times. For \(e^{-ix}\) halve the angle to modulus at most \(1/2\), use cosine and sine through degrees 16 and 17 with errors below \(10^{-19}\), then double by the exact double-angle identities with interval operations. The code's small negative argument tolerances keep the reduced arguments inside the Taylor domains. The endpoints \(3.141592653589792,3.141592653589794\) used for \(\pi\) enclose it even after rounding, by taking 13 terms and the next term bound in each arctangent in \(\pi/4=4\arctan(1/5)-\arctan(1/239)\), obtained by tangent addition.

In \nolinkurl{matrix.hpp} the positive definite tests on an enclosed symmetric matrix use the lower triangle and scalar Schur complements. Completing a square at each successive strictly positive pivot proves the test, and a nonpositive lower bound fails it. The optional conversion to a lower matrix reflects the midpoint of the lower triangle and subtracts the largest row sum of the entrywise error bounds times the identity. The bound follows by \(2|x_i x_j|\le |x_i|^2+|x_j|^2\). Exact trial entries are the finite binary values themselves. The differential inequalities are checked on entire cells and require no error estimate for the trial integrator.

\clause{E2}{Directed physical weight}

For \(z\ne0\) let \(e=z/|z|\) and take azimuthal order \(m\in\mathbb Z\) about \(e\). For the next formulas restrict \(G_H\) and the coefficient vectors to this order and write \(B_m,D_{z,m}\) for the corresponding contributions. For \(G(x)=G_H(x+z)\) put
\[
 I_z=\int |x|^\gamma |G(x)|^2\,dx,\qquad
 J_z=\int (-e\cdot x)|x|^{\gamma-1}|G(x)|^2\,dx,\qquad
 a=.45,\quad d=.0012 .
\]
The factors at \(x=0\) are taken to be zero. For either parity of \(H\),
\[
 aJ_z+dI_z\ \ge\ .445212 |z|^\gamma B_m .                              \tag{E.1}
\]
Indeed a parity component in a fixed order still has the prescribed parity about zero before translation, since averaging rotations about \(e\) with a character commutes with inversion. In the original coordinates set \(y=(x+z)/|z|\), \(R=|y|\) and average the weights at \(y,-y\). The signed average divided by \(|z|^\gamma\) is half the increment from \(-1\) to 1 of
\[
 t\longmapsto(e\cdot(y+te))|y+te|^{-\delta}.
\]
This function is absolutely continuous even on the axis through zero, since \(\gamma>0\). Its derivative is at least \(\gamma |y+te|^{-\delta}\) almost everywhere. Convexity applied to the squared length gives the lower bound \(\gamma(R^2+1/3)^{-\delta/2}\), with the integrable singularity interpreted by a limit. The unsigned average is at least \(2^{-\delta}\max(1,R)^\gamma\) by subadditivity of the power and the triangle inequality. For \(R\le1\) use the bounds at 1. For \(R\ge1\) both lower bounds decrease as \(\delta\) increases. At \(\delta_*\) the combined lower function increases beyond 4, since \(d2^{-\delta_*}>a\delta_*/4\) and \(R(R^2+1/3)^{-1-\delta_*/2}\le R^{-1-\delta_*}\). On each of 8192 equal closed cells from 1 to 4, \nolinkurl{speed.py} takes the right endpoint in the signed bound and the left endpoint in the unsigned bound. Their weighted sum exceeds .445212, proving (E.1) by \(\|G\|_2^2=B_m\).

Use \(t=\log(|z|\rho),\ r=e^t,\ n=\xi/\rho,\ \mu=e\cdot n,\ \rho=|\xi|\). Write \(f=(f_j)_{j\ge|m|}\) for the coefficients of \(e^{ir\mu}\rho^{-s-\gamma}\widehat H(\rho n)\) in the basis \(i^jY_{jm}\), and use a tilde for the unitary Fourier transform in \(t\). In particular \(\int r^\gamma |f|^2dt=|z|^\gamma B_m\). With \(c_j=(2j+3)/4\) define
\[
 b_j^*=2^{\gamma/2+i\eta}
 \frac{\Gamma(c_j+\gamma/4+i\eta/2)}{\Gamma(c_j-\gamma/4-i\eta/2)},\quad
 E_j(\gamma)=\overline{b_j^*}b_{j+1}^*,\quad
 a_{jm}=\sqrt{\frac{(j+1)^2-m^2}{4(j+1)^2-1}} .
\]
Here the star on \(b_j^*\) is part of its name. By \hyperref[D3]{D3} the forms \(D_{z,m},I_z\) have diagonals \(M_{j,\gamma},H_{j,\gamma}=|b_j^*|^2\) in \(\widetilde f\). The form \(J_z\) has only the upper entries \(a_{jm}E_j(\gamma)\) and their conjugates. Indeed with inverse log phase \(e^{i\eta t}\), the unitary inverse on the homogeneous mode \(\rho^{-(3-\gamma)/2+i\eta}i^jY_{jm}\) gives \((-1)^j b_j^* |x|^{-(3+\gamma)/2-i\eta}Y_{jm}\) by the Gaussian calculation in \hyperref[D3]{D3}. The log-radius shift contributes only the common phase \(|z|^{i\eta}\). The neighboring signs cancel the minus in the signed weight, and multiplication by cosine is \hyperref[D1]{D1}. Log Plancherel gives the stated matrix, with absolute summability since \(|E_j|=\sqrt{H_{j,\gamma}H_{j+1,\gamma}}\). The recurrence of gamma yields \(E_j(1)=j+1+i\eta\). This retains the full complex phase of each edge.

\clause{E3}{Two scalar tests}

Use the real arrays, indexed by \(j=0,\ldots,6\),
\[
\begin{gathered}
 S=(-.90,.48,.04,.662,1.57,2.60,2.05),\\
 G=(4.68,2.04,2.55,1.70,1,.95,1.25),\qquad
 b=(1.4,2.1,2.1,3,3,3,3).
\end{gathered}
\]
Define \(w_j=\eta^2/(b_j^2+\eta^2)\) on these indices and \(\tau_0=.6\). Put \(A_j=(j+1)/\sqrt{4(j+1)^2-1}\), \(R_{-1}=0\), and
\[
 R_j=a A_j
 \begin{cases}
 |E_j(\gamma)-[j+1+i\eta(1-(w_j+w_{j+1})/2)]|,&0\le j<6,\\
 |E_j(\gamma)|,&j\ge6 .
 \end{cases}
\]
The directed test is
\[
 M_{j,\gamma}\ \ge\ dH_{j,\gamma}+R_{j-1}+R_j+
 \begin{cases}S_j+G_j w_j,&0\le j\le6,\\ \tau_0,&j\ge7.\end{cases}       \tag{E.2}
\]
For the late test let \(l\ge1\) be an input degree, \(k\ge0\) a translated order in (S2) of \hyperref[D4]{D4} and \(K=k+1/2\). Put \(N_k=\sum_j c_{lkj}M_{j,\gamma}\). For each of the closed \(q\) bands
\[
 [.5,.5625],\quad[.5625,.65],\quad[.65,.75],\quad[.75,.82]
\]
take the corresponding group of three rows of \nolinkurl{params.hpp} and within that group use rows \(1,2,3\) respectively for \(l=1,2,\ge3\). Denote the three vectors of that row divided by 1000 by \(s_k,g_k,b_k^{\rm L}\) for \(0\le k\le6\). Let \(\theta=.96\). Put \(e_k=.05/(2k+1)\) if \(l=k=1,\ l=k=2\) or \(l\ge3,\ k\ge3\), and zero elsewhere. We will prove
\[
 \begin{split}
 N_k&\ge\theta\left(s_k+g_k\frac{\eta^2}{(b_k^{\rm L})^2+\eta^2}
            +2.24\,\mathbf1_{k=6}\right)-e_k,\qquad 0\le k\le6,\\
 N_k&\ge .734 K^\gamma,\qquad k\ge7.                                    
 \end{split}
\tag{E.3}
\]
In all scalar tests conjugation reduces the calculation to \(\eta\ge0\).

\clause{E4}{Analytical bounds for interpolation}

We detail the gamma estimates to specify the log branches and uniform remainders. For \(\Re z=x>0\), use the \hyperref[SOURCES]{gamma inputs}. The digamma difference formula there implies
\[
 \psi(z)-\log z=-\int_0^\infty
       e^{-zu}\left(\frac1{1-e^{-u}}-\frac1u\right)\,du,\qquad
 |\psi(z)-\log z|\le\frac1{|z|},\quad
 |\psi'(z)|\le x^{-1}+x^{-2}.                                         \tag{E.4}
\]
Indeed first subtract the expression at 1 and use \(\log z=\int_0^\infty (e^{-u}-e^{-zu})du/u\), obtained by integrating \(1/z\) along a right-half-plane segment. The bracket increases from \(1/2\) to 1, by \(2\sinh(u/2)\ge u\). The undetermined constant is zero by integration in real \(z\) from \(n\) to \(n+1\), using \(\int_n^{n+1}\psi(z)\,dz=\log n\) and sending \(n\to\infty\). Integrating by parts in \(u\) bounds the integral by \(1/|z|\) from the two half units of boundary and variation. Differentiation under the integral is justified by the locally uniform exponential bound. This proves (E.4).

The unshifted formulas in \hyperref[D3]{D3} apply at \(s=.6\). For evaluating \(W_{j,\gamma}\) at \(j<2\) increment both arguments of its first gamma quotient by one and multiply the shifted expression by \(1-\gamma/(j-w)\). For \(j\le15,\ \eta\le144\), or \(j\le23,\ \eta\le40\), all arguments in the shifted log computation are in the open right half-plane, with modulus below 74. For \(W\) the four real parts in the numerator-denominator order of \hyperref[D3]{D3} are bounded below by \(.7,1.8,.2,1.8\). Logarithms of the gamma terms are the analytic ones real on the positive axis. For \(H\) and the two neighboring factors in \(E\), real parts are at least \(.5\). At fixed \(q,\gamma\), each component of the second \(\eta\)-derivative of the shifted log of \(W\) is bounded by 18, that of \(\log H\) by 6 and that of \(\log(E_j/(j+1+i\eta))\) by 8. For example the four log gamma terms cost \(1/4\) times the sum of the trigamma bounds in (E.4), and the last elementary log costs at most 1. These bounds are applied before exponentiation and before the recurrence for \(W\).

For the power derivatives of the full \(W\), the log derivative has modulus \(<14\), by (E.4), \(|\log z|\le\log 74+\pi/2\) in the stated argument range, and recurrence contribution at most \(1/.5912\). The second log derivative costs at most
\[
 (30+1/1.8^2+1/1.8)/4+1/.5912^2<12 .
\]
For \(E,H\) the bounds are 9 and 1.5 by (E.4) and four slopes of absolute value \(1/4\). Consequently
\[
 |\partial_\gamma^2 W|\le250|W|,\qquad
 |\partial_\gamma^2 E|\le90|E|,\qquad |\partial_\gamma^2 H|\le90 H.    \tag{E.5}
\]
On a power interval of length \(b\), the moduli at every point are bounded by the larger endpoint bound times \(e^{15b}\), by integrating the log derivatives. For \(H\) the log is real. None of these products has zeros on the sets where log derivatives are taken.

In the collision defect, writing \(u=1-q\), the first gain is
\[
 \frac2{q(2-q)}\int_u^1 x^{1+w}P_j\left(\frac{x+u/x}{1+u}\right)\,dx ,       \tag{E.6}
\]
by substituting the length \(A\) in \hyperref[D3]{D3}. The second is \(q^w B_j\) with the product in \hyperref[D3]{D3}. The first integral is evaluated by expanding \(P_j\) and then each binomial. Every power denominator \(2+w+n\) with integral \(n\) is nonzero. Since the lengths are at most 1, the absolute bounds on \(d_j,\partial_\eta d_j,\partial_\eta^2d_j\) are respectively \(3,1.5,4\) from \(2\sup_{0<x\le1}x^{.6}|\log x|^a\) for \(a=1,2\).

We also use
\[
 |\partial_q^2 d_j|\le 6(j+2+\eta)^2.                                 \tag{E.7}
\]
At a fixed impact parameter \(v\in[0,1]\) of \hyperref[D3]{D3} a scaled outgoing vector \(y\) is affine in \(q\). In its plane the log length and polar angle have first and second derivatives bounded by \(|y'|/|y|\) and \(|y'|^2/|y|^2\), respectively, by complex differentiation. The first two derivatives of \(P_j(\cos\vartheta)\) in \(\vartheta\) are bounded by \(j,j^2\), by differentiating the azimuthal mean in \hyperref[D1]{D1} twice (the base and both derivatives have modulus at most one). Therefore the second derivative of the integrand is bounded by \((j+2+\eta)^2|y|^{-1.4}|y'|^2\). The first length satisfies \(A^2\ge1-v,\ |y'|\le1\). Its integrated factor is at most \(10/3\). For length \(q\sqrt v\) retain \(|y'|^2=v\), giving \(2^{1.4}/1.3\). Their sum is less than 6. These integrable majorants justify the differentiations with boundary values by continuity.

For any twice differentiable scalar or vector function with second derivative of norm \(\le M\), the error of linear interpolation on a closed interval of width \(\Delta\) is at most \(M\Delta^2/8\) by Taylor expansion about the evaluation point to both endpoints. We apply this in Euclidean norm for complex chord errors unless the real and imaginary components are enclosed separately, when the bounds are applied to each component. Matrix inequalities use the same estimate on unit quadratic forms.

\clause{E5}{The finite directed and late tests}

The programs \nolinkurl{entry.py} and \nolinkurl{strip.py} use \nolinkurl{band.py} for (E.6), the second gain, the shifted gamma factors and interval chords. All splits are of closed intervals with rational endpoints. Each program includes both bands \([1/2,13/16]\) and \([13/16,41/50]\) and the full closed power interval. On a frequency cell \([x,y]\) the chord enclosures extend the real and imaginary endpoint hulls by \(M(y-x)^2/8\) using \hyperref[E4]{E4}, with 36 for the difference of two shifted log \(W\)'s and 4 for \(d_j\). Factors restored after exponentiation use the whole frequency interval.

For (E.2), \nolinkurl{entry.py} checks \(j=0,\ldots,15\) through frequency 144. At any power endpoint it uses the full edge
\(E_k=(k+1+i\eta)\exp(\log(E_k/(k+1+i\eta)))\), taking ratio one at \(\gamma=1\). At \(k<6\) it subtracts \(k+1+i\eta\) first and adds \(i\eta(w_k+w_{k+1})/2\). This is the complex difference in \hyperref[E3]{E3}. Use the right endpoint in the increasing diagonal \(S_j+G_j w_j\). At the two restitution endpoints first interpolate in \(\gamma\) at the actual frequency. For \(W_*,V_*,J_*\) take the largest corner upper bounds on
\[
 |W_j|,\quad |d_j|,\quad
 dH_j+a\!\!\sum_{k=j-1,j,\ k\ge0} A_k |E_k| ,
\]
respectively. Interpolate each complex edge before taking its modulus and use convexity of the modulus. By (E.5) charge at most
\[
 e^{15\Delta\gamma}(250W_* V_*+90 J_*)\,(\Delta\gamma)^2/8 .
\]
Then interpolate in \(q\) at the actual power. Only \(d_j\) varies, and \((6/8)e^{15\cdot.0088}<1\), so (E.7) permits the charge
\(W_*(j+2+y)^2(\Delta q)^2\).
The smaller corner lower bound for (E.2) after both charges is strictly positive on every accepted cell. These cells start at frequency width \(1/2\) and recursively cover both children of every split, with depth exceeding 55 rejected.

For the late comparison, \nolinkurl{strip.py} proves, at \(0\le\eta\le40,\ 0\le j\le14\),
\[
 \begin{split}
 M_{j,\gamma}&\ge .96 M_{j,1}-.05\mathbf1_{j=0},\\
 M_{j,\gamma}&\ge
 \begin{cases}
 (-.90,.48,.04,.66,1.57,2.60,3.85,5.35)_j,&0\le j\le7,\\
 .83 J_j,&8\le j\le14 .
 \end{cases}                                                         
 \end{split}
\tag{E.8}
\]
For \(15\le j\le23,\ 0\le\eta\le12\), it proves \(M_{j,\gamma}\ge .748 J_j\). It encloses both \(W_\gamma\) and \(W_1(W_\gamma/W_1-.96)\) before multiplication by \(d_j\). In the ratio of shifted quotients the recurrence multiplier for \(j<2\) is \(1+(1-\gamma)/(j-w-1)\). This time interpolate in power at the actual \(q\) and then bound each power endpoint by restitution chords. For the former step bound the interior defect by
\[
 V=\min\left(3,\max_{\text{endpoints in }q}|d_j|+
                       \tfrac34(j+2+y)^2(\Delta q)^2\right)
\]
using (E.7). Charge \(250V W_*e^{15\Delta\gamma}(\Delta\gamma)^2/8\) by (E.5) since the \(W_1\) subtraction is constant in power. At the power endpoints charge \(\max |T|(j+2+y)^2(\Delta q)^2\) with \(T=W_\gamma\) or \(T=W_\gamma-.96W_1\) as appropriate. Both required lower bounds after charges must be strictly positive relative to their targets. Starting frequency widths are \(1/3,1/2\) on the two respective bands, with both children of every split and a depth limit of 50. Thus both finite checks apply on continua.

\clause{E6}{Gamma estimates off the finite boxes}

The recurrence and reflection formulas give
\[
\begin{gathered}
 W_{0,1}=(2+w)\cot(\pi w/2),\quad
 W_{1,1}=-\frac{(3+w)(1+w)}{2+w}\tan(\pi w/2),\\
 \frac{W_{j+2,1}}{W_{j,1}}=1+\frac{2j+3}{(j+3+w)(j-1-w)}.              
\end{gathered}\tag{E.9}
\]
Pair \(\Gamma(2+w/2)\) with \(\Gamma(-w/2)\) in the numerator for the first identity, use \(W_{0,1} W_{1,1}=-(3+w)(1+w)\) for the second, and increment all gamma arguments by one for the third.

For \(\Re z=x>1/4\),
\[
 \Gamma(z+1/2)/\Gamma(z)=\sqrt{z-1/4}\exp E(z),\qquad
 |E(z)|\le[64(x-1/4)^2]^{-1}.
\]
Indeed the logarithmic derivative of the ratio divided by the principal square root is \[\frac12\int_0^\infty e^{-(z-1/4)t}(\operatorname{sech}(t/4)-1)dt\] by the digamma difference integral. Integrate horizontally to \(+\infty\), where this normalized ratio tends to 1 by the \hyperref[SOURCES]{gamma ratio asymptotic}. The absolute integral bound follows from \(1-\operatorname{sech} u\le u^2/2\), by integrating its derivative. Exponentiating the negative integral recovers the ratio with no logarithm ambiguity. Using the two arguments \((j-1-w)/2,(j+3+w)/2\) for \(j\ge15\), the roots have opposite angular signs and the combined exponent is below .00111 in modulus. Thus
\[
 W_{j,1}=\sqrt{L_j^2-2.6^2-5.2i\eta}\,(1+\epsilon_j),\qquad |\epsilon_j|\le .00112 .
\]
The principal root has real part at least \(\sqrt{L_j^2-2.6^2}\) and modulus at most \(\sqrt{L_j^2+2.6^2}\) by \(\eta^2\le L_j^2\). Applying the ratio bound to \(H\) gives \(H_{j,1}\le L_j \exp(1/(8J_j^2))\) for all \(j\ge0\).

For \(j\ge15\) the logarithmic derivative in power of \(W_{j,\gamma}/L_j^\gamma\) is the mean of the two digammas at \((j-w-\gamma)/2,(j+3+w+\gamma)/2\) minus \(\log(L_j/2)\). Compare the logs to those at \((J_j\mp i\eta)/2\), whose mean is precisely that real logarithm. The horizontal distances in the doubled arguments are at most 2.1 and 4.1, with doubled real parts at least 12.4. Integrating \(1/z\) and using (E.4), then integrating in power, gives
\[
 \left|\frac{W_{j,\gamma}}{L_j^{\gamma-1}W_{j,1}}-1\right|
 \le\epsilon_*=\exp(\delta_*(3.1/12.4+2/12.4))-1<.0037.                 \tag{E.10}
\]

For \(j\ge16\) put \(L=L_j\), and for \(0\le j\le15,\eta\ge144\) put \(L=\eta\). On these domains, for \(U=W_j,H_j\) or either existing incident edge \(E_{j-1},E_j\),
\[
 |U(\gamma)/(L^{\gamma-1}U(1))-1|<.020,\qquad H_{j,\gamma}<2.1 L^\gamma. \tag{E.11}
\]
In fact all gamma arguments \(z\) in the power derivative, after the shift of \hyperref[E4]{E4}, satisfy \(.7<2|z|/L<1.4\) by substitution. Their coefficients in the log derivative are positive and sum to one, allowing conjugates in the arguments. The elementary power \(2^\gamma\) accounts for the factor 2 in the reference log. The log errors relative to \(\log(L/2)\) are bounded by \(.36+\pi/2\). Add \(1/4\) for (E.4) at high degrees, or \(2/144+1/144\) at high frequencies including the recurrence. Exponentiating over length \(\delta_*\) gives (E.11), using the preceding \(H_{j,1}\) bound and \(L_j/\eta\le\sqrt{1+(15.5/144)^2}\) in the second case. For \(j\le14,\eta\ge40\) the same doubled modulus bounds hold for \(W\) with \(L=L_j\). Using \(2/40+1/40\) in place of \(3/144\) gives a relative error below .019.

\clause{E7}{Large degrees}

We bound the modulus of the first gain by .239 for \(15\le j\le23\), .204 for \(24\le j\le79\), and .218 for \(j\ge80\). For the first two ranges the program \nolinkurl{high.cpp} integrates the majorant \(A^{.6}|P_j(t_A)|\) of \hyperref[D3]{D3} by uniform midpoints in \(v,q\) on \([0,1]\times[1/2,1]\), using \(N=8192,Q=2048\) respectively. At each node increase \(A^{.6}\) to \(.8\sqrt A+.2A\) by weighted arithmetic-geometric mean. The original majorant has variation at most \(1+4j\) in \(v\), since \(A^{.6}\) is decreasing, \(t_A\) has at most two monotone pieces by its formula, and \(P_j\) has at most \(j\) such pieces each of variation at most 2. The endpoint at \(q=v=1\) is taken by continuity of the product. On each half-cell the variation bounds the difference from the midpoint. This gives total integrated error at most \((1+3j)/N\). The integral in \(v\) is Lipschitz in \(q\) with constant \((j+.6)5/4\) since \(|\partial_q A|, A|\partial_q\vartheta|\le1\) for the outgoing angle, and \(\int_0^1 A^{-.4}dv\le5/4\). Thus the additional pad \((2j+4)/(4Q)\) suffices.

Here only, the sums use ordinary binary64 arithmetic with a final \(10^{-6}\) pad. The midpoint arguments are exact dyadics. Since \(A\ge1/128\) there and the squared argument has error \(<10^{-15}\) by the four elementary operations on quantities of modulus at most 2, the error of \(A\) is \(<1.4\cdot10^{-13}\) and that of \(t_A\) is \(<3\cdot10^{-11}\), using \(|t_A|\le1\). Clipping to 1 cannot increase it. The weight error is below \(10^{-10}\). At a fixed computed cosine \(x\), the checked bound of 2 on polynomial values gives absolute local Legendre recurrence errors below \(10^{-13}\) by the two multiplications by coefficients divided by the new degree (each coefficient ratio is at most 2), subtraction and division. For accumulated errors \(h_j\) the norm of \((h_{j+1}-xh_j,\sqrt{1-x^2}h_j)\) increases by at most the local error. Indeed the unforced first component is \(j(xh_j-h_{j-1})/(j+1)\), and
\[
 (xh_j-h_{j-1})^2+(1-x^2)h_j^2=(h_j-xh_{j-1})^2+(1-x^2)h_{j-1}^2.
\]
Starting at \(h_0=h_1=0\) and summing the first component gives \(|h_j|\le79^2 10^{-13}\). Add \(79\cdot80\cdot3\cdot10^{-11}/2\) for the cosine error by \hyperref[D1]{D1}. The 8192 nonnegative additions of terms below 3 cost at most \(3((1+2^{-53})^{8192}-1)\) in the average plus negligible subnormal errors. Even including the final products and pads this leaves error below \(10^{-6}\). The padded tests require values below .2386 and, from degree 24, .20395, with room for rounding of the comparisons.

For the infinite tail use \hyperref[D1]{D1} with \(\sin\vartheta=q\sqrt{v(1-v)}/A\). Since \(A^{1.1}\le A\le1-3v/8\), the majorant integrates to at most
\[
 \frac{13\sqrt2}{16\sqrt j}\frac{\Gamma(3/4)^2}{\Gamma(3/2)}<.218 .
\]
Here the symmetric weight is \([v(1-v)]^{-1/4}\), and its integral follows by changing the two positive variables of the product gamma integral to their sum and the first one's fraction of the sum.

For the second gain each squared product update in \(B_j\) is at most 1 and increases with frequency. The initial squared factor decreases. The script \nolinkurl{orders.py} uses these respective right and left endpoint bounds for degrees 15 and 16 through frequency 40 with width \(1/100\), for degrees 24 and 25 through 64 with width \(1/40\), and for 40 and 41 through 100 with width \(1/60\). Beyond each frequency endpoint use \(2/\eta\). The bounds on \(|B_j|\) are respectively \(.05,.032,.020\), inherited by all larger degrees in each pair by the recurrence. Since \(q^{.6}<.89\), upper bounds for the second gain in the three first-gain ranges are \(.0445,.032,.020\).

Let \(G_*\) be the sum of the corresponding two bounds and \(u=(2.6/L_j)^2\). By (E.10) the normalized multiplier \(M_{j,\gamma}/L_j^\gamma\) is bounded below by
\[
 \sqrt{1-u}-
 \bigl(.00112+1.00112G_*+\epsilon_*\,1.00112(1+G_*)\bigr)\sqrt{1+u}.
\]
The checks in \nolinkurl{orders.py} at the smallest degrees and zero frequency, hence at maximal \(u\), give lower bounds .688 on the first range and .748 thereafter. For \(15\le j\le23,\eta\ge12\), use \(L_j/J_j\ge\sqrt{1+(24/47)^2}\). Together with \hyperref[E5]{E5} this proves \(M_{j,\gamma}\ge .748J_j^\gamma\) for every \(j\ge15\).

For (E.2) at \(j\ge16\), the two neighboring lengths \(\sqrt{j^2+\eta^2},\sqrt{(j+1)^2+\eta^2}\) have quadratic mean \(\sqrt{L_j^2+1/4}\). Multiplying by the maximum \(2 A_{j-1}\) yields at most \(1.004 L_j\). Thus the cost divided by \(L_j^\gamma\) is at most \(.45\cdot1.004\cdot1.020+.6/16.5^{\gamma_0}+2.1d<.501\) by (E.11), which proves the directed comparison there.

\clause{E8}{Large frequencies}

For \(0\le j\le15,\eta>0\),
\[
 \eta |1-d_j|\le (8/3)(2+15\cdot1.17\cdot .78)+2<45.
\]
In (E.6) integrate against \(x^{1+w}\) by parts with primitive \(x^{2+w}/(2+w)\). Bound both endpoints by 1. Split the angle \(\vartheta=\arccos((x+u/x)/(1+u))\) at \(\sqrt u\). The substitution \(x\mapsto u/x\) matches the two monotone branches, with \(x^{2.6}+(u/x)^{2.6}\le1+u^{2.6}\le1.17\) by expansion of the product of the complementary factors. Each branch spans \(\arcsin(q/(2-q))\le\arcsin(41/59)<.78\). Now use \hyperref[D1]{D1} on the angular derivative and \(2/[q(2-q)]\le8/3\). The second gain costs \(2/\eta\) by the product.

For \(j\le15,\eta\ge144\), (E.9) gives
\[
 |W_{j,1}/\eta-1|\le 1.019\exp(136/\eta^2)-1<.026.
\]
The cotangent and tangent differ from \(-i,i\) by at most \(2e^{-\pi\eta}/(1-e^{-\pi\eta})\). The initial linear term contributes \(2.6/\eta\), with at most \(1/\eta^2\) extra from writing the odd rational factor as \(2+w-1/(2+w)\). Each recurrence correction has modulus at most \((2j+3)/\eta^2\), with numerator sum bounded by 136. By (E.11), \(M_{j,\gamma}/\eta^\gamma>.974-1.026\cdot45/144-.030>.62\), using \(|W_{j,1}d_j|\le1.50\eta\). Put \(A_{-1}=0\). Since \(A_{j-1}+A_j\le1.10\), the retained entries subtracted from the first six edges have modulus \(\le6+9/\eta\), and \(S_j+G_j w_j\le4.36\), the full cost of (E.2) after division by \(\eta^\gamma\) is at most
\[
 .45\cdot1.10\left(1.020\sqrt{1+(16/144)^2}
                  +\frac{6+9/144}{144^{\gamma_0}}\right)
       +4.36/144^{\gamma_0}+2.1d<.565 .
\]
This completes (E.2). For \(j\le14,\eta\ge192\) the same estimates with power 1 give \(M_{j,1}/L_j>.69\), since \((.974-1.026\cdot45/192)/\sqrt{1+(14.5/192)^2}>.69\).

\clause{E9}{Hard-sphere interpolation for the low translated orders}

The following two comparisons on \(0\le\eta\le192\) are proved by \nolinkurl{check.cpp}. Set
\[
 a_j^{\rm loss}=(1.28,.58,1.69,1.74,1.50,1.14,.55,0,\ldots,0)_j.
\]
First \(M_{j,1}\ge .69 L_j-a_j^{\rm loss}\) for \(0\le j\le14\). Second put \(U_j=M_{j,1}\) for \(j<10\), \(U_j=.69L_j\) for \(j\ge10\). For \(1\le l\le15,\ 0\le k\le6\),
\[
 \sum_j c_{lkj}U_j\ \ge\
 s_k+g_k\frac{\eta^2}{(b_k^{\rm L})^2+\eta^2}
       +.64\frac7{\sqrt{195}}\sqrt{49+\eta^2}\,\mathbf1_{k=6}.           \tag{E.12}
\]
The same comparison holds with the whole left side replaced by \(.69L_{16}\) for the \(l\ge3\) row.

Here are the certificate details. The four parameter intervals in the code enclose the four bands, extending the last to at least .85 and slightly enlarging the neighbors of .65. Frequencies start with all 192 closed unit intervals. At a frequency node \(x\) the checker bounds \(W\) by (E.9), writing the cotangent as
\[
 \frac{2t\sin(\pi s)+i(t^2-1)}{1+t^2-2t\cos(\pi s)},\qquad t=e^{-\pi x}
\]
and the tangent by reversing the imaginary sign and using the plus sign in the denominator. Here \(\cos(\pi s)=(1-\sqrt5)/4\) by the fifth-root sum. It evaluates \(d_j\) by (E.6) and the polynomial integral for \(B_j\). In the first gain a monomial of degree \(h\) contributes its coefficient times
\[
 \frac{2}{q(1+u)^{h+1}}\sum_{i=0}^h\binom hi
       \frac{u^i-u^{2+h-i}u^w}{2+h-2i+w}.
\]
The Legendre coefficient for \(h\equiv j\bmod 2\) is
\(2^{-j}(-1)^{(j-h)/2}\binom{j}{(j-h)/2}\binom{j+h}{h}\)
by Rodrigues' formula. The binomial products before interval operations are exact since bounded by \(2^{14}2^{28}\), with individual integer recurrences inside signed 64-bit range. Subtraction \(1-q\) is exact for the binary arguments in this range. For a \(q\)-subinterval \([a',b']\), subtract \(|W_{j,1}|(j+2+x)^2(b'-a')^2\) from the smaller endpoint lower bound by (E.7). Minimize the resulting bounds separately for each degree by testing both children whenever refining. The floating stopping tolerances only decide whether to improve a valid lower bound. The recursion rejects depths over 26.

On a frequency cell \([a',b']\), form bounds \(D_1,D_2\) on the logarithmic derivative of \(W_{j,1}\) and its derivative. The trigonometric factor contributes at most \(8e^{-3a'},70e^{-3a'}\) by the derivatives \(\pm i\pi/\sin(\pi w)\) and their derivatives, since \(|\sin(\pi w)|\ge .95\cosh(\pi\eta)\) and \(|\cos(\pi w)|\le\cosh(\pi\eta)\). Each linear factor or reciprocal in the initial rational part contributes its inverse modulus at \(a'\) and its square. Write each update as
\[
 \frac{(k+4+w)(k-w)}{(k+3+w)(k-1-w)}
\]
with \(k\) here the previous degree. For a pair of like-slope factors differing by 1 with inverse moduli \(f,g\) at \(a'\), add \(fg,fg(f+g)\) respectively by differentiating the log derivative of their quotient. Subdivide unless \(u_1=D_1(b'-a')\le1/2\). Then \(|W_{j,1}|\le |W_{j,1}(a')|/(1-u_1)\). By \hyperref[E4]{E4},
\[
 |M_{j,1}''|\le (3(D_1^2+D_2)+3D_1+4)|W_{j,1}(a')|/(1-u_1).
\]
At both ends subtract this times \((b'-a')^2/8\). For the first comparison the other side is convex. In (E.12), the nonnegative Legendre coefficients sum to one and are enclosed by the multiplication recurrence in \hyperref[D1]{D1}, successively multiplying the product for \(k\) by the independent variable and subtracting the term for \(k-1\) in the Legendre recurrence. The checker subtracts an additional \(4(b'-a')^2/8\). Indeed \(.69L_j\) for \(j\ge10\) has second derivative below .07, the rational term has second derivative bounded in modulus by \(2g_k/(b_k^{\rm L})^2<2.8\) as checked in \nolinkurl{orders.py}, and the square-root term costs less than .05. Both endpoints must give lower margins exceeding \(10^{-7}\). Otherwise subdivide in frequency, with rejection on unresolved depth beyond 16. This proves the two comparisons on the indicated closed ranges, including the synthetic row.

For \(j\le14,\eta\ge40\) combine the first comparison, extended by \hyperref[E8]{E8}, with the power perturbation in \hyperref[E6]{E6}. In (E.9) the initial terms have modulus below \(1.068\eta\) by the same trigonometric estimates, and the recurrence numerators sum to at most 105. Thus \(|W_{j,1}|\le1.068 e^{105/40^2}\eta<1.15\eta\). Since \(|d_j|\le2+2/(2+s)<2.8\), one gets
\[
 M_{j,\gamma}\ \ge\ (.69-1.74/40-.019\cdot3.3)L_j^\gamma>22 .
\]
In particular the constant floors in (E.8) hold globally. At \(j\ge15,\eta\ge40\) the same bound of 22 follows from \hyperref[E7]{E7}.

\clause{E10}{Translated orders}

By \hyperref[D4]{D4} the coefficients \(c_{lkj}\) form a probability supported in \(|l-k|\le j\le l+k\). For \(J=\sum c_{lkj}J_j\), differentiating the product identity at 1 gives \(\sum c_{lkj}J_j^2=K^2+l(l+1)\) since \(P_j'(1)=j(j+1)/2\) by the differential equation. Expanding about \(K\) and using \(|j-k|\le l\) gives \(J\ge K\), and by symmetry \(J\ge l+1/2\). Thus \(J_j\le2J\) on the support and
\[
 .748\sum c_{lkj}J_j^\gamma\ \ge\ .748\,2^{\gamma-1}J^\gamma>.743J^\gamma. \tag{E.13}
\]

For \(k\le6\) the required bound in (E.3) is less than 22 in every row since \nolinkurl{orders.py} checks \(s_k+g_k+2.24\mathbf1_{k=6}\le21.223\). At \(\eta\ge40\) use \hyperref[E9]{E9}. For \(l\ge31\) all degrees are at least 25 and (E.13) gives more than 22 by \(J\ge31.5\). Assume then \(l\le30,\eta\le40\). For \(15\le j\le36\) one has \(L_j\le55\), hence \(.688L_j^\gamma\ge .96\cdot .69L_j\) by \nolinkurl{orders.py}. For \(j\le14\) use \hyperref[E5]{E5} and \hyperref[E9]{E9}. Thus \(M_{j,\gamma}\ge .96U_j-.05\mathbf1_{j=0}\) over the degrees used. At \(l\le15\) apply (E.12). For \(16\le l\le30\) the degrees start at 10 and convexity gives \(\sum c_{lkj}L_j\ge\sqrt{J^2+\eta^2}\ge L_{16}\), so the synthetic comparison applies. The bonus is at least \(.64\cdot49/\sqrt{195}>2.24\) for \(k=6\), and \(c_{lk0}=\mathbf1_{l=k}/(2k+1)\) by orthogonality. This proves the first part of (E.3).

For \(k\ge7\) losses against (E.13) occur only at \(j\le7,\ |l-k|\le7\) by the global floors and \hyperref[E7]{E7}. Let \(F_j\) be the first eight floors of (E.8). Bound each loss by
\[
 D_j=\max(0,.748 J_j-F_j+.003\mathbf1_{j=0}).
\]
The correction covers \(J_0^\gamma>J_0\) when \(\gamma<1\). All \(D_j<2\), and for \(k\ge241\) this is less than \(.009K^\gamma\). For \(40\le k\le240\) use \(K^\gamma\ge.95 K\) and test \(.743-\sum_{j\le7} c_{lkj}D_j/(.95K)>.734\). For \(7\le k<40,\ |l-k|\le7\) all \(j\le85\), so use \(F_j\) up to 7, \(.83J_j\) on 8 through 14 and \(.719J_j\) thereafter by \(.748\cdot86^{-\delta_*}>.719\). Test that this weighted sum divided by \(K\) exceeds .734. These 3509 tests in \nolinkurl{orders.py} use exact fractions via the same multiplication recurrence as in \hyperref[E9]{E9}, with \(c_{lkj}=(2j+1)c_{kjl}/(2l+1)\) by triple integral symmetry to compute only the low contributions when \(k\ge40\). They give the second part of (E.3). All nonconstant numerical power bounds in these product tests are included in \nolinkurl{orders.py}.

\clause{E11}{A projected matrix inequality for each axis}

Work in the fixed order of \hyperref[E2]{E2} and write \(h=0,1\) for even and odd parity respectively. Use the constants
\[
 (\beta_m,K_m)=
 \begin{cases}
 (.379,14),&h=1,\\
 (.348,43),&h=0,\ |m|=2,\\
 (.440,100),&h=0,\ |m|\ne2.
 \end{cases}
\]
Let \(\epsilon_m=a-\beta_m\). We claim
\[
 D_{z,m}-aJ_z-dI_z+\epsilon_m\int\min(r,K_m)|f|^2dt\ge0 .               \tag{E.14}
\]
These symbols \(I_z,J_z\) refer to one order throughout this step. Let \(R\) extract the coordinates \(|m|\le j\le6\), \(v=Rf\), and on them set
\[
 V=\operatorname{diag}\sqrt{G_j},\qquad K=\operatorname{diag} b_j^{-2},
 \qquad T_{j,j+1}=a_{jm},\quad T_{j+1,j}=-a_{jm},\qquad
 W=\tfrac a2 V^{-1}T
\]
with other entries of \(T\) zero. Put \(A\) symmetric tridiagonal with diagonal \(S_j+G_j\) and upper entries \(-a(j+1)a_{jm}\), and \(C=A-\tau_0 I\). By (E.2) the frequency integrand of the first three terms on the left of (E.14) is bounded below by
\[
 \tau_0|\widetilde f|^2+\widetilde v^*C\widetilde v-
  |(I+\eta^2 K)^{-1/2}(V+i\eta W)\widetilde v|^2.                       \tag{E.15}
\]
To see this discard the negative quadratic term in \(W\) from the proposed lower bound. The retained diagonal in the low block is \(S_j+G_j w_j\). The upper entries are
\(-a a_{jm}(j+1+i\eta(1-(w_j+w_{j+1})/2))\).
The error relative to the actual upper entry \(-a a_{jm}E_j\) costs at most \(R_j\) of \hyperref[E3]{E3} on each adjacent diagonal by \(2|xy|\le|x|^2+|y|^2\). The same holds above the block with zero retained upper entries. Thus (E.2) proves (E.15), first on finite columns and then by the absolute convergence in \hyperref[E2]{E2} and \hyperref[D3]{D3}. If the block is empty this proves (E.14).

Write
\[
 d_r=\tau_0+\epsilon_m\min(r,K_m),\quad
 D=[V,-W^{\mathsf T}],\quad J=\operatorname{diag}(I,K),\quad Y=\binom{y}{y'} ,
\]
where a prime denotes differentiation in \(t\). It suffices to show
\[
 \int_{\mathbb R}\left(d_r|f|^2+v^*Cv-2\Re(v^*DY)+Y^*JY\right)dt\ge0     \tag{E.16}
\]
for every smooth rapidly decreasing column \(y(t)\). Integration by parts changes the real cross pairing to \(\Re\int y^*(Vv+Wv')dt\). In frequency the square is minimized at
\(\widetilde y=(I+\eta^2K)^{-1}(V+i\eta W)\widetilde v\), with value the negative squared norm in (E.15). For smooth compact input, \(v\) is rapidly decreasing with all derivatives by the two cancellations at zero, \(s+\gamma<2\), and rapid Fourier decay at infinity, including derivatives of the phase. The minimizing \(y\) belongs to the same class, so (E.16) implies (E.14).

Let \(\Pi_r\) project orthogonally onto the parity \(h\) subspace multiplied by \(e^{ir\mu}\), removing the constant before multiplication in the even order \(m=0\). In the basis \(i^jY_{jm}\), \(f=\Pi_r f\), since parity and zero spherical average pass to the Fourier transform. Put \(P(r)=R\Pi_rR^*\). Using \(p_j^{|m|}\) of \hyperref[D1]{D1}, conjugation of the parity projection by the phase gives
\[
 P_{jl}(r)=\frac{\delta_{jl}}2+
 \frac{(-1)^h(-i)^{j+l}}2\int_{-1}^1 e^{2irx}p_j^{|m|}(x)p_l^{|m|}(x)dx
 -u_j(r)u_l(r)
\]
where \(u_j=(-i)^j\int_{-1}^1e^{irx}p_j^0(x)p_0^0(x)dx\) in the constant-removal case and zero otherwise. Indeed inversion on the sphere multiplies the original \(l\)th harmonic by \((-1)^l\) and reverses the phase. These entries are real by parity. Moreover \(\|P(r)-P(r_0)\|\le|r-r_0|\). The derivative of \(\Pi_r\) is \(i[\mu,\Pi_r]\). Relative to the range of the projection and its orthogonal complement the commutator has only off-diagonal blocks, adjoints up to sign with norm at most one.

The verifier checks \(C>0\). On a cell \([r_-,r_+]\subset[0,K_m]\), set \(d_-=d_{r_-}\), choose \(P_*\succeq P(r)\) throughout the cell, and take any real matrix \(G_*\) of block size. With \(Z=I-CG_*\), put
\[
 H_*=J-D^{\mathsf T}\big(G_*^{\mathsf T}CG_*+d_-^{-1}Z^{\mathsf T}P_* Z\big)D .
\]
The integrand of (E.16) is bounded below by \(Y^*H_*Y\). First subtract the square of \(v-G_*DY\) against \(C\), then bound the remaining pairing using \(v^*ZDY=f^*\Pi_r R^*ZDY\) and complete the square in \(f\) against \(d_- I\). In particular no inverse of \(P(r)\) is needed.

It suffices to construct a continuous real symmetric \(X(r)\), constant near zero and piecewise affine in \(r\) up to \(r_*\le K_m\), satisfying on each cell
\[
 H_*\succeq\begin{pmatrix}r\,dX/dr & X\\ X &0\end{pmatrix},\qquad
 X(r_*)\succeq0,\qquad A+\epsilon_m r_*I-DJ^{-1}D^{\mathsf T}\succeq0.    \tag{E.17}
\]
Only the first inequality is required before the terminal point. Its right hand side paired against \(Y\) gives \(d(y^*Xy)/dt\). Hence its integral up to \(r_*\) is nonnegative by decay at \(t=-\infty\) and the terminal test on \(X\). Beyond \(r_*\), pointwise minimization over \(Y\) gives the last matrix test on \(v\) since \(d_r I+C\succeq A+\epsilon_m r_*I\). The remaining coordinates cost \(d_r\ge0\). If the last test holds at zero, this proof requires no cells.

\clause{E12}{Verification of (E.17)}

The program \nolinkurl{ric.cpp} checks \(C>0\) and attempts the last test at zero for all \(0\le |m|\le6\), both parities. All blocks requiring cells have \(|m|\le2\). In \nolinkurl{projection.hpp} the products \(p_j^{|m|}p_l^{|m|}\) are obtained by the multiplication recurrence of \hyperref[D1]{D1} on the polynomial factors relative to \(p_{|m|}^{|m|}\), starting at 1. The squared starting weights are \(1/2,\ 3(1-x^2)/4,\ 15(1-x^2)^2/16\) respectively. For moments of \(x^j e^{izx}\) on \([-1,1]\) take the real part at even indices and imaginary part at odd ones. At \(z\le6\) the exponential Taylor sum to degree 48 has integrated error at most \(2\cdot6^{49}/49!<10^{-20}\) by the real-variable integral remainder and unit modulus. For \(z>6\) the first moment of degree zero is \(2\sin z/z\), and integration by parts gives
\[
 F_j=(j F_{j-1}-2\cos z)/z\quad(j\ \text{odd}),\qquad
 F_j=(2\sin z-j F_{j-1})/z\quad(j>0\ \text{even}).
\]
The signs from \((-i)^{j+l}\) are positive for \(j+l\equiv0,1\bmod4\) and negative otherwise, with the component convention above. Take \(P_*\) to be this projected matrix at the midpoint plus the half-width times the identity. The first cell \([0,2^{-10}]\) uses the left endpoint and full width instead. These are upper bounds by \hyperref[E11]{E11}.

For reproducibility, the trial \(G_*\) is a floating solution of \((d_-I+P_*C)G_*=P_*\) using midpoint data. Its finite entries are taken exactly and the interval calculation recomputes the full lower matrix \(H_*\) by \hyperref[E1]{E1}. For that lower matrix let \(L=H_*-.001I\) using midpoint data in the proposal only. Use the symmetrized slope
\[
 S(X)=\operatorname{sym}\big[L_{11}-(L_{12}-X)L_{22}^{-1}(L_{21}-X)\big]
\]
in blocks of equal size, where \(\operatorname{sym}B=(B+B^{\mathsf T})/2\). Start the constant matrix at zero and iterate \(X\gets X+.02S(X)\) 1500 times using the first cell. Verify (E.17) with derivative zero there. Subsequent trials from \(r\) use widths \(\Delta\) starting at \(1/256\) halved until \(\Delta\le .003r\), with further halving on each failed test. With \(u=\Delta/(r+\Delta/2)\), propose \(X_+=X+u S(X+(u/2)S(X))\) for the new endpoint. Recompute the derivative as \((X_+-X)/\Delta\) by interval operations from the trial entries. Symmetry and finiteness are checked. Both endpoints must pass the positive pivot test after subtraction of the block matrix in (E.17), using the lower triangle. Since that matrix is affine in \(r\), both successful tests give the assertion on the entire cell. Steps require \(\Delta>10^{-10},\ r<128\), at most 200000 accepted cells, and terminal radius strictly below the corresponding \(K_m\). All endpoints and midpoints are exact dyadics since the least step is at least \(2^{-33}\). The stopping test requires positive \(X\) and the last matrix of (E.17) positive. These checks verify (E.16) and (E.14) for all orders.

\clause{E13}{Speed and the inequality on histories}

Since \(\min(r,K_m)\le K_m^\delta r^\gamma\), (E.1) and (E.14) imply for \(z\ne0\)
\[
 D_{z,m}\ge [.445212-(a-\beta_m)K_m^\delta]\,|z|^\gamma B_m .           \tag{E.18}
\]
At \(z=0\), \(D_0\ge0\) since there is no degree zero and all higher unphased multipliers are positive by \hyperref[E7]{E7} and \hyperref[E9]{E9} with (E.8). Sum over orders before passing to measures as in \hyperref[E0]{E0}. The summed losses are bounded in the odd case by \(.071\cdot14^\delta<.0744\) times the full norm. In the even case the exceptional orders \(m=\pm2\) cost \(.102\cdot43^\delta\), larger than the ordinary \(.010\cdot100^\delta\). The partner \(C=(P_F+A)/2\) in \hyperref[P1]{P1} has a radial half. In that half, the exceptional projection averaged in the axis costs at most \(2/5\) of the norm by \hyperref[D1]{D1}, because only even degrees at least two occur. On the other half charge the full exceptional cost. Both halves have \(m_\gamma(F)\) as their speed moment, so both parity cases yield
\[
 {\cal L}_{C,p}(H)\ge [.445212-L_{\rm ev}(\delta)]m_\gamma(F) B_p(H),
 \qquad L_{\rm ev}(\delta)=.0714\cdot43^\delta+.003\cdot100^\delta.       \tag{E.19}
\]

Here is the required speed estimate. Write \(C_q=(\sqrt{q(2-q)}-q/\sqrt3)^2\), \(D=|x-z|\), \(B'=|x||z|-x\cdot z\). For one pair the angular mean loss of the sum of speeds divided by 2, times \(D^\gamma\), is bounded above by \(C_q B'D^{-\delta}\), taken to be zero at coincidence. By homogeneity it suffices to normalize \(D=2\). Put
\[
 a_0=(|x|+|z|)/2,\quad v=(|x|-|z|)/2,\quad k=1-q,\quad T=\sqrt{1-v^2}.
\]
Then \(a_0\ge1,\ |v|\le1,\ B'=2T^2\). The output spheres have common radius \(q\) and center lengths \(U_\pm=\sqrt{y_\pm^2-L}\), where \(y_\pm=a_0\pm kv,\ L=(1-k^2)T^2\), by direct expansion of the forward rule. The mean speed for center length \(U\) equals
\[
 f(U,q)=\max(U,q)+\frac{\min(U,q)^2}{3\max(U,q)}
\]
by integrating \(\sqrt{U^2+q^2+2Uqt}\) against \(dt/2\) on \([-1,1]\). For \(y=y_\pm>0,\ U=\sqrt{y^2-L}\),
\[
 y[y-f(U,q)]\le(\sqrt L-q/\sqrt3)_+^2.
\]
In fact for \(U\ge q\) the left side is \(Lw/(1+w)-q^2w/3\), \(w=y/U\), with the asserted upper bound by maximization over \(w\ge0\). For \(U\le q\) put \(\theta=y/q,\ u=L/q^2\le3\), so \(\theta\le2\). The left side divided by \(q^2\) is \(\theta^2-\theta-\theta^3/3+\theta u/3\). It is nonpositive for \(u\le1/3\) since \(\theta-1-\theta^2/3\le-1/4\). Otherwise subtract this expression from \((\sqrt u-1/\sqrt3)^2\). Its minimum over real \(\sqrt u\) is \(\theta(2-\theta)^3/[3(3-\theta)]\ge0\).

The average reciprocal of \(y_\pm\) is \(a_0/(a_0^2-k^2v^2)\le1/(1-k^2v^2)\). With \(c=q/\sqrt{3(1-k^2)}\in[1/3,1/\sqrt3]\),
\[
 (T-c)_+\le(1-c)T(1-k^2v^2)\le(1-c)T\sqrt{1-k^2 v^2}.
\]
Indeed \(v^2=(1-T)(1+T)\) and \(c\ge2k^2(1-c)\), so \(c(1-T)\ge(1-c)T k^2v^2\). Thus the half loss is at most \(C_qT^2\), proving the pair bound after multiplication by \(2^\gamma\).

On a normalized history use the speed test of Section~\ref{FLOW}, with the same approximation at the origin. As \(D^2\ge2B'\), we have \(B'D^{-\delta}\le 2^{-\delta/2}(B')^{1-\delta/2}\). Independent centered samples give \(\mathbb E B'=m_1^2\), hence by concavity
\[
 (\log m_1)'\ge\lambda(F)-C_q 2^{-\delta/2} m_1^\gamma,\qquad
 m_1^\gamma\ge M(q):=\frac{q(1-q)}{\sqrt2\,C_q}.                        \tag{E.20}
\]
For the second inequality use \(\lambda(F)\ge q(1-q)2^{\gamma/2-1}\) by Jensen on \(D^2\) with mean 2. On a complete history \(m_1\) has a positive lower bound by interpolation between moments 1 and 4 at fixed \(m_2=1\). If \(m_1^\gamma\) is below \(M(q)\) at some time, choose an intermediate level. On the open component below that level the log derivative is bounded below a.e. by a positive constant. Its left endpoint cannot be finite by continuity and increase, and integration into the infinite past contradicts the lower bound. This gives (E.20).

Take \(b=m_1^\sigma\) for (C). Interpolation gives \(m_\gamma\ge m_1^{2-\gamma}\), so it suffices by (E.19) and (E.20) to have
\[
 T(q,\delta)=\sigma C_q 2^{-\delta/2} M(q)^{-2\delta/\gamma}
                +L_{\rm ev}(\delta)<.445212 .
\]
Both \(C_q\) and \(q(1-q)\) decrease on the range by differentiation. On 8192 equal closed \(q\)-cells the verifier \nolinkurl{speed.py} bounds them separately by endpoints and checks \(.39<M(q)<.66\). The log derivative of the first term with respect to \(\delta\) is at least
\(-1/(2\cdot1.0956)-(\log 2)/2-2\log(.66)>0\), since \(\gamma=1-\delta\) and \(\sigma=.6+\gamma/2\). At \(\delta_*\), using the lower bound on \(M\) and upper bound on \(C_q\) of each cell, the computed upper bound for \(T\) is below .445139. Thus (C) holds with \(\epsilon=.00007\inf m_\gamma(F)>0\) on each history. The function \(b\) is locally absolutely continuous and bounded above and below by positive constants by the speed equation and the same moment bounds.

\clause{E14}{An estimate uniform in the radius of a radial partner}

Take the four bands of \hyperref[E3]{E3} in order. Use respectively
\[
 P=.534,\ .534,\ .510,\ .427 .
\]
For \(a_0\ge0\) we will prove
\[
 \int_{S^2} D_{a_0\omega}(H)\,\frac{d\omega}{4\pi}\ge
                         P a_0^\gamma B_p(H).                          \tag{E.21}
\]
At zero use \hyperref[E13]{E13}. For \(a_0>0\) take \(t=\log(a_0\rho)\), \(r=e^t\), and the scalar coefficient \(u(t)\) of a fixed input harmonic \(l\ge1\) as in \hyperref[D4]{D4}. Use \(f_k(r)=\sqrt{2k+1}\,j_k(r)\), \(Z_k=(k+1/2)^2\) and the moments \(m_2,m_4\) of (S3) in \hyperref[D4]{D4} in this step only. By (S2), it suffices to bound
\[
 \sum_{k\ge0}\int N_k(\eta)|\widetilde{f_k u}(\eta)|^2d\eta
       \ \ge\ P\int r^\gamma |u|^2dt .
\]
The distinguishing feature here is that the same \(\gamma\) enters the high-order lower bound in (E.3) and the required right side. We retain this dependence in a single affine comparison.

On \(0\le r\le48\) put
\[
 \zeta=40+.8r^2,\qquad
 P_\zeta(Z)=\frac{3Z-Z^2/\zeta}{2\sqrt\zeta},\qquad
 \chi(r)=\frac{3m_2-m_4/\zeta}{2\sqrt\zeta}
             -\sum_{k\le6}P_\zeta(Z_k) f_k^2 .
\]
Thus \(\chi=\sum_{k\ge7}P_\zeta(Z_k)f_k^2\), including the entire infinite tail. Put \(\nu=(1-\gamma)/\delta_*\). For \(K=k+1/2,\ k\ge7\) we have
\[
 .734 K^\gamma\ge [(1-\nu).734+\nu .706] P_\zeta(K^2),\qquad
 r^\gamma\le (1-\nu)r+\nu T(r),\quad T(r)=r+.0034-.016(r-2)_+.          \tag{E.22}
\]
In fact \(P_\zeta(Z)\le\sqrt Z\) by multiplying the tangent lower bound for \(Z^{-1/2}\) at \(\zeta\) by \(Z\). The polynomial is nonpositive beyond \(3\zeta\). Below that cutoff \(K<76\) since \(3(40+.8\cdot48^2)<76^2\). Then \(K^{-\delta}\ge1-\nu\delta_*\log76\), and \(.734(1-\delta_*\log76)>.706\). For the second bound use convexity in the exponent. At \(\gamma_0\), the excess over \(r\) for \(0\le r\le1\) has maximum \((1-\gamma_0)\gamma_0^{\gamma_0/(1-\gamma_0)}<.0034\), and on \([1,2]\) it is nonpositive. On \([2,\infty)\) the tangent upper bound for \(r^{\gamma_0}\) at 3 has value less than 2 at 2 and slope below .984. These constants are checked in \nolinkurl{orders.py}.

Let
\[
 c_k=\theta(s_k+g_k+2.24\mathbf1_{k=6})-e_k,\quad
 v_k=\sqrt{\theta g_k}\,f_k,\quad D=\operatorname{diag}((b_k^{\rm L})^2)
 \qquad(0\le k\le6).
\]
Use on \(0\le r\le48\) the two functions
\[
 A_1=\sum_{k\le6} c_k f_k^2+.734\chi-Pr,\qquad
 A_2=\sum_{k\le6} c_k f_k^2+.706\chi-PT(r)
\]
and set \(A=(1-\nu)A_1+\nu A_2\). On \(r>48\) set instead
\[
 A=\sum_{k\le6} c_k f_k^2+.734\sum_{k\ge7}Z_k^{\gamma/2}f_k^2-Pr^\gamma .
\]
Equations (E.3), (E.22) and Plancherel reduce (E.21) to
\[
 \int\left(A|u|^2-2\Re(\bar u\,v^{\mathsf T}y)+|y|^2+y'^*D^{-1}y'\right)dt\ge0   \tag{E.23}
\]
for all rapidly decreasing smooth seven-component columns \(y(t)\). Indeed each rational term is \(\theta g_k-\theta g_k/(1+\eta^2/(b_k^{\rm L})^2)\). In (E.23) choose the minimizing
\(\widetilde y_k=\sqrt{\theta g_k}\,\widetilde{f_k u}/(1+\eta^2/(b_k^{\rm L})^2)\).
It belongs to the same test class by the small-frequency cancellations and rapid decay as in \hyperref[E11]{E11}, since each log derivative of \(f_k(e^t)\) grows at most polynomially in \(e^t\) by its phase integral. The high positive terms are integrable by (S3), or by the absolute convergence in \hyperref[D4]{D4}.

On \(r\ge48\) use the second formula for \(A\) and minimize the integrand pointwise in \(y\) after dropping the derivative term. By Hölder interpolation of the moments of \(Z_k\) between orders \(\gamma/2\) and 2,
\[
 \sum_{k\ge0}Z_k^{\gamma/2} f_k^2
 \ge m_2^{\,2-\gamma/2}\,m_4^{-(1-\gamma/2)}
 \ge (2/3)^{2-\gamma_0/2}(.535)^{-1/2}r^\gamma>.742r^\gamma ,
\]
since \(m_4/r^4<.535\) by (S3). In \(A-|v|^2\), correcting this bound in the first seven terms costs at most \(6\sum_{k\le6} f_k^2\), since \(s_k\ge-.220\), \(e_k\le.05\), \(Z_k^{\gamma/2}\le6.5\) there. The estimate of \hyperref[D5]{D5} gives \(\sum_{k\le6} f_k^2\le49/(r^2-42)\). Thus
\[
 A-|v|^2\ge (.734\cdot.742-.534)r^\gamma-6\cdot49/(r^2-42)>0
\]
by checking at \(48,\gamma_0\) in \nolinkurl{orders.py}.

\clause{E15}{The two matrix comparisons on the bounded radii}

On \([0,48]\) define
\[
 Q_i(r)=\begin{pmatrix}A_i&-v^{\mathsf T}\\-v&I\end{pmatrix}\qquad(i=1,2).
\]
For each of the twelve rows we verify a common continuous symmetric \(X(r)\), piecewise affine in \(r\), constant near zero with \(X(48)>0\), such that
\[
 Q_i(r)\succeq\operatorname{diag}(0,rX_r+XDX)
                    \quad(i=1,2)                                      \tag{E.24}
\]
on each cell. The same comparison holds for their convex combination. Consequently the integrand of (E.23) is at least
\[
 y^*(rX_r+XDX)y+y'^*D^{-1}y'
 =\frac{d}{dt}(y^*Xy)+(y'-DXy)^*D^{-1}(y'-DXy).
\]
The derivative integrates to a nonnegative quantity up to \(r=48\) by the endpoint tests and decay at \(-\infty\). Together with the tail estimate of \hyperref[E14]{E14} this proves (E.23).

For the interpolation bound, separate cells at \(r=2\). On each side the two costs \(Pr,PT\) have zero curvature. We have \(|\zeta'|/\zeta\le .15,\ \zeta''/\zeta\le .04\), whence powers \(\zeta^b\) for \(b=1/2,-1/2,-3/2\) have derivatives of orders 1 and 2 bounded in modulus by .225 and .15 times the original power. Indeed the latter bound uses \(|b|(.04)+|b(b-1)|(.15)^2<.15\). From (S3),
\[
 \frac{3m_2-m_4/\zeta}{2\sqrt\zeta}
     =\tfrac12\left(\tfrac53\sqrt\zeta-\tfrac{104}3\zeta^{-1/2}
                                     -\tfrac{20001}{16}\zeta^{-3/2}\right).
\]
Its second derivative has modulus below 10 by the same bounds and \(40\le\zeta<1884\). For each coefficient of \(f_k^2\) after expanding \(\chi\) use \(s_k+g_k+2.24\mathbf1_{k=6}\le21.223,\ s_k\ge-.22,\ 0<g_k\le19.327\) from \nolinkurl{orders.py}. The absolute sum of the two inverse powers in the subtracted polynomial is at most
\[
 .734(3\cdot42.25+42.25^2/40)/(2\sqrt{40})<10.1.
\]
Hence the coefficients and their first two derivatives have absolute bounds 33, 4 and 3. For \(f=(f_k)_{k\le6}\) the Euclidean norms of \(f,f',f''\) in the radius variable are at most one by projection of \(e^{irx}\) and its derivatives onto normalized Legendre polynomials for \(dx/2\). Differentiating the quadratic expression twice gives
\[
 \|Q_i''\|\le10+4\cdot33+4\cdot4+3+\sqrt{19.327}<200 .
\]
The last summand bounds the norm of the off-diagonal matrix with vector \(v''\). Thus a subtraction of \(160\Delta^2 I\) at both ends of a cell of width \(\Delta\) more than covers the chord error for each matrix. The right side of (E.24) is matrix convex on the cell, since \(rX_r\) is affine and the second derivative of \(XDX\) is \(2X_rDX_r\succeq0\). At each endpoint the checker takes the smaller of \(A_1,A_2\), so a successful test covers both. The interpolation just proved applies to each smooth branch separately and needs no derivative of the minimum.

The programs \nolinkurl{late.cpp} and \nolinkurl{flow.cpp} use the series of \hyperref[D5]{D5} for \(j_k\) up to \(r=5\). Relative to its initial factor \(r^k/(2k+1)!!\), the terms have successive ratios \(-r^2/[2i(2k+2i+1)]\) starting at \(i=1\). The omitted sum after \(i=32\) in the bracket has absolute value at most \(5^{66}/67!<10^{-19}\) by alternation, also valid at zero. Beyond 5 use \(j_0=\sin r/r,\ j_1=(j_0-\cos r)/r\) and \(j_{k+1}=(2k+1)j_k/r-j_{k-1}\), obtained by integration of \(P'_{k+1}-P'_{k-1}=(2k+1)P_k\) against the phase in \hyperref[D4]{D4}, with the endpoint differences zero.

On \([0,2^{-14}]\) the constant trial is diagonal with entries approximating \(.954/b_k^{\rm L}\), the first multiplied by \(\sqrt{s_0/(s_0+g_0)}\). Check (E.24) at both endpoints with derivative zero and the stated subtraction. On subsequent cells use midpoint data for the smaller upper-left entry \(A_{\min}\), the vector \(v\), and the diagonal \(D\). With the symmetrized proposal slope \(S(X)=\operatorname{sym}(.9995 I-vv^{\mathsf T}/A_{\min}-XDX)\), propose the new endpoint as in \hyperref[E12]{E12} using \(u=\Delta/(r+\Delta/2)\). Widths start at \(1/1024\), halved until \(\Delta\le .008r\) without crossing 2 or 48, with further halving on a failed test. The checker requires steps \(>10^{-11}\), at most 200000 accepted steps, hence uses exact binary endpoints and midpoints (minimum step at least \(2^{-36}\)). Symmetric finite trial entries are used as exact binary values and the derivative and both inequalities are checked again by interval operations with the subtraction. The final test requires \(r=48\) and strictly positive pivots for \(X(48)\). The replay succeeds for all twelve rows. This verifies (E.24), completing (E.21) by \hyperref[D4]{D4} and the approximation in \hyperref[E0]{E0}.

Finally \hyperref[R1]{R1}(3) gives \(\lambda(\Phi)/m_\gamma(\Phi)\le H_{\rm tab}/2\) in the closed cells of the radial comparison. The script \nolinkurl{orders.py} takes the printed decimal \(H_{\rm tab}\) as a rational and adds \(10^{-8}\) to its half. On the four closed bands in order, the resulting upper bounds are strictly below
\[
 C=.254001,\qquad .254001,\qquad .242600,\qquad .203100 .
\]
Indeed it checks all radial rows with positive area of intersection, testing the integer indices for \(4096q\) and \(1024\gamma\) by rational cross multiplication. Such closed cells cover the whole band including its boundary, since their finite union contains the dense set of interior points off the grid lines. Each inequality holds directly on the associated closed cell, requiring no regularity of \(\Phi\) in the parameters. In all four cases \(2.1 C<P\) and \(\sigma+\gamma\le2.1\). Integrating (E.21) in the stationary radial speed law yields (L) with
\[
 d_0=P\,m_\gamma(\Phi)-\sigma\lambda(\Phi)>\gamma\lambda(\Phi).
\]
Together with \hyperref[E13]{E13} this proves both assertions of \hyperref[P1]{P1} on the stated edge.

\section{The full parameter range}\label{COVER}

All the inequalities are local to the parameter pair fixed in Theorem~\ref{cooling}. The following comparisons hold on closed sets, restricted throughout to the parameter range in Theorem~\ref{cooling}. In particular a zero-power endpoint in a comparison of constants does not require a zero-power evolution theorem.

\point Use Section~\ref{STAIR} on the 58 closed slabs of \nolinkurl{inputs/stair/stair.csv}, cutting each height off at .35 to the left of .64. At and to the right of .64 use the full height of the last slab.
\point For restitution from 0 to .64 add Section~\ref{BANDS} on [.35,.80] and Section~\ref{EDGE} on [.9912,1].
\point Intersect each of the 24 arbitrary-partner regions in the connecting calculation in Section~\ref{BANDS} with each of its 26 spherical regions. Retain positive-width and positive-height intersections including their boundaries. Both constructions use the same Mellin exponent on each intersection. There are 38 rectangles, 14 below the middle and 24 above.

The finite rational test in \nolinkurl{inputs/cover.py} sorts all horizontal endpoints and retains on each closed slab only rectangles spanning its entire width. Sort their vertical intervals by lower endpoint, start at zero and update the reached height to the maximum of its old value and the next right endpoint as long as the next left endpoint has been reached. Each update preserves interval coverage by overlap, including equality. This reaches one on all 58 slabs. The lower 14 rectangles start at zero restitution and the same check restricted to Section~\ref{STAIR} covers their right-hand complements up to .64. Thus both (C) and (L) hold on the entire domain, including power one. The proof only requires existence of a choice on each closed face.

\appendix
\section{Integration and transform conventions}\label{SOURCES}
For integration, Fourier inversion and the special functions we use \cite{ax,dlmf}, in the following normalizations.

We use the following integration and special-function results.

\point Axler. S. Axler, \href{https://measure.axler.net/MIRA.pdf}{Measure, Integration \& Real Analysis}, Springer GTM 282, 2020, author PDF dated December 14, 2026. For a measure space, 3.11 (p. 78) gives equality of the limit of integrals and integral of the limit for increasing nonnegative measurable functions. For measurable real extended-valued functions converging almost everywhere with common integrable nonnegative absolute majorant, 3.31 (p. 92) gives convergence of the integrals to that of the limit. Statements 5.28 (p. 129) and 5.32 (p. 132) give equality of product and both iterated integrals for nonnegative product-measurable functions or absolutely integrable real functions respectively on two sigma-finite spaces. Section integrals are measurable, with absolute section integrability a.e. in the latter case. In 3.48 (p. 98), every real \(L^1(\mathbb R)\) function is approximable in that norm by continuous functions with bounded support. In 4.19 (p. 111) the primitive from minus infinity of every real \(L^1(\mathbb R)\) function has derivative equal to it a.e. Extend by zero to use this on finite intervals. With \(\mathcal F f(t)=\int_{\mathbb R} f(x)e^{-2\pi itx}\,dx\) for complex \(L^1\) functions (11.47, p. 363), 11.76 (p. 374) states \(f(x)=\int\mathcal F f(t)e^{2\pi ixt}\,dt\) a.e. when the transform belongs to \(L^1\). By 11.82 (p. 375), \(\|\mathcal F f\|_2=\|f\|_2\) for \(f\in L^1\cap L^2\).

\point DLMF. R. A. Askey and R. Roy, \href{https://dlmf.nist.gov/5}{NIST DLMF, Ch. 5}, v1.2.9 (December 15, 2026), electronic locators. \href{https://dlmf.nist.gov/5.2}{5.2.1–2} give the defining integral \(\Gamma(z)=\int_0^\infty t^{z-1}e^{-t}dt\) for \(\Re z>0\), its meromorphic continuation with simple poles at nonpositive integers, no zeros, and \(\psi=\Gamma'/\Gamma\). \href{https://dlmf.nist.gov/5.5}{5.5.1, 5.5.3} give \(\Gamma(z+1)=z\Gamma(z)\), \(\Gamma(z)\Gamma(1-z)=\pi/\sin(\pi z)\) wherever finite. \href{https://dlmf.nist.gov/5.9#E16}{5.9.16} gives \(\psi(z)+\gamma=\int_0^\infty (e^{-t}-e^{-zt})/(1-e^{-t})dt\) for \(\Re z>0\) with Euler's constant \(\gamma\). \href{https://dlmf.nist.gov/5.11#E12}{5.11.12} gives \(\Gamma(z+a)/\Gamma(z+b)\sim z^{a-b}\) for fixed complex a,b and \(z\to\infty\) in a sector \(|\arg z|\le\pi-\delta\), \(0<\delta<\pi\), with the principal power. Only the ratio with \(a=1/2,\ b=0\) along a rightward horizontal ray is used.

\subsection*{Application and conventions}
We record the analytic facts used in the proof to make explicit how much
regularity is required. We work with Borel representatives and Lebesgue
integration, using real and imaginary parts for complex functions.
On products of our \(\sigma\)-finite spaces we use Tonelli for nonnegative
functions, Fubini under absolute integrability, monotone convergence for
increasing nonnegative functions and dominated convergence under an
integrable majorant Axler [3.11, 3.31, 5.28, 5.32].
All density tests and integral bounds are unchanged by null modifications.
Primitives of integrable functions on intervals are used with their
continuous representatives. They are absolutely continuous by truncating
the integrand at a large height and bounding the tail in \(L^1\), and
have the given derivative a.e. by Axler [4.19].
For products of two such primitives the integral rule follows by splitting
the double integral of their increments into the two triangles.
For piecewise smooth continuous functions with integrable derivative over
finitely many pieces, take limits at each endpoint in the ordinary
fundamental theorem.

We spell out the norm facts used below. On a probability space, the
value of a differentiable convex function of a real variable at the mean
is at most its mean value, by integration of the tangent inequality at
that mean. For an endpoint mean the variable is constant almost surely.
The same proof uses either one-sided supporting slope at an interior
corner. Reversal gives the concave case. For conjugate exponents
\(1<p,p'<\infty\), minimizing \(u^p/p-uv\) in \(u\ge0\) gives
\(uv\le u^p/p+v^{p'}/p'\) when \(v\ge0\). Normalize the two absolute
values by their respective nonzero finite norms and integrate to obtain
Hölder, including Cauchy--Schwarz. The zero cases follow by vanishing
almost everywhere. Applying this to two powers of the same function
gives the moment interpolation inequalities. For \(p=1,2\) the triangle
inequality follows respectively by integration and expansion of the
square with Cauchy--Schwarz.

For \(p=1,2\), from any Cauchy sequence in \(L^p\) take a subsequence
with successive differences of norm at most \(2^{-j}\) at step \(j\ge1\).
The sum of their absolute values belongs to \(L^p\), by the triangle
inequality on partial sums and monotone convergence of their \(p\)-th
powers. Summing the differences gives a measurable limit almost
everywhere. The same estimate on the tails gives norm convergence, and
the Cauchy property gives convergence of the full sequence. This argument
applies to complex values and also to countable sums with a fixed
positive measure. Uniform approximation of limiting integral identities
on compact sets uses the finite covering property. For a closed bounded
subset of Euclidean space this property follows by nested bisection of
a containing cube if no finite subcover exists. On a metric space with
convergent subsequences of every sequence, finite nets exist at every
radius by successive selection of separated points. An open cover then
contains a ball of common positive radius about each point in some
member, since otherwise a convergent subsequence of centers of failing
balls with radii tending to zero contradicts openness. A sufficiently
fine finite net thus gives a finite subcover.

With the Fourier convention \(\widehat f(s)=\int e^{-ist}f(t)\,dt\)
on the real line use inversion with \(ds/(2\pi)\) for integrable
functions having integrable transforms, and Plancherel with the same
measure for functions in \(L^1\cap L^2\). This is the substitution
\(s=2\pi t_{\rm Axler}\) in Axler [11.47, 11.76, 11.82].
For a continuous input inversion holds everywhere since the inverse
integral is continuous. Inner products follow by polarization.
In particular if the transform of an integrable function vanishes,
the function vanishes a.e. This implication iterates to higher dimensions.
For each fixed rational tuple of the other frequencies, apply the
one-dimensional implication to the partial transform in those other
variables as a function of the first coordinate, integrable by Fubini.
Off one null set this partial transform vanishes at every rational tuple.
It is continuous by dominated convergence on every integrable slice, so
induction applies. We use continuity of translations in \(L^1\) as well.
On the line approximate by continuous functions of compact support
Axler [3.48], for which it follows from uniform continuity.
Use Fubini in each coordinate, dominating the slice error by twice the
slice norm, and telescope coordinate translations. Integrating the
translation error against probability bumps supported in shrinking balls
then gives convergence of mollifications.

For clarity, the changes of measure used here can be obtained from
one-variable substitution and Fubini. On a monotone smooth branch the
substitution formula follows for interval indicators by integrating the
absolute derivative between inverse endpoints, hence for Borel functions
by nonnegative approximation. In that extension the two locally finite
measures agree first on intervals in compact subintervals, then on Borel
sets there by closure under complements and disjoint countable unions.
Indeed the least class so closed containing an intersection-stable
generator is intersection-stable too, by fixing one member first in
the generator and then in the class and closing under those operations.
Thus it is a sigma algebra. Exhaust the open branches and use monotone
convergence. Orthogonal linear changes preserve volume, since elementary
shears, permutations and coordinate dilations have the indicated absolute
determinant factors and row reduction factors every invertible matrix
into these. Plane polar measure follows by first substituting
\(x_2=x_1\tan\phi\) and then \(x_1=r\cos\phi\) on the two half-planes.
Doing the same with cylindrical radius and height gives in three dimensions
\(r^2dr\,dn\) with surface area \(dn=\sin\theta\,d\theta\,d\phi\).
The area element follows also by the norm of the cross product of the
two spherical coordinate derivatives. Its rotation invariance follows
by integrating over a spherical shell.

\subsection*{Further consequences}

Use \(L^2\) inversion and norm preservation first on smooth compactly supported functions by the one-dimensional formulas and Fubini, then by density. In any finite dimension truncate to a bounded function in a bounded box and convolve with shrinking smooth compact probability bumps. Translation continuity in \(L^2\) for this truncation follows by bounding the squared error by twice the uniform bound times the absolute error. This proves density. The inverse is an isometry by reflection, and the two compositions are identities on the dense class by integration by parts to get integrable transforms. For finite measures, equality of transforms implies equality on compact smooth tests by inversion and Fubini, hence equality on open sets by bounded pointwise approximation and on Borel sets by the generating-class argument. Spherical projection and log Fourier transformation use tensor products of these isometries. A weak first derivative in \(L^2\) corresponds to multiplication by \(i\eta\), by testing against smooth functions and moving differentiation onto the test. On an interval subtract the primitive of the derivative to get a distribution with zero derivative, hence a constant by testing on derivatives of compact smooth tests (all smooth tests of integral zero). Use the resulting locally absolutely continuous representative. For \(h>0\) and zero endpoint values, \(\|v\|_2\le(h/\pi)\|v'\|_2\) on \([0,h]\). Expand \(\int|v'-(\pi/h)\cot(\pi x/h)v|^2\) away from the endpoints and integrate by parts. Boundary products vanish since \(|v(x)|^2/x\le\int_0^x|v'|^2\) and likewise at the other end. Linear interpolation minimizes the integral of squared derivative at given nodes by the constant slope and orthogonal splitting.

Expanding the denominator in DLMF 5.9.16 as a geometric series gives
\[
 \psi(z)=-\gamma_{\rm E}+\sum_{n=0}^\infty[(n+1)^{-1}-(n+z)^{-1}],\qquad \Re z>0.
\]
Absolute integrability after summing follows from the first-order zero at \(t=0\) in the numerator and exponential decay. Differentiated series converge locally uniformly. The gamma factors used in these arguments have holomorphic logarithms on the right half-plane as shown below, real on the positive axis. The beta integral \(\mathrm B(x,y)=\Gamma(x)\Gamma(y)/\Gamma(x+y)\) for positive real parts follows by passing to sum and fraction in the two gamma integrals. The substitution \(v=2t-1\) gives \(\mathrm B(z,z)=2^{1-2z}\mathrm B(1/2,z)\), proving duplication by cancellation. The Gaussian integral gives \(\Gamma(1/2)=\sqrt{\pi}\). For analytic estimates on a disk use Cauchy's integral formula on the circle, giving the \(n\)-th Taylor coefficient bound \(M/R^n\) for radius \(R\) and boundary supremum \(M\). One derivation for the smooth holomorphic integrands here is to differentiate the circular mean in radius using the Cauchy--Riemann equations, obtaining an angular derivative with zero integral. Apply the same rule to the remainder after subtracting the first \(n\) Taylor terms and dividing by the \(n\)-th power of the centered variable. This gives the stated coefficient formula by orthogonality. Laurent coefficients on annuli follow by integrating each angular Fourier coefficient and using the same differential equation in the radius, hence also have geometric bounds on subannuli. Their sum equals the function by absolute convergence and Fourier uniqueness.

For the branch of the logarithm used above take
\[
 L(z)=\int_0^1(z-1)\psi(1+t(z-1))\,dt,\qquad \Re z>0 .
\]
Differentiation on compact subsets is allowed by the series and its
derivative there. The derivative integrand is the \(t\)-derivative of
\(t\psi(1+t(z-1))\), so \(L'=\psi\). Thus
\(\Gamma(z)\exp(-L(z))\) has zero derivative and equals one at one.
It is constant by integration on segments. This also fixes the real
branch on the positive axis.

For the circle uniqueness just used, a continuous function of the angle
with all Fourier coefficients zero integrates to zero against every
translate of the trigonometric polynomial \((1+\cos t)^n\).
Normalize this polynomial to have integral one. Its mass outside
\((-\delta,\delta)\) modulo \(2\pi\) tends to zero for
\(0<\delta<\pi\), by comparison of \(1+\cos\delta\) there with
\(1+\cos(\delta/2)\) on the inner half interval. Uniform continuity
therefore gives zero at every point. This applies to the difference
between the function and the uniformly converging Laurent series on
each interior circle.

\section{Reproducing the finite inequalities}\label{REPLAY}
The verification uses the inclusion principle in ``Ball semantics''
of the FLINT 3.6.0 manual \cite{flint}. For the real, complex, special
function and matrix routines see \nolinkurl{arb.h}, \nolinkurl{acb.h},
\nolinkurl{arb_hypgeom.h} and \nolinkurl{arb_mat.h} in that version.
The distinction between enclosure and approximation matters here.
We use no approximate matrix routine to certify a sign.

The following locations in version 0.9.0 of the bindings specify the
conventions. In \nolinkurl{arb.pyx}, lines 500--521 implement comparisons,
1865--1902 call \nolinkurl{arb_hypgeom_legendre_p_ui_root} for nodes
and weights, and 2069--2080 pass the order before the argument to
\nolinkurl{arb_hypgeom_bessel_j}. For log gamma see \nolinkurl{acb.pyx},
lines 691--705, and the branch of \nolinkurl{acb_lgamma} in the manual.
For matrix products see \nolinkurl{arb_mat.pyx}, lines 289--304, and
\nolinkurl{arb_mat_mul}.

Use a clean working copy of inputs with no cached outputs. Keep assertions and exception checks enabled including in workers. The complete entry points are relative to that copy. The output argument for the first family of angular comparisons denotes a new absolute path outside the copy. The distributed radial coefficient table is uncompressed. In this working copy, create the gzip file expected by the radial verifier from the supplied text before running the five checks.

\begin{Verbatim}[fontsize=\small]
python3 - <<'PY'
import gzip
from pathlib import Path
p = Path('radial/prices.txt')
p.with_suffix('.txt.gz').write_bytes(
    gzip.compress(p.read_bytes(), compresslevel=9, mtime=0))
PY
python3 -B radial/verify.py 4
python3 -B stair/run.py /absolute/path/to/new-output-directory
python3 -B bands/run.py 4
python3 -B edge/run.py
python3 -B cover.py
\end{Verbatim}

The number 4 is a worker count. The component commands of the drivers may run in different orders or with different worker counts, retaining all jobs and checking exit status and inventories. Table entries receive their force from the tests against the stated inequalities. See Section~\ref{RADIAL} \hyperref[R11]{R11}, Section~\ref{STAIR} \hyperref[S12]{S12}, Section~\ref{EDGE} and the paragraphs below for each family.

\subsection*{Enclosures}

The recorded Python environment uses Python 3.13.3, python-flint 0.9.0 (FLINT 3.6.0), NumPy 2.5.4 and SciPy 1.18.1. Use the inclusion contract of \href{https://flintlib.org/doc/arb/index.html}{FLINT real ball arithmetic} and its complex and matrix versions. This proof relies on correct operation of the specified arithmetic, libraries and execution environment. The C++ enclosures have their own error proofs in Section~\ref{RADIAL} and Section~\ref{EDGE}. No rounded eigenvalue is used as a sign decision.

Integers and fractions in Python decision arithmetic are exact, with the specified machine-integer exceptions. A ball encloses the values at all represented exact arguments. Complex coordinates have separate enclosures. The complex log gamma uses the branch real on the positive axis in the right half-plane. Gauss nodes and weights use real Legendre zeros and Lebesgue weights on \((-1,1)\), with index zero at the largest root. The Bessel call uses the argument as receiver and the order as parameter, with positive argument and real half-integer order in the band comparison. A strict comparison of balls requires separation. Use the ball maximum or a maximum of upper endpoints for an upper bound, and symmetrically for lower bounds. Midpoint bisection retains both closed children. Algorithmic choices may vary across platforms. A proposal must pass independent sign tests.

\subsection*{Bands}

Within bands, reach/endpoint/expand is the middle directory and its zero/bridge is the connecting directory. The intermediate directory zero contains the common geometry indexed by the distinct power and coefficient tuples in \nolinkurl{plans.json}. Both copies of \nolinkurl{plans.json} must agree. Weights for entry come from the connecting directory for these tests. The weights one level up supply only a comparison of shared fields. Generate the matrices from scratch.

\point Section~\ref{PAIR} uses \nolinkurl{zeroprice/quadratic.py} at 128 bits from reach/endpoint. Section~\ref{SYMBOL} in the middle uses \nolinkurl{high.py} at 128 bits and \nolinkurl{middle.py}, \nolinkurl{multipliers.py} and \nolinkurl{latecheck.py} at 128 and 192 bits. The aggregate 128-bit inventory in \nolinkurl{rollup.py} checks 1085951, 191086 and 2898742 terminal cells respectively for the arbitrary low degrees, intermediate degrees and grouped low degrees.
\point In the connecting rows, Section~\ref{TAIL} uses \nolinkurl{tail/frequency.py}, \nolinkurl{tail/certify.py} 160 32 256 and \nolinkurl{tail/bind.py} against both parameter tables. The program \nolinkurl{guarded.py} uses 160 bits and all frequency intervals through 160, with 8049744 accepted leaves. The driver requires 24 entry and 26 spherical completions. For each symbol it verifies every key and the bisection identity, with one additional leaf per split starting at 160 unit intervals.
\point Section~\ref{ENTRY} and Section~\ref{GRAM} use \nolinkurl{parallel.py} and \nolinkurl{geometry.py} at 128 bits and Gauss order 32, with \nolinkurl{verifygrid.py} at the same precision for 400 nodal comparisons. In zero use \nolinkurl{assemble.py} and \nolinkurl{forms.py} at 128 bits and order 33 for the 34 distinct tuples and 5 azimuthal orders. In zero/bridge use \nolinkurl{nodecheck.py} at 128 bits for 480 nodal comparisons followed by \nolinkurl{common.py} for the common interpolation coefficient. The real symmetric matrices also control complex coefficients by splitting into real and imaginary parts.
\point Section~\ref{SHELL} uses \nolinkurl{radii.py} at 128 bits with 416 steps per unit length and 54 retained orders, and \nolinkurl{shell/radii.py} in the connecting directory at 128 bits with 464 steps per unit length and 60 retained orders. Check 24 and 26 records, respectively. Use \nolinkurl{rounding.py} and \nolinkurl{shell/check.py} for the independent allowance at the ends with the same angular thresholds. Matrices used for proposals are converted from binary values into balls and signs of pivots and all pads are checked in ball arithmetic.
\point The Section~\ref{BANDS} comparisons with Section~\ref{PAIR} and the radial table are in \nolinkurl{rollup.py}, \nolinkurl{inventory.py} and \nolinkurl{price/check.py}. They use the same conversion convention as Section~\ref{RADIAL}. The final inventory in \nolinkurl{bands/run.py} also rejects trapped worker failures. The numbers of adaptive leaves describe one replay. The criterion is closure of every child of every split by a sign test valid on its whole domain.

\paragraph{AI disclosure.}
OpenAI Codex developed the mathematical argument, wrote and ran the
verification programs, drafted the manuscript and checked the proof
in natural language.
\end{document}